\documentclass[leqno]{article}

\usepackage[english]{babel}

\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage{slashed}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true,hyperfootnotes=false]{hyperref}

\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}

\usepackage{comment}

\usepackage{accents}

\newlength{\dhatheight}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}
\newcommand{\C}{\mathrm{C}}

\newcommand{\E}{\ensuremath{\mathbb{E}}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\N}{\ensuremath{\mathbb{N}}}
\newcommand{\B}{\mathrm{B}}

\let\L\relax 
\newcommand{\L}{\mathrm{L}}

\newcommand{\M}{\mathrm{M}}

\newcommand{\diag}{\mathrm{diag}} 

\newcommand{\dist}{\mathrm{d}}

\let\cal\relax
\newcommand{\cal}{\mathcal}

\newcommand{\Z}{\ensuremath{\mathbb{Z}}}

\newcommand{\R}{\ensuremath{\mathbb{R}}}

\newcommand{\W}{\mathrm{W}}
\newcommand{\sgn}{\mathrm{sgn}}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\VN}{\mathrm{VN}}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}

\newcommand{\xra}{\xrightarrow}
\newcommand{\co}{\colon}

\newcommand{\ot}{\otimes}
\newcommand{\ovl}{\overline}
\newcommand{\otvn}{\ovl\ot}

\newcommand{\cb}{\mathrm{cb}}

\let\i\relax 
\newcommand{\i}{\mathrm{i}}

\newcommand{\ov}{\overset}

\newcommand{\epsi}{\varepsilon}
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}} 
\newcommand{\e}{\mathrm{e}} 
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}}

\DeclareMathOperator{\Span}{span} 
\DeclareMathOperator{\Lip}{\mathrm{Lip}}

\DeclareMathOperator{\tr}{Tr} 
\DeclareMathOperator{\Tr}{Tr} 
\let\ker\relax 
\DeclareMathOperator{\ker}{Ker}

\DeclareMathOperator{\rank}{rank} 
\let\Re\relax 
\DeclareMathOperator{\Re}{Re} 
\let\Im\relax 
\DeclareMathOperator{\Im}{Im} 
\DeclareMathOperator{\card}{card}

\newtheorem{thm}{Theorem}[section]
\newtheorem{defi}[thm]{Definition}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}

\newtheorem{remark}[thm]{Remark}
\newtheorem{example}[thm]{Example}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}

\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}

\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}

\newcommand\reallywidehat[1]{\arraycolsep=0pt\relax
\begin{array}{c}
\stretchto{
  \scaleto{
    \scalerel*[\widthof{\ensuremath{#1}}]{\kern-.5pt\bigwedge\kern-.5pt}
    {\rule[-\textheight/2]{1ex}{\textheight}} 
  }{\textheight} 
}{0.5ex}\\           
#1\\                 
\rule{-1ex}{0ex}
\end{array}
}

\newcommand{\OH}{\mathrm{OH}}

\newcommand{\ttau}{\mathcal{T}}
\newcommand{\sym}{\mathop{\rm Re}}
\newcommand{\oppo}{\mathrm{op}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\bd}{\boldsymbol{b}}
\newcommand{\cdt}{\boldsymbol{c}}
\newcommand{\ad}{\boldsymbol{a}}

\newcommand{\eps}{\epsi}

\newcommand{\vv}{\mathcal{V}}
\newcommand{\specgap}{\mathcal{L}}
\newcommand{\columnb}{\mathsf{B}}
\newcommand{\Nf}{\mathsf{N}}
\newcommand{\Vd}{V_{\mathrm{diag}}}
\newcommand{\vecop}{\operatorname{vec}}
\hypersetup{pdftitle={The operator Hilbert space in preduals of von Neumann algebras},pdfauthor={C\'edric Arhancet},pdfsubject={Operator spaces, noncommutative L1-spaces, free Araki--Woods factors},pdfkeywords={operator Hilbert space, noncommutative L1-spaces, free Araki--Woods factors, type III factors, injective von Neumann algebras, complete isometry, quantum channels}}

\begin{document}


\selectlanguage{english}
\title{\bfseries The operator Hilbert space in preduals of von Neumann algebras}
\date{}
\author{\bfseries C\'edric Arhancet}
\maketitle
\begin{abstract}
We study completely isometric embeddings of Pisier's operator Hilbert space $\mathrm{OH}$ into preduals of von Neumann algebras. We give an explicit linear complete isometry of $\mathrm{OH}$ into the predual of the free Araki--Woods factor associated with the translations of the real line of infinite multiplicity, a factor of type $\mathrm{III}_1$ with separable predual. Each basis vector is sent to a multiple of the sum of two matrix coefficients pairing the vacuum with a fixed one-particle vector, and no ultraproduct is involved. Whether $\mathrm{OH}$ embeds completely isometrically into some noncommutative $\mathrm{L}^1$-space was asked by Pisier and by Haagerup and Musat, and an earlier construction by the author used an ultraproduct. For the normalized trace norms in the finite corners of the continuous core cut out by our windows of width $R$, the error is $O(\tfrac{1}{R})$ and has exact order $\tfrac{1}{R}$ already for the scalar test $1$ as $R \to \infty$. Crossed products by countable groups of modular automorphisms and a direct periodic model give complete isometries of $\mathrm{OH}$ into the predual of a factor of each type $\mathrm{III}_\lambda$, $0 \leq \lambda \leq 1$, including Shlyakhtenko's factors $T_\lambda$. In contrast, the two-dimensional operator Hilbert space $\mathrm{OH}_2$ admits no complete isometry into the predual of an injective or semifinite von Neumann algebra, although its completely bounded distortion can be arbitrarily close to one in the predual of every infinite-dimensional factor, as follows from earlier finite-dimensional models of the author, since the predual of every matrix algebra embeds completely isometrically into the predual of such a factor. The injective obstruction rests on a recovery bound for every sequence of pairs of matrices representing the basis of $\mathrm{OH}_2$ in matrix preduals with asymptotically correct norms at each fixed matrix level. For each fixed quantum memory bound $m$, the lower limit along the sequence of the least sum of the two trace norm errors is bounded below by the same positive constant, independent of $m$ and the sequence. The number of classical outcomes may grow arbitrarily with the index.
\end{abstract}
\makeatletter
\renewcommand{\@makefntext}[1]{#1}
\makeatother
{\small\tableofcontents}


\section{Introduction}
\label{sec:intro}

\subsection{\texorpdfstring{The operator Hilbert space in noncommutative $\L^1$-spaces}{The operator Hilbert space in noncommutative L1-spaces}}

The operator Hilbert space $\OH$ of Pisier \cite{Pis} is the unique operator space structure on $\ell^2$ which is completely isometric, in the canonical way, to its antidual. It occupies in operator space theory the place of $\ell^2$ among Banach spaces. The predual $\cal{M}_*$ of a von Neumann algebra $\cal{M}$, that is the noncommutative $\L^1$-space of $\cal{M}$, carries a natural operator space structure, recalled in Section~\ref{sec:prelim}. The basic question is which preduals contain $\OH$, or its two-dimensional subspace $\OH_2$, and in which sense. For Banach spaces, the corresponding question is elementary: independent standard complex Gaussian variables span an isometric copy of $\ell^2$ in $\L^1([0,1])$, up to a normalization constant, since a linear combination $\sum_ia_i\gamma_i$ of such variables is again a complex Gaussian variable with variance $\sum_i|a_i|^2$. At the level of operator spaces, all the matrix norms have to be preserved, and the type of the von Neumann algebra enters.

The question has a long history. Junge proved that $\OH$ embeds completely isomorphically into the predual of a von Neumann algebra with QWEP \cite[Theorem 3]{Jun}. The construction of the target algebra passes through an ultraproduct of free products \cite[proof of Theorem 7.11 pp.~277--278]{Jun}, and Junge remarked, without giving the details, that by Speicher's central limit theorem the von Neumann algebra underlying the embedding of $\OH$ can be identified with a free quasi-free factor of type $\mathrm{III}_1$ in the sense of Shlyakhtenko \cite[Remark 7.13 pp.~278--279]{Jun}. Pisier gave a second proof, with the constant $2$, in the predual of a free Araki--Woods algebra, through a normal projection whose coefficients pair the vacuum with one-particle vectors \cite[Lemma 2.11 p.~3999 and Appendix pp.~4007--4014]{Pis04b}. He also proved that $\OH$ does not embed completely isomorphically into the predual of a semifinite von Neumann algebra \cite{Pis04}. Junge obtained completely isomorphic embeddings into the predual of the hyperfinite factor $R_\infty$ of type $\mathrm{III}_1$ \cite{Jun06}, and Haagerup and Musat proved that the completely bounded constant can be taken at most $\sqrt{2}$ in this case \cite[Corollary 3.8 p.~620]{HM07}. The existence of a completely isometric embedding of $\OH$ into some noncommutative $\L^1$-space was left open in \cite[Remark following Corollary 7.16 p.~145]{Pis03}, in \cite[Remark A.4 p.~4014]{Pis04b} and in \cite[p.~590]{HM07}. A positive answer was given in the preprint \cite{Arh}, again through an ultraproduct: $\OH$ embeds completely isometrically into the predual of the bidual of a C$^*$-algebraic ultrapower of the free group factor $\VN(\mathbb F_\infty)$ \cite[Theorem 1.1]{Arh}, and into the predual of a $\sigma$-finite factor of type $\mathrm{III}$ \cite[Corollary 6.4 p.~22]{Arh}. Here we have converted the convention of \cite[Section 2 and Theorem 6.2]{Arh}, where $\L^1(\cal{M})$ carries the structure of $(\cal{M}^{\mathrm{op}})_*$ and $\cal{M}$ is itself the opposite of the bidual in that construction.

Two questions are left open by these results. First, the ultraproduct does not say which concrete von Neumann algebras have a predual containing $\OH$ completely isometrically, nor does it provide normal functionals given by closed formulas. Secondly, it is natural to ask whether a nonzero type $\mathrm{III}$ summand is necessary for complete isometries, as it is for complete isomorphisms of the infinite-dimensional space $\OH$ by \cite{Pis04}, and whether the finite-dimensional space $\OH_2$ already requires a non-injective target. The present paper addresses both questions. The first part gives an explicit complete isometry into a prescribed factor with separable predual, and into factors of each type $\mathrm{III}_\lambda$. The second part shows that injectivity and semifiniteness are obstructions, already for $\OH_2$, and interprets the injective obstruction as an obstruction to the approximate recovery of quantum states through quantum memories of bounded size.

\subsection{\texorpdfstring{An explicit copy of $\OH$ in a free Araki--Woods factor}{An explicit copy of OH in a free Araki-Woods factor}}

Let $\cal{P}_\infty$ be the free Araki--Woods factor associated with the translation representation $(U_t f)(v) = f(v-t)$ of $\R$ on the real Hilbert space $\L^2(\R,\ell^2_\R)$, where $\ell^2_\R$ is the closed real span of the canonical basis $(\delta_j)_{j \geq 1}$ of $\ell^2$. Recall that it is generated by the fields $\ell(\xi)+\ell(\xi)^*$ on a full Fock space, where $\xi$ runs through a real subspace determined by the representation, and that the vacuum vector $\Omega$ defines a faithful normal state, the free quasi-free state (Subsection~\ref{subsec:faw}). By a theorem of Shlyakhtenko \cite[Theorem 6.10 p.~366]{Shl97}, $\cal{P}_\infty$ is a factor of type $\mathrm{III}_1$, and its predual is separable. After a Fourier transform, the one-particle space becomes $\L^2(\R,\ell^2)$, the logarithm of the modular operator of the vacuum state acts on one-particle vectors by multiplication by the frequency $u$, and the modular conjugation is $\xi(u) \mapsto \ovl{\xi(-u)}$ (Lemma~\ref{lem:fourier}). Let $(e_j)_{j \geq 1}$ be the canonical basis of $\OH$, and put
\begin{equation}
\label{eq:intro-constants}
\kappa \ov{\mathrm{def}}{=} \frac{2\pi}{\sqrt{3}} ,
\quad
c_* \ov{\mathrm{def}}{=} \frac{8\kappa^{\frac{3}{2}}}{3\pi} .
\end{equation}

\begin{thm}
\label{thm:intro-explicit}
For any integer $j \geq 1$, consider the one-particle vector $g_j \in \L^2(\R,\ell^2)$ and the normal functional $\rho_j$ on $\cal{P}_\infty$ defined by
\[
g_j(u) \ov{\mathrm{def}}{=} \sqrt{\frac{3}{2}}\one_{(-\infty,0)}(u)\e^{\frac{u}{4}}\delta_j ,
\quad
\rho_j(a) \ov{\mathrm{def}}{=} \la a\Omega,g_j\ra+\la ag_j,\Omega\ra ,
\quad a \in \cal{P}_\infty .
\]
Then the linear map $\OH \to (\cal{P}_\infty)_*$, $e_j \mapsto \tfrac{2}{c_*}\rho_j$, is a complete isometry. Moreover the free Araki--Woods factor $\cal{P}_\infty$ is not injective.
\end{thm}

This is Theorem~\ref{thm:explicit}, which holds for any multiplicity $m \in \{1,2,\ldots\} \cup \{\infty\}$, with $\OH_m$ in place of $\OH$. The functionals are fixed before any matrix norm is tested. They do not depend on a choice of witnesses, of a subsequence or of an ultrafilter. The non-injectivity of $\cal{P}_\infty$ is classical, since free Araki--Woods factors are full \cite[Th\'eor\`eme 2.7(1) p.~937-11]{Vae04} (Remark~\ref{rem:full}), and Theorem~\ref{thm:main} below gives an independent proof. A completely isomorphic embedding with constant $2$ into a free Araki--Woods algebra was obtained by Pisier \cite[Appendix]{Pis04b}, by functionals of the same shape. Theorem~\ref{thm:intro-explicit} shows that a suitable choice of the one-particle vectors gives the constant one.

What does the explicit construction add to the ultraproduct approach of \cite{Arh}? First, the target is prescribed in advance, it is a factor with separable predual, and its type is known. Secondly, the functionals are normal and given by closed formulas, which allows one to transport them along conditional expectations and crossed products. Thirdly, the proof is quantitative. For a finite tuple $x = (x_1,\ldots,x_d)$ of $s \times s$ matrices, let $\omega_x$ be the normal functional on $\M_s \otvn \cal{P}_\infty$ defined by $\omega_x([a_{kl}]) \ov{\mathrm{def}}{=} \sum_{j=1}^{d}\sum_{k,l=1}^{s}(x_j)_{lk}\rho_j(a_{kl})$. Its norm, which equals $\tfrac{c_*}{2}\Nf(x)$ with $\Nf$ as in \eqref{eq:N}, is approached at the rate $O(\tfrac{1}{R})$ by trace norms computed in finite corners of width $R$ of the continuous core of $\cal{P}_\infty$ (Corollary~\ref{cor:window-rate}), and the matrix norms of $\sum_{j=1}^{d}x_j \ot \rho_j$ in $\M_s((\cal{P}_\infty)_*)$ are suprema of such norms. The constant in Corollary~\ref{cor:window-rate} is $\sqrt{3\pi^3}$, obtained from the Tomita relation on the first chaos, and the order $\tfrac{1}{R}$ is sharp for this window procedure with its stated normalization. Indeed, in the scalar case, the deficit is equivalent to an explicit integral divided by $R$ (Proposition~\ref{prop:scalar-deficit}).

The method is the following. By Pisier's formula, the matrix norms of $\OH_d$ are given by a completely positive map $\Phi_x$ on $\M_s$, and the dual trace norms $\Nf(x)$ are given by the balancing equations of Lemma~\ref{lem:balance}. In the preprint \cite{Arh}, these trace norms appear in the limit $\eps \to 0$ of operator-valued circular systems whose covariance has the density $t^{-\frac{5}{3}}$ on $[\eps,\tfrac{1}{\eps}]$, through a Dyson equation \cite[Proposition 4.4 and Theorem 5.4]{Arh}. We formulate this limit for abstract operator-valued semicircular systems (Proposition~\ref{prop:dyson-limit}), and we realize such a system inside the continuous core $\cal{P}_\infty \rtimes_{\sigma} \R$, without using the identification of the core. The total frequency $Q$ of the core plays the role of the variable $\tfrac{2}{3}\log t$. A window $\one_I(Q)$, where $I = [-\tfrac{R}{2},\tfrac{R}{2}]$, carries a finite trace. The compressed fields $\one_I(Q)\e^{\frac{Q}{2}}(\ell(\xi)+\ell(\xi)^*)\e^{\frac{Q}{2}}\one_I(Q)$ have exactly the required covariance when $\xi$ has the profile $\e^{-\frac{u}{4}}$ on $[-R,R]$. A Fourier averaging over the window brings the traces back to the factor $\cal{P}_\infty$, where they become the coefficients $\rho_j$. The Tomita reflection exchanges the two halves of the profile, which is why each $\rho_j$ is a sum of two matrix coefficients and why $g_j$ is supported on the negative frequencies. The profile $\e^{-\frac{u}{4}}$ on the whole line is not square integrable, which is why the construction uses windows of finite width.

\subsection{Factors of each type III}

Composition with a normal conditional expectation preserves complete isometries of $\OH$ (Lemma~\ref{lem:cond-exp}). Let $\varphi$ be the vacuum state of $\cal{P}_\infty$. For any countable subgroup $G$ of $\R$, equipped with the discrete topology, consider the crossed product $\cal{N}_G \ov{\mathrm{def}}{=} \cal{P}_\infty \rtimes_{\sigma^\varphi|_G} G$ by the restriction of the modular group, with its zeroth Fourier coefficient $E \co \cal{N}_G \to \cal{P}_\infty$, described below. The crossed product is generated by a canonical copy $\pi_\sigma(\cal{P}_\infty)$ of $\cal{P}_\infty$ and by unitaries $u_g$, $g \in G$, implementing $\sigma^\varphi|_G$, and $E$ is the faithful normal conditional expectation onto $\pi_\sigma(\cal{P}_\infty)$ with $E(u_g) = 0$ for $g \neq 0$. Here and in Theorem~\ref{thm:intro-types}, $\cal{P}_\infty$ is identified with $\pi_\sigma(\cal{P}_\infty)$, so that the functional $\rho_j \circ E$ below is the functional $\rho_j \circ \pi_\sigma^{-1} \circ E$ of Theorem~\ref{thm:types}, part 2.

\begin{thm}
\label{thm:intro-types}
\begin{enumerate}
\item For any countable subgroup $G$ of $\R$, the crossed product $\cal{N}_G$ is a non-injective factor with separable predual, with Connes invariants
\[
T(\cal{N}_G) = G ,
\quad
S(\cal{N}_G) \cap (0,\infty) = \{\e^{u} : u \in \R,\ \e^{\i gu} = 1 \text{ for any } g \in G\} ,
\]
and the map $e_j \mapsto \tfrac{2}{c_*}\rho_j \circ E$ is a complete isometry of $\OH$ into $(\cal{N}_G)_*$. The factor $\cal{N}_G$ is of type $\mathrm{III}_1$ for $G = \{0\}$, of type $\mathrm{III}_\lambda$ for $G = \tfrac{2\pi}{|\log\lambda|}\Z$ with $0 < \lambda < 1$, and of type $\mathrm{III}_0$ for any countable dense subgroup $G$ of $\R$, for instance $G = \Z+\sqrt{2}\Z$.
\item For any $0 < \lambda < 1$, we have $\cal{P}_\infty \rtimes_{\sigma^\varphi_{t_0}} \Z \simeq T_\lambda$ with $t_0 \ov{\mathrm{def}}{=} \tfrac{2\pi}{|\log\lambda|}$, where $T_\lambda$ is Shlyakhtenko's free Araki--Woods factor of type $\mathrm{III}_\lambda$. Consequently, $\OH$ embeds completely isometrically into $(T_\lambda)_*$, and into the predual of the free Araki--Woods algebra of any strongly continuous orthogonal representation $(U_t)_{t \in \R}$ on a separable real Hilbert space whose complexification has an eigenvector $\xi$ with $U_t\xi = \e^{\i bt}\xi$ for any $t \in \R$, for some real number $b \neq 0$.
\end{enumerate}
\end{thm}

Every countable subgroup $G$ of $\R$ is either $\{0\}$, or cyclic and nonzero, hence of the form $\tfrac{2\pi}{|\log\lambda|}\Z$ for a unique $0 < \lambda < 1$, or dense. Indeed, if $G \neq \{0\}$, its closure $\ovl{G}$ is a nonzero closed subgroup of $\R$, hence either of the form $c\Z$ with $c > 0$, in which case $G$ is a nonzero subgroup of $c\Z$ and therefore cyclic, or equal to $\R$, in which case $G$ is dense (proof of Theorem~\ref{thm:types}). Hence the three cases of part 1 cover all countable subgroups $G$. The structure of the crossed products $\cal{N}_G$ is known. Factoriality, the invariant $T$ and the type follow from Houdayer and Trom \cite[Theorem A p.~476 and Application D p.~478]{HT21}, and Vaes treated the cyclic and dense cases \cite[proof of Theorem 3.6(c),(e) pp.~159--160]{Vae05}. The isomorphism $\cal{P}_\infty \rtimes_{\sigma_{t_0}} \Z \simeq T_\lambda$ is stated in the proof of \cite[Theorem 3.6(c)]{Vae05}, through identifications of continuous cores and trace-scaling actions which we do not use (Remark~\ref{rem:periodic-vector}). We give a direct proof (Theorem~\ref{thm:periodic}): the translation fields are folded onto an almost periodic free Araki--Woods algebra, and Shlyakhtenko's classification of almost periodic free Araki--Woods factors \cite[Theorem 6.4 pp.~360--361]{Shl97} concludes. This proof also gives explicit normal functionals realizing $\OH$ in this model of $T_\lambda$ (Corollary~\ref{cor:periodic-explicit}). Compared with \cite{HT21} and \cite{Vae05}, Theorem~\ref{thm:intro-types} adds the transfer of the copy of $\OH$ and a proof of the isomorphism with $T_\lambda$ which does not use continuous cores.

The multiplicity of the translation representation is not essential. If the representation contains the translations of multiplicity one together with a nonzero fixed vector, then a Haar unitary of the centralizer of the vacuum state conjugates the free Araki--Woods factor $\cal{P}_1$ of multiplicity one into infinitely many free copies, which generate an expected copy of $\cal{P}_\infty$ (Proposition~\ref{prop:atom}). This applies to the two factors $\Gamma(\lambda+\delta_0,1)''$ and $\Gamma(\lambda+\delta_0,2)''$ of Shlyakhtenko, which are not isomorphic by \cite[Corollary D p.~3]{HSV}, a result first obtained in the preprint \cite[Theorem 1(a) p.~2]{Shl03}, which was not published separately and was incorporated into \cite{HSV}, see \cite[p.~4]{HSV} (Remark~\ref{rem:atom}). For the factor $\cal{P}_1$ itself, the companion paper \cite{ArhB} proves that $(\cal{P}_1,\varphi) \simeq (\cal{P}_\infty,\varphi)$ by a state-preserving isomorphism \cite[Theorem~4.4]{ArhB}, so that the predual of $\cal{P}_1$ also contains $\OH$ completely isometrically (Remark~\ref{rem:P1}, part 2). None of the theorems proved here depends on \cite{ArhB}.


\subsection{Obstructions from injectivity and semifiniteness}

The type $\mathrm{III}$ targets of Theorems~\ref{thm:intro-explicit} and \ref{thm:intro-types} cannot be replaced by injective or semifinite algebras, even for the operator Hilbert plane $\OH_2$, the span of the first two basis vectors $e_1,e_2$ of $\OH$. Recall that a von Neumann algebra $\cal{M}$ acting on a Hilbert space $H$ is injective if there is a projection of norm one from $\B(H)$ onto $\cal{M}$.

\begin{thm}
\label{thm:main}
Let $\cal{M}$ be an injective von Neumann algebra. There is no linear complete isometry of $\OH_2$ into the predual $\cal{M}_*$.
\end{thm}

\begin{thm}
\label{thm:sf}
Let $\cal{M}$ be a semifinite von Neumann algebra. There is no linear complete isometry of $\OH_2$ into the predual $\cal{M}_*$.
\end{thm}

We make no separability or factoriality assumption. By Connes' theorem \cite[Theorem 6 pp.~74--75]{Con76}, a factor acting on a separable Hilbert space is injective if and only if it is hyperfinite. Hence Theorem~\ref{thm:main} applies to every hyperfinite factor with separable predual, in particular to $R_\infty$. It also applies to the weak$^*$ closure of the union of an upward directed family of finite-dimensional $*$-subalgebras (Remark~\ref{rem:afd-injective}). The case of direct sums of matrix algebras was obtained in \cite[Corollary 6.4 p.~17]{ArhCR}. For the infinite-dimensional space $\OH$ and a semifinite algebra, the conclusion already follows from \cite{Pis04}, even for complete isomorphisms. The cases not covered by these results are those of $\OH_2$, for which only complete isometries are concerned since every linear isomorphism between finite-dimensional operator spaces is a complete isomorphism, and of injective algebras which are not semifinite. Consequently, a von Neumann algebra whose predual contains $\OH_2$ completely isometrically is neither injective nor semifinite. Non-injectivity alone does not suffice: the predual of the free group factor $\VN(\mathbb{F}_2)$, which is semifinite, contains no complete isometric copy of $\OH_2$ (Corollary~\ref{cor:free}).

For an injective linear map $u$ from $\OH_2$ into an operator space we denote by $u^{-1}$ the inverse map defined on the range of $u$, and we call $\|u\|_\cb\|u^{-1}\|_\cb$ the distortion of $u$.

\begin{cor}
\label{cor:inf}
Let $\cal{M}$ be a von Neumann algebra such that, for any integer $n \geq 1$, the predual $(\M_n)_*$ embeds completely isometrically into $\cal{M}_*$. This holds for every infinite-dimensional factor (Remark~\ref{rem:almost}, part 1). Then
\[
\inf\big\{\|u\|_\cb\|u^{-1}\|_\cb : u \co \OH_2 \to \cal{M}_* \text{ linear and injective}\big\} = 1 .
\]
If $\cal{M}$ is moreover injective or semifinite, this infimum is not attained.
\end{cor}

The value one of the infimum already follows from the finite models of \cite[Corollary 6.3(1) p.~21]{Arh} and \cite[Proposition 6.8 p.~19]{ArhCR}. The non-attainment follows from Theorems~\ref{thm:main} and \ref{thm:sf}. The word ``isometric'' cannot be understood in the Banach sense. For instance $e_1 \mapsto e_{11}$, $e_2 \mapsto e_{12}$ defines an isometry of the Hilbert plane into $(\M_2)_*$, which is not a complete isometry of $\OH_2$ (Remark~\ref{rem:banach-isometry}).

The proofs of Theorems~\ref{thm:main} and \ref{thm:sf} use matrix models. For a sequence of pairs $\bd^{(j)} = (b_1^{(j)},b_2^{(j)})$ of $n_j \times n_j$ matrices we consider the linear maps $u_j \co \OH_2 \to (\M_{n_j})_*$, $e_i \mapsto b_i^{(j)}$, where a matrix $b$ represents the functional $z \mapsto \Tr(bz)$. We say that the sequence satisfies condition (G) if for any integer $s \geq 1$
\begin{equation}
\label{eq:G}
\lim_{j \to \infty}\sup\bigg\{\Big|\Big\|\sum_{i=1}^{2}x_i \ot b_i^{(j)}\Big\|_{\M_s((\M_{n_j})_*)}-1\Big| : x \in \M_s(\OH_2),\ \|x\|_{\M_s(\OH_2)} = 1\bigg\} = 0 .
\end{equation}
In words, the maps $u_j$ preserve the norms asymptotically at each fixed matrix level. Pointwise convergence on each level suffices. Indeed, the seminorms $x \mapsto \|\sum_{i=1}^{2}x_i \ot b_i^{(j)}\|_{\M_s((\M_{n_j})_*)}$ are then bounded on a basis of the finite-dimensional space $\M_s(\OH_2)$ uniformly in $j$, since convergent sequences of real numbers are bounded. Hence, writing each $x$ in this basis and using the equivalence of all norms on a finite-dimensional space, there is a constant $C_s \geq 0$, independent of $j$, such that each of these seminorms is bounded by $C_s\|\cdot\|_{\M_s(\OH_2)}$. By the triangle inequality for seminorms they are then $C_s$-Lipschitz for the norm of $\M_s(\OH_2)$, hence equicontinuous, and their pointwise convergence to the continuous function $x \mapsto \|x\|_{\M_s(\OH_2)}$ becomes uniform on the compact unit sphere. Sequences satisfying (G) exist by Corollary~\ref{cor:G-exists}. A pair $\ad = (a_1,a_2)$ of $n \times n$ matrices is block diagonal for a partition $\{1,\ldots,n\} = J_1 \sqcup \cdots \sqcup J_p$ with block sizes at most $m$ if $|J_l| \leq m$ and if $a_1$ and $a_2$ map $\ell^2_{J_l}$ into itself for each $1 \leq l \leq p$. For a pair $\bd = (b_1,b_2)$ of $n \times n$ matrices and an integer $m \geq 1$ we put
\begin{equation}
\label{eq:beta}
\beta_m(\bd) \ov{\mathrm{def}}{=} \inf_{h,U,\ad}\sum_{i=1}^{2}\big\|U(b_i\ot h)U^*-a_i\big\|_1 ,
\end{equation}
where $h \in \M_r$ is any density, that is a positive matrix of trace one, $r \geq 1$, $U \in \M_{nr}$ is one unitary, and $\ad = (a_1,a_2)$ is any pair of $nr \times nr$ matrices which is block diagonal for one partition with block sizes at most $m$. Neither the number of blocks nor the rank of $h$ is bounded. The same definition is used for tuples of any length and for a single matrix.

\begin{thm}
\label{thm:uniform}
There is an absolute constant $\delta > 0$ such that, for any sequence $(\bd^{(j)})$ satisfying (G), we have
\begin{equation}
\label{eq:uniform}
\liminf_{j \to \infty}\beta_m(\bd^{(j)}) \geq \delta \quad \text{for any fixed } m \geq 1 .
\end{equation}
\end{thm}

There is no distributional hypothesis on the pairs, and the order of the quantifiers is essential: taking $m$ equal to the size of the current pair would give zero. Consequently, if the pairs of a sequence satisfying (G) admit block diagonal approximations whose errors in \eqref{eq:beta} are eventually smaller than a fixed number $\delta' < \delta$, then the maximal block sizes of these approximating partitions tend to infinity. The normalization contained in (G) is necessary, since multiplying $\bd^{(j)}$ by $\tfrac{1}{j}$ does not change the distortion of $u_j$ for all sufficiently large $j$ (when $u_j$ is injective by (G) at level one) but gives $\beta_1(\tfrac{1}{j}\bd^{(j)}) \leq \tfrac{1}{j}\sum_{i=1}^{2}\|b_i^{(j)}\|_1 \to 0$. The first proof of Theorem~\ref{thm:main}, for algebras generated by an upward directed family of finite-dimensional $*$-subalgebras, deduces it from Theorem~\ref{thm:uniform} (Proposition~\ref{prop:main-afd}). Indeed, a complete isometry into the predual of an infinite tensor product would give, by restriction to finite tensor products, a sequence satisfying (G) whose later terms are close to amplifications of one earlier term of fixed size.

\subsection{Approximate recovery through quantum memories of bounded size}

The general case of Theorem~\ref{thm:main} is deduced from an obstruction in quantum information. How much quantum memory does one need to retain two matrix coefficients? Let $\bd = (b_1,b_2)$ be a pair of $n \times n$ matrices and let $m \geq 1$ be an integer. We consider composites $\Psi \circ \Gamma$ of two channels $\Gamma \co (\M_n)_* \to \cal{B}_*$ and $\Psi \co \cal{B}_* \to (\M_n)_*$, where $\cal{B} \ov{\mathrm{def}}{=} \bigoplus_{\ell = 1}^N \M_{d_\ell}$ is a finite direct sum of matrix algebras, for integers $N \geq 1$ and $1 \leq d_\ell \leq m$. Here a channel is the preadjoint of a normal unital completely positive map. The index $\ell$ is a classical record. Its number $N$ of values is finite but arbitrary, and only the largest dimension $m$ of a quantum register used with any one outcome is charged. Neither channel is told which coefficient was supplied.

\begin{thm}
\label{thm:intro-qrate}
There exists a constant $\epsi_0 > 0$ with the following property. For any sequence $(\bd^{(j)})_{j \geq 1}$ satisfying (G) and any integer $m \geq 1$, we have
\[
\liminf_{j \to \infty}\ \inf_{\Psi,\Gamma}\ \sum_{i=1}^{2}\big\|\Psi\Gamma(b_i^{(j)})-b_i^{(j)}\big\|_1 \geq \epsi_0 ,
\]
where the infimum runs over the composites described above with block sizes at most $m$.
\end{thm}

This result is Theorem~\ref{thm:qrate}. In words, no channel through a quantum memory of bounded size, even assisted by an arbitrarily large classical memory, approximately recovers the matrix models of $\OH_2$, in the asymptotic sense above. The threshold index for any lower bound strictly below $\epsi_0$ may depend on the sequence and on $m$. The number of classical outcomes is allowed to vary with $j$. The constant $\epsi_0$ is not explicit. Incompressible families of states were found by Wolff, Christandl, Durhuus, Hirche and Winter \cite{WCDHW}. For families built from independent Haar unitaries they give explicit lower bounds for the trace norm error of the joint classical-quantum state, that is for the error averaged over the labels with their probabilities, with at least three labels \cite[Proposition 9 p.~11]{WCDHW} and with at least eight labels \cite[Proposition 8 p.~11]{WCDHW}, using a spectral gap on the traceless Hilbert--Schmidt space. For the selfadjoint average with a fixed even number of terms greater than two, the independent Haar unitaries being paired with their adjoints, Hastings \cite{Has07} proved that this gap holds with probability tending to one as the dimension tends to infinity. The induced norm here is the $2$-to-$2$ norm, as detailed in Remark~\ref{rem:qrate-interpretation}. In these two propositions the dimension of the whole output, classical registers included, is charged. Their argument uses the memory only through the ranks of the Kraus operators of the composite channel. For a memory with a classical register, these Kraus operators can be chosen to factor through a single block, so that the same argument charges only the largest block. A classical record of arbitrary finite size which is not charged is allowed in \cite[Theorem 10 p.~12 and Corollary 19 p.~16]{WCDHW}, for Haar random pure states on a tripartite system, where the loss of mutual information is bounded below once the reference system is large, and in a variant with a classical reference, that is with a large number of labels \cite[p.~17]{WCDHW}. By \cite[Lemma 3 p.~3]{WCDHW}, such a loss also bounds the trace norm recovery error from below. An arbitrary amount of classical side information which is not charged was already allowed by Bluhm, Rauber and Wolf \cite[Definition 4.1 and Theorem 5.1]{BRW} for the compression relative to a fixed compact set of observables, with an error threshold depending on this set. Song and Zong \cite[Theorem~1 and Section~II p.~2]{SZ} gave families of two states for which any fixed fractional reduction of the output dimension, all classical registers being counted in this dimension, loses an amount of mutual information bounded below independently of the input dimension. The point of Theorem~\ref{thm:intro-qrate} is universality: the obstruction holds, with one threshold, for every sequence of matrix models of $\OH_2$ satisfying (G), without any distributional assumption, for two coefficients and with a classical register which is not charged. In its proof the limiting spectral gap of Theorem~\ref{thm:gap}, which is a gap for a limiting distribution and not for operator norms at finite sizes, replaces the gap of random unitary channels. The consequences of Theorem~\ref{thm:intro-qrate} for the compression of finite families of states, obtained by normalizing the positive and negative parts of the real and imaginary parts of the coefficients, are studied in the companion paper \cite{ArhD}, together with reductions to two states.

The proof of Theorem~\ref{thm:intro-qrate} contains a variational step, which is a quantitative and dimension-free version of the argument of Petz for the equality case in the monotonicity of quasi-entropies \cite[proof of Theorem 3 pp.~103--105]{Pet88}. For $A \geq 0$ and $B > 0$ with $A \leq CB$ and $\lambda > 0$, the minimum of $\Tr(1-x)A(1-x)^*+\lambda\Tr x^*Bx$ over the matrices $x$ is attained at a Schur multiplier of the spectral ratios of $A$ and $B$, and this minimum can only increase under a channel. After a Fourier transform in the logarithm of the spectral ratio, approximate preservation of both matrices forces the Kraus operators to change scales in approximately the same way in the weighted mean square estimate for $A$ and for $B$ (Lemma~\ref{lem:qshift}). The filtered Kraus operators give vectors of small energy for the quadratic form of Theorem~\ref{thm:gap}, at a cost of order $D^2$ for a memory of size $D$, and a high moment gives a contradiction with the spectral gap. Finally, Theorem~\ref{thm:main} follows for an arbitrary injective von Neumann algebra: by the implication from injectivity to semidiscreteness in the form of Lemma~\ref{lem:semidiscrete}, a complete isometry of $\OH_2$ into its predual would produce a sequence satisfying (G) which, for each fixed error tolerance, is eventually recovered within that tolerance through one matrix algebra whose size depends on the tolerance, contradicting Theorem~\ref{thm:intro-qrate} (Section~\ref{sec:recovery}).

\subsection{Approach to the obstructions}

Our starting point for the obstructions is that all trace norms $\|\sum_{i=1}^{2}x_i\ot b_i\|_1$ can be recovered from the matrix norms of the predual, by a factorization formula of Pisier (Proposition~\ref{prop:test}). A logarithmic determinant identity then gives the integrated traces of arbitrary nonempty words in the entries of a bounded transform of the column $(b_1,b_2)^{\mathsf T}$ (Lemma~\ref{lem:cycle}). We select sixteen spectral subintervals of the left modulus $|b_1^*|$ and one selfadjoint compression involving the second coefficient (Proposition~\ref{prop:windows}). The distribution of the squared intertwining error in the limiting product trace of two copies of this system is supported away from zero (Theorem~\ref{thm:gap}). Since this distribution only depends on the matrix norms, we compute it in a Gaussian model with a weight of exponent $-\tfrac{5}{3}$, the same weight as in the explicit construction of Section~\ref{sec:explicit}. A common block approximation would give a coupling of positive mass with arbitrarily small intertwining cost, which is the rigidity behind Theorem~\ref{thm:uniform}. For Theorem~\ref{thm:sf} we use a single sample and two disjoint spectral bands. For a semifinite realization the traces of the two band projections would have to be equal at almost every scale, which the Mellin transform shows to be incompatible with a nonzero integrable first coefficient.

The main difficulty is that the definition of condition (G) imposes convergence only at each fixed matrix level, with no prescribed rate in the matrix size $n_j$, and that no distributional assumption is made on the pairs. In particular we do not assume any lower spectral bound in operator norm for the intertwining operator of an arbitrary finite model. Norm estimates for the comparison matrices will be used on events of high probability. All the information is extracted from trace norms of pencils at fixed levels, which by Proposition~\ref{prop:test} converge to the universal values $\Nf(x)$, and it is transported to the limiting distribution of the comparison model, where the spectral gap holds. On the side of the explicit construction, the difficulty is to obtain the exact constant one, which requires the exact covariance of the window fields and the exact identification of the limit in Proposition~\ref{prop:dyson-limit}. The explicit constructions of Sections~\ref{sec:pencils}--\ref{sec:types} do not use random matrices, the spectral gap or ultraproducts. The non-injectivity statements of Corollary~\ref{cor:noninjective} and Theorem~\ref{thm:types} rely on Theorem~\ref{thm:main}, but they also follow from fullness (Remark~\ref{rem:full}). Indeed, if $\cal{N}_G$ were injective, composing a projection of norm one onto $\cal{N}_G$ with the conditional expectation onto the copy of the free Araki--Woods factor would give a projection of norm one onto this copy, which is impossible for a full factor of type $\mathrm{III}_1$ with separable predual.

\subsection{Companion papers}

Three companion papers develop questions arising from the present one, and none of them is used to establish our theorems. We explicitly identify the consequences in the final section that use results from the first companion. The first one \cite{ArhB} concerns free Araki--Woods factors: it shows in particular that $(\cal{P}_m,\varphi) \simeq (\cal{P}_\infty,\varphi)$ for any multiplicity $m$ \cite[Theorem~4.4]{ArhB}, so that the predual of $\cal{P}_1$ also contains $\OH$ completely isometrically, although the isomorphism does not provide a first-chaos formula on $\cal{P}_1$ (Remark~\ref{rem:P1}). The second one \cite{ArhC} studies the simultaneous unitary approximation of finite families of states which are approximately recoverable after a channel, after adjoining a common auxiliary state, and shows that the optimal modulus of stability is of logarithmic order. The third one \cite{ArhD} studies the compression of finite families of states, the role of injectivity, and the reduction of a family of states to two states, building on Theorem~\ref{thm:intro-qrate}.

\subsection{Structure of the paper}

Section~\ref{sec:prelim} recalls operator spaces, preduals, the operator Hilbert space, modular theory, the invariants $T$ and $S$, conditional expectations and free Araki--Woods algebras. Section~\ref{sec:pencils} computes the matrix norms of $\OH_d$ and their dual trace norms. Section~\ref{sec:semicircular} proves a trace norm formula for operator-valued semicircular systems. Section~\ref{sec:explicit} proves Theorem~\ref{thm:intro-explicit}, gives the rate of convergence and its optimal order for our normalized windows, and treats free Araki--Woods algebras with a fixed vector. Section~\ref{sec:types} proves Theorem~\ref{thm:intro-types}. The second part begins with catalysts and reference systems in Section~\ref{sec:trans}. Section~\ref{sec:law} describes the Gaussian comparison model, Sections~\ref{sec:words} and \ref{sec:gap} establish the spectral gap, and Section~\ref{sec:blocks} proves Theorem~\ref{thm:uniform}, the first proof of Theorem~\ref{thm:main}, Corollary~\ref{cor:inf} and Theorem~\ref{thm:sf}. Sections~\ref{sec:single} and \ref{sec:choice} compare positive and complex duplication and describe the freedom left by exact spectral constraints. Section~\ref{sec:recovery} proves Theorem~\ref{thm:intro-qrate} and the general case of Theorem~\ref{thm:main}. 


\section{Preliminaries}
\label{sec:prelim}

\subsection{Operator spaces and preduals}

We refer to \cite{ER} and \cite{Pis} for operator spaces. Throughout the paper, inner products are linear in the first variable and antilinear in the second one. An operator space is a closed subspace $E$ of $\B(H)$ for some Hilbert space $H$. For any integer $s \geq 1$, the space $\M_s(E)$ of $s \times s$ matrices with entries in $E$ is normed by the identification of $\M_s(\B(H))$ with $\B(H^s)$, where $H^s$ is the Hilbert direct sum of $s$ copies of $H$. A linear map $u \co E \to F$ between operator spaces is completely bounded if
\[
\|u\|_\cb \ov{\mathrm{def}}{=} \sup_{s \geq 1}\big\|\Id_{\M_s} \ot u\big\|_{\M_s(E) \to \M_s(F)}
\]
is finite. It is a complete isometry if $\Id_{\M_s} \ot u$ is an isometry for any $s \geq 1$, and a complete contraction if $\|u\|_\cb \leq 1$. A linear complete contraction $u \co E \to F$ which admits a completely contractive linear map $v \co F \to E$ with $v \circ u = \Id_E$ is a complete isometry. Indeed, for any $s \geq 1$ and any $x \in \M_s(E)$ we have
\[
\|x\|_{\M_s(E)}
= \big\|(\Id_{\M_s} \ot v)(\Id_{\M_s} \ot u)(x)\big\|_{\M_s(E)}
\leq \big\|(\Id_{\M_s} \ot u)(x)\big\|_{\M_s(F)}
\leq \|x\|_{\M_s(E)} .
\]
For a linear map $\Psi \co E \to \M_s$ we have
\begin{equation}
\label{eq:Smith}
\|\Psi\|_\cb = \|\Id_{\M_s} \ot \Psi\|_{\M_s(E) \to \M_s(\M_s)}
\end{equation}
by Smith's lemma \cite[Proposition 2.2.2 p.~24]{ER}. If $\cal{A}$ and $\cal{B}$ are unital C$^*$-algebras and $T \co \cal{A} \to \cal{B}$ is a completely positive linear map, then $\|T\|_\cb = \|T\| = \|T(1)\|$ by \cite[Lemma 5.1.1 p.~78]{ER}. In particular a unital completely positive map is a complete contraction.

The predual $\cal{M}_*$ of a von Neumann algebra $\cal{M}$ carries the operator space structure induced by the dual $\cal{M}^*$ \cite{ER}: for $[\varphi_{kl}]_{1 \leq k,l \leq s} \in \M_s(\cal{M}_*)$ the norm is the completely bounded norm of the map
\begin{equation}
\label{eq:predual-norm}
\cal{M} \to \M_s ,\quad z \mapsto [\varphi_{kl}(z)]_{1 \leq k,l \leq s} .
\end{equation}
Let $T \co \cal{N} \to \cal{M}$ be a normal completely bounded map between von Neumann algebras. Its preadjoint $T_* \co \cal{M}_* \to \cal{N}_*$, $\varphi \mapsto \varphi \circ T$, satisfies $\|T_*\|_\cb \leq \|T\|_\cb$. Indeed, if $[\varphi_{kl}] \in \M_s(\cal{M}_*)$ and if $\Phi \co \cal{M} \to \M_s$ denotes the map $z \mapsto [\varphi_{kl}(z)]$, then the element $(\Id_{\M_s} \ot T_*)([\varphi_{kl}]) = [\varphi_{kl} \circ T]$ corresponds to the map $\Phi \circ T$, and $\|\Phi \circ T\|_\cb \leq \|\Phi\|_\cb\|T\|_\cb$. In particular, if $T$ is a normal unital completely positive map, then $T_*$ is a complete contraction.

We use the ordinary trace $\Tr$ on matrices, we write $\|a\|_p \ov{\mathrm{def}}{=} (\Tr|a|^p)^{\frac{1}{p}}$ for the Schatten norms, $1 \leq p < \infty$, and $\|a\|$ for the operator norm. The operator space duality $(\M_n)_* \cong S_1^n$ of \cite[Theorem 3.2.3 p.~43]{ER} is defined with the parallel pairing $\la b,c\ra = \sum_{k,l=1}^{n}b_{kl}c_{kl}$ \cite[(1.3.16) p.~14]{ER}. We use instead the trace pairing, which differs from it by the transposition $b \mapsto b^{\mathsf T}$. Thus a matrix $b \in \M_n$ represents the functional $z \mapsto \Tr(bz)$ on $\M_n$, and $\M_s((\M_n)_*)$ carries the matrix norms just described. When we use the parallel pairing of another reference, we transpose the representing matrix once, so that the same functional is represented. For $n \geq 2$, transposition on the whole predual with the pairing fixed is not a complete isometry. Indeed its adjoint is the transposition on $\M_n$, whose $n$th amplification sends the flip $\sum_{i,j=1}^n e_{ij} \ot e_{ji}$, which is a unitary hence has norm one, to $\sum_{i,j=1}^n e_{ij} \ot e_{ij}$, which is $n$ times a rank one projection, hence has norm $n$.

The mass of a tuple $\bd = (b_1,\ldots,b_k)$ of matrices is $\sum_{i=1}^{k}\|b_i\|_1$. A density is a positive matrix of trace one. The amplification of $\bd$ by a density $h$ is the tuple $\bd \ot h \ov{\mathrm{def}}{=} (b_1 \ot h,\ldots,b_k \ot h)$. A channel between the preduals of two von Neumann algebras is the preadjoint of a normal unital completely positive map.

\subsection{The operator Hilbert space}

Let $(e_j)_{j \geq 1}$ be the canonical basis of $\OH$ and, for an integer $d \geq 1$, let $\OH_d$ be the span of $e_1,\ldots,e_d$. By \cite[Theorem 1.1(iii) p.~12]{Pis}, $\OH_d$ is the $d$-dimensional Hilbert space with the orthonormal basis $(e_1,\ldots,e_d)$ and the matrix norms
\begin{equation}
\label{eq:Pisier-formula}
\bigg\|\sum_{j=1}^{d}x_j \ot e_j\bigg\|_{\M_s(\OH_d)} = \bigg\|\sum_{j=1}^{d}x_j \ot \ovl{x_j}\bigg\|^{\frac{1}{2}} ,\quad x_1,\ldots,x_d \in \M_s ,
\end{equation}
the norm on the right-hand side being computed in $\M_s \ot_{\min} \ovl{\M_s}$. The space $\OH$ is the closure of the union of the increasing family $(\OH_d)_{d \geq 1}$ for these matrix norms. Consequently, a linear map defined on the span of the $e_j$ which is a complete isometry on each $\OH_d$ extends by continuity to a complete isometry of $\OH$.

\begin{remark}
\label{rem:banach-isometry}
\normalfont
A Banach isometry of the Hilbert plane need not be a complete isometry of $\OH_2$. For $a,b \in \Cbb$, the matrix $ae_{11}+be_{12}$ of rank at most one has trace norm $(|a|^2+|b|^2)^{\frac{1}{2}}$, so that $e_1 \mapsto e_{11}$, $e_2 \mapsto e_{12}$ is an isometry of the Hilbert plane into $(\M_2)_*$. Consider the matrix level $s = 2$ and the coefficients $x_1 \ov{\mathrm{def}}{=} e_{11}$ and $x_2 \ov{\mathrm{def}}{=} e_{21}$. The matrix $e_{11}$ represents the functional $z \mapsto \Tr(e_{11}z) = z_{11}$ and the matrix $e_{12}$ represents $z \mapsto \Tr(e_{12}z) = z_{21}$. Hence, by \eqref{eq:predual-norm}, the norm of $x_1 \ot e_{11}+x_2 \ot e_{12}$ in $\M_2((\M_2)_*)$ is the completely bounded norm of the map $z \mapsto z_{11}e_{11}+z_{21}e_{21} = ze_{11}$ on $\M_2$, which is one, since right multiplication by the projection $e_{11}$ is a complete contraction which fixes $e_{11}$. On the other hand, put $X \ov{\mathrm{def}}{=} e_{11} \ot \ovl{e_{11}}+e_{21} \ot \ovl{e_{21}}$. Then $X^*X = 2e_{11} \ot \ovl{e_{11}}$, since the cross terms contain the products $e_{11}e_{21} = 0$ and $e_{12}e_{11} = 0$. Hence
\[
\|x_1 \ot e_1+x_2 \ot e_2\|_{\M_2(\OH_2)}
\ov{\eqref{eq:Pisier-formula}}{=}
\|X\|^{\frac{1}{2}}
= \|X^*X\|^{\frac{1}{4}}
= 2^{\frac{1}{4}} \neq 1 .
\]
\end{remark}

\subsection{Von Neumann algebras and modular theory}

We refer to \cite{Tak1}, \cite{Tak2} and \cite{Str} for the theory of von Neumann algebras. For a subset $\cal{S}$ of $\B(H)$ stable under the adjoint, we denote by $\W^*(\cal{S})$ the von Neumann algebra generated by $\cal{S}$. A von Neumann algebra $\cal{M}$ is semifinite if it admits a normal semifinite faithful trace, and a factor is of type $\mathrm{III}$ if it is not semifinite. Let $\varphi$ be a faithful normal state on a von Neumann algebra $\cal{M}$, and let $(\pi_\varphi,\L^2(\cal{M},\varphi),\Omega_\varphi)$ be its GNS construction. The closure $S_\varphi$ of the antilinear map $x\Omega_\varphi \mapsto x^*\Omega_\varphi$, $x \in \cal{M}$, has the polar decomposition $S_\varphi = J_\varphi\Delta_\varphi^{\frac{1}{2}}$, where $\Delta_\varphi$ is the modular operator, a positive nonsingular selfadjoint operator, and $J_\varphi$ is the modular conjugation, an antiunitary involution \cite[Chapter VI]{Tak2}. In particular, for any $x \in \cal{M}$ the vector $x\Omega_\varphi$ belongs to the domain of $\Delta_\varphi^{\frac{1}{2}}$ and $x^*\Omega_\varphi = J_\varphi\Delta_\varphi^{\frac{1}{2}}x\Omega_\varphi$. We have $J_\varphi\Delta_\varphi J_\varphi = \Delta_\varphi^{-1}$ and $J_\varphi\Delta_\varphi^{\i t}J_\varphi = \Delta_\varphi^{\i t}$ for any $t \in \R$. The modular group $\sigma_t^\varphi(x) \ov{\mathrm{def}}{=} \Delta_\varphi^{\i t}x\Delta_\varphi^{-\i t}$ leaves $\cal{M}$ invariant. The centralizer of $\varphi$ is the fixed point algebra of $\sigma^\varphi$. By \cite[2.21(2) p.~27]{Str}, an element $v \in \cal{M}$ belongs to the centralizer if and only if $\varphi(vx) = \varphi(xv)$ for any $x \in \cal{M}$.

For a factor $\cal{M}$, Connes' invariant $T(\cal{M})$ is the set of $t \in \R$ such that $\sigma_t^\varphi$ is inner for some, hence every, faithful normal semifinite weight $\varphi$ \cite[Section 27.1 p.~369]{Str}, and $S(\cal{M})$ is the intersection of the spectra of the modular operators of all faithful normal semifinite weights \cite[Section 28.2 p.~375]{Str}. A factor of type $\mathrm{III}$ is of type $\mathrm{III}_\lambda$ with $0 < \lambda < 1$ if $S(\cal{M}) = \{0\} \cup \lambda^\Z$, of type $\mathrm{III}_1$ if $S(\cal{M}) = [0,\infty)$, and of type $\mathrm{III}_0$ if $S(\cal{M}) = \{0,1\}$ \cite[Section 28.11 p.~383]{Str}.

Unless otherwise specified, von Neumann subalgebras share the unit of the ambient algebra. A conditional expectation from a von Neumann algebra $\cal{M}$ onto a von Neumann subalgebra $\cal{N}$ is a projection of norm one from $\cal{M}$ onto $\cal{N}$. By Tomiyama's theorem \cite[9.1 p.~99]{Str}, it is positive and $\cal{N}$-bimodular, and by \cite[9.3, Proposition p.~101]{Str} it is completely positive. Since it is unital, it is a complete contraction. By Takesaki's theorem \cite[p.~309]{Tak72}, if $\varphi$ is a faithful normal state on $\cal{M}$ and if $\cal{N}$ is globally invariant under $\sigma^\varphi$, there is a faithful normal conditional expectation $E \co \cal{M} \to \cal{N}$ with $\varphi \circ E = \varphi$.

\begin{lemma}
\label{lem:cond-exp}
Let $\cal{N} \subset \cal{M}$ be von Neumann algebras with a normal conditional expectation $E \co \cal{M} \to \cal{N}$. For any operator space $V$ and any linear complete isometry $u \co V \to \cal{N}_*$, the map $V \to \cal{M}_*$, $v \mapsto u(v) \circ E$, is a complete isometry.
\end{lemma}

\begin{proof}
The preadjoint $E_* \co \cal{N}_* \to \cal{M}_*$, $\psi \mapsto \psi \circ E$, is a complete contraction, since $E$ is a normal unital completely positive map. The restriction map $\cal{M}_* \to \cal{N}_*$, $\varphi \mapsto \varphi|_{\cal{N}}$, is the preadjoint of the inclusion $\cal{N} \subset \cal{M}$, which is a normal unital $*$-homomorphism, hence a complete contraction. Since $E$ is the identity on $\cal{N}$, we have $(\psi \circ E)|_{\cal{N}} = \psi$ for any $\psi \in \cal{N}_*$, so that the restriction map is a completely contractive left inverse of $E_*$. Hence $E_*$ is a complete isometry, and so is $E_* \circ u$.
\end{proof}

The following lemma is used twice to identify von Neumann algebras from their moments.

\begin{lemma}
\label{lem:moments-iso}
For $i = 1,2$, let $\cal{M}_i$ be a von Neumann algebra, let $\pi_i \co \cal{M}_i \to \B(H_i)$ be a faithful normal unital $*$-representation and let $\xi_i \in H_i$ be a unit vector which is cyclic for $\pi_i(\cal{M}_i)$. Put $\psi_i \ov{\mathrm{def}}{=} \la\pi_i(\cdot)\xi_i,\xi_i\ra$. Let $\mathfrak{F}$ be a unital $*$-algebra and let $\Theta_i \co \mathfrak{F} \to \cal{M}_i$ be unital $*$-homomorphisms such that $\Theta_i(\mathfrak{F})$ generates $\cal{M}_i$ as a von Neumann algebra and $\psi_1 \circ \Theta_1 = \psi_2 \circ \Theta_2$. Then there exist a unitary $\Xi \co H_1 \to H_2$ with $\Xi\xi_1 = \xi_2$ and a normal $*$-isomorphism $\Theta \co \cal{M}_1 \to \cal{M}_2$ such that $\Theta \circ \Theta_1 = \Theta_2$, $\psi_2 \circ \Theta = \psi_1$ and $\pi_2(\Theta(x)) = \Xi\pi_1(x)\Xi^*$ for any $x \in \cal{M}_1$.
\end{lemma}

\begin{proof}
By \cite[Proposition III.3.12 p.~136]{Tak1}, $\pi_i(\cal{M}_i)$ is a von Neumann algebra and $\pi_i$ is ultraweakly continuous. Since the ultraweak closure of a unital $*$-subalgebra of $\cal{M}_i$ is a von Neumann subalgebra, the unital $*$-algebra $\Theta_i(\mathfrak{F})$, which generates $\cal{M}_i$, is ultraweakly dense in $\cal{M}_i$, hence $\pi_i(\Theta_i(\mathfrak{F}))$ is ultraweakly dense in $\pi_i(\cal{M}_i)$. Consequently the subspace $\pi_i(\Theta_i(\mathfrak{F}))\xi_i$ is weakly dense, hence norm dense, in the closure of $\pi_i(\cal{M}_i)\xi_i$, which is $H_i$. For $f \in \mathfrak{F}$ we have
\[
\big\|\pi_1(\Theta_1(f))\xi_1\big\|^2 = \psi_1\big(\Theta_1(f^*f)\big) = \psi_2\big(\Theta_2(f^*f)\big) = \big\|\pi_2(\Theta_2(f))\xi_2\big\|^2 .
\]
Hence the map $\pi_1(\Theta_1(f))\xi_1 \mapsto \pi_2(\Theta_2(f))\xi_2$ is well defined and isometric on a dense subspace, with dense range, and it extends to a unitary $\Xi \co H_1 \to H_2$ with $\Xi\xi_1 = \xi_2$. For $f,g \in \mathfrak{F}$ we have $\Xi\pi_1(\Theta_1(f))\pi_1(\Theta_1(g))\xi_1 = \pi_2(\Theta_2(fg))\xi_2 = \pi_2(\Theta_2(f))\Xi\pi_1(\Theta_1(g))\xi_1$, hence $\Xi\pi_1(\Theta_1(f))\Xi^* = \pi_2(\Theta_2(f))$. The map $\mathrm{Ad}(\Xi)$ is an ultraweakly continuous $*$-isomorphism of $\B(H_1)$ onto $\B(H_2)$. It maps the ultraweak closure $\pi_1(\cal{M}_1)$ of $\pi_1(\Theta_1(\mathfrak{F}))$ onto the ultraweak closure $\pi_2(\cal{M}_2)$ of $\pi_2(\Theta_2(\mathfrak{F}))$. Put $\Theta \ov{\mathrm{def}}{=} \pi_2^{-1} \circ \mathrm{Ad}(\Xi) \circ \pi_1$. The map $\pi_2^{-1} \co \pi_2(\cal{M}_2) \to \cal{M}_2$ is normal. Indeed, if $(y_\alpha)$ is a bounded increasing net of selfadjoint elements of $\pi_2(\cal{M}_2)$ with supremum $y$, then $(\pi_2^{-1}(y_\alpha))$ is bounded and increasing, with a supremum $z$, and $\pi_2(z) = \sup_\alpha y_\alpha = y$ by the normality of $\pi_2$. Hence $\Theta$ is a normal $*$-isomorphism with the stated properties, and $\psi_2(\Theta(x)) = \la\Xi\pi_1(x)\Xi^*\xi_2,\xi_2\ra = \psi_1(x)$ since $\Xi^*\xi_2 = \xi_1$.
\end{proof}

\subsection{Free Araki--Woods algebras}
\label{subsec:faw}

We recall the construction of Shlyakhtenko \cite[Section 2]{Shl97}. As in \cite[p.~331]{Shl97} and in \cite[Remarque 1.1 p.~937-04]{Vae04}, all the real Hilbert spaces carrying orthogonal representations are supposed to be separable. Let $H_\R$ be a separable real Hilbert space and let $(U_t)_{t \in \R}$ be a strongly continuous group of orthogonal transformations of $H_\R$. On the complexification $H_\R \ot_\R \Cbb$ write $U_t = A^{\i t}$ by Stone's theorem, where $A$ is a positive nonsingular selfadjoint operator. Let $H$ be the completion of $H_\R \ot_\R \Cbb$ for the inner product $\la 2(1+A^{-1})^{-1}\xi,\eta\ra$. Multiplication by $[2(1+A^{-1})^{-1}]^{\frac{1}{2}}$ extends to a unitary from $H$ onto the original complexification. Indeed the defining norm makes it isometric, and the positive operator is injective with dense range. This unitary intertwines the two actions of $U_t$. We use $A$ also for the positive generator in the expression $U_t = A^{\i t}$ on $H$. Then $H_\R$ embeds as a closed real subspace $K$ of $H$ with $K \cap \i K = \{0\}$ and $K+\i K$ dense in $H$ \cite[pp.~331--333]{Shl97}. This embedding is isometric for the norm of $H_\R$ and the norm of $H$, so that, by polarization, the real part of the inner product of $H$ restricts on $K$ to the inner product of $H_\R$ \cite[p.~332, property (a)]{Shl97}. Indeed, let $c$ be the complex conjugation $\xi \ot z \mapsto \xi \ot \ovl{z}$ of $H_\R \ot_\R \Cbb$, which is antiunitary for the original inner product and satisfies $c^2 = \Id$. Since $U_t$ is real, we have $cU_tc = U_t$. Since $c$ is antiunitary, $cA^{\i t}c = (cAc)^{-\i t}$, where $cAc$ is a positive nonsingular selfadjoint operator, so that $cAc = A^{-1}$ by the uniqueness of the generator in Stone's theorem, and $cf(A)c = f(A^{-1})$ for any bounded real Borel function $f$ on $(0,\infty)$. In particular $c2(1+A^{-1})^{-1}c = 2(1+A)^{-1}$. For $\xi \in H_\R$ we have $c\xi = \xi$, hence
\[
\big\la 2(1+A^{-1})^{-1}\xi,\xi\big\ra
= \big\la c\big(c2(1+A^{-1})^{-1}c\big)c\xi,c\xi\big\ra
= \ovl{\big\la 2(1+A)^{-1}\xi,\xi\big\ra}
= \big\la 2(1+A)^{-1}\xi,\xi\big\ra ,
\]
the last equality since $2(1+A)^{-1}$ is positive. Adding the first and the last expressions and using $(1+A^{-1})^{-1}+(1+A)^{-1} = 1$, we obtain $2\la 2(1+A^{-1})^{-1}\xi,\xi\ra = \la 2\xi,\xi\ra = 2\|\xi\|^2$, that is $\la 2(1+A^{-1})^{-1}\xi,\xi\ra = \|\xi\|^2$. In particular the image $K$ of the complete space $H_\R$ is closed in $H$, and the unit vectors of $H_\R$ are unit vectors of $H$. Let $\F(H) \ov{\mathrm{def}}{=} \Cbb\Omega \oplus \bigoplus_{n \geq 1}H^{\ot n}$ be the full Fock space with vacuum vector $\Omega$, and let $\ell(\xi)$, $\xi \in H$, be the left creation operators, defined by $\ell(\xi)\Omega \ov{\mathrm{def}}{=} \xi$ and $\ell(\xi)(\xi_1 \ot \cdots \ot \xi_n) \ov{\mathrm{def}}{=} \xi \ot \xi_1 \ot \cdots \ot \xi_n$. Their adjoints are given by $\ell(\xi)^*\Omega = 0$ and $\ell(\xi)^*(\xi_1 \ot \cdots \ot \xi_n) = \la\xi_1,\xi\ra\xi_2 \ot \cdots \ot \xi_n$, with the convention that $\xi_2 \ot \cdots \ot \xi_n = \Omega$ if $n = 1$. Consequently $\ell(\xi)^*\ell(\eta) = \la\eta,\xi\ra 1$ and $\|\ell(\xi)\| = \|\xi\|$ for $\xi,\eta \in H$. The free Araki--Woods algebra $\Gamma(H_\R,U_t)''$ is the von Neumann algebra generated by the selfadjoint fields
\[
S(\xi) \ov{\mathrm{def}}{=} \ell(\xi)+\ell(\xi)^* ,\quad \xi \in K .
\]
We have $\|S(\xi)\| \leq 2\|\xi\|$. Shlyakhtenko uses $s(\xi) = \tfrac{1}{2}(\ell(\xi)+\ell(\xi)^*)$, the real part of $\ell(\xi)$, defined on \cite[p.~334]{Shl97} just before \cite[Definition 2.3 p.~334]{Shl97}, in which $\Gamma(H_\R,U_t)$ is defined as the C$^*$-algebra generated by these operators, and his inner products are linear in the second variable. Neither change affects the generated algebra. The vacuum vector is cyclic and separating, and the vector state $\varphi_U$ defined by $\varphi_U(x) \ov{\mathrm{def}}{=} \la x\Omega,\Omega\ra$ is the free quasi-free state. By \cite[formulas (5) and (6) p.~341]{Shl97}, the modular operator and the modular conjugation of $\varphi_U$ have the following formulas on the $n$-particle space for $n \geq 1$. In the first formula we take $\xi_i \in \mathrm{Dom}(A^{-1})$ and in the second we take $\xi_i \in K$. We have
\begin{equation}
\label{eq:Shl-modular}
\Delta(\xi_1 \ot \cdots \ot \xi_n) = A^{-1}\xi_1 \ot \cdots \ot A^{-1}\xi_n ,
\quad
J(\xi_1 \ot \cdots \ot \xi_n) = A^{-\frac{1}{2}}\xi_n \ot \cdots \ot A^{-\frac{1}{2}}\xi_1 ,
\end{equation}
where the first formula specifies the action on a core. Indeed, $\Delta^{\i t}$ is the second quantization of $U_{-t}$ by \cite[p.~341]{Shl97}, so uniqueness of the selfadjoint generator gives the spectral tensor product of $n$ copies of $A^{-1}$ for $\Delta$ on this summand. To see the core assertion, put $P_b \ov{\mathrm{def}}{=} \one_{[-b,b]}(\log A)$ for $b > 0$. The projections $P_b^{\ot n}$ increase strongly to the identity as $b \to \infty$ and commute with $\Delta$ on this summand. Thus for $\zeta \in \mathrm{Dom}(\Delta)$ on this summand the two norms $\|P_b^{\ot n}\zeta-\zeta\|$ and $\|P_b^{\ot n}\Delta\zeta-\Delta\zeta\|$ tend to zero. On the range of $P_b^{\ot n}$ the operator $\Delta$ has norm at most $\e^{nb}$ and finite sums of elementary tensors with factors in $P_b H$ are dense in this range. Moreover $P_b H \subset \mathrm{Dom}(A^{-1})$, since $\log A$ is bounded on $P_b H$. Approximating $P_b^{\ot n}\zeta$ in norm by such finite sums, on which $\Delta$ is bounded by $\e^{nb}$, we see that the finite sums of elementary tensors with factors in $\mathrm{Dom}(A^{-1})$ form a core for $\Delta$ on this summand. For every $n \geq 1$ the second formula is \cite[(6) p.~341]{Shl97}. We check the case $n = 1$ directly and then recall the derivation for $n \geq 2$. Since $\Delta^{\i t}$, which is the second quantization of $U_{-t}$, leaves each $n$-particle summand invariant, the orthogonal projections onto these summands commute with $\Delta^{\i t}$ for any $t \in \R$, hence with the spectral projections of $\log\Delta$, and the operator $\Delta$ is reduced by these summands. By the first formula with $n = 1$, in the spectral form obtained above, the part of $\Delta$ in the one-particle space is $A^{-1}$. Consequently the intersection of $\mathrm{Dom}(\Delta^{\frac{1}{2}})$ with the one-particle space is $\mathrm{Dom}(A^{-\frac{1}{2}})$, and $\Delta^{\frac{1}{2}}$ acts on it as $A^{-\frac{1}{2}}$. For the second formula, every $\xi \in K$ satisfies $\xi = S(\xi)\Omega \in \mathrm{Dom}(\Delta^{\frac{1}{2}}) = \mathrm{Dom}(A^{-\frac{1}{2}})$ on the one-particle space. Since $S(\xi)$ is selfadjoint, $J\Delta^{\frac{1}{2}}\xi = \xi$ and hence $J\xi = A^{-\frac{1}{2}}\xi$. This argument does not require $\xi \in \mathrm{Dom}(\Delta)$. For $n \geq 2$ and $\xi_1,\ldots,\xi_n \in K$, \cite[Lemma 3.2 p.~340]{Shl97} shows that $\xi_n \ot \cdots \ot \xi_1$ belongs to the domain of the closed antilinear operator $S_{\varphi_U} = J\Delta^{\frac{1}{2}}$ of the previous subsection, with $S_{\varphi_U}(\xi_n \ot \cdots \ot \xi_1) = \xi_1 \ot \cdots \ot \xi_n$. Since $J^2 = \Id$, we have $JS_{\varphi_U} = \Delta^{\frac{1}{2}}$ on this domain, hence $J(\xi_1 \ot \cdots \ot \xi_n) = \Delta^{\frac{1}{2}}(\xi_n \ot \cdots \ot \xi_1)$. On the $n$-particle summand, $\Delta^{\frac{1}{2}}$ is the spectral tensor product of $n$ copies of $A^{-\frac{1}{2}}$, and $\xi_1,\ldots,\xi_n \in \mathrm{Dom}(A^{-\frac{1}{2}})$ by the case $n = 1$, so that the right-hand side equals $A^{-\frac{1}{2}}\xi_n \ot \cdots \ot A^{-\frac{1}{2}}\xi_1$. This is the derivation of \cite[(6) p.~341]{Shl97}. Consequently, the modular group of $\varphi_U$ acts on the generators by $\sigma_t^{\varphi_U}(S(\xi)) = S(U_{-t}\xi)$ for $\xi \in K$ and $t \in \R$, since $\Delta^{\i t}\ell(\xi)\Delta^{-\i t} = \ell(U_{-t}\xi)$.

Three results of \cite{Shl97} will be used. First, if $(H_\R,U_t) = \bigoplus_{k \in \cal{I}}(H_\R^{(k)},U_t^{(k)})$ is an orthogonal direct sum indexed by a countable set $\cal{I}$, then the free Araki--Woods algebra of the sum with its free quasi-free state is the free product of the algebras of the summands with their free quasi-free states \cite[Theorem 2.11 p.~339]{Shl97}. Shlyakhtenko states this theorem for the C$^*$-algebras $\Gamma(H_\R,U_t)$, and the version for the von Neumann algebras and their vacuum states, for an arbitrary family of summands, is \cite[Proposition 2.3 p.~937-10]{Vae04}. In this identification the algebra of the summand $H_\R^{(k)}$ is the von Neumann subalgebra generated by the fields $S(\xi)$ with $\xi$ in the image of $H_\R^{(k)}$. Secondly, if $H_\R \neq \{0\}$ and the complexification of $(U_t)$ has no nonzero common eigenvector, then $\Gamma(H_\R,U_t)''$ is a factor of type $\mathrm{III}_1$, and the centralizer of $\varphi_U$ is trivial \cite[Theorem 6.10 p.~366 and its proof]{Shl97}. Thirdly, for $0 < \lambda < 1$, the factor $T_\lambda$ is $\Gamma(\R^2,U_t)''$, where $U_t$ is the rotation group whose least positive period is $\tfrac{2\pi}{|\log\lambda|}$ \cite[p.~354]{Shl97}, and, if $(U_t)$ is almost periodic and nontrivial, then the pair $(\Gamma(H_\R,U_t)'',\varphi_U)$ depends, up to state-preserving isomorphism, only on the subgroup of $(0,\infty)$ generated by the eigenvalues of $A$ \cite[Theorem 6.4 pp.~360--361]{Shl97}. By \cite[p.~356]{Shl97}, every such algebra is a free product of factors $T_{\lambda_k}$, the algebras of trivial summands being absorbed with \cite[Theorem 5.4 p.~354]{Shl97} and \cite[Theorem 2.11]{Shl97}, and the proof of \cite[Theorem 6.4]{Shl97} starts from such a free product. Finitely many applications of \cite[Theorem 5.4 p.~354]{Shl97} absorb finitely many trivial lines. When the trivial summand is infinite-dimensional and there are only finitely many nontrivial planes, at least one plane being present since $(U_t)$ is nontrivial, this does not suffice. In this case the algebra of the trivial summand, with its free quasi-free state, is $\VN(\mathbb F_\infty)$ with its trace $\tau$ \cite[(1) p.~937-10]{Vae04}, and it is absorbed in one step by the isomorphism $(T_\lambda,\varphi_\lambda) \ast (\VN(\mathbb F_\infty),\tau) \simeq (T_\lambda,\varphi_\lambda)$ of \cite[Th\'eor\`eme 2.6 p.~937-11]{Vae04}, where $\varphi_\lambda$ is the free quasi-free state of $T_\lambda$, applied to one of the factors $T_{\lambda_k}$. Moreover, by \cite[Th\'eor\`eme 2.7(1) p.~937-11]{Vae04}, the algebra $\Gamma(H_\R,U_t)''$ is a full factor as soon as $\dim H_\R \geq 2$.


\section{From matrix norms to trace norms}
\label{sec:pencils}

In this section we express the matrix norms of $\OH_d$ through the completely positive maps $\Phi_x$ of \eqref{eq:Phi}, we introduce the number $\Nf(x)$, which is the norm of $\sum_{i}x_i \ot e_i$ in the trace class $S_1^s[\OH_d]$, and we show that all the trace norms $\|\sum_{i}x_i \ot b_i\|_1$ can be read off from the matrix norms of a predual (Proposition~\ref{prop:test}). For regular tuples, $\Nf(x)$ is computed by the balancing equations of Lemma~\ref{lem:balance}. These equations are the limits of the Dyson equations of Section~\ref{sec:semicircular}.

\subsection{\texorpdfstring{The norms of $\M_s(\OH_d)$ and $S_1^s[\OH_d]$}{The norms of Ms(OHd) and S1s[OHd]}}

Let $s,d \geq 1$ be integers. A $d$-tuple $x = (x_1,\ldots,x_d) \in \M_s^d$ is called a tuple of size $s$, and a pencil of size $s$ if $d = 2$. We consider the linear map $\Phi_x \co \M_s \to \M_s$ and its adjoint $\Phi_x^*$ for the Hilbert--Schmidt inner product $\la D,D'\ra \ov{\mathrm{def}}{=} \Tr(D'^*D)$, defined by
\begin{equation}
\label{eq:Phi}
\Phi_x(D) \ov{\mathrm{def}}{=} \sum_{i=1}^{d} x_i D x_i^*
\quad \text{and} \quad
\Phi_x^*(D) \ov{\mathrm{def}}{=} \sum_{i=1}^{d} x_i^* D x_i ,
\quad D \in \M_s ,
\end{equation}
and we put
\begin{equation}
\label{eq:p}
p(x) \ov{\mathrm{def}}{=} \|\Phi_x\|_{S_2^s \to S_2^s}^{\frac{1}{2}} ,
\end{equation}
where $S_2^s$ is $\M_s$ equipped with the Hilbert--Schmidt norm $\|\cdot\|_2$. Then
\begin{equation}
\label{eq:p-OH}
p(x) = \bigg\|\sum_{i=1}^{d}x_i \ot e_i\bigg\|_{\M_s(\OH_d)} .
\end{equation}
Indeed, by \eqref{eq:Pisier-formula} the right-hand side equals $\|\sum_{i=1}^{d}x_i \ot \ovl{x_i}\|^{\frac{1}{2}}$, computed in $\M_s \ot_{\min} \ovl{\M_s} = \B(\Cbb^s \ot \ovl{\Cbb^s})$. Consider the linear map $W \co \Cbb^s \ot \ovl{\Cbb^s} \to S_2^s$, $\xi \ot \ovl{\eta} \mapsto \xi\eta^*$. For $\xi,\xi',\eta,\eta' \in \Cbb^s$ we have
\[
\la\xi\eta^*,\xi'\eta'^*\ra_{S_2^s}
= \Tr\big(\eta'\xi'^*\xi\eta^*\big)
= \la\xi,\xi'\ra\la\eta',\eta\ra
= \big\la\xi \ot \ovl{\eta},\xi' \ot \ovl{\eta'}\big\ra ,
\]
since the inner product of the conjugate space is $\la\ovl{\eta},\ovl{\eta'}\ra = \la\eta',\eta\ra$. Hence $W$ is isometric, and it is a unitary since both spaces have dimension $s^2$. It transforms $x_i \ot \ovl{x_i}$ into the map $D \mapsto x_iDx_i^*$, since $x_i\xi \ot \ovl{x_i\eta} \mapsto x_i\xi\eta^*x_i^*$ and the matrices $\xi\eta^*$ span $\M_s$. Hence $W(\sum_{i=1}^{d}x_i \ot \ovl{x_i})W^* = \Phi_x$, and the two operators have the same norm. We write $x^{\mathsf T} \ov{\mathrm{def}}{=} (x_1^{\mathsf T},\ldots,x_d^{\mathsf T})$ and $cxd' \ov{\mathrm{def}}{=} (cx_1d',\ldots,cx_dd')$ for $c,d' \in \M_s$. Note that $\Phi_x(D) \geq 0$ for any $D \geq 0$. We have
\begin{equation}
\label{eq:p-transpose}
p(x^{\mathsf T}) = p(x) .
\end{equation}
Indeed, for any $D \in \M_s$ we have $\Phi_{x^{\mathsf T}}(D) = \sum_{i=1}^{d}x_i^{\mathsf T}D\ovl{x_i} = (\Phi_x^*(D^{\mathsf T}))^{\mathsf T}$, since $(x_i^*D^{\mathsf T}x_i)^{\mathsf T} = x_i^{\mathsf T}D(x_i^*)^{\mathsf T} = x_i^{\mathsf T}D\ovl{x_i}$. The transposition is an isometry of $S_2^s$, and $\|\Phi_x^*\| = \|\Phi_x\|$ on $S_2^s$, so that $\|\Phi_{x^{\mathsf T}}\| = \|\Phi_x\|$. We will use repeatedly two elementary bounds. If $c,c' \in \M_s$, then $\Phi_{cxc'}(D) = c\Phi_x(c'Dc'^*)c^*$, so that
\begin{equation}
\label{eq:p-contraction}
p(cxc') \leq \|c\|\|c'\|p(x) .
\end{equation}
If $\xi \in \Cbb^s$ is a unit vector, then $\Phi_x(\xi\xi^*) \geq x_i\xi\xi^*x_i^* \geq 0$ for any $1 \leq i \leq d$. For positive matrices $0 \leq C \leq C'$ we have $\Tr(C^2) = \Tr(C^{\frac{1}{2}}CC^{\frac{1}{2}}) \leq \Tr(C^{\frac{1}{2}}C'C^{\frac{1}{2}}) = \Tr(C'^{\frac{1}{2}}CC'^{\frac{1}{2}}) \leq \Tr(C'^2)$, that is $\|C\|_2 \leq \|C'\|_2$. Since $\|\xi\xi^*\|_2 = 1$ and $\|x_i\xi\xi^*x_i^*\|_2 = \|x_i\xi\|^2$, we obtain $p(x)^2 \geq \|\Phi_x(\xi\xi^*)\|_2 \geq \|x_i\xi\|^2$. Consequently, we have
\begin{equation}
\label{eq:p-entries}
\max_{1 \leq i \leq d}\|x_i\| \leq p(x) .
\end{equation}

By \cite[Theorem 1.5 p.~21]{Pis98}, applied with $p = 1$ and the operator space $E = \OH_d$, the norm of $S_1^s[\OH_d]$ is given by
\begin{equation}
\label{eq:S1OH}
\bigg\|\sum_{i=1}^{d}x_i \ot e_i\bigg\|_{S_1^s[\OH_d]}
= \inf\big\{\|a\|_2 p(w)\|b\|_2 : a,b \in \M_s,\ w \in \M_s^d,\ x = awb\big\} .
\end{equation}
We put
\begin{equation}
\label{eq:N}
\Nf(x) \ov{\mathrm{def}}{=} \inf_{\substack{A,B > 0 \\ \Tr(A^2) = \Tr(B^2) = 1}}
p\big(A^{-1}xB^{-1}\big) ,
\end{equation}
where $A,B > 0$ means that $A$ and $B$ are positive and invertible. Since $\Phi_{A^{-1}xB^{-1}}(D) = A^{-1}\Phi_x(B^{-1}DB^{-1})A^{-1}$ for any $D \in \M_s$, the number $\Nf(x)$ depends only on the map $\Phi_x$. In particular, if $x \in \M_s^d$ and $y \in \M_s^{d'}$ satisfy $\Phi_x = \Phi_y$, then $\Nf(x) = \Nf(y)$ and $p(x) = p(y)$.

\begin{lemma}
\label{lem:N-factor}
Let $x$ be a tuple of size $s$.
\begin{enumerate}
\item We have $\Nf(x) = \|\sum_{i=1}^{d}x_i \ot e_i\|_{S_1^s[\OH_d]}$. In particular $\Nf(x) \leq \|a\|_2p(w)\|b\|_2$ for any factorization $x = awb$ with $a,b \in \M_s$.
\item The function $\Nf$ is continuous on $\M_s^d$ and $\Nf(x^{\mathsf T}) = \Nf(x)$.
\item We have
\begin{equation}
\label{eq:dual}
p(x) = \sup_{\substack{A,B \geq 0 \\ \|A\|_2 = \|B\|_2 = 1}} \Nf(AxB) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
1. Denote by $\Nf'(x)$ the right-hand side of \eqref{eq:S1OH}. Each factorization in \eqref{eq:N} is a factorization $x = A(A^{-1}xB^{-1})B$ with $\|A\|_2 = \|B\|_2 = 1$. Hence $\Nf'(x) \leq \Nf(x)$. Conversely, let $x = awb$ with $a,b \in \M_s$. Consider polar decompositions $a = |a^*|u_a$ and $b = u_b|b|$ with unitaries $u_a,u_b$. Then $x = |a^*|(u_awu_b)|b|$, and $p(u_awu_b) = p(w)$ by \eqref{eq:p-contraction} applied to $u_a,u_b$ and to their inverses. Hence we can suppose that $a,b \geq 0$. Let $\eta > 0$. Put $w' \ov{\mathrm{def}}{=} (a+\eta I_s)^{-1}aw b(b+\eta I_s)^{-1}$, so that $x = (a+\eta I_s)w'(b+\eta I_s)$. The matrices $(a+\eta I_s)^{-1}a$ and $b(b+\eta I_s)^{-1}$ are contractions, so that $p(w') \leq p(w)$ by \eqref{eq:p-contraction}. With $A \ov{\mathrm{def}}{=} \tfrac{a+\eta I_s}{\|a+\eta I_s\|_2}$ and $B \ov{\mathrm{def}}{=} \tfrac{b+\eta I_s}{\|b+\eta I_s\|_2}$, we obtain
\[
\Nf(x) \leq p\big(A^{-1}xB^{-1}\big) = \|a+\eta I_s\|_2\|b+\eta I_s\|_2 p(w')
\leq \big(\|a\|_2+\eta\sqrt{s}\big)\big(\|b\|_2+\eta\sqrt{s}\big)p(w) .
\]
Letting $\eta \to 0$ and taking the infimum over all factorizations gives $\Nf(x) \leq \Nf'(x)$. With \eqref{eq:S1OH}, this proves the first assertion.

2. For fixed $A,B > 0$ the function $x \mapsto p(A^{-1}xB^{-1})$ is continuous. Hence $\Nf$ is upper semicontinuous as an infimum of continuous functions. Taking $A = B = s^{-\frac{1}{2}}I_s$ in \eqref{eq:N}, we obtain
\begin{equation}
\label{eq:N-upper}
\Nf(y) \leq p(sy) = s p(y)
\end{equation}
for any tuple $y$ of size $s$. Now, let $(x^{(j)})_{j \geq 1}$ be a sequence converging to $x$ and let $(x^{(j_q)})_{q \geq 1}$ be a subsequence such that $\Nf(x^{(j_q)}) \to \liminf_{j \to \infty}\Nf(x^{(j)})$ as $q \to \infty$. Choose $A_q,B_q > 0$ with $\Tr(A_q^2) = \Tr(B_q^2) = 1$ such that $w^{(q)} \ov{\mathrm{def}}{=} A_q^{-1}x^{(j_q)}B_q^{-1}$ satisfies $p(w^{(q)}) \leq \Nf(x^{(j_q)})+\tfrac{1}{q}$. By \eqref{eq:N-upper} and the continuity of $p$, the numbers $\Nf(x^{(j_q)}) \leq s p(x^{(j_q)})$ are bounded, so that the sequence $(w^{(q)})_{q \geq 1}$ is bounded by \eqref{eq:p-entries}. After a further extraction we have $A_q \to A$, $B_q \to B$ and $w^{(q)} \to w$ as $q \to \infty$, with $\|A\|_2 = \|B\|_2 = 1$ and $x = AwB$. By the first part and the continuity of $p$, we obtain $\Nf(x) \leq p(w) = \lim_{q \to \infty}p(w^{(q)}) \leq \liminf_{j \to \infty}\Nf(x^{(j)})$. Thus $\Nf$ is continuous. Finally, the factorizations $x = awb$ and $x^{\mathsf T} = b^{\mathsf T}w^{\mathsf T}a^{\mathsf T}$ correspond to each other, with $p(w^{\mathsf T}) = p(w)$ by \eqref{eq:p-transpose} and $\|a^{\mathsf T}\|_2 = \|a\|_2$. Hence $\Nf(x^{\mathsf T}) = \Nf(x)$ by the first part.

3. If $A,B \geq 0$ satisfy $\|A\|_2 = \|B\|_2 = 1$, the factorization $AxB = A \cdot x \cdot B$ and the first part give $\Nf(AxB) \leq p(x)$. Hence the right-hand side of \eqref{eq:dual} is at most $p(x)$. For $p(x) = 0$ there is nothing more to prove. Suppose that $p(x) > 0$. We first show that the norm of $\Phi_x$ on $S_2^s$ is attained at a positive matrix of Hilbert--Schmidt norm one. By compactness it is attained at some $E_0 \in \M_s$ with $\|E_0\|_2 = 1$. Write $E_0 = E_1+\i E_2$ with selfadjoint $E_1,E_2$. Then $\|E_0\|_2^2 = \|E_1\|_2^2+\|E_2\|_2^2$, and since $\Phi_x(E_k)$ is selfadjoint for $k = 1,2$, also $\|\Phi_x(E_0)\|_2^2 = \|\Phi_x(E_1)\|_2^2+\|\Phi_x(E_2)\|_2^2$. If we had $\|\Phi_x(E_k)\|_2 < p(x)^2\|E_k\|_2$ for every $k$ with $E_k \neq 0$, we would get $\|\Phi_x(E_0)\|_2 < p(x)^2$. Hence the norm is attained at the selfadjoint matrix $\tfrac{E_k}{\|E_k\|_2}$ for some $k$ with $E_k \neq 0$, which we still denote by $E_0$. Write $E_0 = E_+-E_-$ with $E_\pm \geq 0$ and $E_+E_- = 0$. Then $|E_0| = E_++E_-$ satisfies $\||E_0|\|_2 = \|E_0\|_2 = 1$. Since $\Phi_x(E_+),\Phi_x(E_-) \geq 0$, we have $\Tr(\Phi_x(E_+)\Phi_x(E_-)) \geq 0$, hence
\[
\big\|\Phi_x(|E_0|)\big\|_2^2
= \big\|\Phi_x(E_+)\big\|_2^2+\big\|\Phi_x(E_-)\big\|_2^2+2\Tr\big(\Phi_x(E_+)\Phi_x(E_-)\big)
\geq \big\|\Phi_x(E_0)\big\|_2^2 .
\]
Since $\|\Phi_x(|E_0|)\|_2 \leq p(x)^2\||E_0|\|_2 = p(x)^2 = \|\Phi_x(E_0)\|_2$, we obtain $\|\Phi_x(|E_0|)\|_2 = p(x)^2 > 0$. Put $B \ov{\mathrm{def}}{=} |E_0| \geq 0$ and $A \ov{\mathrm{def}}{=} \tfrac{\Phi_x(B)}{\|\Phi_x(B)\|_2} \geq 0$. Then $\|A\|_2 = \|B\|_2 = 1$ and $\Tr(A\Phi_x(B)) = \|\Phi_x(B)\|_2 = p(x)^2$. Let $C,C' > 0$ with $\Tr(C^2) = \Tr(C'^2) = 1$ and put $w \ov{\mathrm{def}}{=} C^{-1}AxBC'^{-1}$, so that $Ax_iB = Cw_iC'$ for $1 \leq i \leq d$. For any $y \in \M_s^d$, we have $\Tr(C\Phi_y(C')) \leq \|C\|_2\|\Phi_y(C')\|_2 \leq p(y)^2$. By the Cauchy--Schwarz inequality in the Hilbert direct sum of $d$ copies of $S_2^s$, applied to the tuples $(C^{\frac{1}{2}}w_iC'^{\frac{1}{2}})_{1 \leq i \leq d}$ and $(C^{\frac{1}{2}}x_iC'^{\frac{1}{2}})_{1 \leq i \leq d}$, whose squared norms are $\sum_{i=1}^{d}\Tr(C'^{\frac{1}{2}}w_i^*Cw_iC'^{\frac{1}{2}}) = \Tr(C\Phi_w(C'))$ and $\Tr(C\Phi_x(C'))$, we obtain
\[
p(x)^2
= \sum_{i=1}^{d}\Tr\big(Ax_iBx_i^*\big)
= \sum_{i=1}^{d}\Tr\big(Cw_iC'x_i^*\big)
\leq \sqrt{\Tr\big(C\Phi_w(C')\big)\Tr\big(C\Phi_x(C')\big)}
\leq p(w)p(x) .
\]
Hence $p(w) \geq p(x)$. Taking the infimum over $C,C'$ gives $\Nf(AxB) \geq p(x)$. This proves \eqref{eq:dual}.
\end{proof}

\subsection{Trace norms of pencils}

Let $n \geq 1$ and let $\bd = (b_1,b_2)$ be a pair of matrices of $\M_n$. Recall that $b \in \M_n$ represents the functional $z \mapsto \Tr(bz)$ on $\M_n$. For a pencil $x$ of size $s$ we put
\begin{equation}
\label{eq:Z}
Z_{\bd}(x) \ov{\mathrm{def}}{=} \sum_{i=1}^{2}x_i \ot b_i \in \M_s \ot \M_n
\quad \text{and} \quad
p_{\bd}(x) \ov{\mathrm{def}}{=} \bigg\|\sum_{i=1}^{2}x_i^{\mathsf T} \ot b_i\bigg\|_{\M_s((\M_n)_*)} .
\end{equation}
The function $p_{\bd}$ is the matrix norm of the image of $x^{\mathsf T}$ under the linear map $u_{\bd} \co \OH_2 \to (\M_n)_*$, $e_i \mapsto b_i$. Thus, by \eqref{eq:p-transpose}, the map $u_{\bd}$ is isometric at the level $s$ if and only if $p_{\bd}(x) = p(x)$ for any pencil $x$ of size $s$.

\begin{prop}
\label{prop:test}
\begin{enumerate}
\item For any pencil $x$ of size $s$, we have
\begin{equation}
\label{eq:cb}
 \begin{gathered}
 p_{\bd}(x) = \sup_{\substack{C,D \geq 0 \\ \|C\|_2,\|D\|_2 \leq 1}}
 \big\|(C\ot I_n)Z_{\bd}(x)(D\ot I_n)\big\|_1 ,
 \\
 \big\|Z_{\bd}(x)\big\|_1 = \inf_{\substack{A,B > 0 \\ \Tr(A^2) = \Tr(B^2) = 1}} p_{\bd}\big(A^{-1}xB^{-1}\big) .
 \end{gathered}
\end{equation}
\item A sequence $(\bd^{(j)})_{j \geq 1}$ of pairs $\bd^{(j)} = (b_1^{(j)},b_2^{(j)})$ of $n_j \times n_j$ matrices satisfies (G) if and only if
\begin{equation}
\label{eq:G-trace}
 \lim_{j \to \infty}\big\|Z_{\bd^{(j)}}(x)\big\|_1 = \Nf(x)
\end{equation}
for any $s \geq 1$ and any pencil $x$ of size $s$. In this case, for any $s \geq 1$ the convergence \eqref{eq:G-trace} is uniform in the following relative sense: there are $\epsi_j(s) \geq 0$ with $\epsi_j(s) \to 0$ as $j \to \infty$ such that $|\|Z_{\bd^{(j)}}(x)\|_1-\Nf(x)| \leq \epsi_j(s)\Nf(x)$ for any pencil $x$ of size $s$.
\end{enumerate}
\end{prop}

A rectangular pencil, that is a pair of $s \times t$ matrices, is reduced to a square pencil by adding zero rows or columns to both matrices. This does not change $\|Z_{\bd}(x)\|_1$. We will therefore also use \eqref{eq:G-trace} for rectangular pencils, where $\Nf$ is computed after zero padding.

\begin{proof}
1. By definition of the operator space structure of $(\M_n)_*$, the number $p_{\bd}(x)$ is the completely bounded norm of the map
\[
 \Psi \co \M_n \to \M_s, \quad z \mapsto \sum_{i=1}^{2}\Tr(b_iz)x_i^{\mathsf T} .
\]
Let $\Psi_* \co \M_s \to \M_n$ be the map defined by $\Tr(\Psi(z)w) = \Tr(z\Psi_*(w))$ for $z \in \M_n$ and $w \in \M_s$. Since $\Tr(\Psi(z)w) = \sum_{i=1}^{2}\Tr(b_iz)\Tr(x_i^{\mathsf T}w)$, we have $\Psi_*(w) = \sum_{i=1}^{2}\Tr(x_i^{\mathsf T}w)b_i$. In particular $\Psi_*(e_{kl}) = \sum_{i=1}^{2}(x_i)_{kl}b_i$ for the matrix units $e_{kl}$ of $\M_s$, so that
\begin{equation}
\label{eq:Choi}
 \sum_{k,l=1}^{s}e_{kl} \ot \Psi_*(e_{kl}) = \sum_{i=1}^{2}x_i \ot b_i = Z_{\bd}(x) .
\end{equation}
The left-hand side of \eqref{eq:Choi}, in which the input factor $\M_s$ comes first, is the image of the Choi matrix $\sum_{k,l=1}^{s}\Psi_*(e_{kl}) \ot e_{kl}$ of \cite[(2.65) p.~78]{Wat}, in which the output factor comes first, under the flip of the two tensor factors. We only use the trace norms of such matrices, which the flip preserves. For any $q \geq 1$ the trace pairing identifies $S_1^{sq}$ isometrically with the dual of $\M_{sq}$, and the adjoint of $\Psi \ot \Id_{\M_q}$ for these pairings is $\Psi_* \ot \Id_{\M_q}$. Hence $\|\Psi \ot \Id_{\M_q}\|_{\M_{nq} \to \M_{sq}} = \|\Psi_* \ot \Id_{\M_q}\|_{S_1^{sq} \to S_1^{nq}}$. Taking the supremum over $q \geq 1$, we see that $\|\Psi\|_\cb$ is the completely bounded trace norm of $\Psi_*$. By \cite[Theorem 3.46 p.~173]{Wat} this supremum is attained at $q = s$, and by \cite[Proposition 3.44(1) p.~171]{Wat} we have
\[
 \|\Psi\|_\cb = \max\Big\{\big\|(\Psi_* \ot \Id_{\M_s})\big(\vecop(C)\vecop(D)^*\big)\big\|_1 : \|C\|_2 = \|D\|_2 = 1\Big\} ,
\]
where $\vecop(C) \ov{\mathrm{def}}{=} \sum_{k,l=1}^{s}C_{kl}e_k \ot e_l \in \Cbb^s \ot \Cbb^s$. We compute this element. We have $\vecop(C)\vecop(D)^* = \sum_{k,l,k',l'=1}^{s}C_{kl}\ovl{D_{k'l'}}e_{kk'} \ot e_{ll'}$, hence
\[
 (\Psi_* \ot \Id_{\M_s})\big(\vecop(C)\vecop(D)^*\big)
 = \sum_{i=1}^{2}\sum_{k,l,k',l'=1}^{s}C_{kl}(x_i)_{kk'}\ovl{D_{k'l'}}b_i \ot e_{ll'} .
\]
After the flip of the two tensor factors, which preserves the trace norm, this is $\sum_{i=1}^{2}C^{\mathsf T}x_i\ovl{D} \ot b_i = (C^{\mathsf T} \ot I_n)Z_{\bd}(x)(\ovl{D} \ot I_n)$. The maps $C \mapsto C^{\mathsf T}$ and $D \mapsto \ovl{D}$ preserve the unit sphere of $S_2^s$. Moreover, if $C = U|C|$ and $D = |D^*|V$ are polar decompositions with unitaries $U,V$, the unitary invariance of the trace norm gives $\|(C \ot I_n)Z(D \ot I_n)\|_1 = \|(|C| \ot I_n)Z(|D^*| \ot I_n)\|_1$. Finally, the function $(C,D) \mapsto \|(C \ot I_n)Z(D \ot I_n)\|_1$ is positively homogeneous of degree one separately in $C$ and in $D$, and it vanishes if $C = 0$ or $D = 0$. Hence its supremum over the pairs of positive matrices with $\|C\|_2,\|D\|_2 \leq 1$ equals its supremum over the pairs with $\|C\|_2 = \|D\|_2 = 1$: a pair of nonzero matrices with norms at most one may be replaced by $(\tfrac{C}{\|C\|_2},\tfrac{D}{\|D\|_2})$, which multiplies the value by $\tfrac{1}{\|C\|_2\|D\|_2} \geq 1$. This proves the first equality of \eqref{eq:cb}.

We prove the second equality. Let $A,B > 0$ with $\Tr(A^2) = \Tr(B^2) = 1$ and put $w \ov{\mathrm{def}}{=} A^{-1}xB^{-1}$. Then $Z_{\bd}(x) = (A \ot I_n)Z_{\bd}(w)(B \ot I_n)$. Testing the first equality of \eqref{eq:cb} for $w$ with $C = A$ and $D = B$ gives $\|Z_{\bd}(x)\|_1 \leq p_{\bd}(w)$. For the converse inequality we may suppose $Z \ov{\mathrm{def}}{=} Z_{\bd}(x) \neq 0$, since otherwise $Z_{\bd}(A^{-1}xB^{-1}) = 0$ for all $A,B$. Let $\Tr_n$ be the partial trace $\Id_{\M_s} \ot \Tr \co \M_s \ot \M_n \to \M_s$ and put
\[
 \rho_L \ov{\mathrm{def}}{=} \Tr_n(|Z^*|) ,
 \quad
 \rho_R \ov{\mathrm{def}}{=} \Tr_n(|Z|) ,
\]
which are positive matrices of trace $\|Z\|_1$. Let $\eta > 0$ and put
\[
 A^2 \ov{\mathrm{def}}{=} \frac{1}{1+s\eta}\bigg(\frac{\rho_L}{\|Z\|_1}+\eta I_s\bigg) ,
 \quad
 B^2 \ov{\mathrm{def}}{=} \frac{1}{1+s\eta}\bigg(\frac{\rho_R}{\|Z\|_1}+\eta I_s\bigg) ,
\]
with $A,B > 0$. Then $\Tr(A^2) = \Tr(B^2) = 1$, $\rho_L \leq (1+s\eta)\|Z\|_1A^2$ and $\rho_R \leq (1+s\eta)\|Z\|_1B^2$. Let $Z = v|Z|$ be the polar decomposition of $Z$, so that $Z = |Z^*|^{\frac{1}{2}}v|Z|^{\frac{1}{2}}$. Let $C,D \geq 0$ with $\|C\|_2,\|D\|_2 \leq 1$ and put $w \ov{\mathrm{def}}{=} A^{-1}xB^{-1}$. By H\"older's inequality,
\[
 \big\|(C \ot I_n)Z_{\bd}(w)(D \ot I_n)\big\|_1
 \leq \big\|(CA^{-1} \ot I_n)|Z^*|^{\frac{1}{2}}\big\|_2\big\||Z|^{\frac{1}{2}}(B^{-1}D \ot I_n)\big\|_2 .
\]
Using the definition of the partial trace, we obtain
\[
 \big\|(CA^{-1} \ot I_n)|Z^*|^{\frac{1}{2}}\big\|_2^2
 = \Tr\big(CA^{-1}\rho_LA^{-1}C\big)
 \leq (1+s\eta)\|Z\|_1\Tr(C^2)
 \leq (1+s\eta)\|Z\|_1 ,
\]
since $A^{-1}\rho_LA^{-1} \leq (1+s\eta)\|Z\|_1I_s$. In the same way the second factor is at most $\sqrt{(1+s\eta)\|Z\|_1}$. Taking the supremum over $C,D$ in the first equality of \eqref{eq:cb} for $w$, we obtain $p_{\bd}(A^{-1}xB^{-1}) \leq (1+s\eta)\|Z\|_1$. Letting $\eta \to 0$ proves the second equality of \eqref{eq:cb}.

2. Suppose that (G) holds. Fix $s \geq 1$. By (G) and \eqref{eq:p-transpose}, there are $\epsi_j(s) \geq 0$ with $\epsi_j(s) \to 0$ as $j \to \infty$ such that $(1-\epsi_j(s))p(w) \leq p_{\bd^{(j)}}(w) \leq (1+\epsi_j(s))p(w)$ for any pencil $w$ of size $s$. For $j$ sufficiently large we have $\epsi_j(s) < 1$. Applying these bounds to $w = A^{-1}xB^{-1}$ and taking the infimum over $A,B$ in \eqref{eq:N} and in the second equality of \eqref{eq:cb}, we obtain $(1-\epsi_j(s))\Nf(x) \leq \|Z_{\bd^{(j)}}(x)\|_1 \leq (1+\epsi_j(s))\Nf(x)$. No bound on the norms of $A^{-1}$ and $B^{-1}$ is needed. This proves \eqref{eq:G-trace} with the stated uniformity.

Conversely, suppose that \eqref{eq:G-trace} holds for any pencil. Taking $s = 1$ and $x = (1,0)$, respectively $x = (0,1)$, we obtain $\|b_i^{(j)}\|_1 \to \Nf(1,0) = 1$ for $i = 1,2$, since $\Nf(1,0)$ is the norm of $e_1$ in $\OH_2$. Hence there is $\Theta \geq 1$ with $\|b_i^{(j)}\|_1 \leq \Theta$ for any $j \geq 1$ and $i = 1,2$. Fix $s \geq 1$. For pencils $y,y'$ of size $s$, the triangle inequality and $\|y_i \ot b_i\|_1 = \|y_i\|_1\|b_i\|_1$ give
\[
 \Big|\big\|Z_{\bd^{(j)}}(y)\big\|_1-\big\|Z_{\bd^{(j)}}(y')\big\|_1\Big| \leq \Theta\sum_{i=1}^{2}\|y_i-y'_i\|_1 .
\]
Thus the functions $y \mapsto \|Z_{\bd^{(j)}}(y)\|_1$, $j \geq 1$, are equi-Lipschitz for the norm $\|y\|_{\ell^1(S_1)} \ov{\mathrm{def}}{=} \sum_{i=1}^{2}\|y_i\|_1$, and the pointwise convergence \eqref{eq:G-trace} is uniform on each compact set $\cal{K}$ of pencils of size $s$. Indeed, let $\delta > 0$. The function $\Nf$ is uniformly continuous on $\cal{K}$ by Lemma~\ref{lem:N-factor}, part 2. Choose $\delta' > 0$ such that $|\Nf(y)-\Nf(y')| \leq \delta$ for $y,y' \in \cal{K}$ with $\|y-y'\|_{\ell^1(S_1)} \leq \delta'$, and choose a finite subset $\cal{K}_0$ of $\cal{K}$ such that every $y \in \cal{K}$ is at distance at most $\min(\delta',\tfrac{\delta}{\Theta})$ of some $y' \in \cal{K}_0$. Then $|\|Z_{\bd^{(j)}}(y)\|_1-\Nf(y)| \leq 2\delta+\max_{y' \in \cal{K}_0}|\|Z_{\bd^{(j)}}(y')\|_1-\Nf(y')|$ for any $y \in \cal{K}$, and the last maximum tends to $0$ as $j \to \infty$. Let $x$ be a pencil of size $s$. The set $\cal{K}_x \ov{\mathrm{def}}{=} \{CxD : C,D \geq 0,\ \|C\|_2 = \|D\|_2 = 1\}$ is compact. By the first equality of \eqref{eq:cb} for $\bd^{(j)}$ and by \eqref{eq:dual},
\[
 \big|p_{\bd^{(j)}}(x)-p(x)\big|
 = \bigg|\sup_{y \in \cal{K}_x}\big\|Z_{\bd^{(j)}}(y)\big\|_1-\sup_{y \in \cal{K}_x}\Nf(y)\bigg|
 \leq \sup_{y \in \cal{K}_x}\Big|\big\|Z_{\bd^{(j)}}(y)\big\|_1-\Nf(y)\Big|
 \xra[j \to \infty]{} 0 .
\]
Here we used that for $\|C\|_2,\|D\|_2 \leq 1$ the supremum in \eqref{eq:cb} can be restricted to the unit sphere. Replacing $x$ by $x^{\mathsf T}$ and using \eqref{eq:p-transpose}, we see that $\|x_1 \ot b_1^{(j)}+x_2 \ot b_2^{(j)}\|_{\M_s((\M_{n_j})_*)} \to \|x\|_{\M_s(\OH_2)}$ for any $x \in \M_s(\OH_2)$. As explained after the statement of (G), this pointwise convergence is uniform on the unit sphere of $\M_s(\OH_2)$. This is (G).
\end{proof}

\subsection{The balancing equations}

Recall from \eqref{eq:intro-constants} the constant
\begin{equation}
\label{eq:kappa}
 \kappa = \frac{2\pi}{\sqrt{3}} .
\end{equation}
We have
\begin{equation}
\label{eq:kappa-integral}
\int_0^\infty\frac{w^{-\frac{2}{3}}}{1+w}\d w = \kappa .
\end{equation}
Indeed, the substitution $w = r^3$ transforms the left-hand side into $3\int_0^\infty\tfrac{\d r}{1+r^3}$. For $r \geq 0$ we have the partial fraction decomposition
\[
\frac{1}{1+r^3} = \frac{1}{3(1+r)}-\frac{2r-1}{6(r^2-r+1)}+\frac{1}{2(r^2-r+1)} ,
\]
as one checks by reducing to the common denominator $(1+r)(r^2-r+1) = 1+r^3$. Since $r^2-r+1 = (r-\tfrac{1}{2})^2+\tfrac{3}{4}$, we obtain for any $X > 0$
\[
\int_0^X\frac{\d r}{1+r^3}
= \frac{1}{6}\log\frac{(1+X)^2}{X^2-X+1}+\frac{1}{\sqrt{3}}\bigg(\arctan\frac{2X-1}{\sqrt{3}}+\arctan\frac{1}{\sqrt{3}}\bigg) .
\]
As $X \to \infty$, the logarithm tends to $0$ and the bracket tends to $\tfrac{\pi}{2}+\tfrac{\pi}{6} = \tfrac{2\pi}{3}$. Hence $\int_0^\infty\tfrac{\d r}{1+r^3} = \tfrac{2\pi}{3\sqrt{3}}$, which gives \eqref{eq:kappa-integral}.

A tuple $x$ is called regular if the matrices $\Phi_x(I_s)$ and $\Phi_x^*(I_s)$ are invertible. The next lemma is the balancing theorem of \cite[Proposition 3.1 and Theorem 3.2(2) p.~9]{Arh} with the constant $\kappa$, which is also used in \cite[(5.4)]{Arh}. We include the proof, written for an arbitrary number $d$ of coefficients, since the normalization and the trace identity are used repeatedly below. For positive invertible matrices $A,B \in \M_s$ we use the Thompson distance
\begin{equation}
\label{eq:Thompson}
 \dist_{\mathrm T}(A,B) \ov{\mathrm{def}}{=} \inf\big\{t \geq 0 : \e^{-t}A \leq B \leq \e^{t}A\big\} .
\end{equation}
The infimum is attained, since the set of the numbers $t$ in \eqref{eq:Thompson} is closed. It is finite, since $\lambda_{\min}(A)\|B\|^{-1}B \leq A \leq \|A\|\lambda_{\min}(B)^{-1}B$, where $\lambda_{\min}$ denotes the smallest eigenvalue. It is a metric on the cone of positive invertible matrices. Indeed, $\dist_{\mathrm T}(A,B) = 0$ implies $A \leq B \leq A$, and if $\e^{-t}A \leq B \leq \e^{t}A$ and $\e^{-t'}B \leq C \leq \e^{t'}B$, then $\e^{-t-t'}A \leq C \leq \e^{t+t'}A$. This metric is complete. Indeed, if $\e^{-t}A \leq B \leq \e^{t}A$, then $-(\e^{t}-1)A \leq B-A \leq (\e^{t}-1)A$, hence
\begin{equation}
\label{eq:Thompson-norm}
\|B-A\| \leq \big(\e^{\dist_{\mathrm T}(A,B)}-1\big)\|A\| .
\end{equation}
Let $(A_k)_{k \geq 1}$ be a Cauchy sequence for $\dist_{\mathrm T}$ and choose $k_0$ with $\dist_{\mathrm T}(A_k,A_{k_0}) \leq 1$ for $k \geq k_0$. Then $\e^{-1}A_{k_0} \leq A_k \leq \e A_{k_0}$ for $k \geq k_0$, and \eqref{eq:Thompson-norm} with $\|A_l\| \leq \e\|A_{k_0}\|$ shows that $(A_k)$ is a Cauchy sequence for the operator norm. Its limit $A$ satisfies $\e^{-1}A_{k_0} \leq A \leq \e A_{k_0}$, hence is positive and invertible. Given $\delta > 0$, choose $k_1$ with $\dist_{\mathrm T}(A_k,A_l) \leq \delta$ for $k,l \geq k_1$. For fixed $k \geq k_1$, letting $l \to \infty$ in $\e^{-\delta}A_k \leq A_l \leq \e^{\delta}A_k$ gives $\dist_{\mathrm T}(A_k,A) \leq \delta$. Hence $A_k \to A$ for $\dist_{\mathrm T}$. On pairs we use the complete metric $\dist_{\mathrm T}((P,Q),(P',Q')) \ov{\mathrm{def}}{=} \max(\dist_{\mathrm T}(P,P'),\dist_{\mathrm T}(Q,Q'))$.

\begin{lemma}
\label{lem:balance}
Let $x$ be a regular tuple of size $s$. There exists a unique pair $(P_0,Q_0)$ of positive invertible matrices of $\M_s$ such that
\begin{equation}
\label{eq:balance}
 P_0 = \kappa\Phi_x\big(Q_0^{-\frac{1}{3}}\big)
 \quad \text{and} \quad
 Q_0 = \kappa\Phi_x^*\big(P_0^{-\frac{1}{3}}\big) .
\end{equation}
Moreover $\Tr\big(P_0^{\frac{2}{3}}\big) = \Tr\big(Q_0^{\frac{2}{3}}\big) = \sqrt{\kappa}\Nf(x)$.
\end{lemma}

\begin{proof}
We first show that the map
\[
 T(P,Q) \ov{\mathrm{def}}{=} \Big(\kappa\Phi_x\big(Q^{-\frac{1}{3}}\big),\kappa\Phi_x^*\big(P^{-\frac{1}{3}}\big)\Big)
\]
is a contraction with constant $\tfrac{1}{3}$ for $\dist_{\mathrm T}$ on the set of pairs of positive invertible matrices. If $V > 0$, then $\Phi_x(V) \geq \lambda_{\min}(V)\Phi_x(I_s)$, where $\lambda_{\min}(V) > 0$ is the smallest eigenvalue of $V$. Since $x$ is regular, $\Phi_x(V)$ is invertible, and in the same way $\Phi_x^*(V)$ is invertible. Thus $T$ maps pairs of positive invertible matrices to pairs of positive invertible matrices. If $\e^{-t}A \leq B \leq \e^{t}A$, then $\e^{-t}\Phi_x(A) \leq \Phi_x(B) \leq \e^{t}\Phi_x(A)$ since $\Phi_x$ is positive, so that $\dist_{\mathrm T}(\kappa\Phi_x(A),\kappa\Phi_x(B)) \leq \dist_{\mathrm T}(A,B)$, and the same holds for $\Phi_x^*$. The function $t \mapsto t^{\frac{1}{3}}$ is operator monotone on $[0,\infty)$. Indeed, for any $t \geq 0$ we have
\[
 t^{\frac{1}{3}} = \frac{1}{\kappa}\int_0^\infty \frac{t}{u+t}u^{-\frac{2}{3}}\d u ,
\]
by the substitution $u = tv$ and \eqref{eq:kappa-integral} if $t > 0$, both sides vanishing if $t = 0$. Each function $t \mapsto \tfrac{t}{u+t} = 1-u(u+t)^{-1}$, $u > 0$, is operator monotone on $[0,\infty)$, since $0 \leq C \leq C'$ implies $(u+C')^{-1} \leq (u+C)^{-1}$. For positive matrices the integral converges in norm, and integrating the inequalities gives the operator monotonicity of $t \mapsto t^{\frac{1}{3}}$. Hence $\e^{-t}A \leq B \leq \e^{t}A$ implies $\e^{-\frac{t}{3}}A^{\frac{1}{3}} \leq B^{\frac{1}{3}} \leq \e^{\frac{t}{3}}A^{\frac{1}{3}}$, and, since inversion reverses the order on positive invertible matrices, $\e^{-\frac{t}{3}}A^{-\frac{1}{3}} \leq B^{-\frac{1}{3}} \leq \e^{\frac{t}{3}}A^{-\frac{1}{3}}$. Consequently, we have $\dist_{\mathrm T}(T(P,Q),T(P',Q')) \leq \tfrac{1}{3}\dist_{\mathrm T}((P,Q),(P',Q'))$. By the Banach fixed point theorem, $T$ has a unique fixed point $(P_0,Q_0)$, which is the unique solution of \eqref{eq:balance}. Pairing the two equations with $P_0^{-\frac{1}{3}}$ and $Q_0^{-\frac{1}{3}}$, we obtain
\[
 \Tr\big(P_0^{\frac{2}{3}}\big)
 = \kappa\Tr\Big(\Phi_x\big(Q_0^{-\frac{1}{3}}\big)P_0^{-\frac{1}{3}}\Big)
 = \kappa\Tr\Big(Q_0^{-\frac{1}{3}}\Phi_x^*\big(P_0^{-\frac{1}{3}}\big)\Big)
 = \Tr\big(Q_0^{\frac{2}{3}}\big) .
\]

Now, we compute $\Nf(x)$. Put
\[
 \ell \ov{\mathrm{def}}{=} \Tr\big(P_0^{\frac{2}{3}}\big)^{\frac{1}{2}} ,
 \quad
 A \ov{\mathrm{def}}{=} \frac{P_0^{\frac{1}{3}}}{\ell} ,
 \quad
 B \ov{\mathrm{def}}{=} \frac{Q_0^{\frac{1}{3}}}{\ell} ,
 \quad
 T_0 \ov{\mathrm{def}}{=} \frac{\ell^2}{\sqrt{\kappa}} .
\]
Then $\Tr(A^2) = \Tr(B^2) = 1$. By \eqref{eq:balance}, we have $\Phi_x(B^{-1}) = \ell\Phi_x(Q_0^{-\frac{1}{3}}) = \tfrac{\ell}{\kappa}P_0 = \tfrac{\ell^4}{\kappa}A^3 = T_0^2A^3$, and in the same way $\Phi_x^*(A^{-1}) = T_0^2B^3$. Put $y \ov{\mathrm{def}}{=} T_0^{-1}A^{-1}xB^{-1}$. Then
\[
 \Phi_y(B) = T_0^{-2}A^{-1}\Phi_x(B^{-1})A^{-1} = A
 \quad \text{and} \quad
 \Phi_y^*(A) = T_0^{-2}B^{-1}\Phi_x^*(A^{-1})B^{-1} = B .
\]
Consider the linear map $\Psi \ov{\mathrm{def}}{=} \Phi_y^*\Phi_y$ on $S_2^s$. It is a selfadjoint operator on the Hilbert space $S_2^s$, it maps positive matrices to positive matrices, since $\Phi_y$ and $\Phi_y^*$ do, and it satisfies $\Psi(B) = \Phi_y^*(A) = B$. Let $V$ be a selfadjoint matrix and put $c \ov{\mathrm{def}}{=} \|B^{-\frac{1}{2}}VB^{-\frac{1}{2}}\|$, so that $-cB \leq V \leq cB$ and $c \leq \|B^{-1}\|\|V\| \leq \|B^{-1}\|\|V\|_2$. Applying the positive map $\Psi$ repeatedly and using $\Psi(B) = B$, we obtain $-cB \leq \Psi^k(V) \leq cB$ for any integer $k \geq 1$. For the selfadjoint matrix $\Psi^k(V)$ this gives $\|\Psi^k(V)\| \leq c\|B\|$, hence
\[
\big\|\Psi^k(V)\big\|_2 \leq \sqrt{s}\big\|\Psi^k(V)\big\| \leq \sqrt{s}\|B\|\|B^{-1}\|\|V\|_2 .
\]
An arbitrary $D \in \M_s$ is $D = V_1+\i V_2$ with $V_1 \ov{\mathrm{def}}{=} \tfrac{1}{2}(D+D^*)$ and $V_2 \ov{\mathrm{def}}{=} \tfrac{1}{2\i}(D-D^*)$, which are selfadjoint with $\|V_1\|_2,\|V_2\|_2 \leq \|D\|_2$. Since $\Psi^k$ is complex linear, we obtain $\|\Psi^k\| \leq 2\sqrt{s}\|B\|\|B^{-1}\|$ for any $k \geq 1$, the norm being the operator norm on $S_2^s$. Since $\Psi$ is selfadjoint, $\|\Psi^k\| = \|\Psi\|^k$, and we conclude that $\|\Psi\| \leq 1$. Since $\Psi(B) = B \neq 0$, we have $\|\Psi\| = 1$, so that $\|\Phi_y\|^2 = \|\Phi_y^*\Phi_y\| = 1$, that is $p(y) = 1$. The factorization $x = A(T_0y)B$, with $\|A\|_2 = \|B\|_2 = 1$, and the first part of Lemma~\ref{lem:N-factor} give $\Nf(x) \leq p(T_0y) = T_0$.

Conversely, let $C,D > 0$ with $\Tr(C^2) = \Tr(D^2) = 1$ and put $w \ov{\mathrm{def}}{=} C^{-1}xD^{-1}$. Since $x_i = T_0Ay_iB$, we have
\[
 \sum_{i=1}^{d}\Tr(x_iy_i^*)
 = T_0^{-1}\Tr\big(A^{-1}\Phi_x(B^{-1})\big)
 = T_0\Tr(A^2)
 = T_0 .
\]
On the other hand, $\sum_{i=1}^{d}\Tr(x_iy_i^*) = \sum_{i=1}^{d}\Tr(Cw_iDy_i^*)$. By the Cauchy--Schwarz inequality with the weights $C^{\frac{1}{2}}$ and $D^{\frac{1}{2}}$ as in the proof of Lemma~\ref{lem:N-factor}, we obtain
\[
 T_0 \leq \sqrt{\Tr\big(C\Phi_w(D)\big)\Tr\big(C\Phi_y(D)\big)} \leq p(w)p(y) = p(w) .
\]
Taking the infimum over $C,D$ gives $T_0 \leq \Nf(x)$. Hence $\Nf(x) = T_0 = \tfrac{\ell^2}{\sqrt{\kappa}}$, that is $\Tr(P_0^{\frac{2}{3}}) = \sqrt{\kappa}\Nf(x)$.
\end{proof}



\section{Operator-valued semicircular systems and trace norms}
\label{sec:semicircular}

In this section we compute the trace norms of matrix combinations of operator-valued semicircular families with a specific covariance. The computation is the one of \cite[Proposition 4.4 and Theorem 5.4]{Arh}, where it is carried out for circular families in the free group factor. We formulate it for an abstract system, so that it applies both to the free model of Section~\ref{sec:law} and to the free Araki--Woods factors of Section~\ref{sec:explicit}, where the variables are selfadjoint and do not have the same full covariance as circular variables.

\subsection{The weight and the covariance}

Let $0 < \eps < 1$ be a cutoff. We put
\begin{equation}
\label{eq:constants}
L \ov{\mathrm{def}}{=} \log\frac{1}{\eps} ,\quad
\d\sigma(t) \ov{\mathrm{def}}{=} \one_{[\eps,\frac{1}{\eps}]}(t)t^{-\frac{5}{3}}\d t ,\quad
M \ov{\mathrm{def}}{=} \sigma(\R) ,\quad
K \ov{\mathrm{def}}{=} \frac{2\kappa^{\frac{3}{2}}}{\pi} ,\quad
\text{so that}\quad c_* = \frac{4K}{3} = \frac{8\kappa^{\frac{3}{2}}}{3\pi} ,
\end{equation}
where $\kappa = \tfrac{2\pi}{\sqrt{3}}$ and $c_* = \tfrac{8\kappa^{\frac{3}{2}}}{3\pi}$ are the constants of \eqref{eq:intro-constants}, see also \eqref{eq:kappa}. A direct integration gives
\begin{equation}
\label{eq:mass}
M = \int_{\eps}^{\frac{1}{\eps}}t^{-\frac{5}{3}}\d t = \frac{3}{2}\big(\eps^{-\frac{2}{3}}-\eps^{\frac{2}{3}}\big) \leq \frac{3}{2}\eps^{-\frac{2}{3}}
\end{equation}
and
\begin{equation}
\label{eq:first-moment}
\int_{\R}t\d\sigma(t) = \int_{\eps}^{\frac{1}{\eps}}t^{-\frac{2}{3}}\d t = 3\big(\eps^{-\frac{1}{3}}-\eps^{\frac{1}{3}}\big) \leq 3\eps^{-\frac{1}{3}} .
\end{equation}
We identify $\L^\infty(\sigma)$ with the algebra of essentially bounded measurable functions on $[\eps,\tfrac{1}{\eps}]$, and we put
\begin{equation}
\label{eq:eta}
\eta(w)(t) \ov{\mathrm{def}}{=} t\int_{\R}vw(v)\d\sigma(v) ,\quad w \in \L^\infty(\sigma),\ t \in [\eps,\frac{1}{\eps}] .
\end{equation}
The map $\eta \co \L^\infty(\sigma) \to \L^\infty(\sigma)$ is linear and positive. For an integer $r \geq 1$ we extend it entrywise to the algebra $\M_r(\L^\infty(\sigma)) = \L^\infty(\sigma,\M_r)$ of essentially bounded measurable functions with values in $\M_r$, still denoting the extension by $\eta$, so that $\eta(\beta)(t) = t\int_{\R}v\beta(v)\d\sigma(v)$ for $\beta \in \L^\infty(\sigma,\M_r)$.

\begin{defi}
\label{def:system}
A $\sigma$-semicircular system with $d$ variables, where $d \geq 1$ is an integer, consists of a von Neumann algebra $\cal{N}$, a normal unital injective $*$-homomorphism $\iota \co \L^\infty(\sigma) \to \cal{N}$, a normal unital completely positive map $E \co \cal{N} \to \L^\infty(\sigma)$ and selfadjoint elements $X_1,\ldots,X_d$ of $\cal{N}$, with the following properties.
\begin{enumerate}
\item For any $w,w' \in \L^\infty(\sigma)$ and any $B \in \cal{N}$ we have $E(\iota(w)B\iota(w')) = wE(B)w'$.
\item The normal positive functional $\tau \ov{\mathrm{def}}{=} \int_{\R}E(\cdot)\d\sigma$ on $\cal{N}$ is tracial, that is $\tau(BC) = \tau(CB)$ for any $B,C \in \cal{N}$.
\item For any integer $n \geq 1$, any indices $j_1,\ldots,j_n \in \{1,\ldots,d\}$ and any $w_1,\ldots,w_{n-1} \in \L^\infty(\sigma)$, the moment
\[
\mu(j_1,w_1,j_2,\ldots,w_{n-1},j_n) \ov{\mathrm{def}}{=} E\big(X_{j_1}\iota(w_1)X_{j_2}\iota(w_2)\cdots\iota(w_{n-1})X_{j_n}\big)
\]
satisfies the first-return recursion
\begin{equation}
\label{eq:first-return}
\mu(j_1,w_1,\ldots,j_n)
= \sum_{q=2}^{n}\delta_{j_1j_q}\eta\big(w_1\mu(j_2,w_2,\ldots,w_{q-2},j_{q-1})w_{q-1}\big)w_q\mu(j_{q+1},w_{q+1},\ldots,j_n) ,
\end{equation}
with the conventions that a moment with no index is the constant function $1$, that $w_q \ov{\mathrm{def}}{=} 1$ if $q = n$, and that the inner factor reduces to $\eta(w_1)$ if $q = 2$.
\end{enumerate}
\end{defi}

For $n = 1$ the sum in \eqref{eq:first-return} is empty, so that $E(X_j) = 0$. The recursion \eqref{eq:first-return} determines all the moments, by induction on $n$. It expresses that $(X_1,\ldots,X_d)$ is an $\L^\infty(\sigma)$-valued semicircular family with covariance $\delta_{jk}\eta$, in the sense that the moments are the sums over the noncrossing pairings of the nested evaluations of $\eta$, relative to the conditional expectation $\iota \circ E$ onto $\iota(\L^\infty(\sigma))$ (compare \cite[Definition 7 and Remark 9 pp.~240--241]{MS17}). Decomposing a noncrossing pairing according to the partner $q$ of the first position gives \eqref{eq:first-return}. Only the case $w_1 = \cdots = w_{n-1} = 1$ of \eqref{eq:first-return} is used in Lemmas~\ref{lem:moment-recursion}, \ref{lem:dyson} and \ref{lem:fx}. Since $E$ is completely positive and unital, we have $E(B^*) = E(B)^*$ and $\|E(B)\| \leq \|B\|$ for any $B \in \cal{N}$, and the amplifications $\Id_{\M_r} \ot E$ are positive and contractive. Complete positivity is used only through these properties of $\Id_{\M_r} \ot E$ in Lemma~\ref{lem:dyson}. The faithfulness of $\tau$ is never used.

\subsection{Matrix coefficients and the Dyson equation}

Let $(\cal{N},\iota,E,X_1,\ldots,X_d)$ be a $\sigma$-semicircular system. Let $r \geq 1$ be an integer and let $U_1,\ldots,U_d \in \M_r$ be selfadjoint matrices. We put
\begin{equation}
\label{eq:H-general}
H \ov{\mathrm{def}}{=} \sum_{j=1}^{d}U_j \ot X_j \in \M_r \ot \cal{N} ,
\quad
E^{(r)} \ov{\mathrm{def}}{=} \Id_{\M_r} \ot E \co \M_r \ot \cal{N} \to \L^\infty(\sigma,\M_r) ,
\end{equation}
and we define the linear map $\vv \co \L^\infty(\sigma,\M_r) \to \L^\infty(\sigma,\M_r)$ by
\begin{equation}
\label{eq:V-general}
\vv(\beta) \ov{\mathrm{def}}{=} \sum_{j=1}^{d}U_j\eta(\beta)U_j ,
\quad \beta \in \L^\infty(\sigma,\M_r) .
\end{equation}

\begin{lemma}
\label{lem:moment-recursion}
For any integer $l \geq 0$ we have $E^{(r)}(H^{2l+1}) = 0$ and
\begin{equation}
\label{eq:matrix-recursion}
E^{(r)}(H^{2l+2}) = \sum_{q=0}^{l}\vv\big(E^{(r)}(H^{2q})\big)E^{(r)}\big(H^{2l-2q}\big) ,
\end{equation}
with $E^{(r)}(H^0) = I_r$.
\end{lemma}

\begin{proof}
Let $n \geq 1$. Expanding the product and using the matrix units $e_{ab}$ of $\M_r$, we have
\[
H^n = \sum_{j_1,\ldots,j_n = 1}^{d}U_{j_1}U_{j_2}\cdots U_{j_n} \ot X_{j_1}X_{j_2}\cdots X_{j_n} ,
\]
hence, since $E$ is linear,
\begin{equation}
\label{eq:Hn-expansion}
E^{(r)}(H^n) = \sum_{j_1,\ldots,j_n = 1}^{d}U_{j_1}\cdots U_{j_n}\mu(j_1,1,j_2,\ldots,1,j_n) .
\end{equation}
Here and below a scalar matrix multiplied by a function means the function with values in $\M_r$. We apply \eqref{eq:first-return} with $w_1 = \cdots = w_{n-1} = 1$:
\[
\mu(j_1,1,\ldots,1,j_n) = \sum_{q=2}^{n}\delta_{j_1j_q}\eta\big(\mu(j_2,1,\ldots,1,j_{q-1})\big)\mu(j_{q+1},1,\ldots,1,j_n) .
\]
Substituting this in \eqref{eq:Hn-expansion} and exchanging the finite sums, we obtain
\begin{align*}
E^{(r)}(H^n)
&= \sum_{q=2}^{n}\sum_{j=1}^{d}U_j\bigg(\sum_{j_2,\ldots,j_{q-1} = 1}^{d}U_{j_2}\cdots U_{j_{q-1}}\eta\big(\mu(j_2,1,\ldots,1,j_{q-1})\big)\bigg)U_j \\
&\qquad \times\sum_{j_{q+1},\ldots,j_n = 1}^{d}U_{j_{q+1}}\cdots U_{j_n}\mu(j_{q+1},1,\ldots,1,j_n) .
\end{align*}
Since $\eta$ is linear and commutes with multiplication by scalar matrices, the bracket equals $\eta(E^{(r)}(H^{q-2}))$ by \eqref{eq:Hn-expansion}, and the last sum equals $E^{(r)}(H^{n-q})$. Hence
\begin{equation}
\label{eq:Hn-recursion}
E^{(r)}(H^n) = \sum_{q=2}^{n}\vv\big(E^{(r)}(H^{q-2})\big)E^{(r)}\big(H^{n-q}\big) .
\end{equation}
We have $E^{(r)}(H) = 0$, since $E(X_j) = 0$. By induction on $n$, \eqref{eq:Hn-recursion} gives $E^{(r)}(H^n) = 0$ for odd $n$: if $n$ is odd, then for each $q$ one of the two integers $q-2$ and $n-q$, whose sum $n-2$ is odd, is odd, and the corresponding factor vanishes by the induction hypothesis. For $n = 2l+2$ only the terms with $q-2 = 2q'$ even remain, and \eqref{eq:Hn-recursion} becomes \eqref{eq:matrix-recursion}.
\end{proof}

Now, fix an integer $s \geq 1$ and a tuple $y = (y_1,\ldots,y_d) \in \M_s^d$. We put $r \ov{\mathrm{def}}{=} 2s$,
\begin{equation}
\label{eq:Z-general}
Z \ov{\mathrm{def}}{=} \sum_{j=1}^{d}y_j \ot X_j \in \M_s \ot \cal{N} ,
\quad
U_j \ov{\mathrm{def}}{=}
\begin{bmatrix}
0 & y_j \\
y_j^* & 0
\end{bmatrix} \in \M_2 \ot \M_s ,
\end{equation}
so that $H = \sum_{j=1}^{d}U_j \ot X_j = \begin{bmatrix} 0 & Z \\ Z^* & 0 \end{bmatrix}$, since the $X_j$ are selfadjoint. For a block diagonal element $\beta = \diag(\beta_1,\beta_2)$ of $\L^\infty(\sigma,\M_2 \ot \M_s)$, a direct multiplication of block matrices gives $U_j\diag(\eta(\beta_1),\eta(\beta_2))U_j = \diag(y_j\eta(\beta_2)y_j^*,y_j^*\eta(\beta_1)y_j)$, hence
\begin{equation}
\label{eq:V-blocks}
\vv\big(\diag(\beta_1,\beta_2)\big) = \diag\big(\Phi_y(\eta(\beta_2)),\Phi_y^*(\eta(\beta_1))\big) ,
\end{equation}
where $\Phi_y$ and $\Phi_y^*$ are defined by \eqref{eq:Phi} with $d$ coefficients and act pointwise. On non block diagonal elements, $\vv$ has the off-diagonal block $\sum_{j=1}^{d}y_j\eta(\beta_{21})y_j$, which need not vanish. It will play no role, since all the moments of $H$ are block diagonal.

For any $z \in \Cbb$ with $\Im z > 0$, the element $z-H$ is invertible in $\M_r \ot \cal{N}$, since $H$ is selfadjoint, and we put
\begin{equation}
\label{eq:resolvent}
G(z) \ov{\mathrm{def}}{=} E^{(r)}\big((z-H)^{-1}\big) \in \L^\infty(\sigma,\M_r) .
\end{equation}

\begin{lemma}
\label{lem:dyson}
\begin{enumerate}
\item For any $z \in \Cbb$ with $\Im z > 0$, the function $G(z)$ is block diagonal and satisfies $zG(z) = 1+\vv(G(z))G(z)$.
\item Let $a > 0$ and put $W \ov{\mathrm{def}}{=} \i G(\i a)$. Then $(a+\vv(W))W = 1$, and the diagonal blocks of $W$ are the positive elements
\[
W_{11} = (\Id_{\M_s} \ot E)\big(a(a^2+ZZ^*)^{-1}\big) ,
\quad
W_{22} = (\Id_{\M_s} \ot E)\big(a(a^2+Z^*Z)^{-1}\big) .
\]
\item Put
\[
P_a \ov{\mathrm{def}}{=} \frac{1}{a}\Phi_y\bigg(\int_{\R}vW_{22}(v)\d\sigma(v)\bigg) ,
\quad
Q_a \ov{\mathrm{def}}{=} \frac{1}{a}\Phi_y^*\bigg(\int_{\R}vW_{11}(v)\d\sigma(v)\bigg) ,
\]
which are positive matrices of $\M_s$. Then for $\sigma$-almost every $t$ we have
\begin{equation}
\label{eq:W-explicit}
W_{11}(t) = \frac{1}{a}(1+tP_a)^{-1} ,
\quad
W_{22}(t) = \frac{1}{a}(1+tQ_a)^{-1} ,
\end{equation}
and
\begin{equation}
\label{eq:dyson}
P_a = \frac{1}{a^2}\Phi_y\big(F(Q_a)\big) ,
\quad
Q_a = \frac{1}{a^2}\Phi_y^*\big(F(P_a)\big) ,
\end{equation}
where we put
\begin{equation}
\label{eq:F}
F(V) \ov{\mathrm{def}}{=} \int_{\R}t(1+tV)^{-1}\d\sigma(t) ,\quad V \geq 0 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
1. For $|z| > \|H\|$ the Neumann series $(z-H)^{-1} = \sum_{n \geq 0}z^{-n-1}H^n$ converges in norm, and the normal map $E^{(r)}$ is norm continuous, so that $G(z) = \sum_{n \geq 0}z^{-n-1}E^{(r)}(H^n)$. By Lemma~\ref{lem:moment-recursion}, only even powers contribute. The element $H^{2l} = \diag((ZZ^*)^l,(Z^*Z)^l)$ is block diagonal, hence so is $E^{(r)}(H^{2l})$, since $E^{(r)}$ acts entrywise. Thus $G(z)$ is block diagonal for $|z| > \|H\|$. Put $M_{2l} \ov{\mathrm{def}}{=} E^{(r)}(H^{2l})$, so that $\|M_{2l}\| \leq \|H\|^{2l}$. Since $\vv$ is bounded, the double series below converge absolutely for $|z| > \|H\|$, and \eqref{eq:matrix-recursion} gives
\begin{align*}
\vv(G(z))G(z)
&= \sum_{q,q' \geq 0}z^{-2q-1}z^{-2q'-1}\vv(M_{2q})M_{2q'}
= \sum_{l \geq 0}z^{-2l-2}\sum_{q=0}^{l}\vv(M_{2q})M_{2l-2q} \\
&\ov{\eqref{eq:matrix-recursion}}{=} \sum_{l \geq 0}z^{-2l-2}M_{2l+2} = zG(z)-1 .
\end{align*}
The function $z \mapsto (z-H)^{-1}$ is holomorphic on the open upper half-plane, and $E^{(r)}$ is a bounded linear map, so that $G$ and $z \mapsto zG(z)-1-\vv(G(z))G(z)$ are holomorphic there with values in the Banach space $\L^\infty(\sigma,\M_r)$. The latter function vanishes on the nonempty open set of points of the upper half-plane with $|z| > \|H\|$. By the identity theorem it vanishes on the connected upper half-plane. In the same way the off-diagonal blocks of $G(z)$ vanish on the whole upper half-plane.

2. We have $(\i a-H)(-\i a-H) = a^2+H^2$, so that $(\i a-H)^{-1} = -(\i a+H)(a^2+H^2)^{-1}$ and
\[
W = \i G(\i a) = E^{(r)}\big(a(a^2+H^2)^{-1}\big)-\i E^{(r)}\big(H(a^2+H^2)^{-1}\big) .
\]
Since $H^2 = \diag(ZZ^*,Z^*Z)$ is block diagonal and $H$ is block off-diagonal, the first term is block diagonal and the second one is block off-diagonal. By the first part, $W$ is block diagonal, hence the second term vanishes, and the diagonal blocks of $W$ are as stated. They are positive, since $\Id_{\M_s} \ot E$ is positive. The identity of the first part at $z = \i a$ reads $\i a G = 1+\vv(G)G$ with $G = -\i W$, that is $aW = 1-\vv(W)W$. This is $(a+\vv(W))W = 1$.

3. By \eqref{eq:eta} and \eqref{eq:V-blocks}, the upper left diagonal block of $\vv(W)$ is the function
\[
t \mapsto t\Phi_y\bigg(\int_{\R}vW_{22}(v)\d\sigma(v)\bigg) = taP_a ,
\]
and in the same way the lower right block is $t \mapsto taQ_a$. The matrices $P_a$ and $Q_a$ are positive since $W_{11},W_{22} \geq 0$ and $\Phi_y,\Phi_y^*$ are positive. Hence $a+\vv(W)$ is block diagonal with the diagonal blocks $a(1+tP_a)$ and $a(1+tQ_a)$, which are invertible for $t \geq 0$. The identity $(a+\vv(W))W = 1$ in $\L^\infty(\sigma,\M_r)$ gives \eqref{eq:W-explicit} for $\sigma$-almost every $t$. Substituting \eqref{eq:W-explicit} into the definitions of $P_a$ and $Q_a$, we obtain
\[
P_a = \frac{1}{a}\Phi_y\bigg(\int_{\R}v\frac{1}{a}(1+vQ_a)^{-1}\d\sigma(v)\bigg) = \frac{1}{a^2}\Phi_y\big(F(Q_a)\big) ,
\]
and in the same way $Q_a = \tfrac{1}{a^2}\Phi_y^*(F(P_a))$.
\end{proof}

\subsection{The trace norm}

We keep the notation of the previous subsection. Since $\tau$ is a normal positive tracial functional on $\cal{N}$, the functional $\Tr \ot \tau$ on $\M_s \ot \cal{N}$ is a normal positive trace. For $B \in \M_s \ot \cal{N}$ we put $\|B\|_{1} \ov{\mathrm{def}}{=} (\Tr \ot \tau)(|B|)$. This defines a seminorm, which is a norm when $\tau$ is faithful, the trace being allowed to be nonfaithful. Let $B = V|B|$ be the polar decomposition of $B$. For any $C \in \M_s \ot \cal{N}$ we have, by the Cauchy--Schwarz inequality for the positive trace $\Tr \ot \tau$,
\begin{equation}
\label{eq:trace-duality}
\big|(\Tr \ot \tau)(CB)\big| = \big|(\Tr \ot \tau)\big(|B|^{\frac{1}{2}}CV|B|^{\frac{1}{2}}\big)\big| \leq \|C\|\|B\|_{1} ,
\end{equation}
with equality for $C = V^*$, since $V^*V|B| = |B|$. Hence $\|B\|_{1} = \sup_{\|C\| \leq 1}|(\Tr \ot \tau)(CB)|$, so that $\|\cdot\|_{1}$ satisfies the triangle inequality. Moreover $|b \ot X| = |b| \ot |X|$ for $b \in \M_s$ and $X \in \cal{N}$, so that $\|b \ot X\|_{1} = \|b\|_1\tau(|X|)$. Note that the faithfulness of $\tau$ is not needed. For $a > 0$ we put
\begin{equation}
\label{eq:fx}
f_y(a) \ov{\mathrm{def}}{=} (\Tr\ot\tau)\big(Z^*Z(a^2+Z^*Z)^{-1}\big) .
\end{equation}

\begin{lemma}
\label{lem:fx}
\begin{enumerate}
\item For any $a > 0$ we have
\begin{equation}
\label{eq:fx-formula}
f_y(a) = \Tr\int_{\R}\big(1-(1+tQ_a)^{-1}\big)\d\sigma(t) = \Tr\big(Q_aF(Q_a)\big) ,
\end{equation}
and
\begin{equation}
\label{eq:modulus-integral}
(\Tr\ot\tau)(|Z|) = \frac{2}{\pi}\int_0^\infty f_y(a)\d a .
\end{equation}
\item For any $a > 0$ we have $0 \leq f_y(a) \leq sM$ and $f_y(a) \leq \tfrac{1}{a^2}(\int_{\R}t\d\sigma(t))^2\sum_{j=1}^{d}\|y_j\|_2^2$.
\item The distribution of $|Z|$ for the trace $\Tr \ot \tau$ depends only on $\sigma$ and on $y$. In particular all the variables $X_j$ have the same distribution for $\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Since $Z^*Z(a^2+Z^*Z)^{-1} = 1-a^2(a^2+Z^*Z)^{-1}$, we have
\[
f_y(a) = (\Tr \ot \tau)(1)-a(\Tr \ot \tau)\big(a(a^2+Z^*Z)^{-1}\big) .
\]
By the definition of $\tau$ and by Lemma~\ref{lem:dyson}, part 2, we have $(\Tr \ot \tau)(a(a^2+Z^*Z)^{-1}) = \int_{\R}\Tr W_{22}(t)\d\sigma(t)$, and $(\Tr \ot \tau)(1) = s\int_{\R}E(1)\d\sigma = s\sigma(\R) = \Tr\int_{\R}1\d\sigma$. With \eqref{eq:W-explicit} we obtain the first equality of \eqref{eq:fx-formula}. The second one follows from $1-(1+tQ_a)^{-1} = tQ_a(1+tQ_a)^{-1}$, the matrices $Q_a$ and $(1+tQ_a)^{-1}$ commuting. For any $t \geq 0$ we have $\int_0^\infty\tfrac{t}{a^2+t}\d a = \tfrac{\pi}{2}\sqrt{t}$. Let $\nu_Z$ be the finite positive Borel measure on $[0,\|Z\|^2]$ defined by $\nu_Z(F) \ov{\mathrm{def}}{=} (\Tr \ot \tau)(\one_F(Z^*Z))$. Then $(\Tr \ot \tau)(g(Z^*Z)) = \int g\d\nu_Z$ for any bounded Borel function $g$, and the Fubini--Tonelli theorem for the nonnegative function $(a,t) \mapsto \tfrac{t}{a^2+t}$ gives
\[
(\Tr\ot\tau)(|Z|) = \int\sqrt{t}\d\nu_Z(t) = \frac{2}{\pi}\int\int_0^\infty\frac{t}{a^2+t}\d a\d\nu_Z(t) = \frac{2}{\pi}\int_0^\infty f_y(a)\d a .
\]

2. Since $0 \leq Z^*Z(a^2+Z^*Z)^{-1} \leq 1$, we have $0 \leq f_y(a) \leq (\Tr \ot \tau)(1) = sM$. Since $Z^*Z(a^2+Z^*Z)^{-1} \leq a^{-2}Z^*Z$, we have $f_y(a) \leq a^{-2}(\Tr \ot \tau)(Z^*Z)$. Now $Z^*Z = \sum_{j,k=1}^{d}y_j^*y_k \ot X_jX_k$, and \eqref{eq:first-return} with $n = 2$ gives $E(X_jX_k) = \delta_{jk}\eta(1)$, so that
\[
(\Tr \ot \tau)(Z^*Z) = \sum_{j=1}^{d}\Tr(y_j^*y_j)\int_{\R}\eta(1)(t)\d\sigma(t) = \bigg(\int_{\R}t\d\sigma(t)\bigg)^2\sum_{j=1}^{d}\|y_j\|_2^2 .
\]

3. For any integer $l \geq 0$, the moment $(\Tr \ot \tau)((Z^*Z)^l)$ is the integral against $\sigma$ of the trace of the lower right block of $E^{(r)}(H^{2l})$, which is determined by $\sigma$ and $y$ by Lemma~\ref{lem:moment-recursion}. The measure $\nu_Z$ has compact support, and it is determined by its moments. Hence $\nu_Z$, and the distribution of $|Z|$, depend only on $\sigma$ and $y$. For the last assertion, note that $\tau(X_j^n) = \int_{\R}\mu(j,1,j,\ldots,1,j)\d\sigma$ with $n$ occurrences of $j$, and that for a constant sequence of indices the recursion \eqref{eq:first-return} involves only the Kronecker symbols $\delta_{jj} = 1$. Hence the moments $\tau(X_j^n)$, $n \geq 0$, do not depend on $j$. Since $X_j$ is bounded and selfadjoint, its distribution for the positive functional $\tau$ is a compactly supported measure determined by these moments.
\end{proof}

We now rescale. For $a > 0$ we put $P' \ov{\mathrm{def}}{=} a^{\frac{3}{2}}P_a$ and $Q' \ov{\mathrm{def}}{=} a^{\frac{3}{2}}Q_a$. For any positive matrix $V \in \M_s$ we put
\begin{equation}
\label{eq:Fa}
F_a(V) \ov{\mathrm{def}}{=} \int_{\eps a^{-\frac{3}{2}}}^{\eps^{-1}a^{-\frac{3}{2}}}u^{-\frac{2}{3}}(1+uV)^{-1}\d u ,
\end{equation}
and for any positive invertible matrix $V \in \M_s$ we put
\begin{equation}
\label{eq:Finfty}
F_\infty(V) \ov{\mathrm{def}}{=} \int_0^\infty u^{-\frac{2}{3}}(1+uV)^{-1}\d u = \kappa V^{-\frac{1}{3}} .
\end{equation}
The integral \eqref{eq:Fa} is over a compact subinterval of $(0,\infty)$ and converges in norm. The integral \eqref{eq:Finfty} converges in norm for $V > 0$, since $\|(1+uV)^{-1}\| = (1+u\lambda_{\min}(V))^{-1}$ and $u \mapsto u^{-\frac{2}{3}}(1+u\lambda_{\min}(V))^{-1}$ is integrable on $(0,\infty)$. It diverges if $V$ has a nonzero kernel, which is why $F_\infty$ is only defined on positive invertible matrices. The last equality of \eqref{eq:Finfty} follows from the spectral theorem and from the identity
\[
\int_0^\infty\frac{u^{-\frac{2}{3}}}{1+uv}\d u = v^{-\frac{1}{3}}\int_0^\infty\frac{w^{-\frac{2}{3}}}{1+w}\d w \ov{\eqref{eq:kappa-integral}}{=} \kappa v^{-\frac{1}{3}} ,\quad v > 0 ,
\]
obtained by the substitution $w = uv$ and \eqref{eq:kappa-integral}. Since $(1+uV)^{-1} \leq (1+uV')^{-1}$ for $0 \leq V' \leq V$ and $u \geq 0$, the maps $F_a$ and $F_\infty$ are order reversing, and $0 \leq F_a(V) \leq F_\infty(V)$ for $V > 0$. For $V \geq 0$, the substitution $t = a^{\frac{3}{2}}u$ in \eqref{eq:F} gives
\[
F\big(a^{-\frac{3}{2}}V\big) = \int_{\eps}^{\frac{1}{\eps}}t^{-\frac{2}{3}}\big(1+ta^{-\frac{3}{2}}V\big)^{-1}\d t = a^{\frac{1}{2}}F_a(V) ,
\]
since $t^{-\frac{2}{3}}\d t = a^{-1}u^{-\frac{2}{3}}a^{\frac{3}{2}}\d u$. Consequently \eqref{eq:dyson} and \eqref{eq:fx-formula} become
\begin{equation}
\label{eq:dyson-rescaled}
P' = \Phi_y\big(F_a(Q')\big) ,
\quad
Q' = \Phi_y^*\big(F_a(P')\big) ,
\quad
af_y(a) = \Tr\big(Q'F_a(Q')\big) .
\end{equation}
Indeed $P' = a^{\frac{3}{2}}a^{-2}\Phi_y(F(a^{-\frac{3}{2}}Q')) = a^{-\frac{1}{2}}a^{\frac{1}{2}}\Phi_y(F_a(Q'))$, and $af_y(a) = a\Tr(a^{-\frac{3}{2}}Q'a^{\frac{1}{2}}F_a(Q')) = \Tr(Q'F_a(Q'))$. If we replace $F_a$ by $F_\infty$, the first two equations of \eqref{eq:dyson-rescaled} become the balancing equations \eqref{eq:balance}.

\begin{prop}
\label{prop:dyson-limit}
Let $s,d \geq 1$ be integers and let $y \in \M_s^d$. For any cutoff $\eps \in (0,1)$, put $\mathfrak{n}_\eps(y) \ov{\mathrm{def}}{=} (\Tr \ot \tau)(|Z|)$, computed in any $\sigma$-semicircular system with $d$ variables and cutoff $\eps$. By Lemma~\ref{lem:fx}, part 3, this number does not depend on the choice of the system, and such systems exist for any $\eps \in (0,1)$ by Lemma~\ref{lem:Bsemi}, part 2, or by Lemma~\ref{lem:window-system} below. Then
\[
\lim_{\eps \to 0^+}\frac{\mathfrak{n}_\eps(y)}{c_*L} = \Nf(y) ,
\]
where $L = \log\tfrac{1}{\eps}$ and $\Nf$ is defined by \eqref{eq:N} with $d$ coefficients.
\end{prop}

\begin{proof}
We first suppose that $y$ is regular, that is $\Phi_y(I_s)$ and $\Phi_y^*(I_s)$ are invertible, and we put
\[
\lambda_y \ov{\mathrm{def}}{=} \min\big\{\lambda_{\min}(\Phi_y(I_s)),\lambda_{\min}(\Phi_y^*(I_s))\big\} > 0 ,
\quad
\Lambda_y \ov{\mathrm{def}}{=} \max\big\{\|\Phi_y(I_s)\|,\|\Phi_y^*(I_s)\|\big\} ,
\]
where $\lambda_{\min}$ denotes the smallest eigenvalue. Let $(P_0,Q_0)$ be the solution of \eqref{eq:balance} given by Lemma~\ref{lem:balance}.

\emph{Step 1: a priori bounds.} Suppose that $0 < \eps \leq \tfrac{1}{2}$ and that $\eps^{\frac{2}{3}} \leq a \leq \eps^{-\frac{2}{3}}$. The endpoints $u_- \ov{\mathrm{def}}{=} \eps a^{-\frac{3}{2}}$ and $u_+ \ov{\mathrm{def}}{=} \eps^{-1}a^{-\frac{3}{2}}$ of the integral defining $F_a$ satisfy $\eps^2 \leq u_- \leq 1 \leq u_+$ and $\tfrac{u_+}{u_-} = \eps^{-2} \geq 4$. Hence $[u_-,u_+]$ contains an interval $J$ of length at least $\tfrac{1}{2}$ contained in $[\tfrac{1}{2},2]$: if $u_- \leq \tfrac{1}{2}$ we take $J = [\tfrac{1}{2},1]$, and otherwise $u_+ \geq 4u_- > 2$ and we take $J = [1,2]$. The matrices $P'$ and $Q'$ are invertible. Indeed, the integrand of $F_a(V)$ is at least $u^{-\frac{2}{3}}(1+u\|V\|)^{-1}I_s$, so that $F_a(V)$ is invertible for any $V \geq 0$, and then $P' \geq \lambda_{\min}(F_a(Q'))\Phi_y(I_s)$ is invertible, and in the same way $Q'$ is invertible. Let $\alpha$ be the smallest of the eigenvalues of $P'$ and of $Q'$, and let $\beta$ be the largest of them. For $V \in \{P',Q'\}$ we have, on the one hand,
\[
F_a(V) \geq \int_Ju^{-\frac{2}{3}}(1+uV)^{-1}\d u \geq \frac{1}{2}\cdot 2^{-\frac{2}{3}}(1+2\beta)^{-1}I_s = 2^{-\frac{5}{3}}(1+2\beta)^{-1}I_s ,
\]
since $u^{-\frac{2}{3}} \geq 2^{-\frac{2}{3}}$ and $(1+uV)^{-1} \geq (1+2\beta)^{-1}I_s$ for $u \in J$. On the other hand, $F_a(V) \leq F_\infty(V) = \kappa V^{-\frac{1}{3}} \leq \kappa\alpha^{-\frac{1}{3}}I_s$. Applying the positive maps $\Phi_y$ and $\Phi_y^*$ in \eqref{eq:dyson-rescaled}, we obtain
\[
\alpha \geq \frac{2^{-\frac{5}{3}}\lambda_y}{1+2\beta} ,
\quad
\beta \leq \kappa\Lambda_y\alpha^{-\frac{1}{3}} .
\]
Consequently $\beta^3 \leq \kappa^3\Lambda_y^3\alpha^{-1} \leq 2^{\frac{5}{3}}\kappa^3\Lambda_y^3\lambda_y^{-1}(1+2\beta)$. If $\beta \geq 1$, then $1+2\beta \leq 3\beta$ and $\beta^2 \leq 3 \cdot 2^{\frac{5}{3}}\kappa^3\Lambda_y^3\lambda_y^{-1}$. Thus
\begin{equation}
\label{eq:apriori}
\beta \leq \beta_y \ov{\mathrm{def}}{=} \max\Big\{1,\big(3 \cdot 2^{\frac{5}{3}}\kappa^3\Lambda_y^3\lambda_y^{-1}\big)^{\frac{1}{2}}\Big\} ,
\quad
\alpha \geq \alpha_y \ov{\mathrm{def}}{=} \frac{2^{-\frac{5}{3}}\lambda_y}{1+2\beta_y} ,
\end{equation}
and the constants $\alpha_y,\beta_y$ depend neither on $a$ nor on $\eps$. Moreover, since $Q'$ commutes with $F_a(Q') \leq \kappa Q'^{-\frac{1}{3}}$, we obtain
\begin{equation}
\label{eq:af-bound}
0 \leq af_y(a) \ov{\eqref{eq:dyson-rescaled}}{=} \Tr\big(Q'F_a(Q')\big) \leq \kappa\Tr\big(Q'^{\frac{2}{3}}\big) \leq \kappa s\beta_y^{\frac{2}{3}} .
\end{equation}

\emph{Step 2: the central range.} Fix $v \in (-\tfrac{2}{3},\tfrac{2}{3})$ and put $a \ov{\mathrm{def}}{=} \eps^{-v}$. Let $\cal{K}$ be the compact set of selfadjoint matrices $V$ with $\alpha_yI_s \leq V \leq \beta_yI_s$. For $V \in \cal{K}$ we have
\begin{align*}
\big\|F_a(V)-F_\infty(V)\big\|
&\leq \int_0^{\eps a^{-\frac{3}{2}}}u^{-\frac{2}{3}}\d u+\int_{\eps^{-1}a^{-\frac{3}{2}}}^\infty\frac{u^{-\frac{5}{3}}}{\alpha_y}\d u
= 3\big(\eps a^{-\frac{3}{2}}\big)^{\frac{1}{3}}+\frac{3}{2\alpha_y}\big(\eps a^{\frac{3}{2}}\big)^{\frac{2}{3}} \\
&= 3\eps^{\frac{1}{3}+\frac{v}{2}}+\frac{3}{2\alpha_y}\eps^{\frac{2}{3}-v} ,
\end{align*}
which tends to $0$ as $\eps \to 0^+$ since $|v| < \tfrac{2}{3}$. Here we used $\|(1+uV)^{-1}\| \leq \min\{1,(u\alpha_y)^{-1}\}$ for $V \in \cal{K}$ and $u > 0$. Note that $f_y$, $P'$ and $Q'$ depend on the cutoff $\eps$, through the measure $\sigma$ and the system. Let $(\eps_k)_{k \geq 1}$ be a sequence in $(0,\tfrac{1}{2}]$ converging to $0$, put $a_k \ov{\mathrm{def}}{=} \eps_k^{-v}$, which satisfies $\eps_k^{\frac{2}{3}} \leq a_k \leq \eps_k^{-\frac{2}{3}}$, and denote by $(P'_k,Q'_k)$ the pair $(P',Q')$ associated with the cutoff $\eps_k$ and with $a = a_k$. By Step 1, these pairs belong to the compact set $\cal{K} \times \cal{K}$. Let $(P_*,Q_*)$ be the limit of a convergent subsequence $(P'_{k_q},Q'_{k_q})_{q \geq 1}$. The norm of $\Phi_y$ on $\M_s$ with the operator norm equals $\|\Phi_y(I_s)\| \leq \Lambda_y$, since $\Phi_y$ is positive. By \eqref{eq:dyson-rescaled}, we have
\[
\big\|P'_k-\Phi_y\big(F_\infty(Q'_k)\big)\big\| = \big\|\Phi_y\big(F_{a_k}(Q'_k)-F_\infty(Q'_k)\big)\big\| \leq \Lambda_y\sup_{V \in \cal{K}}\big\|F_{a_k}(V)-F_\infty(V)\big\| \xra[k \to \infty]{} 0 ,
\]
where $F_{a_k}$ is computed with the cutoff $\eps_k$. Since $V \mapsto F_\infty(V) = \kappa V^{-\frac{1}{3}}$ is continuous on $\cal{K}$, letting $q \to \infty$ gives $P_* = \kappa\Phi_y(Q_*^{-\frac{1}{3}})$, and in the same way $Q_* = \kappa\Phi_y^*(P_*^{-\frac{1}{3}})$. The matrices $P_*,Q_*$ belong to $\cal{K}$, hence are positive and invertible. By the uniqueness part of Lemma~\ref{lem:balance}, $(P_*,Q_*) = (P_0,Q_0)$. Thus every convergent subsequence of the sequence $(P'_k,Q'_k)_{k \geq 1}$, which lies in a compact set, has the limit $(P_0,Q_0)$. Hence the whole sequence converges to $(P_0,Q_0)$. Finally, by \eqref{eq:dyson-rescaled},
\begin{align*}
\Big|a_kf_y(a_k)-\Tr\big(Q_0F_\infty(Q_0)\big)\Big|
&\leq s\beta_y\sup_{V \in \cal{K}}\big\|F_{a_k}(V)-F_\infty(V)\big\| \\
&\qquad+\Big|\Tr\big(Q'_kF_\infty(Q'_k)\big)-\Tr\big(Q_0F_\infty(Q_0)\big)\Big| ,
\end{align*}
and both terms tend to $0$, the second one by the continuity of $V \mapsto \Tr(VF_\infty(V))$ on $\cal{K}$. Since the sequence $(\eps_k)$ is arbitrary, we obtain
\begin{equation}
\label{eq:pencil-interior}
\lim_{\eps \to 0^+}af_y(a) = \Tr\big(Q_0F_\infty(Q_0)\big) = \kappa\Tr\big(Q_0^{\frac{2}{3}}\big) \ov{\text{Lemma~\ref{lem:balance}}}{=} \kappa^{\frac{3}{2}}\Nf(y) ,\quad a = \eps^{-v} .
\end{equation}

\emph{Step 3: integration.} We split the integral in \eqref{eq:modulus-integral} at $\eps^{\frac{2}{3}}$ and $\eps^{-\frac{2}{3}}$. By Lemma~\ref{lem:fx}, part 2, and by \eqref{eq:mass} and \eqref{eq:first-moment}, we have
\[
\int_0^{\eps^{\frac{2}{3}}}f_y(a)\d a \leq \eps^{\frac{2}{3}}sM \leq \frac{3s}{2} ,
\quad
\int_{\eps^{-\frac{2}{3}}}^\infty f_y(a)\d a \leq 9\eps^{-\frac{2}{3}}\sum_{j=1}^{d}\|y_j\|_2^2\int_{\eps^{-\frac{2}{3}}}^\infty\frac{\d a}{a^2} = 9\sum_{j=1}^{d}\|y_j\|_2^2 .
\]
Both bounds are independent of $\eps$. On the central interval we substitute $a = \eps^{-v} = \e^{Lv}$, so that $\d a = La\d v$ and
\[
\frac{1}{L}\int_{\eps^{\frac{2}{3}}}^{\eps^{-\frac{2}{3}}}f_y(a)\d a = \int_{-\frac{2}{3}}^{\frac{2}{3}}\eps^{-v}f_y(\eps^{-v})\d v \xra[\eps \to 0^+]{} \frac{4}{3}\kappa^{\frac{3}{2}}\Nf(y) ,
\]
by \eqref{eq:pencil-interior} and the dominated convergence theorem, with the constant domination \eqref{eq:af-bound} on an interval of length $\tfrac{4}{3}$. Combining with \eqref{eq:modulus-integral}, we obtain
\[
\frac{\mathfrak{n}_\eps(y)}{L} \xra[\eps \to 0^+]{} \frac{2}{\pi}\cdot\frac{4}{3}\kappa^{\frac{3}{2}}\Nf(y) \ov{\eqref{eq:constants}}{=} c_*\Nf(y) .
\]

\emph{Step 4: arbitrary tuples.} Let $e^{(1)} \ov{\mathrm{def}}{=} (1,0,\ldots,0) \in \M_1^d$. It is regular, with $\Phi_{e^{(1)}}(1) = 1$, and $\Nf(e^{(1)}) = \|e_1\|_{\OH_d} = 1$ by Lemma~\ref{lem:N-factor}, part 1. This value also follows from \eqref{eq:N} and \eqref{eq:p} alone, without the identification, in part 1 of Lemma~\ref{lem:N-factor}, of $\Nf$ with the norm of $S_1^s[\OH_d]$: for $s = 1$ the only positive $1 \times 1$ matrix $A$ with $\Tr(A^2) = 1$ is $A = 1$, and $\Phi_{e^{(1)}}$ is the identity of $\M_1 = \Cbb$, so that $\Nf(e^{(1)}) = p(e^{(1)}) = \|\Phi_{e^{(1)}}\|^{\frac{1}{2}} = 1$. By Steps 1--3, $\tfrac{\tau(|X_1|)}{L} = \tfrac{\mathfrak{n}_\eps(e^{(1)})}{L} \to c_*$, and by Lemma~\ref{lem:fx}, part 3, $\tau(|X_j|) = \tau(|X_1|)$ for any $j$. Hence there is $\eps_1 \in (0,\tfrac{1}{2}]$ such that $\tau(|X_j|) \leq 2c_*L$ for any $j$ and any $\eps \leq \eps_1$. For tuples $y,y' \in \M_s^d$, the triangle inequality for $\|\cdot\|_{1}$ and the equality $\|b \ot X\|_{1} = \|b\|_1\tau(|X|)$ give
\[
\big|\mathfrak{n}_\eps(y)-\mathfrak{n}_\eps(y')\big| \leq \sum_{j=1}^{d}\|y_j-y'_j\|_1\tau(|X_j|) \leq 2c_*L\sum_{j=1}^{d}\|y_j-y'_j\|_1 .
\]
The regular tuples are dense in $\M_s^d$. Indeed, replacing $y_1$ by $y_1+\theta I_s$ for all but finitely many $\theta \in \Cbb$ gives an invertible first coefficient, and then $\Phi_y(I_s) \geq y_1y_1^*$ and $\Phi_y^*(I_s) \geq y_1^*y_1$ are invertible. Given $y$ and $\delta > 0$, choose a regular $y'$ with $2c_*\sum_{j=1}^{d}\|y_j-y'_j\|_1 \leq \delta$ and $|\Nf(y)-\Nf(y')| \leq \delta$, by the continuity of $\Nf$ (Lemma~\ref{lem:N-factor}, part 2). Then $\limsup_{\eps \to 0^+}|\tfrac{\mathfrak{n}_\eps(y)}{c_*L}-\Nf(y)| \leq \tfrac{\delta}{c_*}+\delta$. Since $\delta$ is arbitrary, this proves the proposition.
\end{proof}

\begin{remark}
\label{rem:dyson-arh}
\normalfont
For circular variables in the free group factor and regular tuples with an arbitrary number of coefficients, Steps 1--3 of the proof correspond to \cite[Proposition 4.4 and Theorem 5.4]{Arh}, where an error term $O(1)$ is even obtained. There the domination on the central range comes from the global upper bound \cite[Proposition 5.3]{Arh}, obtained by monotonicity in the measure, and here it is replaced by the a priori bound \eqref{eq:af-bound}. The covariance $\vv$ of the selfadjoint family $(X_j)$ differs from the covariance of circular families on off-diagonal blocks, but Lemma~\ref{lem:moment-recursion} shows that only its restriction to block diagonal elements enters the computation.
\end{remark}



\section{\texorpdfstring{An explicit copy of $\OH$ in a free Araki--Woods factor}{An explicit copy of OH in a free Araki-Woods factor}}
\label{sec:explicit}

In this section we prove Theorem~\ref{thm:explicit}, which is Theorem~\ref{thm:intro-explicit} for an arbitrary multiplicity $m$. Let us first describe the construction. By Proposition~\ref{prop:dyson-limit}, the trace norms $\|\sum_jx_j \ot X_j\|_1$ of a $\sigma$-semicircular system with the weight $t^{-\frac{5}{3}}\d t$ on $[\eps,\tfrac{1}{\eps}]$ are asymptotic to $c_*\log(\tfrac{1}{\eps})\Nf(x)$, and by Lemma~\ref{lem:N-factor} the numbers $\Nf$ determine the matrix norms of $\OH$. We realize such systems inside the continuous core of the free Araki--Woods factor $\cal{P}_m$ of the translations, without using the identification of this core (Remark~\ref{rem:core}). The total frequency $Q$ of the core is the sum of the variable $y$ of the crossed product and of the logarithm $D$ of the modular operator, and the compression to a window $\one_I(Q)$ with $I = [-\tfrac{R}{2},\tfrac{R}{2}]$ carries a finite trace $\tau_R$ (Lemma~\ref{lem:window-trace}). The variable $z \in I$ of $Q$ plays the role of $\tfrac{2}{3}\log t$. The fields of one-particle vectors with the profile $\e^{-\frac{u}{4}}$ on $[-R,R]$, compressed by $\one_I(Q)\e^{\frac{Q}{2}}$ on both sides, have exactly the covariance of the weight $t^{-\frac{5}{3}}$ (Lemma~\ref{lem:window-system}). Finally, an averaging map $A_R$ over the window brings the trace $\tau_R$ back to the factor $\cal{P}_m$ (Lemma~\ref{lem:averaging}). On the vacuum, the Tomita reflection exchanges the negative and the positive halves of the profile, so that the trace pairing with a window field becomes the sum $\rho_j$ of two matrix coefficients (Lemma~\ref{lem:window-pair}). Letting $R \to \infty$ gives the norm of $\sum_jx_j \ot \rho_j$, and a polar decomposition argument gives its matrix norms. More precisely, for every $s \geq 1$ and every $x \in \M_s^d$ with $d \leq m$, the limit gives the norm of the normal functional $\omega_x$ of \eqref{eq:omega-x} on $\M_s \otvn \cal{P}_m$, that is the norm of $\sum_jx_j \ot \rho_j$ in the predual of $\M_s \otvn \cal{P}_m$, the matrix $x_j$ representing the functional $z \mapsto \Tr(x_jz)$ on $\M_s$, and this norm equals $\tfrac{c_*}{2}\Nf(x)$ by \eqref{eq:omega-norm}. The polar decomposition argument, at the same matrix level $s$, then gives the norm of $\sum_jx_j \ot \rho_j$ in $\M_s((\cal{P}_m)_*)$. For $s = 1$ we have $\Nf(c) = p(c) = (\sum_j|c_j|^2)^{\frac{1}{2}}$ for $c \in \Cbb^d = \M_1^d$ by \eqref{eq:N} and \eqref{eq:p}, and both levels give the Banach isometry $\|\sum_jc_j\rho_j\| = \tfrac{c_*}{2}(\sum_j|c_j|^2)^{\frac{1}{2}}$. The estimates are quantitative (Corollary~\ref{cor:window-rate} and Proposition~\ref{prop:scalar-deficit}).

\subsection{The Fourier realization}
\label{subsec:explicit}

For $m \in \{1,2,\ldots\} \cup \{\infty\}$ let $E_m$ be the complex Hilbert space with orthonormal basis $(\delta_j)_{1 \leq j \leq m}$, the index set being $\N \setminus \{0\}$ if $m = \infty$, and let $E_m^{\R}$ be the closed real span of this basis. Let $\cal{P}_m$ be the free Araki--Woods algebra of the orthogonal representation of $\R$ on the real Hilbert space $\L^2(\R,E_m^\R)$ by the translations $(U_tf)(v) \ov{\mathrm{def}}{=} f(v-t)$, $t,v \in \R$. We denote by $\mathscr{F} \co \L^2(\R,E_m) \to \L^2(\R,E_m)$ the unitary Fourier transform $(\mathscr{F}f)(u) \ov{\mathrm{def}}{=} (2\pi)^{-\frac{1}{2}}\int_{\R}\e^{-\i uv}f(v)\d v$, first defined on integrable square integrable functions.

\begin{lemma}
\label{lem:fourier}
Put $H \ov{\mathrm{def}}{=} \L^2(\R,E_m)$, with the Lebesgue measure, and
\begin{equation}
\label{eq:Km}
K_m \ov{\mathrm{def}}{=} \big\{\xi \in H : \xi(u) = \e^{-\frac{u}{2}}\ovl{\xi(-u)} \text{ for almost every } u \in \R\big\} ,
\end{equation}
where the conjugation of $E_m$ is taken with respect to the basis $(\delta_j)$.
\begin{enumerate}
\item The map $f \mapsto (\tfrac{2}{1+\e^u})^{\frac{1}{2}}\mathscr{F}f$ induces a unitary from the one-particle space of \cite[pp.~331--333]{Shl97} associated with $(U_t)$ onto $H$, which sends the real subspace $\L^2(\R,E_m^\R)$ onto $K_m$. We have $K_m \cap \i K_m = \{0\}$ and $K_m+\i K_m$ is dense in $H$.
\item In this realization, $\cal{P}_m$ is the von Neumann algebra on $\F(H)$ generated by the fields $S(\xi) \ov{\mathrm{def}}{=} \ell(\xi)+\ell(\xi)^*$, $\xi \in K_m$. Let $\varphi$ be the vacuum state. On $H^{\ot n}$, identified with $\L^2(\R^n,E_m^{\ot n})$, the logarithm $D \ov{\mathrm{def}}{=} \log\Delta$ of the modular operator of $\varphi$ is the multiplication by $u_1+\cdots+u_n$, and $D\Omega = 0$. The modular conjugation is given by $(Jf)(u_1,\ldots,u_n) = \mathrm{Rev}_n\ovl{f(-u_n,\ldots,-u_1)}$, where the conjugation of $E_m^{\ot n}$ is taken with respect to the product basis and $\mathrm{Rev}_n$ is the unitary of $E_m^{\ot n}$ reversing the order of the tensor factors, $\mathrm{Rev}_n(\delta_{i_1} \ot \cdots \ot \delta_{i_n}) \ov{\mathrm{def}}{=} \delta_{i_n} \ot \cdots \ot \delta_{i_1}$. Moreover $J\Omega = \Omega$.
\item We have $JDJ = -D$, and $Jg(D)J = \ovl{g}(-D)$ for any bounded Borel function $g \co \R \to \Cbb$. For any $a \in \cal{P}_m$, the vector $a\Omega$ belongs to the domain of $\e^{\frac{D}{2}}$, and $a^*\Omega = J\e^{\frac{D}{2}}a\Omega$. For any $t \in \R$ and $\xi \in K_m$ we have $\sigma_t^\varphi(S(\xi)) = S(\e^{\i tu}\xi)$, where $\e^{\i tu}\xi$ denotes the function $u \mapsto \e^{\i tu}\xi(u)$.
\item The algebra $\cal{P}_m$ is a factor of type $\mathrm{III}_1$ with separable predual, and the centralizer of $\varphi$ is trivial.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Since $(U_tf)(v) = f(v-t)$, we have $(\mathscr{F}U_tf)(u) = \e^{-\i tu}(\mathscr{F}f)(u)$. Hence, on the complexification $\L^2(\R,E_m)$, the generator $A$ of \cite{Shl97}, defined by $U_t = A^{\i t}$, is the multiplication by $\e^{-u}$ after the Fourier transform, and the inner product $\la 2(1+A^{-1})^{-1}\xi,\eta\ra$ becomes $\int_{\R}\tfrac{2}{1+\e^u}\la\xi(u),\eta(u)\ra\d u$. Thus multiplication by $(\tfrac{2}{1+\e^u})^{\frac{1}{2}}$ is isometric from the space of Fourier transforms with this inner product into $H$. Its range contains every function $\zeta$ of $H$ with bounded support, since $(\tfrac{1+\e^u}{2})^{\frac{1}{2}}\zeta$ is then square integrable. Hence it extends to a unitary from the completion onto $H$. A function $f \in \L^2(\R,E_m)$ takes values in $E_m^\R$ if and only if $\phi \ov{\mathrm{def}}{=} \mathscr{F}f$ satisfies $\phi(-u) = \ovl{\phi(u)}$ for almost every $u$. For $\xi \ov{\mathrm{def}}{=} (\tfrac{2}{1+\e^u})^{\frac{1}{2}}\phi$, this condition reads
\[
\xi(-u) = \Big(\frac{2}{1+\e^{-u}}\Big)^{\frac{1}{2}}\ovl{\phi(u)} = \Big(\frac{1+\e^{u}}{1+\e^{-u}}\Big)^{\frac{1}{2}}\ovl{\xi(u)} = \e^{\frac{u}{2}}\ovl{\xi(u)} ,
\]
that is $\xi(u) = \e^{-\frac{u}{2}}\ovl{\xi(-u)}$ after the change of $u$ into $-u$. Hence the image of $\L^2(\R,E_m^\R)$ is contained in $K_m$. Conversely, let $\xi \in K_m$ and put $\phi \ov{\mathrm{def}}{=} (\tfrac{1+\e^u}{2})^{\frac{1}{2}}\xi$. The relation defining $K_m$ gives $\phi(-u) = \ovl{\phi(u)}$, hence $\|\phi(-u)\| = \|\phi(u)\|$, and
\[
\int_{\R}\|\phi(u)\|^2\d u
= \int_{\R}\Big(\frac{1}{1+\e^{u}}+\frac{1}{1+\e^{-u}}\Big)\|\phi(u)\|^2\d u
= \int_{\R}\frac{2}{1+\e^{u}}\|\phi(u)\|^2\d u = \|\xi\|^2 ,
\]
where we used $\tfrac{1}{1+\e^u}+\tfrac{1}{1+\e^{-u}} = 1$ and the change of $u$ into $-u$ in the integral of the second term. Hence $\phi$ is square integrable, $\phi = \mathscr{F}f$ for some $f \in \L^2(\R,E_m^\R)$, and $\xi$ is the image of $f$. This proves the description of the image. The last assertion holds for any embedding of a real Hilbert space of this type \cite[pp.~331--333]{Shl97}. It can also be seen directly: if $\xi$ and $\i\xi$ belong to $K_m$, then $\xi(u) = \e^{-\frac{u}{2}}\ovl{\xi(-u)}$ and $\i\xi(u) = -\i\e^{-\frac{u}{2}}\ovl{\xi(-u)}$, hence $\xi = 0$, and every $\zeta \in H$ with bounded support is $\xi_1+\i\xi_2$ with $\xi_1 \ov{\mathrm{def}}{=} \tfrac{1}{2}(\zeta+\theta\zeta) \in K_m$ and $\xi_2 \ov{\mathrm{def}}{=} \tfrac{1}{2\i}(\zeta-\theta\zeta) \in K_m$, where $(\theta\zeta)(u) \ov{\mathrm{def}}{=} \e^{-\frac{u}{2}}\ovl{\zeta(-u)}$. Indeed, if $\zeta$ is supported in a symmetric interval $[-b,b]$ with $b > 0$, then so is $\theta\zeta$, the map $\theta$ is a bounded antilinear involution on the space of functions of $H$ supported in $[-b,b]$, with norm at most $\e^{\frac{b}{2}}$, and $\theta\xi_1 = \xi_1$, $\theta\xi_2 = \xi_2$, that is $\xi_1,\xi_2 \in K_m$. Since the functions with bounded support are dense in $H$, the space $K_m+\i K_m$ is dense in $H$.

2. The first assertion is the definition of the free Araki--Woods algebra, transported by the unitary of the first part and by its second quantization, with the normalization $S(\xi) = 2s(\xi)$. By \eqref{eq:Shl-modular}, $\Delta$ acts on $H^{\ot n}$ as $(A^{-1})^{\ot n}$, that is as the multiplication by $\e^{u_1+\cdots+u_n}$, so that $D$ is the multiplication by $u_1+\cdots+u_n$. For $\xi \in K_m$ we have $A^{-\frac{1}{2}}\xi = \e^{\frac{u}{2}}\xi$, and the relation defining $K_m$ gives $(\e^{\frac{u}{2}}\xi)(u) = \ovl{\xi(-u)}$. By \eqref{eq:Shl-modular}, $J(\xi_1 \ot \cdots \ot \xi_n) = A^{-\frac{1}{2}}\xi_n \ot \cdots \ot A^{-\frac{1}{2}}\xi_1$ for $\xi_1,\ldots,\xi_n \in K_m$, which is the function $(u_1,\ldots,u_n) \mapsto \ovl{\xi_n(-u_1)} \ot \cdots \ot \ovl{\xi_1(-u_n)}$. The antilinear isometry $f \mapsto [(u_1,\ldots,u_n) \mapsto \mathrm{Rev}_n\ovl{f(-u_n,\ldots,-u_1)}]$ coincides with $J$ on these simple tensors, since $\mathrm{Rev}_n(\ovl{\xi_1(-u_n)} \ot \cdots \ot \ovl{\xi_n(-u_1)}) = \ovl{\xi_n(-u_1)} \ot \cdots \ot \ovl{\xi_1(-u_n)}$, hence on the closed real span of the simple tensors of vectors of $K_m$, and, by antilinearity, on its complex span, which is dense in $H^{\ot n}$ since $K_m+\i K_m$ is dense in $H$. By continuity, it coincides with $J$ on $H^{\ot n}$.

3. The equality $JDJ = -D$ follows from the second part, since $J$ changes $u_1+\cdots+u_n$ into $-(u_n+\cdots+u_1)$, the unitary $\mathrm{Rev}_n$ acting only on $E_m^{\ot n}$. Consequently, for any bounded Borel function $g$, the antilinear map $J$ satisfies $Jg(D)J = \ovl{g}(-D)$ on each $H^{\ot n}$. By Tomita--Takesaki theory, $a\Omega$ belongs to the domain of $\Delta^{\frac{1}{2}} = \e^{\frac{D}{2}}$ and $a^*\Omega = S_\varphi a\Omega = J\Delta^{\frac{1}{2}}a\Omega$ for any $a \in \cal{P}_m$. Finally $\sigma_t^\varphi(S(\xi)) = \Delta^{\i t}S(\xi)\Delta^{-\i t} = S(\Delta^{\i t}\xi)$, since $\Delta^{\i t}$ is the second quantization of the one-particle unitary $\e^{\i tu}$, which preserves $K_m$.

4. For any fixed $t \neq 0$, every level set of $u \mapsto \e^{-\i tu}$ is countable and has Lebesgue measure zero. Thus $U_t$ has no eigenvector in the complexification. Moreover, on each $n$-particle summand with $n \geq 1$, a vector fixed by all $\Delta^{\i t}$ is supported on the null hyperplane $u_1+\cdots+u_n = 0$, as is seen by testing at all rational times. Indeed, $\Delta^{\i t}$ is the multiplication by $\e^{\i t(u_1+\cdots+u_n)}$ on this summand, a fixed vector $f$ satisfies $(\e^{\i t(u_1+\cdots+u_n)}-1)f = 0$ almost everywhere for each rational $t$, and outside the union of these countably many null sets every point with $u_1+\cdots+u_n \neq 0$ admits a rational $t$ with $\e^{\i t(u_1+\cdots+u_n)} \neq 1$, so that $f$ vanishes almost everywhere outside the hyperplane. Since this hyperplane has Lebesgue measure zero in $\R^n$, such a vector vanishes. Hence the vectors of $\F(H)$ fixed by all $\Delta^{\i t}$ are the multiples of $\Omega$, since $\Delta^{\i t}$ preserves each summand $H^{\ot n}$ and fixes $\Omega$. If $a$ belongs to the centralizer, then $a\Omega$ is fixed, since $\Delta^{\i t}a\Omega = \sigma_t^\varphi(a)\Delta^{\i t}\Omega = a\Omega$, so $a\Omega \in \Cbb\Omega$ and $a \in \Cbb 1$ since $\Omega$ is separating. By \cite[Theorem 6.10 p.~366]{Shl97} and its proof, $\cal{P}_m$ is a factor of type $\mathrm{III}_1$ and the centralizer of $\varphi$ is trivial. The predual is separable since $\cal{P}_m$ acts on the separable Hilbert space $\F(H)$.
\end{proof}

For $j \geq 1$ with $j \leq m$, we put
\begin{equation}
\label{eq:explicit}
g_j(u) \ov{\mathrm{def}}{=} \sqrt{\frac{3}{2}}\one_{(-\infty,0)}(u)\e^{\frac{u}{4}}\delta_j ,\quad
\rho_j(a) \ov{\mathrm{def}}{=} \la a\Omega,g_j\ra+\la ag_j,\Omega\ra ,
\quad a \in \cal{P}_m .
\end{equation}
We have $\|g_j\|^2 = \tfrac{3}{2}\int_{-\infty}^0\e^{\frac{u}{2}}\d u = 3$. Each $\rho_j$ is the sum of two matrix coefficients $a \mapsto \la a\Omega,g_j\ra$ and $a \mapsto \la ag_j,\Omega\ra$, which are normal functionals of norm at most $\|g_j\|$. Moreover $\rho_j$ is selfadjoint, that is $\rho_j(a^*) = \ovl{\rho_j(a)}$, since $\la a^*\Omega,g_j\ra = \ovl{\la ag_j,\Omega\ra}$. For $b > 0$, the functional obtained by replacing $g_j$ with $\one_{[-b,0)}(D)g_j$ differs from $\rho_j$ by at most $2\|\one_{(-\infty,-b)}(D)g_j\| = 2(\tfrac{3}{2}\int_{-\infty}^{-b}\e^{\frac{u}{2}}\d u)^{\frac{1}{2}} = 2\sqrt{3}\e^{-\frac{b}{4}}$ in norm. The vector $\sqrt{\tfrac{3}{2}}\e^{-\frac{u}{4}}\delta_j$ on the whole line, which would correspond to the field vectors of Lemma~\ref{lem:window-pair} for $R = \infty$, is not square integrable. This is why the construction uses windows of finite width $R$.

\begin{thm}
\label{thm:explicit}
Let $m \in \{1,2,\ldots\} \cup \{\infty\}$. With $c_*$ as in \eqref{eq:constants}, the map $e_j \mapsto \tfrac{2}{c_*}\rho_j$, $1 \leq j \leq m$, extends to a linear complete isometry from $\OH_m$ into $(\cal{P}_m)_*$, where $\OH_\infty = \OH$.
\end{thm}

The proof occupies the rest of this section. In the remainder of this section we fix $m$ and we write $\cal{P} \ov{\mathrm{def}}{=} \cal{P}_m$.

\subsection{A finite trace on a window of the core}

Consider the Hilbert space $\L^2(\R,\F(H))$ of square integrable functions of a variable $y \in \R$ with values in $\F(H)$, identified with $\L^2(\R) \ot \F(H)$. We let $\cal{P}$ act constantly, by $a \mapsto 1 \ot a$, and we denote by $Q$ the selfadjoint closure of $y \ot 1+1 \ot D$, so that $\e^{\i tQ} = \e^{\i ty} \ot \e^{\i tD}$ for $t \in \R$. We denote by $\cal{W}$ the von Neumann algebra generated by $1 \ot \cal{P}$ and by the unitaries $\e^{\i tQ}$, $t \in \R$. For any $a \in \cal{P}$ and $t \in \R$ we have
\begin{equation}
\label{eq:covariance-core}
\e^{\i tQ}(1 \ot a)\e^{-\i tQ} = 1 \ot \e^{\i tD}a\e^{-\i tD} = 1 \ot \sigma_t^\varphi(a) .
\end{equation}

\begin{remark}
\label{rem:core}
\normalfont
By \eqref{eq:covariance-core}, the algebra $\cal{W}$ is generated by a copy of $\cal{P}$ and a unitary group implementing the modular group. More precisely, $\cal{W}$ is spatially isomorphic to the crossed product $\cal{P} \rtimes_{\sigma^\varphi} \R$, that is the continuous core of $\cal{P}$, in the realization of \cite[12.4 p.~144]{Str} on $\L^2(\R,\F(H))$, where it is generated by the operators $(I(x)\xi)(r) \ov{\mathrm{def}}{=} \sigma_{-r}^\varphi(x)\xi(r)$, $x \in \cal{P}$, and $(\lambda(t)\xi)(r) \ov{\mathrm{def}}{=} \xi(r-t)$, $t \in \R$. Indeed, let $V$ be the unitary of $\L^2(\R,\F(H))$ defined by $(V\xi)(r) \ov{\mathrm{def}}{=} \e^{\i rD}\xi(r)$, and let $\mathfrak{U}$ be the unitary of $\L^2(\R)$ defined by $(\mathfrak{U}f)(y) \ov{\mathrm{def}}{=} (2\pi)^{-\frac{1}{2}}\int_{\R}\e^{\i ry}f(r)\d r$ on the integrable square integrable functions. For $x \in \cal{P}$, $t \in \R$ and almost every $r \in \R$ we have
\begin{align*}
(VI(x)V^*\xi)(r) &= \e^{\i rD}\e^{-\i rD}x\e^{\i rD}\e^{-\i rD}\xi(r) = x\xi(r) , \\
(V\lambda(t)V^*\xi)(r) &= \e^{\i rD}\e^{-\i(r-t)D}\xi(r-t) = \e^{\i tD}\xi(r-t) .
\end{align*}
Since $(\mathfrak{U}f(\cdot-t))(y) = \e^{\i ty}(\mathfrak{U}f)(y)$, the unitary $(\mathfrak{U} \ot \Id_{\F(H)})V$ conjugates $I(x)$ to $1 \ot x$ and $\lambda(t)$ to $\e^{\i ty} \ot \e^{\i tD} = \e^{\i tQ}$. Hence it carries $\cal{P} \rtimes_{\sigma^\varphi} \R$ onto $\cal{W}$. We do not compare the functional $\tau_R$ below with the canonical trace of the core. Neither this identification nor such a comparison is used in the proofs.
\end{remark}

The elements of $\cal{W}$ commute with the operators of multiplication by bounded measurable functions of $y$, since $1 \ot \cal{P}$ and the unitaries $\e^{\i tQ}$ do. By \cite[Theorem IV.7.10 p.~259]{Tak1}, applied to the separable Hilbert space $\F(H)$, every $B \in \cal{W}$ is decomposable: there is a bounded weakly measurable function $y \mapsto B(y)$ with values in $\B(\F(H))$, unique up to a null set, with $(B\zeta)(y) = B(y)\zeta(y)$ for any $\zeta \in \L^2(\R,\F(H))$ and almost every $y$. We have $(1 \ot a)(y) = a$, $\e^{\i tQ}(y) = \e^{\i t(y+D)}$, and more generally $g(Q)(y) = g(y+D)$ for any bounded Borel function $g$, by the spectral theorem for the strongly commuting selfadjoint operators $y \ot 1$ and $1 \ot D$. The decomposition is multiplicative and $*$-preserving: $(BC)(y) = B(y)C(y)$ and $B^*(y) = B(y)^*$ for almost every $y$.

Fix $R > 0$ and put
\[
I \ov{\mathrm{def}}{=} \Big[-\frac{R}{2},\frac{R}{2}\Big] ,
\quad
\Pi \ov{\mathrm{def}}{=} \one_I(Q) ,
\quad
\Pi_y \ov{\mathrm{def}}{=} \one_I(y+D) ,
\quad
\cal{B}_R \ov{\mathrm{def}}{=} \Pi\cal{W}\Pi .
\]
The projection $\Pi$ belongs to $\cal{W}$, since $\cal{W}$ contains the von Neumann algebra generated by the unitary group $(\e^{\i tQ})_{t \in \R}$. Hence $\cal{B}_R$ is a von Neumann algebra on the range of $\Pi$, with unit $\Pi$. For $B \in \cal{B}_R$ we have $B(y) = \Pi_yB(y)\Pi_y$ for almost every $y$. We put
\begin{equation}
\label{eq:tauR}
\tau_R(B) \ov{\mathrm{def}}{=} \frac{3}{2}\int_I\e^{-y}\la B(y)\Omega,\Omega\ra\d y ,\quad B \in \cal{B}_R .
\end{equation}
With $\zeta_0(y) \ov{\mathrm{def}}{=} (\tfrac{3}{2})^{\frac{1}{2}}\one_I(y)\e^{-\frac{y}{2}}\Omega$, we have $\tau_R(B) = \la B\zeta_0,\zeta_0\ra$, so that $\tau_R$ is a normal positive functional on $\cal{B}_R$.

\begin{lemma}
\label{lem:window-trace}
The functional $\tau_R$ is a finite normal trace on $\cal{B}_R$.
\end{lemma}

\begin{proof}
Let $\cal{S}$ be the linear span of the elements $(1 \ot a)\e^{\i tQ}$, $a \in \cal{P}$, $t \in \R$. By \eqref{eq:covariance-core}, $(1 \ot a)\e^{\i sQ}(1 \ot b)\e^{\i tQ} = (1 \ot a\sigma_s^\varphi(b))\e^{\i(s+t)Q}$ and $((1 \ot a)\e^{\i tQ})^* = (1 \ot \sigma_{-t}^\varphi(a^*))\e^{-\i tQ}$. Hence $\cal{S}$ is a unital $*$-algebra, and it is ultraweakly dense in $\cal{W}$ by the bicommutant theorem. Since $B \mapsto \Pi B\Pi$ is ultraweakly continuous, $\Pi\cal{S}\Pi$ is an ultraweakly dense subspace of $\cal{B}_R$, stable under the adjoint.

We first show that $\tau_R(B^*B) = \tau_R(BB^*)$ for $B \in \Pi\cal{S}\Pi$. Write $B = \sum_{k=1}^{l}\Pi(1 \ot a_k)\e^{\i t_kQ}\Pi$ with $a_k \in \cal{P}$ and $t_k \in \R$. For $y \in I$ we have $\Pi_y\Omega = \one_I(y)\Omega = \Omega$ and $\e^{\i t_k(y+D)}\Omega = \e^{\i t_ky}\Omega$, since $D\Omega = 0$, hence
\[
B(y)\Omega = \Pi_y\zeta_y ,
\quad
\zeta_y \ov{\mathrm{def}}{=} \sum_{k=1}^{l}\e^{\i t_ky}a_k\Omega .
\]
For $1 \leq k,k' \leq l$ let $\mu_{kk'}$ be the complex Borel measure on $\R$ defined by $\mu_{kk'}(F) \ov{\mathrm{def}}{=} \la\one_F(D)a_k\Omega,a_{k'}\Omega\ra$. Its total variation is at most $\|a_k\Omega\|\|a_{k'}\Omega\|$. By the spectral theorem,
\[
\frac{2}{3}\tau_R(B^*B) = \int_I\e^{-y}\|\Pi_y\zeta_y\|^2\d y
= \sum_{k,k'=1}^{l}\int_{\R}\int_{\R}\one_I(y)\one_I(y+u)\e^{-y}\e^{\i(t_k-t_{k'})y}\d\mu_{kk'}(u)\d y .
\]
Similarly, $B^*(y) = \sum_{k=1}^{l}\Pi_y\e^{-\i t_k(y+D)}a_k^*\Pi_y$, and for $y \in I$, using $a_k^*\Omega = J\e^{\frac{D}{2}}a_k\Omega$ and $Jg(D)J = \ovl{g}(-D)$ from Lemma~\ref{lem:fourier}, part 3,
\[
B^*(y)\Omega = \sum_{k=1}^{l}\one_I(y+D)\e^{-\i t_k(y+D)}J\e^{\frac{D}{2}}a_k\Omega
= J\sum_{k=1}^{l}\one_I(y-D)\e^{\i t_k(y-D)}\e^{\frac{D}{2}}a_k\Omega .
\]
Here $\one_I(y-D)\e^{\frac{D}{2}}$ is a bounded operator, since $y-I$ is bounded. Since $J$ is isometric, we obtain
\[
\frac{2}{3}\tau_R(BB^*) = \int_I\e^{-y}\|B^*(y)\Omega\|^2\d y
= \sum_{k,k'=1}^{l}\int_{\R}\int_{\R}\one_I(y)\one_I(y-u)\e^{-y+u}\e^{\i(t_k-t_{k'})(y-u)}\d\mu_{kk'}(u)\d y .
\]
The integrands are bounded by $\e^{R}$ and supported in $\{y \in I\}$, and the measures $\mu_{kk'}$ are finite, so that the Fubini theorem applies. In fact the integrands are even bounded by $\e^{\frac{R}{2}}$, since $-y \leq \tfrac{R}{2}$ for $y \in I$ and $-(y-u) \leq \tfrac{R}{2}$ for $y-u \in I$, the exponentials $\e^{\i(t_k-t_{k'})y}$ and $\e^{\i(t_k-t_{k'})(y-u)}$ having modulus one. For fixed $u$, the translation $y' \ov{\mathrm{def}}{=} y-u$ of the Lebesgue integral transforms $\one_I(y)\one_I(y-u)\e^{-y+u}\e^{\i(t_k-t_{k'})(y-u)}$ into $\one_I(y'+u)\one_I(y')\e^{-y'}\e^{\i(t_k-t_{k'})y'}$. Hence $\tau_R(BB^*) = \tau_R(B^*B)$.

By polarization, $\tau_R(B^*C) = \tau_R(CB^*)$ for any $B,C \in \Pi\cal{S}\Pi$, since this space is a complex vector space stable under the adjoint. For fixed $C \in \Pi\cal{S}\Pi$, both sides are ultraweakly continuous functions of $B \in \cal{B}_R$, since the adjoint operation, the multiplications and $\tau_R$ are ultraweakly continuous. Hence the identity holds for $B \in \cal{B}_R$ and $C \in \Pi\cal{S}\Pi$. In the same way, for fixed $B \in \cal{B}_R$, it extends to $C \in \cal{B}_R$. Thus $\tau_R(BC) = \tau_R(CB)$ for any $B,C \in \cal{B}_R$.
\end{proof}

\subsection{Averaging back to the factor}

We define the operator $V_R \co \F(H) \to \L^2(\R,\F(H))$ by $(V_R\zeta)(y) \ov{\mathrm{def}}{=} R^{-\frac{1}{2}}\Pi_y\zeta$, and we put
\begin{equation}
\label{eq:AR}
A_R(B) \ov{\mathrm{def}}{=} V_R^*BV_R ,\quad B \in \cal{B}_R .
\end{equation}

\begin{lemma}
\label{lem:averaging}
\begin{enumerate}
\item The map $V_R$ is an isometry with range in the range of $\Pi$, and $A_R$ is a normal unital completely positive map from $\cal{B}_R$ into $\cal{P}$.
\item For any $a \in \cal{P}$ and $t \in \R$, we have
\begin{equation}
\label{eq:AR-formula}
A_R\big(\Pi(1 \ot a)\e^{\i tQ}\Pi\big) = \frac{1}{R}\int_{\R}\widehat{b_t}(v)\ovl{\widehat{b_0}(v)}\sigma_{-v}^\varphi(a)\d v ,
\end{equation}
where $b_t(y) \ov{\mathrm{def}}{=} \one_I(y)\e^{\i ty}$, $\widehat{b}(v) \ov{\mathrm{def}}{=} (2\pi)^{-\frac{1}{2}}\int_{\R}\e^{-\i vy}b(y)\d y$, and the integral converges ultraweakly.
\item For any $a \in \cal{P}$, we have $A_R(\Pi(1 \ot a)\Pi) \to a$ ultraweakly as $R \to \infty$.
\item For any $B \in \cal{B}_R$, we have $A_R(B)\Omega = \tfrac{1}{R}\int_IB(y)\Omega\d y$, as a Bochner integral in $\F(H)$, and the vectors $A_R(B)\Omega$ and $A_R(B)^*\Omega$ belong to the range of $\one_{[-R,R]}(D)$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. For $\zeta \in \F(H)$, let $\mu_\zeta$ be the spectral measure of $D$ in $\zeta$, that is $\mu_\zeta(F) \ov{\mathrm{def}}{=} \|\one_F(D)\zeta\|^2$. By the Tonelli theorem,
\[
\|V_R\zeta\|^2 = \frac{1}{R}\int_{\R}\|\one_I(y+D)\zeta\|^2\d y = \frac{1}{R}\int_{\R}\int_{\R}\one_I(y+u)\d y\d\mu_\zeta(u) = \|\zeta\|^2 ,
\]
since $\int_{\R}\one_I(y+u)\d y = R$ for any $u$. Moreover $(\Pi V_R\zeta)(y) = \Pi_yR^{-\frac{1}{2}}\Pi_y\zeta = (V_R\zeta)(y)$. Hence $V_R$ is an isometry with range in the range of $\Pi$, so that $A_R$ is a normal completely positive map on $\cal{B}_R$ with $A_R(\Pi) = V_R^*V_R = 1$. The range assertion follows from the second part. Indeed, by the second part and since the conjugates $\sigma_{-v}^\varphi(a)$ belong to $\cal{P}$, the operator $A_R(B)$ belongs to the ultraweakly closed algebra $\cal{P}$ for $B \in \Pi\cal{S}\Pi$, and $\Pi\cal{S}\Pi$ is ultraweakly dense in $\cal{B}_R$ while $A_R$ is normal.

2. Let $\zeta,\zeta' \in \F(H)$ and $B \ov{\mathrm{def}}{=} \Pi(1 \ot a)\e^{\i tQ}\Pi$. We have
\[
\la A_R(B)\zeta,\zeta'\ra = \la BV_R\zeta,V_R\zeta'\ra = \frac{1}{R}\int_{\R}\big\la ab_t(y+D)\zeta,b_0(y+D)\zeta'\big\ra\d y ,
\]
since $\Pi_y\e^{\i t(y+D)}\Pi_y = b_t(y+D)$ and $\Pi_y = b_0(y+D)$. The function $y \mapsto b(y+D)\zeta$ belongs to $\L^2(\R,\F(H))$ for $b \in \L^1(\R) \cap \L^\infty(\R)$, and its Fourier transform in $y$ is $v \mapsto \widehat{b}(v)\e^{\i vD}\zeta$. Indeed, in a spectral representation of $D$ this is the formula $\widehat{b(\cdot+u)}(v) = \e^{\i uv}\widehat{b}(v)$ for the translates of $b$. The bounded operator $a$ commutes with the Fourier transform in $y$. By the Plancherel theorem for functions with values in the Hilbert space $\F(H)$,
\[
\la A_R(B)\zeta,\zeta'\ra = \frac{1}{R}\int_{\R}\widehat{b_t}(v)\ovl{\widehat{b_0}(v)}\la a\e^{\i vD}\zeta,\e^{\i vD}\zeta'\ra\d v = \frac{1}{R}\int_{\R}\widehat{b_t}(v)\ovl{\widehat{b_0}(v)}\la\sigma_{-v}^\varphi(a)\zeta,\zeta'\ra\d v .
\]
The function $\widehat{b_t}\ovl{\widehat{b_0}}$ is integrable, as a product of two square integrable functions, and $v \mapsto \sigma_{-v}^\varphi(a)$ is bounded and ultraweakly continuous. Hence the right-hand side of \eqref{eq:AR-formula} is an ultraweakly convergent integral defining an element of $\cal{P}$, and the last display shows that it equals $A_R(B)$.

3. For $t = 0$ we have $\widehat{b_0}(v) = (2\pi)^{-\frac{1}{2}}\int_{-\frac{R}{2}}^{\frac{R}{2}}\e^{-\i vy}\d y = (2\pi)^{-\frac{1}{2}}\tfrac{2}{v}\sin(\tfrac{Rv}{2})$, so that \eqref{eq:AR-formula} gives $A_R(\Pi(1 \ot a)\Pi) = \int_{\R}k_R(v)\sigma_{-v}^\varphi(a)\d v$ with
\[
k_R(v) \ov{\mathrm{def}}{=} \frac{1}{R}|\widehat{b_0}(v)|^2 = \frac{2\sin^2(\frac{Rv}{2})}{\pi Rv^2} \geq 0 .
\]
By the Plancherel theorem $\int_{\R}k_R(v)\d v = \tfrac{1}{R}\|\one_I\|_2^2 = 1$. For $\delta > 0$, the bound $\sin^2 \leq 1$ gives $\int_{|v| > \delta}k_R(v)\d v \leq \tfrac{2}{\pi R}\int_{|v| > \delta}\tfrac{\d v}{v^2} = \tfrac{4}{\pi R\delta}$. Let $\omega \in \cal{P}_*$. Then
\[
\big|\omega\big(A_R(\Pi(1 \ot a)\Pi)\big)-\omega(a)\big| \leq \int_{\R}k_R(v)\big|\omega(\sigma_{-v}^\varphi(a)-a)\big|\d v \leq \sup_{|v| \leq \delta}\big|\omega(\sigma_{-v}^\varphi(a)-a)\big|+\frac{8\|\omega\|\|a\|}{\pi R\delta} .
\]
Since $v \mapsto \omega(\sigma_v^\varphi(a))$ is continuous, the right-hand side is arbitrarily small for $\delta$ small and then $R$ large.

4. We have $(V_R\Omega)(y) = R^{-\frac{1}{2}}\one_I(y)\Omega$, since $D\Omega = 0$. For $F \in \L^2(\R,\F(H))$ and $\zeta \in \F(H)$, we have $\la V_R^*F,\zeta\ra = \la F,V_R\zeta\ra = R^{-\frac{1}{2}}\int_{\R}\la\Pi_yF(y),\zeta\ra\d y$. Applied to $F = BV_R\Omega$, this gives $A_R(B)\Omega = R^{-1}\int_I\Pi_yB(y)\Omega\d y = R^{-1}\int_IB(y)\Omega\d y$, the integrand being weakly measurable, bounded and separably valued, hence Bochner integrable. For $y \in I$, the vector $B(y)\Omega = \Pi_yB(y)\Omega$ belongs to the range of $\one_{I-y}(D)$, and $I-y \subset [-R,R]$. Hence $A_R(B)\Omega$ belongs to the closed subspace $\one_{[-R,R]}(D)\F(H)$. Since $A_R(B)^* = A_R(B^*)$, the same holds for $A_R(B)^*\Omega$.
\end{proof}

\subsection{The window fields}

For $1 \leq j \leq m$ we put
\begin{equation}
\label{eq:xijR}
\xi_{j,R}(u) \ov{\mathrm{def}}{=} \sqrt{\frac{3}{2}}\one_{[-R,R]}(u)\e^{-\frac{u}{4}}\delta_j ,
\quad
h_I(y) \ov{\mathrm{def}}{=} \one_I(y)\e^{\frac{y}{2}} ,
\end{equation}
and
\begin{equation}
\label{eq:CjYj}
C_j \ov{\mathrm{def}}{=} h_I(Q)\big(1 \ot \ell(\xi_{j,R})\big)h_I(Q) ,
\quad
Y_j \ov{\mathrm{def}}{=} C_j+C_j^* .
\end{equation}
We have $\e^{-\frac{u}{2}}\ovl{\xi_{j,R}(-u)} = \sqrt{\tfrac{3}{2}}\one_{[-R,R]}(u)\e^{-\frac{u}{2}}\e^{\frac{u}{4}}\delta_j = \xi_{j,R}(u)$, so that $\xi_{j,R} \in K_m$. The operator $h_I(Q)$ is selfadjoint, bounded by $\e^{\frac{R}{4}}$, and satisfies $h_I(Q) = \Pi h_I(Q)\Pi$. Hence $Y_j = h_I(Q)(1 \ot S(\xi_{j,R}))h_I(Q)$ is a selfadjoint element of $\cal{B}_R$. The auxiliary operators $C_j$ need not belong to $\cal{B}_R$.

\begin{lemma}
\label{lem:window-pair}
For any $1 \leq j \leq m$ and any $B \in \cal{B}_R$, we have
\begin{equation}
\label{eq:window-pair}
\tau_R(Y_jB) = \frac{3R}{2}\rho_j\big(A_R(B)\big) .
\end{equation}
\end{lemma}

\begin{proof}
Let $y \in I$. We have $h_I(Q)(y) = h_I(y+D)$ and $h_I(y+D)\Omega = \e^{\frac{y}{2}}\Omega$, since $D\Omega = 0$. Moreover $S(\xi_{j,R})\Omega = \xi_{j,R}$, since $\ell(\xi_{j,R})^*\Omega = 0$. Hence
\[
Y_j(y)\Omega = h_I(y+D)S(\xi_{j,R})\e^{\frac{y}{2}}\Omega = \e^{\frac{y}{2}}\one_I(y+D)\e^{\frac{y+D}{2}}\xi_{j,R} = \e^y\Pi_y\e^{\frac{D}{2}}\xi_{j,R} ,
\]
where $\e^{\frac{D}{2}}\xi_{j,R}$ is defined since $\xi_{j,R}$ has bounded support. Since $Y_j$ is selfadjoint, $Y_j(y)$ is selfadjoint for almost every $y$. For $B \in \cal{B}_R$ we have $B(y)\Omega = \Pi_yB(y)\Omega$, hence
\[
\tau_R(Y_jB) \ov{\eqref{eq:tauR}}{=} \frac{3}{2}\int_I\e^{-y}\la B(y)\Omega,Y_j(y)\Omega\ra\d y = \frac{3}{2}\int_I\big\la B(y)\Omega,\e^{\frac{D}{2}}\xi_{j,R}\big\ra\d y = \frac{3R}{2}\big\la a\Omega,\e^{\frac{D}{2}}\xi_{j,R}\big\ra ,
\]
where $a \ov{\mathrm{def}}{=} A_R(B)$ and we used Lemma~\ref{lem:averaging}, part 4. Now we split the vector $\e^{\frac{D}{2}}\xi_{j,R}(u) = \sqrt{\tfrac{3}{2}}\one_{[-R,R]}(u)\e^{\frac{u}{4}}\delta_j$. Put $g \ov{\mathrm{def}}{=} \one_{[-R,0)}(D)g_j$. We have $(Jg)(u) = \ovl{g(-u)} = \sqrt{\tfrac{3}{2}}\one_{(0,R]}(u)\e^{-\frac{u}{4}}\delta_j$, which has bounded support, so that $(\e^{\frac{D}{2}}Jg)(u) = \sqrt{\tfrac{3}{2}}\one_{(0,R]}(u)\e^{\frac{u}{4}}\delta_j$. Hence $\e^{\frac{D}{2}}\xi_{j,R} = g+\e^{\frac{D}{2}}Jg$ almost everywhere. Since $a\Omega$ belongs to the domain of the selfadjoint operator $\e^{\frac{D}{2}}$, and since $\la\zeta,J\zeta'\ra = \la\zeta',J\zeta\ra$ for the antiunitary involution $J$, we obtain
\[
\big\la a\Omega,\e^{\frac{D}{2}}Jg\big\ra = \big\la\e^{\frac{D}{2}}a\Omega,Jg\big\ra = \big\la g,J\e^{\frac{D}{2}}a\Omega\big\ra = \la g,a^*\Omega\ra = \la ag,\Omega\ra .
\]
Here $J\e^{\frac{D}{2}}a\Omega = a^*\Omega$ by Lemma~\ref{lem:fourier}, part 3. Note that we applied $\e^{\frac{D}{2}}$ only to the truncated vector $Jg$, the vector $Jg_j$ being outside the domain of $\e^{\frac{D}{2}}$. Finally $g_j-g = \one_{(-\infty,-R)}(D)g_j$ is orthogonal to $a\Omega$ and to $a^*\Omega$, which belong to the range of $\one_{[-R,R]}(D)$ by Lemma~\ref{lem:averaging}, part 4. Hence $\la a\Omega,g\ra = \la a\Omega,g_j\ra$ and $\la ag,\Omega\ra = \la g,a^*\Omega\ra = \la g_j,a^*\Omega\ra = \la ag_j,\Omega\ra$. We conclude that $\la a\Omega,\e^{\frac{D}{2}}\xi_{j,R}\ra = \rho_j(a)$.
\end{proof}

We now show that the window fields form a $\sigma$-semicircular system. Put $\eps \ov{\mathrm{def}}{=} \e^{-\frac{3R}{4}}$, so that $L = \log\tfrac{1}{\eps} = \tfrac{3R}{4}$, and let $\sigma$ be the measure \eqref{eq:constants} with this cutoff. The map $\theta \co I \to [\eps,\tfrac{1}{\eps}]$, $z \mapsto \e^{\frac{3z}{2}}$, is a diffeomorphism. For $w \in \L^\infty(\sigma)$ we put $\iota_R(w) \ov{\mathrm{def}}{=} (w \circ \theta)(Q)\Pi$, where $w \circ \theta$ is extended by zero outside $I$, and for $B \in \cal{B}_R$ we let $E_R(B) \in \L^\infty(\sigma)$ be the function $t \mapsto \la B(\theta^{-1}(t))\Omega,\Omega\ra$.

\begin{lemma}
\label{lem:window-system}
Let $m_0 \leq m$ be a positive integer. Then $(\cal{B}_R,\iota_R,E_R,Y_1,\ldots,Y_{m_0})$ is a $\sigma$-semicircular system with $d = m_0$ variables in the sense of Definition~\ref{def:system}, and the associated functional $\int_{\R}E_R(\cdot)\d\sigma$ is the trace $\tau_R$.
\end{lemma}

\begin{proof}
\emph{Step 1: the structure maps.} For any vector $f \ot \zeta$ with $f \in \L^2(\R)$ and $\zeta \in \F(H)$, and any Borel set $F \subset \R$, the spectral theorem gives $\la\one_F(Q)(f \ot \zeta),f \ot \zeta\ra = \int_{\R}\int_{\R}\one_F(y+u)|f(y)|^2\d y\d\mu_\zeta(u)$, where $\mu_\zeta$ is the spectral measure of $D$ in $\zeta$. Hence $\one_F(Q) = 0$ if $F$ is Lebesgue negligible, so that bounded Borel functions of $Q$ only depend on their classes modulo Lebesgue negligible sets, and $\iota_R$ is well defined on $\L^\infty(\sigma)$, the measure $\sigma$ being equivalent to the image of the Lebesgue measure of $I$ under $\theta$. The map $\iota_R$ is a normal $*$-homomorphism by the spectral theorem, and $\iota_R(1) = \one_I(Q)\Pi = \Pi$ is the unit of $\cal{B}_R$. It is injective, since on the subspace $\L^2(I) \ot \Cbb\Omega$ of the range of $\Pi$ the operator $\iota_R(w)$ acts by multiplication by the function $w \circ \theta$, so that $\iota_R(w) = 0$ forces $w \circ \theta = 0$ almost everywhere on $I$. Let $V_0 \co \L^2(I) \to \L^2(\R,\F(H))$ be the isometry $(V_0\phi)(y) \ov{\mathrm{def}}{=} \phi(y)\Omega$. For $B \in \cal{B}_R$, the operator $V_0^*BV_0$ is the multiplication by $y \mapsto \la B(y)\Omega,\Omega\ra$ on $\L^2(I)$. Hence $E_R$ is the composition of the normal unital completely positive compression $B \mapsto V_0^*BV_0$ with the $*$-isomorphism $\L^\infty(I) \to \L^\infty(\sigma)$ induced by $\theta$. For $w \in \L^\infty(\sigma)$ and $y \in I$, we have $\iota_R(w)(y)\Omega = (w \circ \theta)(y+D)\Pi_y\Omega = w(\theta(y))\Omega$, and in the same way $\iota_R(w)(y)^*\Omega = \iota_R(\ovl{w})(y)\Omega = \ovl{w(\theta(y))}\Omega$. Hence $\la\iota_R(w)(y)B(y)\iota_R(w')(y)\Omega,\Omega\ra = w(\theta(y))\la B(y)\Omega,\Omega\ra w'(\theta(y))$ for $w,w' \in \L^\infty(\sigma)$, that is $E_R(\iota_R(w)B\iota_R(w')) = wE_R(B)w'$. The substitution $t = \e^{\frac{3y}{2}}$ gives $\d t = \tfrac{3}{2}t\d y$ and $\e^{-y} = t^{-\frac{2}{3}}$, so that $\tfrac{3}{2}\e^{-y}\d y = t^{-\frac{5}{3}}\d t$ and
\[
\int_{\R}E_R(B)\d\sigma = \int_{\eps}^{\frac{1}{\eps}}\la B(\theta^{-1}(t))\Omega,\Omega\ra t^{-\frac{5}{3}}\d t = \frac{3}{2}\int_I\e^{-y}\la B(y)\Omega,\Omega\ra\d y \ov{\eqref{eq:tauR}}{=} \tau_R(B) .
\]
By Lemma~\ref{lem:window-trace}, this functional is tracial.

\emph{Step 2: the contraction identity.} We identify $\L^2(\R,H^{\ot n})$ with $\L^2(\R \times \R^n,E_m^{\ot n})$, with variables $(y,u_1,\ldots,u_n)$, so that $Q$ acts by multiplication by $y+u_1+\cdots+u_n$. For $\xi \in H$, the operator $1 \ot \ell(\xi)$ maps $f$ to the function $(y,u_0,u_1,\ldots,u_n) \mapsto \xi(u_0) \ot f(y,u_1,\ldots,u_n)$, and $1 \ot \ell(\xi)^*$ maps a function $F$ of $(y,u_0,\ldots,u_n)$ to $(y,u_1,\ldots,u_n) \mapsto \int_{\R}(\la\cdot,\xi(u_0)\ra \ot \Id)F(y,u_0,u_1,\ldots,u_n)\d u_0$, the inner product acting on the first tensor factor. Let $w$ be a bounded Borel function on $\R$ and let $1 \leq j,k \leq m$. Let $n \geq 0$ and let $f \in \L^2(\R \times \R^n,E_m^{\ot n})$ be bounded with bounded support, where for $n = 0$ this space is $\L^2(\R) \ot \Cbb\Omega$, and write $z \ov{\mathrm{def}}{=} y+u_1+\cdots+u_n$, with $z = y$ if $n = 0$. Applying successively $h_I(Q)$, $1 \ot \ell(\xi_{k,R})$, $h_I(Q)w(Q)h_I(Q)$, $1 \ot \ell(\xi_{j,R})^*$ and $h_I(Q)$, and using $\la\xi_{k,R}(u_0),\xi_{j,R}(u_0)\ra = \delta_{jk}\tfrac{3}{2}\one_{[-R,R]}(u_0)\e^{-\frac{u_0}{2}}$, we obtain that $C_j^*w(Q)C_kf$ is the function
\[
\delta_{jk}h_I(z)^2\int_{\R}\frac{3}{2}\one_{[-R,R]}(u_0)\e^{-\frac{u_0}{2}}h_I(z+u_0)^2w(z+u_0)\d u_0 \cdot f .
\]
For $z \in I$, the condition $z+u_0 \in I$ implies $|u_0| \leq R$, and the substitution $v \ov{\mathrm{def}}{=} z+u_0$ gives
\begin{align*}
h_I(z)^2\int_{\R}\frac{3}{2}\one_{[-R,R]}(u_0)\e^{-\frac{u_0}{2}}\one_I(z+u_0)\e^{z+u_0}w(z+u_0)\d u_0
&= \frac{3}{2}\e^{z}\int_I\e^{-\frac{v-z}{2}}\e^{v}w(v)\d v \\
&= \frac{3}{2}\e^{\frac{3z}{2}}\int_I\e^{\frac{v}{2}}w(v)\d v .
\end{align*}
For $z \notin I$ the expression vanishes. Since these functions $f$ are dense and all the operators involved are bounded, we obtain the operator identity on $\L^2(\R,\F(H))$
\begin{equation}
\label{eq:contraction}
C_j^*w(Q)C_k = \delta_{jk}\vartheta(w)(Q) ,
\quad
\vartheta(w)(z) \ov{\mathrm{def}}{=} \one_I(z)\frac{3}{2}\e^{\frac{3z}{2}}\int_I\e^{\frac{v}{2}}w(v)\d v .
\end{equation}
With $t = \theta(z)$ and the substitution $v' = \theta(v)$, for which $\d v = \tfrac{2}{3}\tfrac{\d v'}{v'}$ and $\e^{\frac{v}{2}} = v'^{\frac{1}{3}}$, we have
\[
\vartheta(w)(z) = \frac{3}{2}t\int_{\eps}^{\frac{1}{\eps}}v'^{\frac{1}{3}}(w \circ \theta^{-1})(v')\frac{2}{3}\frac{\d v'}{v'} = t\int_{\R}v'(w \circ \theta^{-1})(v')\d\sigma(v') = \eta(w \circ \theta^{-1})(t) ,
\]
by \eqref{eq:eta}. In other words, for $w' \in \L^\infty(\sigma)$ we have $C_j^*\iota_R(w')C_k = \delta_{jk}\iota_R(\eta(w'))$, where we used $C_k = \Pi C_k$ and $C_j^* = C_j^*\Pi$. Moreover $C_j^*$ vanishes on the subspace $\L^2(\R) \ot \Cbb\Omega$, since $\ell(\xi)^*\Omega = 0$ and $h_I(Q)$ preserves this subspace.

\emph{Step 3: the first-return recursion.} Consider a word
\[
\mathsf{W} = \iota_R(w_0)T_1\iota_R(w_1)T_2\cdots\iota_R(w_{n-1})T_n\iota_R(w_n) ,
\]
where $n \geq 0$, $w_0,\ldots,w_n \in \L^\infty(\sigma)$, and each letter $T_p$ is either $C_{j_p}$ or $C_{j_p}^*$. For $n = 0$ the word is $\mathsf{W} = \iota_R(w_0)$. Since $h_I(Q)$ and $1 \ot \ell(\xi)$ commute with the multiplications by bounded functions of $y$, every such word is decomposable and satisfies $\mathsf{W} = \Pi\mathsf{W}\Pi$, and we extend $E_R$ linearly to these operators by $E_R(\mathsf{W})(t) \ov{\mathrm{def}}{=} \la\mathsf{W}(\theta^{-1}(t))\Omega,\Omega\ra$, that is by the compression $\mathsf{W} \mapsto V_0^*\mathsf{W}V_0$ of Step 1. Its pattern is the sequence of signs $+1$ for $C$ and $-1$ for $C^*$. Each letter $C$ increases the particle number by one, each $C^*$ decreases it by one, and the elements $\iota_R(w)$ preserve it. Call the pattern a Dyck pattern if the partial sums of the signs read from the right, that is of the letters $T_n,T_{n-1},\ldots,T_p$, are nonnegative for any $p$ and vanish for $p = 1$. We claim that a word with a Dyck pattern is equal, as an operator, to $\iota_R(g_{\mathsf{W}})$ for some $g_{\mathsf{W}} \in \L^\infty(\sigma)$, and that a word with another pattern satisfies $E_R(\mathsf{W}) = 0$.

If the pattern is a Dyck pattern and $n \geq 2$, then $T_n = C_{j_n}$, and the first letter $C^*$ met when reading from the right is immediately preceded on the right by a letter $C$. Thus $\mathsf{W}$ contains a subword $C_{j_p}^*\iota_R(w_p)C_{j_{p+1}}$, which equals $\delta_{j_pj_{p+1}}\iota_R(\eta(w_p))$ by Step 2. Replacing it, and merging $\iota_R(w_{p-1})\iota_R(\eta(w_p))\iota_R(w_{p+1}) = \iota_R(w_{p-1}\eta(w_p)w_{p+1})$, we obtain a word of the same form with a Dyck pattern of length $n-2$. By induction on $n$, starting from the words $\iota_R(w_0)$ of length $0$, the claim holds for Dyck patterns. If the total sum of the signs is nonzero, then $\mathsf{W}$ maps the subspace $\L^2(\R) \ot \Cbb\Omega$ into the orthogonal complement of this subspace, so that $E_R(\mathsf{W}) = 0$. If the total sum vanishes but some partial sum from the right is negative, let $p$ be the largest index with a negative partial sum. Then $T_p = C_{j_p}^*$ and the word $\iota_R(w_p)T_{p+1}\iota_R(w_{p+1})\cdots T_n\iota_R(w_n)$, which is $\iota_R(w_p)$ if $p = n$, is of the above form and has a Dyck pattern, so that it preserves the subspace $\L^2(\R) \ot \Cbb\Omega$ by the first case, and $C_{j_p}^*$ vanishes on it by Step 2. Hence $\mathsf{W}$ vanishes on this subspace, and $E_R(\mathsf{W}) = 0$.

Expanding each $Y_{j_p} = C_{j_p}+C_{j_p}^*$, we obtain $E_R(Y_{j_1}\iota_R(w_1)\cdots Y_{j_n}) = \sum_{\mathsf{W}}g_{\mathsf{W}}$, the sum running over the words $\mathsf{W}$ with $w_0 = w_n = 1$ and with Dyck patterns. Let $\mathsf{W}$ have a Dyck pattern, with $n \geq 2$, and denote by $S_p$ the sum of the signs of $T_p,\ldots,T_n$, with $S_{n+1} \ov{\mathrm{def}}{=} 0$. Since $S_1 = 0$ and $S_2 \geq 0$, we have $T_1 = C_{j_1}^*$ and $S_2 = 1$. Let $q$ be the smallest index $q \geq 2$ with $S_{q+1} = 0$. Then $S_p \geq 1$ for $2 \leq p \leq q$, hence $S_q = 1$ and $T_q = C_{j_q}$. In other words, the particle removed by $T_1$ is created by $T_q$. The patterns of $T_2\cdots T_{q-1}$ and of $T_{q+1}\cdots T_n$ are Dyck patterns, since their partial sums are $S_p-1 \geq 0$ and $S_p \geq 0$. Conversely any choice of $q \in \{2,\ldots,n\}$ and of Dyck patterns for these two subwords, together with $T_1 = C_{j_1}^*$ and $T_q = C_{j_q}$, gives a Dyck pattern for $\mathsf{W}$ whose index $q$ is the chosen one. Reducing first the two subwords, we obtain
\[
\mathsf{W} = C_{j_1}^*\iota_R\big(w_1g_{\mathsf{W}'}w_{q-1}\big)C_{j_q}\iota_R(w_q)\iota_R(g_{\mathsf{W}''}) = \delta_{j_1j_q}\iota_R\big(\eta(w_1g_{\mathsf{W}'}w_{q-1})w_qg_{\mathsf{W}''}\big) ,
\]
where $\mathsf{W}'$ and $\mathsf{W}''$ are the two subwords, the subword $\mathsf{W}'$ being taken with the outer weights $w_1$ and $w_{q-1}$ removed and the subword $\mathsf{W}''$ with its initial weight $w_q$ removed, where $w_1g_{\mathsf{W}'}w_{q-1}$ is to be read as $w_1$ if $q = 2$, and where $w_q \ov{\mathrm{def}}{=} 1$ and $g_{\mathsf{W}''} \ov{\mathrm{def}}{=} 1$ if $q = n$. Summing over the patterns of $\mathsf{W}'$ and $\mathsf{W}''$, and using that the sums of the $g_{\mathsf{W}'}$ and of the $g_{\mathsf{W}''}$ are the corresponding moments, we obtain the recursion \eqref{eq:first-return}.
\end{proof}



\subsection{Proof of Theorem~\ref{thm:explicit}}

Fix integers $s,d \geq 1$ with $d \leq m$ and a tuple $x = (x_1,\ldots,x_d) \in \M_s^d$. Let $\omega_x$ be the normal functional on $\M_s \otvn \cal{P}$ defined by
\begin{equation}
\label{eq:omega-x}
\omega_x\big([a_{kl}]_{1 \leq k,l \leq s}\big) \ov{\mathrm{def}}{=} \sum_{j=1}^{d}\sum_{k,l=1}^{s}(x_j)_{lk}\rho_j(a_{kl}) .
\end{equation}
For $R > 0$ we put $Z_R \ov{\mathrm{def}}{=} \sum_{j=1}^{d}x_j \ot Y_j \in \M_s \ot \cal{B}_R$.

\begin{lemma}
\label{lem:window-law}
For any $R > 0$ we have
\begin{equation}
\label{eq:omega-AR}
\big\|\omega_x \circ (\Id_{\M_s} \ot A_R)\big\| = \frac{2}{3R}(\Tr\ot\tau_R)(|Z_R|) ,
\end{equation}
the norm being computed in the dual of $\M_s \otvn \cal{B}_R$, and
\begin{equation}
\label{eq:window-limit}
\lim_{R \to \infty}\frac{2}{3R}(\Tr\ot\tau_R)(|Z_R|) = \frac{c_*}{2}\Nf(x) .
\end{equation}
\end{lemma}

\begin{proof}
Let $B = [B_{kl}] \in \M_s \ot \cal{B}_R$. By \eqref{eq:window-pair},
\[
\omega_x\big((\Id_{\M_s} \ot A_R)(B)\big) = \sum_{j=1}^{d}\sum_{k,l=1}^{s}(x_j)_{lk}\frac{2}{3R}\tau_R(Y_jB_{kl}) = \frac{2}{3R}(\Tr \ot \tau_R)(Z_RB) ,
\]
since the $(l,l)$ entry of $Z_RB$ is $\sum_{j=1}^{d}\sum_{k=1}^{s}(x_j)_{lk}Y_jB_{kl}$. Since $\Tr \ot \tau_R$ is a trace on $\M_s \ot \cal{B}_R$ by Lemma~\ref{lem:window-trace}, we have $(\Tr \ot \tau_R)(Z_RB) = (\Tr \ot \tau_R)(BZ_R)$, so that \eqref{eq:trace-duality} applies with $B$ in place of $C$ and $Z_R$ in place of $B$, the equality being attained at $B = V^*$ for the polar decomposition $Z_R = V|Z_R|$, with $V \in \M_s \ot \cal{B}_R$. By \eqref{eq:trace-duality} applied to the finite normal trace $\Tr \ot \tau_R$, the supremum of the modulus of the right-hand side over the contractions $B$ is $\tfrac{2}{3R}(\Tr\ot\tau_R)(|Z_R|)$. This proves \eqref{eq:omega-AR}. By Lemma~\ref{lem:window-system}, $(\cal{B}_R,\iota_R,E_R,Y_1,\ldots,Y_d)$ is a $\sigma$-semicircular system with cutoff $\eps = \e^{-\frac{3R}{4}}$ and trace $\tau_R$. Hence $(\Tr \ot \tau_R)(|Z_R|) = \mathfrak{n}_\eps(x)$ in the notation of Proposition~\ref{prop:dyson-limit}, with $L = \tfrac{3R}{4}$, and Proposition~\ref{prop:dyson-limit} gives
\[
\frac{2}{3R}(\Tr\ot\tau_R)(|Z_R|) = \frac{2L}{3R}\cdot\frac{\mathfrak{n}_\eps(x)}{L} \xra[R \to \infty]{} \frac{1}{2}c_*\Nf(x) ,
\]
since $\tfrac{2L}{3R} = \tfrac{1}{2}$.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:explicit}]
\emph{Step 1: the norm of $\omega_x$.} By Lemma~\ref{lem:averaging}, part 1, the map $\Id_{\M_s} \ot A_R$ is a normal unital completely positive map from $\M_s \ot \cal{B}_R$ into $\M_s \otvn \cal{P}$, hence a contraction. Thus $\|\omega_x \circ (\Id_{\M_s} \ot A_R)\| \leq \|\omega_x\|$ for any $R > 0$, and \eqref{eq:omega-AR} and \eqref{eq:window-limit} give $\tfrac{c_*}{2}\Nf(x) \leq \|\omega_x\|$. Conversely, let $T = [T_{kl}]$ be a contraction of $\M_s \otvn \cal{P}$, and put $\Pi_s \ov{\mathrm{def}}{=} I_s \ot \Pi$. The element $\Pi_s(1 \ot T)\Pi_s = [\Pi(1 \ot T_{kl})\Pi]$ is a contraction of $\M_s \ot \cal{B}_R$. By Lemma~\ref{lem:averaging}, part 3, applied entrywise, $A_R(\Pi(1 \ot T_{kl})\Pi) \to T_{kl}$ ultraweakly as $R \to \infty$. Since $\omega_x$ is normal,
\[
|\omega_x(T)| = \lim_{R \to \infty}\big|\big(\omega_x \circ (\Id_{\M_s} \ot A_R)\big)\big(\Pi_s(1 \ot T)\Pi_s\big)\big| \leq \liminf_{R \to \infty}\big\|\omega_x \circ (\Id_{\M_s} \ot A_R)\big\| \ov{\eqref{eq:window-limit}}{=} \frac{c_*}{2}\Nf(x) .
\]
Taking the supremum over $T$, we obtain
\begin{equation}
\label{eq:omega-norm}
\|\omega_x\| = \frac{c_*}{2}\Nf(x) .
\end{equation}

\emph{Step 2: the matrix norms.} Consider the linear map $\Psi_x \co \cal{P} \to \M_s$, $a \mapsto \sum_{j=1}^{d}\rho_j(a)x_j^{\mathsf T}$. By \eqref{eq:predual-norm}, its completely bounded norm is the norm of $\sum_{j=1}^{d}x_j^{\mathsf T} \ot \rho_j$ in $\M_s(\cal{P}_*)$, and by \eqref{eq:Smith} it equals the norm of $\Id_{\M_s} \ot \Psi_x$ on $\M_s(\cal{P})$. Let $[a_{kl}]$ be a contraction of $\M_s(\cal{P})$ and let $\gamma,\gamma' \in \Cbb^s \ot \Cbb^s$ be unit vectors, the first tensor factor being the amplification index. Write $\gamma = \sum_{k,p=1}^{s}C_{kp}e_k \ot e_p$ and $\gamma' = \sum_{l,q=1}^{s}C'_{lq}e_l \ot e_q$ with matrices $C,C' \in \M_s$ of Hilbert--Schmidt norm one. Then
\begin{align*}
\big\la(\Id_{\M_s} \ot \Psi_x)([a_{kl}])\gamma',\gamma\big\ra
&= \sum_{j=1}^{d}\sum_{k,l,p,q=1}^{s}\rho_j(a_{kl})(x_j^{\mathsf T})_{pq}C'_{lq}\ovl{C_{kp}} \\
&= \sum_{j=1}^{d}\sum_{k,l=1}^{s}\big(C'x_jC^*\big)_{lk}\rho_j(a_{kl})
\ov{\eqref{eq:omega-x}}{=} \omega_{C'xC^*}([a_{kl}]) ,
\end{align*}
where $C'xC^* \ov{\mathrm{def}}{=} (C'x_1C^*,\ldots,C'x_dC^*)$ and we used $(x_j^{\mathsf T})_{pq} = (x_j)_{qp}$ and $\sum_{p,q}C'_{lq}(x_j)_{qp}\ovl{C_{kp}} = (C'x_jC^*)_{lk}$. Taking the supremum over $[a_{kl}]$, $\gamma$ and $\gamma'$, we obtain, with \eqref{eq:omega-norm},
\[
\bigg\|\sum_{j=1}^{d}x_j^{\mathsf T} \ot \frac{2}{c_*}\rho_j\bigg\|_{\M_s(\cal{P}_*)} = \sup_{\|C\|_2 = \|C'\|_2 = 1}\frac{2}{c_*}\|\omega_{C'xC^*}\| = \sup_{\|C\|_2 = \|C'\|_2 = 1}\Nf(C'xC^*) .
\]
Write $C' = W'|C'|$ and $C^* = |C|W$ with unitaries $W,W'$, by polar decomposition. Then $C'xC^* = W'(|C'|x|C|)W$, and $\Nf(W'yW) = \Nf(y)$ for any tuple $y$ and unitaries $W,W'$, by \eqref{eq:N}, since $p(W'yW) = p(y)$ by \eqref{eq:p-contraction} and since both $A \mapsto W'^*AW'$ and $B \mapsto WBW^*$ preserve the positive invertible matrices with $\Tr(A^2) = 1$. Hence the last supremum equals the supremum of $\Nf(AxB)$ over the positive matrices $A,B$ with $\|A\|_2 = \|B\|_2 = 1$, which is $p(x)$ by \eqref{eq:dual}. Replacing $x$ by $x^{\mathsf T}$ and using \eqref{eq:p-transpose} and \eqref{eq:p-OH}, we obtain
\[
\bigg\|\sum_{j=1}^{d}x_j \ot \frac{2}{c_*}\rho_j\bigg\|_{\M_s(\cal{P}_*)} = p(x^{\mathsf T}) = p(x) = \bigg\|\sum_{j=1}^{d}x_j \ot e_j\bigg\|_{\M_s(\OH_d)}
\]
for any $s \geq 1$ and any $x \in \M_s^d$. Thus the linear map $e_j \mapsto \tfrac{2}{c_*}\rho_j$ is a complete isometry from $\OH_d$ into $\cal{P}_*$ for any finite $d \leq m$.

\emph{Step 3: infinite multiplicity.} Suppose that $m = \infty$. The case $s = 1$ of Step 2 shows that $\|\sum_{j=1}^{d}c_j\rho_j\| = \tfrac{c_*}{2}(\sum_{j=1}^{d}|c_j|^2)^{\frac{1}{2}}$ for any finitely supported sequence $(c_j)$, so that the map extends by continuity to a linear map $u \co \OH \to \cal{P}_*$. For any $s \geq 1$, the map $\Id_{\M_s} \ot u$ is isometric on the dense subspace $\bigcup_{d \geq 1}\M_s(\OH_d)$ of $\M_s(\OH)$ by Step 2, hence isometric on $\M_s(\OH)$ by continuity.
\end{proof}

The proof of Theorem~\ref{thm:explicit} uses neither part 4 of Lemma~\ref{lem:fourier} nor the identification, in part 1 of Lemma~\ref{lem:N-factor}, of $\Nf$ with the norm of $S_1^s[\OH_d]$, which rests on \cite[Theorem 1.5 p.~21]{Pis98}. Indeed, Lemma~\ref{lem:N-factor} enters the proof only through \eqref{eq:dual}, in Step 2, through the continuity of $\Nf$ in its part 2 and through the proof of the last assertion of Lemma~\ref{lem:balance}, both used in the proof of Proposition~\ref{prop:dyson-limit}, and through the value $\Nf(e^{(1)}) = 1$ in Step 4 of that proof, which also follows from \eqref{eq:N} and \eqref{eq:p}. The proofs of \eqref{eq:dual}, of part 2 of Lemma~\ref{lem:N-factor} and of Lemma~\ref{lem:balance} use part 1 of Lemma~\ref{lem:N-factor} only through the inequality $\Nf(x) \leq \|a\|_2p(w)\|b\|_2$ for the factorizations $x = awb$, which is established directly in the proof of that part, from the definition \eqref{eq:N} and without \cite{Pis98}. The matrix norms of $\OH_d$ enter only through \eqref{eq:Pisier-formula}, by \eqref{eq:p-OH}.

\begin{cor}
\label{cor:noninjective}
For $m \geq 2$, the factor $\cal{P}_m$ is not injective.
\end{cor}

\begin{proof}
By Theorem~\ref{thm:explicit}, the restriction of the map $e_j \mapsto \tfrac{2}{c_*}\rho_j$ to $\OH_2$ is a complete isometry into $(\cal{P}_m)_*$. By Theorem~\ref{thm:main}, $\cal{P}_m$ is not injective.
\end{proof}

\begin{remark}
\label{rem:full}
\normalfont
Corollary~\ref{cor:noninjective} is not new. The factor $\cal{P}_m$ is full for any $m \geq 1$ by \cite[Th\'eor\`eme 2.7(1) p.~937-11]{Vae04}, since the real Hilbert space $\L^2(\R,E_m^\R)$ has dimension at least $2$. On the other hand, every injective factor of type $\mathrm{III}_1$ with separable predual is isomorphic to the Araki--Woods factor $R_\infty$ by \cite[Corollary 2.4 p.~105]{Haa87}. The factor $R_\infty$ is not full. Hence $\cal{P}_m$, which is full as recalled above, and which is of type $\mathrm{III}_1$ with separable predual by Lemma~\ref{lem:fourier}, part 4, is not isomorphic to $R_\infty$, and therefore it is not injective. To check nonfullness separately, realize $R_\infty$ as $R_\infty \otvn R$, where $R$ is the hyperfinite factor of type $\mathrm{II}_1$ in its tracial infinite tensor product model. Indeed the tensor product is again an injective factor with separable predual and of type $\mathrm{III}_1$ (its continuous core for a product state with the trace is the tensor product of the original core with $R$, hence a factor), so uniqueness applies. In the $k$-th copy of $\M_2$ in $R$ take the diagonal unitary $u_k$ with entries $1,-1$. It centralizes every normal functional supported on a finite initial segment and tensored with the tail trace once $k$ is past that segment. Such functionals span a norm dense subspace of the predual by the density of finite tensors in the product representation. Thus $\|u_k\omega-\omega u_k\| \to 0$ for every normal functional $\omega$ as $k \to \infty$. Yet for the product state $\psi$ we have $\psi(|u_k-z1|^2) = 1+|z|^2$ for every $z \in \Cbb$, excluding asymptotic scalarity. Indeed, if $(\lambda_k)$ is a bounded sequence of scalars, then $\psi(|u_k-\lambda_k1|^2) = 1+|\lambda_k|^2 \geq 1$, so that $u_k-\lambda_k1$ does not converge to zero strongly, since the strong convergence of a bounded sequence $(y_k)$ to zero implies $\psi(y_k^*y_k) \to 0$ for the normal state $\psi$. Thus $(u_k)$ is a centralizing sequence, that is a strongly central sequence in the sense of \cite[Definition XIV.3.2 and Remark XIV.3.3 p.~108]{Tak3}, which is not trivial, the center of $R_\infty$ being $\Cbb1$. By \cite[Theorem XIV.3.8 p.~111]{Tak3}, which characterizes the full von Neumann algebras with separable predual as those whose strongly central sequences are all trivial, a characterization due to Connes, the factor $R_\infty$ is not full. Alternatively, one can see directly the failure of closedness of the group of inner automorphisms in the group of automorphisms, which is the definition of fullness used in \cite[p.~937-06]{Vae04}. The automorphism acting trivially on $R_\infty$ and by conjugation by the diagonal sign in every tracial slot preserves the product state, so it extends normally in the product representation. The inner automorphisms implemented by $u_1\cdots u_N$ converge to it pointwise in norm on the predual by the same density. If a unitary $v$ implemented the limit, $(u_1\cdots u_N)^*v$ would commute with $R_\infty$ and the first $N$ tracial slots, hence would belong to the tail factor. For any $a$ supported in $R_\infty$ and finitely many tracial slots, taking $N$ beyond these slots gives $\psi(av) = 0$ by the zero trace of $u_N$. Normality would give $\psi(v^*v) = 0$, a contradiction. Hence the limit automorphism is not inner, the group of inner automorphisms of $R_\infty \otvn R$ is not closed, and $R_\infty$ is not full in the sense of \cite[p.~937-06]{Vae04} either. The cited uniqueness corollary combines Haagerup's proof that such factors have a trivial bicentralizer with Connes' theorem \cite[Section IV, Theorem 1 p.~204]{Con85}, which assumes that the factor is hyperfinite of type $\mathrm{III}_1$ and has trivial bicentralizer. In particular $\cal{P}_1$ is not injective either, although Corollary~\ref{cor:noninjective} is restricted to $m \geq 2$, since its proof uses a complete isometry of $\OH_2$. The proof above is independent of these results, but it relies on Theorem~\ref{thm:main}, whose proof is longer.
\end{remark}

\begin{proof}[of Theorem~\ref{thm:intro-explicit}]
This is Theorem~\ref{thm:explicit} with $m = \infty$, together with Corollary~\ref{cor:noninjective}.
\end{proof}

\subsection{A rate of convergence and its optimal order for the windows}

The following corollary makes the convergence \eqref{eq:window-limit} quantitative. We put
\begin{equation}
\label{eq:csharp}
c_\sharp \ov{\mathrm{def}}{=} 2\bigg(\frac{3}{2}\int_0^\infty\frac{v^2\e^{-\frac{v}{2}}}{1+\e^{-v}}\d v\bigg)^{\frac{1}{2}} .
\end{equation}

\begin{lemma}
\label{lem:csharp}
We have $c_\sharp = \sqrt{3\pi^3}$. In particular $9.64 < c_\sharp < 9.65 < 4\sqrt{6}$.
\end{lemma}

\begin{proof}
For $v > 0$ and $N \geq 0$ we have $\sum_{k=0}^{N}(-1)^k\e^{-kv} = \tfrac{1-(-\e^{-v})^{N+1}}{1+\e^{-v}}$, which tends to $\tfrac{1}{1+\e^{-v}}$ as $N \to \infty$ and is bounded by $2$ in modulus. By the dominated convergence theorem, with the integrable domination $2v^2\e^{-\frac{v}{2}}$, and since $\int_0^\infty v^2\e^{-cv}\d v = \tfrac{2}{c^3}$ for $c > 0$,
\[
\int_0^\infty\frac{v^2\e^{-\frac{v}{2}}}{1+\e^{-v}}\d v
= \sum_{k=0}^{\infty}(-1)^k\int_0^\infty v^2\e^{-(k+\frac{1}{2})v}\d v
= \sum_{k=0}^{\infty}\frac{2(-1)^k}{(k+\frac{1}{2})^3}
= 16\sum_{k=0}^{\infty}\frac{(-1)^k}{(2k+1)^3} .
\]
We compute the last series. Let $\phi$ be the odd $2\pi$-periodic function on $\R$ equal to $x(\pi-x)$ on $[0,\pi]$. It is continuous, since $\phi(0) = \phi(\pi) = 0$. For any integer $n \geq 1$, two integrations by parts give
\[
\int_0^\pi x(\pi-x)\sin(nx)\d x
= \frac{1}{n}\int_0^\pi(\pi-2x)\cos(nx)\d x
= \frac{2}{n^2}\int_0^\pi\sin(nx)\d x
= \frac{2(1-(-1)^n)}{n^3} ,
\]
the boundary terms vanishing. Hence the Fourier series of $\phi$ is $\sum_{n \geq 1}b_n\sin(nx)$ with $b_n = \tfrac{2}{\pi}\cdot\tfrac{2(1-(-1)^n)}{n^3}$, that is $b_n = \tfrac{8}{\pi n^3}$ for odd $n$ and $b_n = 0$ for even $n$. This series converges uniformly on $\R$, since $\sum_n|b_n| < \infty$, to a continuous function with the same Fourier coefficients as $\phi$. Since the trigonometric system is an orthonormal basis of $\L^2([-\pi,\pi])$, the two continuous functions coincide. At $x = \tfrac{\pi}{2}$, using $\sin((2k+1)\tfrac{\pi}{2}) = (-1)^k$, we obtain $\tfrac{\pi^2}{4} = \tfrac{8}{\pi}\sum_{k \geq 0}\tfrac{(-1)^k}{(2k+1)^3}$, that is $\sum_{k \geq 0}\tfrac{(-1)^k}{(2k+1)^3} = \tfrac{\pi^3}{32}$. Consequently the integral in \eqref{eq:csharp} equals $\tfrac{\pi^3}{2}$ and $c_\sharp = 2(\tfrac{3\pi^3}{4})^{\frac{1}{2}} = \sqrt{3\pi^3}$. Finally $3\pi^3 \in (93.01,93.02)$, so that $c_\sharp \in (9.64,9.65)$, whereas $4\sqrt{6} = \sqrt{96} > 9.79$.
\end{proof}

\begin{cor}
\label{cor:window-rate}
For any finite tuple $x \in \M_s^d$ with $d \leq m$ and any $R > 0$, we have
\[
0 \leq \frac{c_*}{2}\Nf(x)-\frac{2}{3R}(\Tr\ot\tau_R)(|Z_R|) \leq \frac{c_\sharp}{R}\sum_{j=1}^{d}\|x_j\|_1 .
\]
\end{cor}

\begin{proof}
\emph{Step 1: the averaging of a constant element.} Put $T_R(a) \ov{\mathrm{def}}{=} A_R(\Pi(1 \ot a)\Pi)$ for $a \in \cal{P}$. The map $a \mapsto \Pi(1 \ot a)\Pi$ is a unital completely positive map from $\cal{P}$ into $\cal{B}_R$, since $\Pi$ is the unit of $\cal{B}_R$, and $A_R$ is a normal unital completely positive map from $\cal{B}_R$ into $\cal{P}$ by Lemma~\ref{lem:averaging}, part 1. Hence $T_R$ is a normal unital completely positive map on $\cal{P}$ with $T_R(a^*) = T_R(a)^*$. By Lemma~\ref{lem:averaging}, part 4, applied to $B = \Pi(1 \ot a)\Pi$, for which $B(y)\Omega = \Pi_ya\Pi_y\Omega = \one_I(y+D)a\Omega$ for $y \in I$, we have $T_R(a)\Omega = \tfrac{1}{R}\int_I\one_I(y+D)a\Omega\d y$. For any $u \in \R$, the length of $I \cap (I-u)$ is $(R-|u|)_+$. Hence, testing against a vector $\zeta \in \F(H)$ and applying the Fubini theorem to the finite complex spectral measure $F \mapsto \la\one_F(D)a\Omega,\zeta\ra$ of $D$, we obtain $T_R(a)\Omega = (1-\tfrac{|D|}{R})_+a\Omega$. Applying this to $a^*$, we obtain $T_R(a)^*\Omega = T_R(a^*)\Omega = (1-\tfrac{|D|}{R})_+a^*\Omega$. Put $\chi_R(u) \ov{\mathrm{def}}{=} 1-(1-\tfrac{|u|}{R})_+ = \min\{1,\tfrac{|u|}{R}\}$ for $u \in \R$. Since $g_j$ is a one-particle vector and $(1-\tfrac{|D|}{R})_+$ is a selfadjoint operator, we obtain
\begin{equation}
\label{eq:rho-TR}
\rho_j(a)-\rho_j(T_R(a)) = \la a\Omega,\chi_R(D)g_j\ra+\la\chi_R(D)g_j,a^*\Omega\ra ,\quad a \in \cal{P} .
\end{equation}
Indeed, $\rho_j(b) = \la b\Omega,g_j\ra+\la g_j,b^*\Omega\ra$ for $b \in \cal{P}$, and with $b = T_R(a)$ we obtain
\begin{align*}
\rho_j(T_R(a))
&= \Big\la\Big(1-\frac{|D|}{R}\Big)_+a\Omega,g_j\Big\ra+\Big\la g_j,\Big(1-\frac{|D|}{R}\Big)_+a^*\Omega\Big\ra \\
&= \Big\la a\Omega,\Big(1-\frac{|D|}{R}\Big)_+g_j\Big\ra+\Big\la\Big(1-\frac{|D|}{R}\Big)_+g_j,a^*\Omega\Big\ra .
\end{align*}
Subtracting this from $\rho_j(a) = \la a\Omega,g_j\ra+\la g_j,a^*\Omega\ra$ and using $1-(1-\tfrac{|D|}{R})_+ = \chi_R(D)$ gives \eqref{eq:rho-TR}. Only the boundedness and the selfadjointness of $(1-\tfrac{|D|}{R})_+$ are used in this computation. The fact that $g_j$ is a one-particle vector is used in Step 2, where it gives $\chi_R(D)g_j \in H$.

\emph{Step 2: the norm of $\psi_j \ov{\mathrm{def}}{=} \rho_j-\rho_j \circ T_R$.} The functional $\psi_j$ is normal and selfadjoint, that is $\psi_j(a^*) = \ovl{\psi_j(a)}$, since $\rho_j$ is selfadjoint and $T_R$ preserves the adjoint. For such a functional and any $a \in \cal{P}$, choose $\theta \in \R$ with $\e^{\i\theta}\psi_j(a) = |\psi_j(a)|$. Then
\[
|\psi_j(a)| = \Re\psi_j(\e^{\i\theta}a) = \frac{1}{2}\big(\psi_j(\e^{\i\theta}a)+\psi_j((\e^{\i\theta}a)^*)\big) = \psi_j(b) ,\quad b \ov{\mathrm{def}}{=} \Re(\e^{\i\theta}a) ,
\]
and $\|b\| \leq \|a\|$. Hence $\|\psi_j\|$ is the supremum of $|\psi_j(b)|$ over the selfadjoint contractions $b$ of $\cal{P}$. Let $b$ be such a contraction. Then $b^*\Omega = b\Omega$, and \eqref{eq:rho-TR} gives $\psi_j(b) = 2\Re\la b\Omega,\chi_R(D)g_j\ra$. Let $f \in H$ be the one-particle component of $b\Omega$, that is its orthogonal projection onto $H \subset \F(H)$. Since $\chi_R(D)g_j \in H$, we have $\la b\Omega,\chi_R(D)g_j\ra = \la f,\chi_R(D)g_j\ra$. The orthogonal projection $P_1$ onto $H$ commutes with $J$ and with the spectral projections of $D$, which preserve each $H^{\ot n}$ by Lemma~\ref{lem:fourier}, part 2. By Lemma~\ref{lem:fourier}, part 3, $b\Omega$ belongs to the domain of $\e^{\frac{D}{2}}$ and $J\e^{\frac{D}{2}}b\Omega = b^*\Omega = b\Omega$. Applying $P_1$, we obtain that $f$ belongs to the domain of $\e^{\frac{D}{2}}$ and $J\e^{\frac{D}{2}}f = f$. In the Fourier realization of Lemma~\ref{lem:fourier}, part 2, with $n = 1$, this reads
\[
f(u) = \e^{-\frac{u}{2}}\ovl{f(-u)} \quad\text{for almost every } u \in \R .
\]
Hence $\int_0^\infty\|f(u)\|^2\d u = \int_0^\infty\e^{-u}\|f(-u)\|^2\d u = \int_{-\infty}^0\e^{u}\|f(u)\|^2\d u$, and
\begin{equation}
\label{eq:tomita-weight}
\int_{-\infty}^0(1+\e^{u})\|f(u)\|^2\d u = \|f\|^2 \leq \|b\Omega\|^2 \leq 1 .
\end{equation}
The vector $\chi_R(D)g_j$ is the function $u \mapsto \chi_R(u)g_j(u)$, supported in $(-\infty,0]$, with $\|g_j(u)\|^2 = \tfrac{3}{2}\e^{\frac{u}{2}}$ for $u < 0$. By the Cauchy--Schwarz inequality for the weights $(1+\e^u)^{\pm\frac{1}{2}}$, by \eqref{eq:tomita-weight} and by $\chi_R(u) \leq \tfrac{|u|}{R}$, we obtain
\begin{align*}
|\la f,\chi_R(D)g_j\ra|
&\leq \bigg(\int_{-\infty}^0(1+\e^{u})\|f(u)\|^2\d u\bigg)^{\frac{1}{2}}\bigg(\int_{-\infty}^0\frac{\chi_R(u)^2\|g_j(u)\|^2}{1+\e^{u}}\d u\bigg)^{\frac{1}{2}} \\
&\leq \frac{1}{R}\bigg(\frac{3}{2}\int_0^\infty\frac{v^2\e^{-\frac{v}{2}}}{1+\e^{-v}}\d v\bigg)^{\frac{1}{2}} ,
\end{align*}
where we substituted $u = -v$. With \eqref{eq:csharp}, we conclude that $|\psi_j(b)| \leq \tfrac{c_\sharp}{R}$, hence
\begin{equation}
\label{eq:psi-norm}
\big\|\rho_j-\rho_j \circ T_R\big\| \leq \frac{c_\sharp}{R} ,\quad 1 \leq j \leq d .
\end{equation}

\emph{Step 3: the matrix functional.} Write $x_j = \sum_{p=1}^{s}\varsigma_{jp}\alpha_{jp}\beta_{jp}^*$ by singular value decomposition, with unit vectors $\alpha_{jp},\beta_{jp} \in \Cbb^s$ and $\varsigma_{jp} \geq 0$, $\sum_{p}\varsigma_{jp} = \|x_j\|_1$. Let $[a_{kl}]$ be a contraction of $\M_s \otvn \cal{P}$ and let $\psi$ be a normal functional on $\cal{P}$. Since $(x_j)_{lk} = \sum_p\varsigma_{jp}(\alpha_{jp})_l\ovl{(\beta_{jp})_k}$, we have
\[
\sum_{k,l=1}^{s}(x_j)_{lk}\psi(a_{kl}) = \sum_{p=1}^{s}\varsigma_{jp}\psi\big(a^{(jp)}\big) ,
\quad
a^{(jp)} \ov{\mathrm{def}}{=} \sum_{k,l=1}^{s}\ovl{(\beta_{jp})_k}(\alpha_{jp})_la_{kl} ,
\]
and $a^{(jp)}$ is a contraction of $\cal{P}$, since it is the compression of $[a_{kl}]$ by the column isometries $\cal{H} \to \Cbb^s \ot \cal{H}$, $\zeta \mapsto \alpha_{jp} \ot \zeta$ and $\zeta \mapsto \beta_{jp} \ot \zeta$, where $\cal{H} = \F(H)$. Hence $|\sum_{k,l}(x_j)_{lk}\psi(a_{kl})| \leq \|x_j\|_1\|\psi\|$. Applying this to $\psi = \rho_j-\rho_j \circ T_R$ and using \eqref{eq:psi-norm}, we obtain
\[
\big\|\omega_x-\omega_x \circ (\Id_{\M_s} \ot T_R)\big\| \leq \frac{c_\sharp}{R}\sum_{j=1}^{d}\|x_j\|_1 .
\]

\emph{Step 4: conclusion.} The maps $\Id_{\M_s} \ot A_R \co \M_s \ot \cal{B}_R \to \M_s \otvn \cal{P}$ and $[b_{kl}] \mapsto [\Pi(1 \ot b_{kl})\Pi]$ from $\M_s \otvn \cal{P}$ into $\M_s \ot \cal{B}_R$ are unital completely positive, hence contractive. Since $\Id_{\M_s} \ot T_R$ is their composition, we obtain
\[
\big\|\omega_x \circ (\Id_{\M_s} \ot T_R)\big\| \leq \big\|\omega_x \circ (\Id_{\M_s} \ot A_R)\big\| \leq \|\omega_x\| .
\]
Hence $0 \leq \|\omega_x\|-\|\omega_x \circ (\Id_{\M_s} \ot A_R)\| \leq \|\omega_x\|-\|\omega_x \circ (\Id_{\M_s} \ot T_R)\| \leq \|\omega_x-\omega_x \circ (\Id_{\M_s} \ot T_R)\|$. With \eqref{eq:omega-AR} and \eqref{eq:omega-norm}, this gives the claim.
\end{proof}

\begin{remark}
\label{rem:rate-independent}
\normalfont
1. The estimate $0 \leq \|\omega_x\|-\tfrac{2}{3R}(\Tr\ot\tau_R)(|Z_R|) \leq \tfrac{c_\sharp}{R}\sum_{j=1}^{d}\|x_j\|_1$ obtained in the proof of Corollary~\ref{cor:window-rate} uses \eqref{eq:omega-AR}, but neither \eqref{eq:window-limit} nor Proposition~\ref{prop:dyson-limit}. Proposition~\ref{prop:dyson-limit} is used only through \eqref{eq:omega-norm}, to identify $\|\omega_x\|$ with $\tfrac{c_*}{2}\Nf(x)$.

2. Without the Tomita relation \eqref{eq:tomita-weight}, the bound $|\psi_j(a)| \leq 2\|a\|\|\chi_R(D)g_j\| \leq \tfrac{2}{R}\|a\|\|Dg_j\|$, with $\|Dg_j\|^2 = \tfrac{3}{2}\int_{-\infty}^0u^2\e^{\frac{u}{2}}\d u = 24$, gives the constant $2\sqrt{24} = 4\sqrt{6}$ in place of $c_\sharp$. By Lemma~\ref{lem:csharp}, the constant $4\sqrt{6}$ is not optimal. We do not know the optimal constant. Proposition~\ref{prop:scalar-deficit} below shows that it is at least $\tfrac{2}{3}C_{\mathrm{sc}}$, where $C_{\mathrm{sc}} > 0$ is defined in \eqref{eq:Csc}, and that the order $\tfrac{1}{R}$ cannot be improved for these windows with this normalization.
\end{remark}

In the scalar case the deficit can be computed exactly, up to an error $o(\tfrac{1}{R})$. Let $\mathsf{P} \co \R \to (0,1)$ be the distribution function
\begin{equation}
\label{eq:distribution-P}
\mathsf{P}(x) \ov{\mathrm{def}}{=} \frac{1}{\kappa}\int_{-\infty}^{x}\frac{\e^{\frac{v}{3}}}{1+\e^{v}}\d v ,\quad x \in \R ,
\end{equation}
which is a distribution function of a probability measure since $\int_{\R}\tfrac{\e^{\frac{v}{3}}}{1+\e^{v}}\d v = \kappa$ by \eqref{eq:kappa-integral} and the substitution $w = \e^{v}$. We put
\begin{equation}
\label{eq:Csc}
C_{\mathrm{sc}} \ov{\mathrm{def}}{=} \frac{4\kappa^{\frac{3}{2}}}{3\pi}\int_{\R}\Big(1-\mathsf{P}(y)^{\frac{3}{2}}-\big(1-\mathsf{P}(y)\big)^{\frac{3}{2}}\Big)\d y .
\end{equation}

\begin{prop}
\label{prop:scalar-deficit}
The number $C_{\mathrm{sc}}$ belongs to $(0,\infty)$, and for $s = d = 1$ and $x = (1)$, so that $Z_R = Y_1$ and $\Nf(x) = 1$, we have
\[
\lim_{R \to \infty}R\bigg(\frac{c_*}{2}-\frac{2}{3R}\tau_R(|Y_1|)\bigg) = \frac{2}{3}C_{\mathrm{sc}} .
\]
\end{prop}

\begin{proof}
We have $\Nf(x) = p(x) = 1$, since the only positive $1 \times 1$ matrix $A$ with $\Tr(A^2) = 1$ is $A = 1$.

\emph{Step 1: reduction to a scalar equation.} Fix $R > 0$ and put $\eps \ov{\mathrm{def}}{=} \e^{-\frac{3R}{4}}$, so that $L = \tfrac{3R}{4}$, and let $\sigma$ be the measure \eqref{eq:constants} with this cutoff. By Lemma~\ref{lem:window-system} with $m_0 = 1$, the system $(\cal{B}_R,\iota_R,E_R,Y_1)$ is a $\sigma$-semicircular system with one variable and trace $\tau_R$. We apply Lemmas~\ref{lem:dyson} and \ref{lem:fx} with $s = d = 1$ and $y = (1)$, so that $Z = Y_1$ and $\Phi_y = \Phi_y^* = \Id_{\Cbb}$. For $a > 0$, the numbers $P_a,Q_a \geq 0$ satisfy $P_a = a^{-2}F(Q_a)$ and $Q_a = a^{-2}F(P_a)$ by \eqref{eq:dyson}, and $f_y(a) = Q_aF(Q_a)$ by \eqref{eq:fx-formula}, where $F(q) = \int_{\R}\tfrac{t}{1+tq}\d\sigma(t)$ for $q \geq 0$. The function $q \mapsto qF(q) = \int_{\R}\tfrac{tq}{1+tq}\d\sigma(t)$ is strictly increasing on $[0,\infty)$. Since $P_aF(P_a) = a^{-2}F(Q_a)F(P_a) = Q_aF(Q_a)$, we obtain $P_a = Q_a$. We denote this number by $q_a$. Then $a^2q_a = F(q_a)$, and $q_a > 0$ since $F(0) = \int t\d\sigma(t) > 0$. The function $q \mapsto \tfrac{F(q)}{q}$ is continuous and strictly decreasing on $(0,\infty)$, since $F$ is nonincreasing, it tends to $\infty$ as $q \to 0^+$, and it tends to $0$ as $q \to \infty$, since $F(q) \leq \tfrac{M}{q}$. Hence $q_a$ is the unique solution $q > 0$ of $\tfrac{F(q)}{q} = a^2$, and the map $a \mapsto q_a$ is a decreasing homeomorphism of $(0,\infty)$ onto itself, whose inverse is
\[
\alpha \co (0,\infty) \to (0,\infty) ,\quad q \mapsto \bigg(\frac{F(q)}{q}\bigg)^{\frac{1}{2}} .
\]
By \eqref{eq:F}, $F(q) = \int_\eps^{\frac{1}{\eps}}t^{-\frac{2}{3}}(1+tq)^{-1}\d t$, which is continuously differentiable on $(0,\infty)$ with $F'(q) = -\int_\eps^{\frac{1}{\eps}}t^{\frac{1}{3}}(1+tq)^{-2}\d t < 0$, by differentiation under the integral sign on the compact interval $[\eps,\tfrac{1}{\eps}]$. Hence $\alpha$ is continuously differentiable.

\emph{Step 2: an integral formula.} By \eqref{eq:modulus-integral}, $\tau_R(|Y_1|) = \tfrac{2}{\pi}\int_0^\infty q_aF(q_a)\d a$. Let $0 < \delta < 1$. The change of variables $a = \alpha(q)$ on the interval $[\delta,\tfrac{1}{\delta}]$ of the variable $q$ gives
\[
\int_{\alpha(1/\delta)}^{\alpha(\delta)}q_aF(q_a)\d a = \int_\delta^{\frac{1}{\delta}}qF(q)\big(-\alpha'(q)\big)\d q .
\]
From $\alpha = F^{\frac{1}{2}}q^{-\frac{1}{2}}$ and $(F^{\frac{3}{2}})' = \tfrac{3}{2}F^{\frac{1}{2}}F'$, we obtain
\[
qF(q)\big(-\alpha'(q)\big) = \frac{1}{2}q^{-\frac{1}{2}}F(q)^{\frac{3}{2}}-\frac{1}{2}q^{\frac{1}{2}}F(q)^{\frac{1}{2}}F'(q) = \frac{1}{2}q^{-\frac{1}{2}}F(q)^{\frac{3}{2}}-\frac{1}{3}q^{\frac{1}{2}}\big(F^{\frac{3}{2}}\big)'(q) .
\]
An integration by parts gives
\[
\int_\delta^{\frac{1}{\delta}}q^{\frac{1}{2}}\big(F^{\frac{3}{2}}\big)'(q)\d q = \Big[q^{\frac{1}{2}}F(q)^{\frac{3}{2}}\Big]_\delta^{\frac{1}{\delta}}-\frac{1}{2}\int_\delta^{\frac{1}{\delta}}q^{-\frac{1}{2}}F(q)^{\frac{3}{2}}\d q .
\]
Since $0 < F(q) \leq \min\{F(0),\tfrac{M}{q}\}$, the boundary term is bounded in modulus by $\delta^{\frac{1}{2}}F(0)^{\frac{3}{2}}+\delta^{-\frac{1}{2}}(M\delta)^{\frac{3}{2}}$, which tends to $0$ as $\delta \to 0^+$, and the function $q \mapsto q^{-\frac{1}{2}}F(q)^{\frac{3}{2}}$, bounded by $q^{-\frac{1}{2}}F(0)^{\frac{3}{2}}$ and by $M^{\frac{3}{2}}q^{-2}$, is integrable on $(0,\infty)$. Letting $\delta \to 0^+$, and using the monotone convergence theorem on the left-hand side, since $\alpha(\tfrac{1}{\delta}) \to 0$ and $\alpha(\delta) \to \infty$, we obtain
\begin{equation}
\label{eq:scalar-integral}
\tau_R(|Y_1|) = \frac{2}{\pi}\bigg(\frac{1}{2}+\frac{1}{6}\bigg)\int_0^\infty q^{-\frac{1}{2}}F(q)^{\frac{3}{2}}\d q = \frac{4}{3\pi}\int_0^\infty q^{-\frac{1}{2}}F(q)^{\frac{3}{2}}\d q .
\end{equation}

\emph{Step 3: a translation-invariant form.} Let $x \in \R$. The substitution $t = \e^{v-x}$, for which $t^{-\frac{2}{3}}\d t = \e^{\frac{v-x}{3}}\d v$ and $1+t\e^{x} = 1+\e^{v}$, gives
\[
F(\e^{x}) = \e^{-\frac{x}{3}}\int_{x-L}^{x+L}\frac{\e^{\frac{v}{3}}}{1+\e^{v}}\d v = \kappa\e^{-\frac{x}{3}}W_L(x) ,
\quad
W_L(x) \ov{\mathrm{def}}{=} \mathsf{P}(x+L)-\mathsf{P}(x-L) \in [0,1] .
\]
With the substitution $q = \e^{x}$ in \eqref{eq:scalar-integral}, we obtain $\tau_R(|Y_1|) = \tfrac{4\kappa^{\frac{3}{2}}}{3\pi}\int_{\R}W_L(x)^{\frac{3}{2}}\d x$. By the Tonelli theorem,
\[
\int_{\R}W_L(x)\d x = \int_{\R}\int_{\R}\one_{(x-L,x+L]}(v)\d\mathsf{P}(v)\d x = \int_{\R}2L\d\mathsf{P}(v) = 2L .
\]
Since $c_*L = \tfrac{8\kappa^{\frac{3}{2}}}{3\pi}L = \tfrac{4\kappa^{\frac{3}{2}}}{3\pi} \cdot 2L$ by \eqref{eq:constants}, we obtain, with $g(z) \ov{\mathrm{def}}{=} z-z^{\frac{3}{2}}$ for $z \in [0,1]$,
\begin{equation}
\label{eq:scalar-deficit}
c_*L-\tau_R(|Y_1|) = \frac{4\kappa^{\frac{3}{2}}}{3\pi}\int_{\R}g\big(W_L(x)\big)\d x .
\end{equation}

\emph{Step 4: the limit.} For $z \in [0,1]$ we have $g(z) = z(1-z^{\frac{1}{2}}) \leq z$ and $g(z) = \tfrac{z(1-z)}{1+z^{\frac{1}{2}}} \leq 1-z$, so that $0 \leq g(z) \leq \min\{z,1-z\}$. The function $h(v) \ov{\mathrm{def}}{=} \tfrac{\e^{\frac{v}{3}}}{1+\e^{v}}$ satisfies $h(v) \leq \e^{\frac{v}{3}}$ and $h(v) \leq \e^{-\frac{2v}{3}}$, so that
\begin{equation}
\label{eq:P-tails}
\mathsf{P}(y) \leq \frac{3}{\kappa}\e^{\frac{y}{3}} ,
\quad
1-\mathsf{P}(y) \leq \frac{3}{2\kappa}\e^{-\frac{2y}{3}} ,
\quad y \in \R .
\end{equation}
We split the integral in \eqref{eq:scalar-deficit} at $0$ and we substitute $x = y-L$ on $(-\infty,0]$ and $x = y+L$ on $[0,\infty)$:
\[
\int_{\R}g\big(W_L(x)\big)\d x = \int_{\R}\one_{(-\infty,L]}(y)g\big(\mathsf{P}(y)-\mathsf{P}(y-2L)\big)\d y+\int_{\R}\one_{[-L,\infty)}(y)g\big(\mathsf{P}(y+2L)-\mathsf{P}(y)\big)\d y .
\]
In the first integral, the integrand is at most $\mathsf{P}(y)$ for $y \leq 0$, and at most $1-\mathsf{P}(y)+\mathsf{P}(y-2L) \leq 1-\mathsf{P}(y)+\mathsf{P}(-y)$ for $0 < y \leq L$, since then $y-2L \leq -y$. In the second integral, the integrand is at most $\mathsf{P}(y+2L)-\mathsf{P}(y) \leq 1-\mathsf{P}(y)$ for $y \geq 0$, and at most $1-\mathsf{P}(y+2L)+\mathsf{P}(y) \leq 1-\mathsf{P}(-y)+\mathsf{P}(y)$ for $-L \leq y < 0$, since then $y+2L \geq -y$. By \eqref{eq:P-tails}, these bounds, which do not depend on $L$, are integrable on $\R$. For fixed $y$, we have $\mathsf{P}(y-2L) \to 0$ and $\mathsf{P}(y+2L) \to 1$ as $L \to \infty$, and $g$ is continuous. By the dominated convergence theorem,
\[
\lim_{L \to \infty}\int_{\R}g\big(W_L(x)\big)\d x = \int_{\R}\Big(g\big(\mathsf{P}(y)\big)+g\big(1-\mathsf{P}(y)\big)\Big)\d y = \int_{\R}\Big(1-\mathsf{P}(y)^{\frac{3}{2}}-\big(1-\mathsf{P}(y)\big)^{\frac{3}{2}}\Big)\d y .
\]
With \eqref{eq:scalar-deficit}, we obtain $c_*L-\tau_R(|Y_1|) \to C_{\mathrm{sc}}$ as $R \to \infty$. Since $L = \tfrac{3R}{4}$, we have $\tfrac{c_*}{2}-\tfrac{2}{3R}\tau_R(|Y_1|) = \tfrac{2}{3R}(c_*L-\tau_R(|Y_1|))$, which gives the limit of the proposition. Finally, the integrand in \eqref{eq:Csc} is bounded by $2\min\{\mathsf{P},1-\mathsf{P}\}$, hence integrable by \eqref{eq:P-tails}, and it is positive, since $\mathsf{P}(y) \in (0,1)$ and $z^{\frac{3}{2}}+(1-z)^{\frac{3}{2}} < z+(1-z) = 1$ for $z \in (0,1)$. Thus $0 < C_{\mathrm{sc}} < \infty$.
\end{proof}

\emph{An exponential bound for the remainder.} The convergence in Step 4 of the proof of Proposition~\ref{prop:scalar-deficit} is exponentially fast. For $z \in (0,1)$ we have $g'(z) = 1-\tfrac{3}{2}z^{\frac{1}{2}} \in [-\tfrac{1}{2},1]$, so that $|g(z)-g(z')| \leq |z-z'|$ for $z,z' \in [0,1]$. We write $\int_{\R}g(\mathsf{P}(y))\d y = \int_{-\infty}^{L}g(\mathsf{P}(y))\d y+\int_{L}^{\infty}g(\mathsf{P}(y))\d y$ and $\int_{\R}g(1-\mathsf{P}(y))\d y = \int_{-L}^{\infty}g(1-\mathsf{P}(y))\d y+\int_{-\infty}^{-L}g(1-\mathsf{P}(y))\d y$, and we compare with the two integrals of Step 4 term by term. We use $|g(\mathsf{P}(y)-\mathsf{P}(y-2L))-g(\mathsf{P}(y))| \leq \mathsf{P}(y-2L)$, and, since $\mathsf{P}(y+2L)-\mathsf{P}(y) = (1-\mathsf{P}(y))-(1-\mathsf{P}(y+2L))$, also $|g(\mathsf{P}(y+2L)-\mathsf{P}(y))-g(1-\mathsf{P}(y))| \leq 1-\mathsf{P}(y+2L)$. With the bounds $0 \leq g(z) \leq \min\{z,1-z\}$, which give $g(\mathsf{P}(y)) \leq 1-\mathsf{P}(y)$ and $g(1-\mathsf{P}(y)) \leq \mathsf{P}(y)$, and the substitutions $u = y-2L$ and $u = y+2L$, we obtain
\begin{align*}
\MoveEqLeft
\bigg|\int_{\R}g\big(W_L(x)\big)\d x-\int_{\R}\Big(g\big(\mathsf{P}(y)\big)+g\big(1-\mathsf{P}(y)\big)\Big)\d y\bigg| \\
&\leq \int_{-\infty}^{L}\mathsf{P}(y-2L)\d y+\int_{L}^{\infty}g\big(\mathsf{P}(y)\big)\d y
+\int_{-L}^{\infty}\big(1-\mathsf{P}(y+2L)\big)\d y+\int_{-\infty}^{-L}g\big(1-\mathsf{P}(y)\big)\d y \\
&\leq 2\int_{-\infty}^{-L}\mathsf{P}(u)\d u+2\int_{L}^{\infty}\big(1-\mathsf{P}(u)\big)\d u .
\end{align*}
By \eqref{eq:P-tails}, we have
\[
\int_{-\infty}^{-L}\mathsf{P}(u)\d u \leq \frac{3}{\kappa}\int_{-\infty}^{-L}\e^{\frac{u}{3}}\d u = \frac{9}{\kappa}\e^{-\frac{L}{3}} ,
\quad
\int_{L}^{\infty}\big(1-\mathsf{P}(u)\big)\d u \leq \frac{3}{2\kappa}\int_{L}^{\infty}\e^{-\frac{2u}{3}}\d u = \frac{9}{4\kappa}\e^{-\frac{2L}{3}} .
\]
Since $\e^{-\frac{2L}{3}} \leq \e^{-\frac{L}{3}}$, and since $g(\mathsf{P})+g(1-\mathsf{P}) = 1-\mathsf{P}^{\frac{3}{2}}-(1-\mathsf{P})^{\frac{3}{2}}$, we obtain with \eqref{eq:scalar-deficit} and \eqref{eq:Csc}
\[
\big|c_*L-\tau_R(|Y_1|)-C_{\mathrm{sc}}\big|
\leq \frac{4\kappa^{\frac{3}{2}}}{3\pi}\bigg(\frac{18}{\kappa}+\frac{9}{2\kappa}\bigg)\e^{-\frac{L}{3}}
= \frac{4\kappa^{\frac{3}{2}}}{3\pi}\cdot\frac{45}{2\kappa}\e^{-\frac{L}{3}}
= \frac{30\sqrt{\kappa}}{\pi}\e^{-\frac{R}{4}} ,
\]
since $L = \tfrac{3R}{4}$. Since $R(\tfrac{c_*}{2}-\tfrac{2}{3R}\tau_R(|Y_1|)) = \tfrac{2}{3}(c_*L-\tau_R(|Y_1|))$, as in Step 4, we conclude that
\[
\bigg|R\bigg(\frac{c_*}{2}-\frac{2}{3R}\tau_R(|Y_1|)\bigg)-\frac{2}{3}C_{\mathrm{sc}}\bigg| \leq \frac{20\sqrt{\kappa}}{\pi}\e^{-\frac{R}{4}} ,\quad R > 0 .
\]
In particular the error $o(\tfrac{1}{R})$ announced before Proposition~\ref{prop:scalar-deficit} is at most $\tfrac{20\sqrt{\kappa}}{\pi R}\e^{-\frac{R}{4}}$. This bound is not used in the paper.

A numerical quadrature gives $C_{\mathrm{sc}} \approx 7.0013$ and $\tfrac{2}{3}C_{\mathrm{sc}} \approx 4.6675$, to be compared with $c_\sharp \approx 9.6446$. These approximate values are not used in the paper. Proposition~\ref{prop:scalar-deficit} shows that the deficit of Corollary~\ref{cor:window-rate} is of exact order $\tfrac{1}{R}$ for $x = (1)$, so that the order $\tfrac{1}{R}$ cannot be improved for these windows with this normalization, and that the best constant in Corollary~\ref{cor:window-rate} lies in the interval $[\tfrac{2}{3}C_{\mathrm{sc}},c_\sharp]$.
This argument neither determines the best matrix constant nor bounds the error of a different approximation procedure from below.

\subsection{Transfers and a rigidity remark}

\begin{cor}
\label{cor:explicit-transfer}
\begin{enumerate}
\item If a von Neumann algebra $\cal{N}$ contains a copy of $\cal{P}_m$ with a normal conditional expectation onto it, then $\OH_m$ embeds completely isometrically into $\cal{N}_*$.
\item Let $(V_t)$ be a strongly continuous orthogonal representation of $\R$ on a separable real Hilbert space which contains the translations on $\L^2(\R,E_m^\R)$ as a direct summand. Then $\OH_m$ embeds completely isometrically into the predual of the free Araki--Woods algebra of $(V_t)$.
\end{enumerate}
\end{cor}

\begin{proof}
1. This follows from Theorem~\ref{thm:explicit} and Lemma~\ref{lem:cond-exp}. In more detail, let $\cal{Q} \subset \cal{N}$ be the copy, let $\alpha \co \cal{P}_m \to \cal{Q}$ be a $*$-isomorphism and let $F \co \cal{N} \to \cal{Q}$ be a normal conditional expectation. The $*$-isomorphisms $\alpha$ and $\alpha^{-1}$ are normal, since they preserve the order, hence the suprema of bounded increasing nets of selfadjoint elements. They are unital completely positive, so that their preadjoints are complete contractions, as recalled for normal unital completely positive maps in Section~\ref{sec:prelim}. Hence $\chi \mapsto \chi \circ \alpha^{-1}$ is a complete isometry from $(\cal{P}_m)_*$ onto $\cal{Q}_*$, with the completely contractive inverse $\chi' \mapsto \chi' \circ \alpha$. By Theorem~\ref{thm:explicit}, the map $e_j \mapsto \tfrac{2}{c_*}\rho_j \circ \alpha^{-1}$ is a complete isometry from $\OH_m$ into $\cal{Q}_*$. Lemma~\ref{lem:cond-exp}, applied to $F$, shows that $e_j \mapsto \tfrac{2}{c_*}\rho_j \circ \alpha^{-1} \circ F$ is a complete isometry from $\OH_m$ into $\cal{N}_*$.

2. Write the representation as the orthogonal direct sum of the translations on $\L^2(\R,E_m^\R)$ and of a second representation $(V'_t)$. By \cite[Theorem 2.11 p.~339]{Shl97} and \cite[Proposition 2.3 p.~937-10]{Vae04}, the free Araki--Woods algebra of $(V_t)$ with its free quasi-free state $\psi$ is the free product of $(\cal{P}_m,\varphi)$ and of the free Araki--Woods algebra of $(V'_t)$ with its free quasi-free state, the copy of $\cal{P}_m$ being generated by the fields of the vectors of the first summand. By \eqref{eq:Shl-modular}, $\Delta_\psi^{\i t}$ is the second quantization of $V_{-t}$, so that $\sigma_t^\psi(S(v)) = S(V_{-t}v)$ for $v$ in the real subspace. Since $V_{-t}$ preserves the summand $\L^2(\R,E_m^\R)$, the copy of $\cal{P}_m$ is globally invariant under $\sigma^\psi$. By Takesaki's theorem \cite[p.~309]{Tak72}, there is a normal conditional expectation onto $\cal{P}_m$, and the first part applies, with $\alpha$ the state-preserving isomorphism of $(\cal{P}_m,\varphi)$ onto this copy given by the free product decomposition.
\end{proof}

The second part of Corollary~\ref{cor:explicit-transfer} requires a summand of multiplicity $m$ to embed $\OH_m$. The following observation shows that a trivial summand can replace the multiplicity. We use the free product decomposition \cite[Proposition 2.3 p.~937-10]{Vae04} as in the proof of Corollary~\ref{cor:explicit-transfer}.

\begin{prop}
\label{prop:atom}
Let $(V_t)$ be a strongly continuous orthogonal representation of $\R$ on a separable real Hilbert space $H_\R$ which is the orthogonal direct sum of the translations on $\L^2(\R,\R)$ and of a representation $(V'_t)$ admitting a nonzero fixed vector. Let $\cal{M}$ be the free Araki--Woods algebra of $(V_t)$ and $\psi$ its free quasi-free state. Then $\cal{M}$ contains a von Neumann subalgebra $\cal{Q}$ such that $(\cal{Q},\psi|_{\cal{Q}})$ is isomorphic to $(\cal{P}_\infty,\varphi)$, with a normal conditional expectation $\cal{M} \to \cal{Q}$ preserving $\psi$. Consequently, $\OH$ embeds completely isometrically into $\cal{M}_*$.
\end{prop}

\begin{proof}
\emph{Step 1: a Haar unitary in the centralizer.} Let $v$ be a fixed unit vector of $(V'_t)$, and let $H'_\R$ be the orthogonal complement of $\R v$ in the space of $(V'_t)$, which is invariant since $V'_t$ is orthogonal. Let $\cal{P}$, $\cal{A}$ and $\cal{M}'$ be the von Neumann subalgebras of $\cal{M}$ generated by the fields of the vectors of the three summands $\L^2(\R,\R)$, $\R v$ and $H'_\R$. In this proof, $\cal{P}$ denotes this subalgebra, which is a copy of $(\cal{P}_1,\varphi)$ with the restriction of $\psi$ by the free product decomposition recalled in the next sentence, and not the algebra $\cal{P}_m$ fixed after Theorem~\ref{thm:explicit}. By \cite[Theorem 2.11 p.~339]{Shl97} and \cite[Proposition 2.3 p.~937-10]{Vae04}, $(\cal{M},\psi)$ is the free product of these three algebras with the restrictions of $\psi$. In particular $\cal{P}$ and $\cal{A}$ are free in $(\cal{M},\psi)$. The algebra $\cal{A} = \W^*(S(v))$ is abelian. The vacuum moment $\psi(S(v)^k)$ is the number of words of length $k$ in $\ell(v)$ and $\ell(v)^*$ which map $\Omega$ to a multiple of $\Omega$ without annihilating it, since $\ell(v)^*\ell(v) = 1$ and $\ell(v)^*\Omega = 0$. This is the number of Dyck paths of length $k$, that is $0$ for odd $k$ and the Catalan number $C_{\frac{k}{2}}$ for even $k$, which is the $k$th moment of the semicircle law $\mu_{\mathrm{sc}}$ on $[-2,2]$ \cite[p.~23]{MS17}. Since a compactly supported measure is determined by its moments, the distribution of $S(v)$ for $\psi$ is $\mu_{\mathrm{sc}}$. Let $F_{\mathrm{sc}}$ be the distribution function of $\mu_{\mathrm{sc}}$, which is continuous since $\mu_{\mathrm{sc}}$ has no atom, and put $u \ov{\mathrm{def}}{=} \e^{2\pi\i F_{\mathrm{sc}}(S(v))} \in \cal{A}$. The image of $\mu_{\mathrm{sc}}$ under $F_{\mathrm{sc}}$ is the Lebesgue measure on $[0,1]$, so that $\psi(u^k) = \int_0^1\e^{2\pi\i kr}\d r = 0$ for any integer $k \neq 0$. Moreover $\sigma_t^\psi(S(v)) = S(V_{-t}v) = S(v)$ for $t \in \R$ by Subsection~\ref{subsec:faw}, so that $\cal{A}$, hence $u$, belongs to the centralizer of $\psi$.

\emph{Step 2: freeness of the conjugates.} For $k \in \Z$ put $\cal{P}^{(k)} \ov{\mathrm{def}}{=} u^k\cal{P}u^{-k}$. Since $u$ belongs to the centralizer, we have $\psi(u^kau^{-k}) = \psi(au^{-k}u^k) = \psi(a)$ for $a \in \cal{M}$ by \cite[2.21(2) p.~27]{Str}, so that $\mathrm{Ad}(u^k)$ is a state-preserving isomorphism of $(\cal{P},\psi|_{\cal{P}})$ onto $(\cal{P}^{(k)},\psi|_{\cal{P}^{(k)}})$. We claim that the family $(\cal{P}^{(k)})_{k \in \Z}$ is free in $(\cal{M},\psi)$. Let $n \geq 1$, let $k_1,\ldots,k_n \in \Z$ with $k_i \neq k_{i+1}$ for $1 \leq i < n$, and let $a_1,\ldots,a_n \in \cal{P}$ with $\psi(a_i) = 0$. The centered elements of $\cal{P}^{(k_i)}$ are exactly the elements $u^{k_i}a_iu^{-k_i}$ with such $a_i$. Using again that $u^{k_1}$ belongs to the centralizer, we obtain
\[
\psi\big(u^{k_1}a_1u^{-k_1}u^{k_2}a_2u^{-k_2}\cdots u^{k_n}a_nu^{-k_n}\big)
= \psi\big(a_1u^{k_2-k_1}a_2u^{k_3-k_2}\cdots a_nu^{k_1-k_n}\big) .
\]
For $n = 1$ the right-hand side is $\psi(a_1) = 0$. Suppose that $n \geq 2$. The exponents $k_{i+1}-k_i$, $1 \leq i < n$, are nonzero, so that the elements $u^{k_{i+1}-k_i}$ are centered elements of $\cal{A}$ by Step 1. If $k_1 \neq k_n$, the last factor $u^{k_1-k_n}$ is also a centered element of $\cal{A}$, and the right-hand side is the value of $\psi$ on an alternating product of centered elements of $\cal{P}$ and of $\cal{A}$, which vanishes by freeness. If $k_1 = k_n$, the last factor is $1$, and the product $a_1u^{k_2-k_1}a_2\cdots u^{k_n-k_{n-1}}a_n$ is again alternating and centered, so that its value vanishes. This proves the claim.

\emph{Step 3: identification with $\cal{P}_\infty$.} Let $\cal{Q}$ be the von Neumann algebra generated by the algebras $\cal{P}^{(k)}$, $k \in \Z$. We first record that the vacuum moments of fields only depend on inner products. Let $\eta_1,\ldots,\eta_p$ be vectors of the one-particle space of a free Araki--Woods algebra. Expanding $S(\eta_1)\cdots S(\eta_p)$ into words in the operators $\ell(\eta_i)$ and $\ell(\eta_i)^*$ and using the relations $\ell(\eta)^*\ell(\eta') = \la\eta',\eta\ra1$ and $\ell(\eta)^*\Omega = 0$ from the right, we see by induction on $p$ that each word maps $\Omega$ to a scalar multiple of a simple tensor of some of the vectors $\eta_i$, the scalar being a product of inner products $\la\eta_i,\eta_{i'}\ra$. Hence $\la S(\eta_1)\cdots S(\eta_p)\Omega,\Omega\ra$ is a universal polynomial in the inner products $\la\eta_i,\eta_{i'}\ra$, $1 \leq i,i' \leq p$.

Let $(\delta_k)_{k \in \Z}$ be the canonical orthonormal basis of $\ell^2_\R(\Z)$, and let $\cal{P}'_\infty$ be the free Araki--Woods algebra of the translations on $\L^2(\R,\ell^2_\R(\Z)) = \bigoplus_{k \in \Z}\L^2(\R,\R\delta_k)$, with its vacuum state $\varphi$. A relabelling of the basis gives $(\cal{P}'_\infty,\varphi) \simeq (\cal{P}_\infty,\varphi)$. Let $\cal{P}'^{(k)}$ be the von Neumann subalgebra of $\cal{P}'_\infty$ generated by the fields $S(\xi\delta_k)$, $\xi \in \L^2(\R,\R)$. By \cite[Theorem 2.11 p.~339]{Shl97} and \cite[Proposition 2.3 p.~937-10]{Vae04}, the family $(\cal{P}'^{(k)})_{k \in \Z}$ is free in $(\cal{P}'_\infty,\varphi)$. Let $\mathfrak{F}$ be the free unital $*$-algebra generated by selfadjoint symbols $x^{(k)}_\xi$, $k \in \Z$, $\xi \in \L^2(\R,\R)$, and let $\mathfrak{F}_k$ be its unital $*$-subalgebra generated by the symbols $x^{(k)}_\xi$, $\xi \in \L^2(\R,\R)$. Let $\Theta_1 \co \mathfrak{F} \to \cal{Q}$ and $\Theta_2 \co \mathfrak{F} \to \cal{P}'_\infty$ be the unital $*$-homomorphisms with
\[
\Theta_1\big(x^{(k)}_\xi\big) \ov{\mathrm{def}}{=} u^kS(\xi)u^{-k} ,
\quad
\Theta_2\big(x^{(k)}_\xi\big) \ov{\mathrm{def}}{=} S(\xi\delta_k) ,
\]
where in the first formula $\xi$ is regarded as a vector of the summand $\L^2(\R,\R)$ of $H_\R$. Consider the states $\omega_1 \ov{\mathrm{def}}{=} \psi \circ \Theta_1$ and $\omega_2 \ov{\mathrm{def}}{=} \varphi \circ \Theta_2$ on $\mathfrak{F}$. For $\xi_1,\ldots,\xi_p \in \L^2(\R,\R)$, we have $\omega_1(x^{(k)}_{\xi_1}\cdots x^{(k)}_{\xi_p}) = \psi(S(\xi_1)\cdots S(\xi_p))$, since $u$ belongs to the centralizer, and $\omega_2(x^{(k)}_{\xi_1}\cdots x^{(k)}_{\xi_p}) = \varphi(S(\xi_1\delta_k)\cdots S(\xi_p\delta_k))$. The inner products of the vectors $\xi_i$ in the one-particle space of $(V_t)$ and of the vectors $\xi_i\delta_k$ in the one-particle space of the translations on $\L^2(\R,\ell^2_\R(\Z))$ coincide, since in both cases they are given by the formula of Subsection~\ref{subsec:faw} for the translations on $\L^2(\R,\R)$. By the preceding paragraph, $\omega_1$ and $\omega_2$ coincide on each $\mathfrak{F}_k$. Moreover the subalgebras $\mathfrak{F}_k$, $k \in \Z$, are free in $(\mathfrak{F},\omega_1)$ and in $(\mathfrak{F},\omega_2)$. Indeed, $\Theta_1(\mathfrak{F}_k) \subset \cal{P}^{(k)}$ and $\Theta_2(\mathfrak{F}_k) \subset \cal{P}'^{(k)}$, so that an alternating product of $\omega_i$-centered elements of the algebras $\mathfrak{F}_k$ is mapped by $\Theta_i$ to an alternating product of centered elements of free subalgebras. By \cite[Proposition 13 p.~27]{MS17}, applied to the finitely many subalgebras $\mathfrak{F}_k$ involved in a given element of $\mathfrak{F}$, the restriction of a state to the algebra generated by free subalgebras is determined by its restrictions to these subalgebras. Hence $\omega_1 = \omega_2$. The algebra $\Theta_1(\mathfrak{F})$ generates $\cal{Q}$. The algebra $\Theta_2(\mathfrak{F})$ generates $\cal{P}'_\infty$, since the real span of the vectors $\xi\delta_k$ is dense in $\L^2(\R,\ell^2_\R(\Z))$, hence in the real subspace of the one-particle space, and since $\|S(\eta)\| \leq 2\|\eta\|$. The state $\psi$ is faithful on $\cal{M}$, hence on $\cal{Q}$. Lemma~\ref{lem:moments-iso}, applied to the GNS representations of $(\cal{Q},\psi|_{\cal{Q}})$ and of $(\cal{P}'_\infty,\varphi)$, which are faithful since the states are faithful, and normal by \cite[Proposition III.3.12 p.~136]{Tak1}, gives a normal $*$-isomorphism of $\cal{Q}$ onto $\cal{P}'_\infty$ which carries $\psi|_{\cal{Q}}$ to $\varphi$.

\emph{Step 4: the conditional expectation.} The algebra $\cal{P}$ is globally invariant under $\sigma^\psi$, since $\sigma_t^\psi(S(\xi)) = S(V_{-t}\xi)$ and $V_{-t}$ preserves the summand $\L^2(\R,\R)$. Since $u$ belongs to the centralizer, we have $\sigma_t^\psi(u^kau^{-k}) = u^k\sigma_t^\psi(a)u^{-k}$ for $a \in \cal{P}$. Hence each $\cal{P}^{(k)}$, and thus $\cal{Q}$, is globally invariant under $\sigma^\psi$. By Takesaki's theorem \cite[p.~309]{Tak72}, there is a normal conditional expectation $\cal{M} \to \cal{Q}$ preserving $\psi$. The last assertion follows from Theorem~\ref{thm:explicit} with $m = \infty$ and Corollary~\ref{cor:explicit-transfer}, part 1, applied with $\cal{N} = \cal{M}$ and with $\alpha$ the composition of the relabelling isomorphism $(\cal{P}_\infty,\varphi) \simeq (\cal{P}'_\infty,\varphi)$ of Step 3 and of the inverse of the isomorphism of $\cal{Q}$ onto $\cal{P}'_\infty$ obtained there.
\end{proof}

\begin{remark}
\label{rem:atom}
\normalfont
Let $\lambda$ be the Lebesgue measure on $\R$ and $\delta_0$ the Dirac measure at $0$. In the measure notation of \cite[Theorem 1]{Shl03} and \cite[Corollary D p.~3]{HSV}, the free Araki--Woods factors $\Gamma(\lambda+\delta_0,1)''$ and $\Gamma(\lambda+\delta_0,2)''$ are associated with representations whose absolutely continuous part has multiplicity $1$, respectively $2$, and is the translation representation on $\L^2(\R,\R)$, respectively $\L^2(\R,\R^2)$, after a Fourier transform, and whose trivial part has dimension $1$, respectively $2$. These two factors are not isomorphic by \cite[Theorem 1(a) p.~2]{Shl03}, see also \cite[Corollary D p.~3]{HSV}. The published proof is the one of \cite{HSV} just cited: the preprint \cite{Shl03}, in which this result was first obtained, was not published separately and was incorporated into \cite{HSV}, see \cite[p.~4]{HSV}. Proposition~\ref{prop:atom} applies to both of them, so that their preduals contain $\OH$ completely isometrically. For the second one, Corollary~\ref{cor:explicit-transfer}, part 2, already gives $\OH_2$. Thus the presence of a completely isometric copy of $\OH$ does not distinguish them. Proposition~\ref{prop:atom} gives an inclusion with conditional expectation, not an isomorphism. For these two factors, see also \cite[Proposition~3.10]{ArhB}. The case of the factor $\cal{P}_1$ itself, without trivial summand, is treated in the companion paper \cite{ArhB}, where it is shown that $(\cal{P}_1,\varphi) \simeq (\cal{P}_\infty,\varphi)$ \cite[Theorem~4.4]{ArhB}, by a construction on the full Fock space which does not use an identification of continuous cores, see Remark~\ref{rem:P1} below. This result is not used in the proofs of the present paper.
\end{remark}

\begin{remark}
\label{rem:kernel-rigidity}
\normalfont
The covariance used above imposes a restriction on this construction. For an arbitrary free Araki--Woods representation let $D_1$ be the one-particle logarithm of the modular operator. Suppose that $d$ one-particle vectors $\xi_1,\ldots,\xi_d$ at width $R$ give exactly the contraction identities \eqref{eq:contraction} for every bounded Borel function $w$ on $I$, extended by zero, simultaneously for all pairs $(j,k)$. Put $\mu_{jk}(F) \ov{\mathrm{def}}{=} \la\one_F(D_1)\xi_k,\xi_j\ra$ for Borel sets $F$. The spectral theorem on the added particle replaces $\delta_{jk}\tfrac{3}{2}\e^{-\frac{u}{2}}\d u$ by $\d\mu_{jk}(u)$ in the calculation of Step 2 of the proof of Lemma~\ref{lem:window-system}. Testing on the vacuum fibres with $\e^{-z}$ times the indicator functions of $I \cap (a,b]$ with $a,b \in \mathbb{Q}$ and $a < b$, and dividing by $\e^{y}$, one obtains the equality of the two measures restricted to $I-y$ for almost every $y \in I$, outside a common null set. Since for $u \in (-R,R)$ the set of $y \in I$ with $u \in I-y$ has measure $R-|u| > 0$, countably many of these intervals, taken outside the null set, have interiors covering $(-R,R)$, and we obtain
\[
\d\mu_{jk}(u) = \delta_{jk}\frac{3}{2}\e^{-\frac{u}{2}}\d u\quad\text{on } (-R,R) .
\]
In particular a purely atomic one-particle spectrum cannot work. A simple Lebesgue spectrum cannot work for $d \geq 2$ either, since the matrix of densities of the $\mu_{jk}$ would have rank at most one almost everywhere. This argument concerns the equality of the prescribed covariance maps. It does not show that an arbitrary complete isometry must induce these maps.
\end{remark}



\section{Factors of each type III and the factors \texorpdfstring{$T_\lambda$}{T lambda}}
\label{sec:types}

In this section $m \in \{1,2,\ldots\} \cup \{\infty\}$ is fixed, $\cal{P} = \cal{P}_m$ is the free Araki--Woods factor of Section~\ref{sec:explicit}, $\varphi$ is its vacuum state and $\sigma_t \ov{\mathrm{def}}{=} \sigma_t^\varphi$. Recall from Lemma~\ref{lem:fourier} that $\sigma_t(S(\xi)) = S(\e^{\i tu}\xi)$ for $\xi \in K_m$ and $t \in \R$.

Since the functionals $\rho_j$ of Theorem~\ref{thm:explicit} are normal, the complete isometry of Theorem~\ref{thm:explicit} can be transported along normal conditional expectations (Lemma~\ref{lem:cond-exp}). We apply this to the crossed products of $\cal{P}$ by countable subgroups of the modular group, whose structure is known by the work of Houdayer and Trom \cite{HT21}, and we obtain factors of each type $\mathrm{III}_\lambda$, $0 \leq \lambda \leq 1$, whose preduals contain $\OH$ completely isometrically (Theorem~\ref{thm:types}). For a cyclic subgroup $t_0\Z$, we give a direct proof that the crossed product is Shlyakhtenko's factor $T_\lambda$ (Theorem~\ref{thm:periodic}). The idea is to fold the real line of frequencies onto the circle $\R/\gamma\Z$, where $\gamma = |\log\lambda|$: a frequency $u$ is written $u = n\gamma+s-t$ with $n \in \Z$ and $s,t \in [0,\gamma)$, the integer $n$ is carried by an eigenvector of the almost periodic representation of frequency $n\gamma$, and the variables $s$ and $t$ are carried by a diffuse abelian algebra which plays the role of the crossed product unitary. This gives explicit normal functionals realizing $\OH$ in the predual of $T_\lambda$ (Corollary~\ref{cor:periodic-explicit}).

\subsection{Crossed products by the modular group}

Let $G$ be a countable subgroup of $\R$, equipped with the discrete topology. We denote by $\cal{N}_G \ov{\mathrm{def}}{=} \cal{P} \rtimes_{\sigma|_G} G$ the crossed product \cite[Section 22.1 p.~313]{Str}, which acts on $\F(H) \ot \ell^2(G)$ and is generated by a copy $\pi_\sigma(\cal{P})$ of $\cal{P}$ and by unitaries $u_g$, $g \in G$, with $u_g\pi_\sigma(a)u_g^* = \pi_\sigma(\sigma_g(a))$ for $a \in \cal{P}$ and $g \in G$. By \cite[Section 22.2 p.~315]{Str}, there is a faithful normal conditional expectation $E \co \cal{N}_G \to \pi_\sigma(\cal{P})$ with $E(u_g) = 0$ for $g \neq 0$. For $G = \{0\}$ we have $\cal{N}_G = \pi_\sigma(\cal{P}) \simeq \cal{P}$ and $E = \Id$.

\begin{thm}
\label{thm:types}
Let $G$ be a countable subgroup of $\R$.
\begin{enumerate}
\item The crossed product $\cal{N}_G$ is a factor with separable predual and $T(\cal{N}_G) = G$. It is of type $\mathrm{III}_1$ if $G = \{0\}$, of type $\mathrm{III}_\lambda$ if $G = \tfrac{2\pi}{|\log\lambda|}\Z$ with $0 < \lambda < 1$, and of type $\mathrm{III}_0$ if $G$ is dense in $\R$. In all cases
\begin{equation}
\label{eq:ST}
S(\cal{N}_G) \cap (0,\infty) = \big\{\e^{u} : u \in \R,\ \e^{\i gu} = 1 \text{ for any } g \in G\big\} .
\end{equation}
\item The linear map $e_j \mapsto \tfrac{2}{c_*}\rho_j \circ \pi_\sigma^{-1} \circ E$, $1 \leq j \leq m$, is a complete isometry from $\OH_m$ into $(\cal{N}_G)_*$.
\item If $m \geq 2$, the factor $\cal{N}_G$ is not injective.
\end{enumerate}
\end{thm}

\begin{proof}
1. The algebra $\cal{N}_G$ acts on the separable Hilbert space $\F(H) \ot \ell^2(G)$, hence has separable predual. By \eqref{eq:Shl-modular}, $\Delta^{\i t}$ is the second quantization of $U_{-t}$, so that $\sigma_g$ is the free Bogoljubov automorphism of $\cal{P}$ associated with the orthogonal transformation $\pi_g \ov{\mathrm{def}}{=} U_{-g}$ of $\L^2(\R,E_m^\R)$. The orthogonal representation $\pi \co G \to O(\L^2(\R,E_m^\R))$ commutes with $(U_t)$, and $\cal{N}_G$ is the extension $\Gamma(U,\pi)''$ of \cite[p.~475]{HT21}. The real Hilbert space $\L^2(\R,E_m^\R)$ has dimension at least $2$. Since $G$ is abelian, its FC-radical is $G$ and its center is $G$. For $g \neq 0$, the translation $\pi_g$ is not the identity. By \cite[Theorem A(i) p.~476]{HT21}, $\cal{N}_G$ is a factor, and by \cite[Theorem A(ii) p.~476]{HT21},
\[
T(\cal{N}_G) = \{t \in \R : U_t = \pi_g \text{ for some } g \in G\} = \{t \in \R : U_t = U_{-g} \text{ for some } g \in G\} = -G = G ,
\]
since $U_t = U_s$ only for $t = s$. A countable subgroup $G$ of $\R$ is either $\{0\}$, or cyclic and nonzero, or dense. Indeed, a nonzero closed subgroup of $\R$ is either of the form $c\Z$ with $c > 0$ or equal to $\R$. If $\ovl{G} = c\Z$, then $G$ is a nonzero subgroup of $c\Z$, hence cyclic, and $G = \tfrac{2\pi}{|\log\lambda|}\Z$ for a unique $0 < \lambda < 1$. If $\ovl{G} = \R$, then $G$ is dense. By \cite[Theorem A(iii) p.~476]{HT21}, $\cal{N}_G$ is of type $\mathrm{III}_1$ if $G = \{0\}$, of type $\mathrm{III}_\lambda$ if $G = \tfrac{2\pi}{|\log\lambda|}\Z$, and of type $\mathrm{III}_0$ if $G$ is countable and dense. By the definition of the types \cite[28.11 p.~383]{Str}, the set $S(\cal{N}_G) \cap (0,\infty)$ equals $(0,\infty)$, $\{\lambda^k : k \in \Z\}$ and $\{1\}$ in these three cases. We compare with the right-hand side of \eqref{eq:ST}. If $G = \{0\}$, it is $(0,\infty)$. If $G = t_0\Z$ with $t_0 = \tfrac{2\pi}{|\log\lambda|}$, the condition $\e^{\i t_0ku} = 1$ for any $k \in \Z$ means $u \in \tfrac{2\pi}{t_0}\Z = |\log\lambda|\Z$, and the right-hand side is $\{\lambda^k : k \in \Z\}$. If $G$ is dense, the condition $\e^{\i gu} = 1$ for any $g \in G$ extends by continuity to any $g \in \R$, which forces $u = 0$, and the right-hand side is $\{1\}$. This proves \eqref{eq:ST}.

2. By Theorem~\ref{thm:explicit}, the map $e_j \mapsto \tfrac{2}{c_*}\rho_j \circ \pi_\sigma^{-1}$ is a complete isometry from $\OH_m$ into $\pi_\sigma(\cal{P})_*$. Lemma~\ref{lem:cond-exp}, applied to the faithful normal conditional expectation $E$, gives the second part.

3. Suppose that $m \geq 2$. By the second part, $\OH_2$ embeds completely isometrically into $(\cal{N}_G)_*$. Hence $\cal{N}_G$ is not injective by Theorem~\ref{thm:main}.
\end{proof}

\begin{remark}
\label{rem:types-history}
\normalfont
The crossed products $\cal{N}_G$ are classical. Their factoriality, the invariant $T$ and their types are given by \cite[Theorem A p.~476]{HT21}. The realization of \cite[Section 2.3]{HT21} is unitarily equivalent to ours, and the sign convention for the modular group in \cite[p.~483]{HT21} is the opposite of \eqref{eq:Shl-modular}, which does not affect the result since $G$ is a group. For dense $G$, \cite[Application D p.~478]{HT21} applies, since the translations are mixing, that is $\la U_tf,g\ra \to 0$ as $|t| \to \infty$, first for compactly supported $f,g$ and then by density, and since replacing $\pi_g = U_{-g}$ by $U_g$ only reindexes the crossed product. It shows moreover that $\cal{N}_G$ is prime and has no Cartan subalgebra. For the multiplicity $m = \infty$, Vaes treated the cyclic and the dense cases in \cite[proof of Theorem 3.6(c) pp.~159--160 and (e) p.~160]{Vae05}. One can also compute $S(\cal{N}_G)$ directly, through the modular spectra of the corners of $\cal{N}_G$ by the projections of the centralizer of the state $\varphi \circ \pi_\sigma^{-1} \circ E$ and \cite[Theorem 28.3(2) p.~375]{Str}, each spectrum being intersected with $(0,\infty)$. We do not need this computation. Compared with \cite[Theorem A p.~476]{HT21}, Theorem~\ref{thm:types} adds its second part, which follows from Theorem~\ref{thm:explicit} and Lemma~\ref{lem:cond-exp}. For $m = 1$ the factor $\cal{N}_G$ is not injective either, since it contains $\cal{P}_1$ with the normal conditional expectation $E$ and $\cal{P}_1$ is not injective by Remark~\ref{rem:full}: composing a projection of norm one onto $\cal{N}_G$ with $E$ would give a projection of norm one onto the copy of $\cal{P}_1$.
\end{remark}

\subsection{A periodic model of the factors \texorpdfstring{$T_\lambda$}{T lambda}}
\label{subsec:periodic}

Fix $0 < \lambda < 1$ and put
\begin{equation}
\label{eq:periodic-constants}
\gamma  \ov{\mathrm{def}}{=} |\log\lambda| ,
\quad
t_0 \ov{\mathrm{def}}{=} \frac{2\pi}{\gamma} ,
\quad
I_\gamma  \ov{\mathrm{def}}{=} [0,\gamma) ,
\quad
w(s) \ov{\mathrm{def}}{=} \frac{\e^{-s}}{1-\e^{-\gamma}} ,\quad s \in [0,\gamma] .
\end{equation}
The function $w$ is continuous and positive on $[0,\gamma]$, with $\tfrac{\e^{-\gamma}}{1-\e^{-\gamma}} \leq w \leq \tfrac{1}{1-\e^{-\gamma}}$, and $\int_{I_\gamma}w(s)\d s = 1$. We denote by $\cal{P} \rtimes_{\sigma_{t_0}} \Z$ the crossed product $\cal{N}_{t_0\Z}$, with the unitary $u_{t_0}$, so that $u_{t_0}^k = u_{kt_0}$ for $k \in \Z$.

\begin{thm}
\label{thm:periodic}
For any $m \in \{1,2,\ldots\} \cup \{\infty\}$ and any $0 < \lambda < 1$, the crossed product $\cal{P}_m \rtimes_{\sigma_{t_0}} \Z$ is isomorphic to Shlyakhtenko's factor $T_\lambda$.
\end{thm}

The proof constructs an explicit model. We first describe the target algebra.

\emph{The almost periodic algebra.} Let $H_\R^{\mathrm{per}}$ be the orthogonal direct sum of a line $\R_B$, of lines $\R_{0,j}$, $1 \leq j \leq m$, and of planes $\R^2_{n,j}$, $n \geq 1$, $1 \leq j \leq m$. Let $(V_t)_{t \in \R}$ act trivially on the lines and by the rotation of angle $n\gamma t$ on the plane $\R^2_{n,j}$. This is a nontrivial almost periodic orthogonal representation, and the point spectrum of its positive generator $A^{\mathrm{per}}$, defined by $V_t = (A^{\mathrm{per}})^{\i t}$, is $\{\e^{n\gamma} : n \in \Z\}$, which generates the subgroup $\{\lambda^k : k \in \Z\}$ of $(0,\infty)$. Let $\cal{M}^{\mathrm{per}} \ov{\mathrm{def}}{=} \Gamma(H_\R^{\mathrm{per}},V_t)''$, acting on the full Fock space $\F^{\mathrm{per}} \ov{\mathrm{def}}{=} \F(H^{\mathrm{per}})$ of the one-particle space $H^{\mathrm{per}}$ of Section~\ref{sec:prelim}, and let $\omega$ be its vacuum state.

\begin{lemma}
\label{lem:periodic-target}
\begin{enumerate}
\item The pair $(\cal{M}^{\mathrm{per}},\omega)$ is isomorphic to $(T_\lambda,\varphi_\lambda)$, where $\varphi_\lambda$ is the free quasi-free state of $T_\lambda$.
\item Let $S_1 = J_1\Delta_1^{\frac{1}{2}}$ be the restriction to the one-particle space of the Tomita operator of $\omega$. There is an orthonormal basis of $H^{\mathrm{per}}$ formed by a vector $v_B$ and by vectors $v_{n,j}$, $n \in \Z$, $1 \leq j \leq m$, such that $S_1v_B = v_B$, $v_B$ belongs to the complexification of $\R_B$, $v_{0,j}$ belongs to the complexification of $\R_{0,j}$, $v_{n,j}$ and $v_{-n,j}$ belong to the complexification of $\R^2_{n,j}$ for $n \geq 1$, and
\begin{equation}
\label{eq:S1-basis}
S_1v_{n,j} = \e^{\frac{n\gamma}{2}}v_{-n,j} ,\quad n \in \Z,\ 1 \leq j \leq m .
\end{equation}
\item Put $\ell_{n,j} \ov{\mathrm{def}}{=} \ell(v_{n,j})$. The operators $X_{n,j} \ov{\mathrm{def}}{=} \ell_{n,j}+\e^{\frac{n\gamma}{2}}\ell_{-n,j}^*$ belong to $\cal{M}^{\mathrm{per}}$, and $\cal{M}^{\mathrm{per}}$ is generated by $S(v_B)$ and the operators $X_{n,j}$, $n \in \Z$, $1 \leq j \leq m$.
\item Let $B \ov{\mathrm{def}}{=} \W^*(S(v_B))$. There is a $*$-isomorphism from $\L^\infty(I_\gamma)$ onto $B$, which we use to identify $B$ with $\L^\infty(I_\gamma)$, such that $\omega(b) = \int_{I_\gamma}b(s)w(s)\d s$ for $b \in B$. Moreover, for any $b \in B$, $n,n' \in \Z$ and $1 \leq j,j' \leq m$, we have
\begin{equation}
\label{eq:periodic-freeness}
\ell_{n,j}^*b\ell_{n',j'} = \delta_{nn'}\delta_{jj'}\omega(b)1 ,
\end{equation}
and $\ell_{n,j}^*$ vanishes on the closed subspace $\cal{H}_B \ov{\mathrm{def}}{=} \ovl{B\Omega}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. By \cite[Theorem 6.4 pp.~360--361]{Shl97}, the pair $(\Gamma(H_\R,V_t)'',\varphi_V)$ attached to a nontrivial almost periodic representation depends, up to state-preserving isomorphism, only on the subgroup of $(0,\infty)$ generated by the point spectrum of the generator. The proof of this theorem first writes the algebra as a free product of factors $T_{\lambda_k}$, by \cite[Theorem 2.11 p.~339]{Shl97} and \cite[Theorem 5.4 p.~354]{Shl97}, see \cite[p.~356]{Shl97}. In our case this first step can be made explicit: we group the line $\R_B$ with the plane $\R^2_{1,1}$, and the line $\R_{0,j}$ with the plane $\R^2_{j+1,1}$ for $1 \leq j \leq m$. By \cite[Theorem 2.11 p.~339]{Shl97}, stated there for C$^*$-algebras, and its von Neumann algebraic version \cite[Proposition 2.3 p.~937-10]{Vae04}, $(\cal{M}^{\mathrm{per}},\omega)$ is the free product of the free Araki--Woods algebras of these groups of summands and of the remaining planes, with their free quasi-free states. By \cite[Theorem 5.4 p.~354]{Shl97}, the free product of $(T_{\lambda^n},\varphi_{\lambda^n})$ with the algebra of a trivial line, which is generated by a semicircular element, is isomorphic to $(T_{\lambda^n},\varphi_{\lambda^n})$. Hence $(\cal{M}^{\mathrm{per}},\omega)$ is a free product of factors $T_{\lambda^n}$, $n \geq 1$, with their free quasi-free states. The algebra $T_\lambda$ is attached to the rotation of a plane of least positive period $\tfrac{2\pi}{\gamma}$ \cite[p.~354]{Shl97}, whose generator has the point spectrum $\{\lambda,\lambda^{-1}\}$, which generates the same subgroup $\{\lambda^k : k \in \Z\}$. Theorem 6.4 of \cite{Shl97} gives the first part.

2. By \cite[pp.~331--333 and p.~339]{Shl97}, the one-particle space $H^{\mathrm{per}}$ is the orthogonal direct sum of the completed complexifications of the summands, and by \eqref{eq:Shl-modular}, $\Delta_1$ is the inverse of the generator, which acts on each summand. The modular conjugation $J_1$ is antiunitary, satisfies $J_1^2 = 1$ and $J_1\Delta_1J_1 = \Delta_1^{-1}$, and preserves each summand, by \eqref{eq:Shl-modular}. For $n \geq 1$, the complexification of $\R^2_{n,j}$ is spanned by two eigenvectors of $\Delta_1$ with the eigenvalues $\e^{n\gamma}$ and $\e^{-n\gamma}$. Let $v_{n,j}$ be a unit eigenvector for $\e^{n\gamma}$ and put $v_{-n,j} \ov{\mathrm{def}}{=} J_1v_{n,j}$. Then $\Delta_1v_{-n,j} = J_1\Delta_1^{-1}v_{n,j} = \e^{-n\gamma}v_{-n,j}$, so that $v_{-n,j}$ is a unit vector orthogonal to $v_{n,j}$, and
\[
S_1v_{n,j} = J_1\e^{\frac{n\gamma}{2}}v_{n,j} = \e^{\frac{n\gamma}{2}}v_{-n,j} ,
\quad
S_1v_{-n,j} = J_1\Delta_1^{\frac{1}{2}}J_1v_{n,j} = \Delta_1^{-\frac{1}{2}}v_{n,j} = \e^{-\frac{n\gamma}{2}}v_{n,j} .
\]
On a line the generator is trivial, so that $S_1 = J_1$ there. We take for $v_B$ and $v_{0,j}$ the images of unit vectors of $\R_B$ and $\R_{0,j}$, which are fixed by $S_1$ since they belong to the real subspace $K^{\mathrm{per}}$ of Section~\ref{sec:prelim}. They have norm one since the embedding of $H_\R^{\mathrm{per}}$ into $H^{\mathrm{per}}$ is isometric on a trivial summand. In fact this embedding is isometric on the whole of $H_\R^{\mathrm{per}}$, by Subsection~\ref{subsec:faw}. On a trivial summand it is moreover the identity of the complexification, since there $A^{\mathrm{per}} = 1$ and the inner product $\la 2(1+(A^{\mathrm{per}})^{-1})^{-1}\xi,\eta\ra$ is the original one.

3. The Tomita operator of $\omega$ fixes the vectors $S(v)\Omega = v$, $v \in K^{\mathrm{per}}$, since $S(v)$ is selfadjoint. Hence $S_1$ fixes $K^{\mathrm{per}}$ pointwise, and $S_1(v_1+\i v_2) = v_1-\i v_2$ for $v_1,v_2 \in K^{\mathrm{per}}$, by antilinearity. For such $v = v_1+\i v_2$ we obtain
\[
\ell(v)+\ell(S_1v)^* = \ell(v_1)+\ell(v_1)^*+\i\big(\ell(v_2)+\ell(v_2)^*\big) = S(v_1)+\i S(v_2) \in \cal{M}^{\mathrm{per}} ,
\]
since $\ell$ is linear and the adjoint is antilinear. Let $K_{n,j}$ be the image of the plane $\R^2_{n,j}$ in $K^{\mathrm{per}}$, for $n \geq 1$. It is a real subspace of dimension $2$ of the complexification of the plane, which has complex dimension $2$, and $K_{n,j} \cap \i K_{n,j} = \{0\}$ \cite[pp.~331--333]{Shl97}. Hence $K_{n,j}+\i K_{n,j}$ is the whole complexified plane, which contains $v_{n,j}$ and $v_{-n,j}$. With $v = v_{n,j}$ and \eqref{eq:S1-basis}, the display gives $X_{n,j} \in \cal{M}^{\mathrm{per}}$. For $n = 0$ we have $X_{0,j} = S(v_{0,j})$. Conversely, the image of the algebraic sum of the summands of $H_\R^{\mathrm{per}}$ is dense in $K^{\mathrm{per}}$, since the embedding of $H_\R^{\mathrm{per}}$ into $H^{\mathrm{per}}$ is continuous. The fields of vectors of $K_{n,j}$ are real linear combinations of $X_{n,j}+X_{n,j}^*$ and of $\i(X_{n,j}-X_{n,j}^*)$, since $K_{n,j}$ is spanned over $\R$ by $v_{n,j}+S_1v_{n,j}$ and $\i(v_{n,j}-S_1v_{n,j})$, whose fields are $X_{n,j}+X_{n,j}^*$ and $\i(X_{n,j}-X_{n,j}^*)$ by the display above. Indeed, the fixed points of $S_1$ in the complexified plane form a real subspace $\cal{K}$ with $\cal{K} \cap \i\cal{K} = \{0\}$, so that $\dim_\R\cal{K} \leq 2$, and $\cal{K} \supset K_{n,j}$ gives $\cal{K} = K_{n,j}$. The vectors $v_{n,j}+S_1v_{n,j}$ and $\i(v_{n,j}-S_1v_{n,j})$ belong to $\cal{K}$, since $S_1^2 = \Id$ on the complexified plane, and they are linearly independent over $\R$, since $v_{n,j}$ and $S_1v_{n,j} = \e^{\frac{n\gamma}{2}}v_{-n,j}$ are orthogonal and nonzero. Since $\|S(v)\| \leq 2\|v\|$, all the fields $S(v)$, $v \in K^{\mathrm{per}}$, belong to the von Neumann algebra generated by $S(v_B)$ and the $X_{n,j}$.

4. The vacuum distribution of $S(v_B)$ is the semicircle law on $[-2,2]$. Indeed, the vacuum moment $\la S(v_B)^k\Omega,\Omega\ra$ is the number of words in $\ell(v_B)$ and $\ell(v_B)^*$ of length $k$ which do not annihilate the vacuum and return to it, that is the number of Dyck paths of length $k$, as in Step 1 of the proof of Proposition~\ref{prop:atom}, since $v_B$ is a unit vector with $\ell(v_B)^*\ell(v_B) = 1$ and $\ell(v_B)^*\Omega = 0$, the Dyck patterns being those of Step 3 of the proof of Lemma~\ref{lem:window-system}. This number vanishes for odd $k$ and is the Catalan number $C_{\frac{k}{2}}$ for even $k$, which is the $k$th moment of the semicircle law \cite[p.~23]{MS17}, and a compactly supported measure is determined by its moments. The vacuum is faithful on $\cal{M}^{\mathrm{per}}$, since it is separating. Let $F_{\mathrm{sc}}$ be the distribution function of the semicircle law and $F_w(s) \ov{\mathrm{def}}{=} \int_0^sw(r)\d r$ for $s \in [0,\gamma]$. Both are continuous and strictly increasing homeomorphisms of $[-2,2]$ and of $[0,\gamma]$ onto $[0,1]$. Hence $\vartheta \ov{\mathrm{def}}{=} F_w^{-1} \circ F_{\mathrm{sc}}$ pushes the semicircle law to the measure $w(s)\d s$, and $b \mapsto (b \circ \vartheta)(S(v_B))$ is the required isomorphism. In more detail, $\vartheta$ is a homeomorphism of $[-2,2]$ onto $[0,\gamma]$ which pushes the semicircle law $\mu_{\mathrm{sc}}$ to the measure $w(s)\d s$, and this measure is equivalent to the Lebesgue measure of $I_\gamma$, since $w$ is bounded and bounded below. Hence $b \mapsto b \circ \vartheta$ is a well defined $*$-isomorphism of $\L^\infty(I_\gamma)$ onto $\L^\infty([-2,2],\mu_{\mathrm{sc}})$, with inverse $f \mapsto f \circ \vartheta^{-1}$. Since $\Omega$ is separating for $B$, a bounded Borel function $f$ on $[-2,2]$ satisfies $f(S(v_B)) = 0$ if and only if $\|f(S(v_B))\Omega\|^2 = \int_{-2}^{2}|f|^2\d\mu_{\mathrm{sc}} = 0$. Thus the Borel functional calculus induces an injective normal $*$-homomorphism of $\L^\infty([-2,2],\mu_{\mathrm{sc}})$ into $B$. Its range is contained in $B = \W^*(S(v_B))$, contains $S(v_B)$, the image of the identity function, and is a von Neumann algebra by \cite[Proposition III.3.12 p.~136]{Tak1}, hence it is equal to $B$. Consequently $b \mapsto (b \circ \vartheta)(S(v_B))$ is a $*$-isomorphism of $\L^\infty(I_\gamma)$ onto $B$, and $\omega((b \circ \vartheta)(S(v_B))) = \int_{-2}^{2}b \circ \vartheta\d\mu_{\mathrm{sc}} = \int_{I_\gamma}b(s)w(s)\d s$.

Let $\F(\Cbb v_B) \subset \F^{\mathrm{per}}$ be the closed span of $\Omega$ and of the tensor powers of $v_B$. Every simple tensor of vectors of the basis of the second part is the tensor product of a maximal initial string of copies of $v_B$ and of a tail which is either empty or starts with a basis vector orthogonal to $v_B$. This gives a unitary identification $\F^{\mathrm{per}} \simeq \F(\Cbb v_B) \ot (\Cbb\Omega \oplus (\{v_B\}^\perp \ot \F^{\mathrm{per}}))$, under which $\ell(v_B)$ and $\ell(v_B)^*$, hence all the elements of $B$, act on the first tensor factor only. In particular $\cal{H}_B = \F(\Cbb v_B) \ot \Cbb\Omega$. Indeed $S(v_B)\Omega = v_B$ and $S(v_B)v_B^{\ot k} = v_B^{\ot (k+1)}+v_B^{\ot (k-1)}$ for $k \geq 1$, with $v_B^{\ot 0} = \Omega$. Thus every tensor power belongs to $B\Omega$ by induction. Let $\eta \in \F^{\mathrm{per}}$ and $b \in B$. The vector $\ell_{n',j'}\eta = v_{n',j'} \ot \eta$ belongs to $\Omega \ot (\{v_B\}^\perp \ot \F^{\mathrm{per}})$, hence $b\ell_{n',j'}\eta = (b\Omega) \ot v_{n',j'} \ot \eta$ in this identification. Write $b\Omega = \omega(b)\Omega+\zeta$ with $\zeta$ in the closed span of the nonzero tensor powers of $v_B$. The operator $\ell_{n,j}^*$ annihilates every simple tensor starting with $v_B$, since $v_{n,j} \perp v_B$, hence it annihilates $\zeta \ot v_{n',j'} \ot \eta$, and $\ell_{n,j}^*(v_{n',j'} \ot \eta) = \la v_{n',j'},v_{n,j}\ra\eta$. This gives \eqref{eq:periodic-freeness}. Finally $\ell_{n,j}^*$ annihilates $\Omega$ and the tensor powers of $v_B$, hence $\cal{H}_B$.
\end{proof}

\emph{Kernels.} For a bounded Borel function $F$ on $I_\gamma  \times I_\gamma$ of the form $F(s,t) = \sum_{a=1}^{k}b_a(s)c_a(t)$ with $b_a,c_a \in B = \L^\infty(I_\gamma)$, we put
\[
C_{n,j}(F) \ov{\mathrm{def}}{=} \sum_{a=1}^{k}b_a\ell_{n,j}c_a ,
\quad
F^\sharp(s,t) \ov{\mathrm{def}}{=} \ovl{F(t,s)} .
\]
Here the functions $b_a$ and $c_a$ are classes modulo null sets, so that $F$ is regarded as an element of $\L^\infty(I_\gamma \times I_\gamma)$, that is as a bounded Borel function up to equality almost everywhere, and the same function may have several representations of this form. By \eqref{eq:periodic-freeness}, for two such functions $F,F'$, any $b \in B$, $n,n' \in \Z$ and $1 \leq j,j' \leq m$, we have
\begin{equation}
\label{eq:kernel-contraction}
C_{n,j}(F)^*bC_{n',j'}(F') = \delta_{nn'}\delta_{jj'}\bigg[t \mapsto \int_{I_\gamma}\ovl{F(s,t)}b(s)F'(s,t)w(s)\d s\bigg] ,
\end{equation}
the right-hand side being an element of $B$. Indeed, writing $F' = \sum_{a'}b'_{a'} \ot c'_{a'}$, we have
\[
C_{n,j}(F)^*bC_{n',j'}(F') = \sum_{a,a'}\ovl{c_a}\ell_{n,j}^*\ovl{b_a}bb'_{a'}\ell_{n',j'}c'_{a'} ,
\]
and $\ell_{n,j}^*\ovl{b_a}bb'_{a'}\ell_{n',j'} = \delta_{nn'}\delta_{jj'}\int_{I_\gamma}\ovl{b_a}bb'_{a'}w\d s$ by \eqref{eq:periodic-freeness}. With $b = 1$ and $F' = F$, we obtain $\|C_{n,j}(F)\|^2 = \sup_t\int_{I_\gamma}|F(s,t)|^2w(s)\d s \leq \|F\|_\infty^2$, the supremum being essential. Consequently $C_{n,j}$ is well defined, linear, and extends uniquely to a contraction from the closure in the uniform norm of the space of such functions into $\B(\F^{\mathrm{per}})$. Indeed, the formula for $\|C_{n,j}(F)\|^2$ only involves the class of $F$: if two representations define the same element of $\L^\infty(I_\gamma \times I_\gamma)$, the difference of the two operators is $C_{n,j}$ of a representation of the zero class, whose norm vanishes by the formula. Here the uniform norm is the essential supremum norm $\|F\|_\infty$ of $\L^\infty(I_\gamma \times I_\gamma)$, and the closure is taken in $\L^\infty(I_\gamma \times I_\gamma)$. This closure contains all the continuous functions on $[0,\gamma]^2$, by the Stone--Weierstrass theorem, and their products $b(s)F(s,t)c(t)$ with $b,c \in B$. The identities $C_{n,j}(bFc) = bC_{n,j}(F)c$ and \eqref{eq:kernel-contraction} extend to this closure by continuity. We also put
\[
X_{n,j}(F) \ov{\mathrm{def}}{=} C_{n,j}(F)+\e^{\frac{n\gamma}{2}}C_{-n,j}(F^\sharp)^* .
\]
For $F(s,t) = \sum_ab_a(s)c_a(t)$ we have $X_{n,j}(F) = \sum_ab_aX_{n,j}c_a \in \cal{M}^{\mathrm{per}}$, since $C_{-n,j}(F^\sharp) = \sum_a\ovl{c_a}\ell_{-n,j}\ovl{b_a}$. By continuity $X_{n,j}(F) \in \cal{M}^{\mathrm{per}}$ for every $F$ in the closure.

\emph{Folding the real line.} For $\xi \in H = \L^2(\R,E_m)$ and $1 \leq j \leq m$, we denote by $\xi_j(u) \ov{\mathrm{def}}{=} \la\xi(u),\delta_j\ra$ the scalar coordinates of $\xi$, so that $\xi(u) = \sum_j\xi_j(u)\delta_j$. We call test vector a family $\xi = (\xi_j)_{1 \leq j \leq m}$ of continuous functions with compact support on $\R$, all but finitely many of them being zero, and we regard it as the element $u \mapsto \sum_j\xi_j(u)\delta_j$ of $H$. For a test vector $\xi$ we put
\[
F^\xi_{n,j}(s,t) \ov{\mathrm{def}}{=} \frac{\xi_j(n\gamma+s-t)}{\sqrt{w(s)}} ,
\quad
C(\xi) \ov{\mathrm{def}}{=} \sum_{n \in \Z}\sum_{j=1}^{m}C_{n,j}(F^\xi_{n,j}) ,
\quad
(S_0\xi)_j(u) \ov{\mathrm{def}}{=} \e^{-\frac{u}{2}}\ovl{\xi_j(-u)} .
\]
The functions $F^\xi_{n,j}$ are continuous on $[0,\gamma]^2$, and only finitely many of them are nonzero, since $|s-t| \leq \gamma$. We use the same formula for $S_0$ on its natural domain $\{\xi \in H : \int_{\R}\e^u\|\xi(u)\|^2\d u < \infty\}$, since this integral equals $\|S_0\xi\|^2$ by reflection. On this domain $S_0$ is an antilinear involution. It preserves the test vectors, and its fixed point space is $K_m$ by \eqref{eq:Km}.

\begin{lemma}
\label{lem:folding}
\begin{enumerate}
\item For any test vectors $\xi,\xi'$ we have $C(\xi)^*C(\xi') = \la\xi',\xi\ra1$. Consequently $C$ extends uniquely to a linear isometric map $\xi \mapsto C(\xi)$ from $H$ into $\B(\F^{\mathrm{per}})$, with $C(\xi)^*C(\xi') = \la\xi',\xi\ra1$ for any $\xi,\xi' \in H$, and $C(\xi)^*$ vanishes on $\cal{H}_B$.
\item For any test vector $\xi$, the operator $Y(\xi) \ov{\mathrm{def}}{=} C(\xi)+C(S_0\xi)^*$ is equal to $\sum_{n,j}X_{n,j}(F^\xi_{n,j})$, hence belongs to $\cal{M}^{\mathrm{per}}$. It depends linearly on $\xi$, and it is selfadjoint if $S_0\xi = \xi$.
\item The set $\cal{D} \ov{\mathrm{def}}{=} \{\xi \text{ test vector} : S_0\xi = \xi\}$ is dense in $K_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. By \eqref{eq:kernel-contraction} with $b = 1$,
\begin{align*}
C(\xi)^*C(\xi')(t)
&= \sum_{n \in \Z}\sum_{j=1}^{m}\int_{I_\gamma}\frac{\ovl{\xi_j(n\gamma+s-t)}\xi'_j(n\gamma+s-t)}{w(s)}w(s)\d s \\
&= \sum_{j=1}^{m}\int_{\R}\ovl{\xi_j(r)}\xi'_j(r)\d r = \la\xi',\xi\ra ,
\end{align*}
since for each fixed $t \in I_\gamma$ the intervals $n\gamma+I_\gamma-t$, $n \in \Z$, form a partition of $\R$, and the substitution $r = n\gamma+s-t$ is a translation on each of them. In particular $\|C(\xi)\| = \|\xi\|$. The test vectors form a dense subspace of $H$, and $C$ is linear, so that $C$ extends uniquely by continuity, and the identity persists. Each $C_{n,j}(F)^* = \sum_a\ovl{c_a}\ell_{n,j}^*\ovl{b_a}$ vanishes on $\cal{H}_B$, since $\ovl{b_a}$ preserves $\cal{H}_B$ and $\ell_{n,j}^*$ vanishes there by Lemma~\ref{lem:periodic-target}. By continuity $C(\xi)^*$ vanishes on $\cal{H}_B$ for any $\xi \in H$.

2. Since $\sqrt{\tfrac{w(s)}{w(t)}} = \e^{-\frac{s-t}{2}}$, we have
\[
F^{S_0\xi}_{n,j}(s,t) = \frac{\e^{-\frac{n\gamma+s-t}{2}}\ovl{\xi_j(-n\gamma-s+t)}}{\sqrt{w(s)}} = \e^{-\frac{n\gamma}{2}}\frac{\ovl{\xi_j(-n\gamma+t-s)}}{\sqrt{w(t)}} = \e^{-\frac{n\gamma}{2}}\big(F^\xi_{-n,j}\big)^\sharp(s,t) .
\]
Hence, replacing $n$ by $-n$ in the sum defining $C(S_0\xi)$,
\[
C(S_0\xi) = \sum_{n,j}\e^{-\frac{n\gamma}{2}}C_{n,j}\big((F^\xi_{-n,j})^\sharp\big) = \sum_{n,j}\e^{\frac{n\gamma}{2}}C_{-n,j}\big((F^\xi_{n,j})^\sharp\big) ,
\]
and $Y(\xi) = \sum_{n,j}X_{n,j}(F^\xi_{n,j})$. The map $\xi \mapsto C(S_0\xi)^*$ is the composition of two antilinear maps, hence linear. If $S_0\xi = \xi$, then $Y(\xi) = C(\xi)+C(\xi)^*$ is selfadjoint.

3. Let $\xi \in K_m$ and $\delta > 0$. For an integer $N \geq 1$, the truncation $\xi^{(N)}$, defined by $\xi^{(N)}_j \ov{\mathrm{def}}{=} \one_{[-N,N]}\xi_j$ for $j \leq N$ and $\xi^{(N)}_j \ov{\mathrm{def}}{=} 0$ otherwise, satisfies $S_0\xi^{(N)} = \xi^{(N)}$, since the interval $[-N,N]$ is symmetric, and $\|\xi-\xi^{(N)}\| \leq \delta$ for $N$ large. Choose a test vector $\eta$ supported in $[-N-1,N+1]$, with $\eta_j = 0$ for $j > N$ and $\|\eta-\xi^{(N)}\| \leq \delta\e^{-\frac{N+1}{2}}$. On the functions supported in $[-N-1,N+1]$ the antilinear map $S_0$ is bounded by $\e^{\frac{N+1}{2}}$. Hence the test vector $\eta' \ov{\mathrm{def}}{=} \tfrac{1}{2}(\eta+S_0\eta)$, which satisfies $S_0\eta' = \eta'$ since $S_0^2 = \Id$, satisfies
\[
\|\eta'-\xi^{(N)}\| = \Big\|\frac{1}{2}\big(\eta-\xi^{(N)}\big)+\frac{1}{2}S_0\big(\eta-\xi^{(N)}\big)\Big\| \leq \frac{1+\e^{\frac{N+1}{2}}}{2}\delta\e^{-\frac{N+1}{2}} \leq \delta .
\]
Thus $\|\eta'-\xi\| \leq 2\delta$.
\end{proof}


\emph{The state and the unitary.} We put
\begin{equation}
\label{eq:periodic-state}
U_{\mathrm{p}} \ov{\mathrm{def}}{=} \e^{\i t_0s} \in B ,
\quad
h(s) \ov{\mathrm{def}}{=} \frac{1}{\gamma w(s)} ,
\quad
\zeta \ov{\mathrm{def}}{=} h^{\frac{1}{2}}\Omega \in \cal{H}_B ,
\quad
\psi(x) \ov{\mathrm{def}}{=} \la x\zeta,\zeta\ra ,\quad x \in \cal{M}^{\mathrm{per}} .
\end{equation}
The function $h$ is bounded and bounded below on $I_\gamma$, so that $h^{\frac{1}{2}}$ is invertible in $B$, and $\psi(1) = \omega(h) = \tfrac{1}{\gamma}\int_{I_\gamma}\d s = 1$. Since $\Omega$ is cyclic and separating for $\cal{M}^{\mathrm{per}}$ and $h^{\frac{1}{2}} \in \cal{M}^{\mathrm{per}}$ is invertible, the vector $\zeta$ is cyclic and separating for $\cal{M}^{\mathrm{per}}$, and $\psi$ is a faithful normal state. The function $s \mapsto \e^{\i t_0s}$ is a Borel isomorphism of $I_\gamma$ onto the unit circle, since $t_0\gamma  = 2\pi$. Hence $\W^*(U_{\mathrm{p}}) = B$.

\begin{lemma}
\label{lem:periodic-moments}
\begin{enumerate}
\item For any test vector $\xi$, we have $U_{\mathrm{p}}C(\xi)U_{\mathrm{p}}^* = C(\e^{\i t_0u}\xi)$ and $U_{\mathrm{p}}Y(\xi)U_{\mathrm{p}}^* = Y(\e^{\i t_0u}\xi)$, where $\e^{\i t_0u}\xi$ denotes the test vector $u \mapsto \e^{\i t_0u}\xi(u)$.
\item Let $k \geq 0$ be an integer, $\xi_1,\ldots,\xi_k \in \cal{D}$, and let $p \ov{\mathrm{def}}{=} Y(\xi_1)\cdots Y(\xi_k)$ and $q \ov{\mathrm{def}}{=} S(\xi_1)\cdots S(\xi_k) \in \cal{P}$. Then $\la p\eta,\eta'\ra = \varphi(q)\la\eta,\eta'\ra$ for any $\eta,\eta' \in \cal{H}_B$. Consequently $\psi(pU_{\mathrm{p}}^l) = \delta_{l0}\varphi(q)$ for any $l \in \Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Left multiplication by $U_{\mathrm{p}}$ multiplies the first variable of a kernel by $\e^{\i t_0s}$, and right multiplication by $U_{\mathrm{p}}^* = \e^{-\i t_0t}$ multiplies the second variable by $\e^{-\i t_0t}$. Since $t_0n\gamma  = 2\pi n$, we have $\e^{\i t_0(s-t)} = \e^{\i t_0(n\gamma+s-t)}$, hence $U_{\mathrm{p}}C_{n,j}(F^\xi_{n,j})U_{\mathrm{p}}^* = C_{n,j}(F^{\e^{\i t_0u}\xi}_{n,j})$ and $U_{\mathrm{p}}C(\xi)U_{\mathrm{p}}^* = C(\e^{\i t_0u}\xi)$. Moreover $S_0(\e^{\i t_0u}\xi)(u) = \e^{-\frac{u}{2}}\ovl{\e^{-\i t_0u}\xi(-u)} = \e^{\i t_0u}(S_0\xi)(u)$, so that $U_{\mathrm{p}}C(S_0\xi)^*U_{\mathrm{p}}^* = (U_{\mathrm{p}}C(S_0\xi)U_{\mathrm{p}}^*)^* = C(S_0(\e^{\i t_0u}\xi))^*$. Summing gives the second identity.

2. Expanding $Y(\xi_i) = C(\xi_i)+C(\xi_i)^*$ and $S(\xi_i) = \ell(\xi_i)+\ell(\xi_i)^*$, it suffices to show that for any word $T_1\cdots T_k$, where $T_i$ is either $C(\xi_i)$ or $C(\xi_i)^*$, and for the corresponding word $T'_1\cdots T'_k$ in the operators $\ell(\xi_i)$ and $\ell(\xi_i)^*$, we have $\la T_1\cdots T_k\eta,\eta'\ra = \la T'_1\cdots T'_k\Omega,\Omega\ra\la\eta,\eta'\ra$. Both families satisfy the relations $C(\xi)^*C(\xi') = \la\xi',\xi\ra1$ and $\ell(\xi)^*\ell(\xi') = \la\xi',\xi\ra1$, and $C(\xi)^*$ vanishes on $\cal{H}_B$ while $\ell(\xi)^*$ vanishes on $\Omega$. We argue by induction on $k$, the case $k = 0$ being trivial. If $T_k$ is an adjoint, both sides vanish. If no $T_i$ is an adjoint, then both sides vanish for $k \geq 1$, since $\la T_1\cdots T_k\eta,\eta'\ra = \la\eta,T_k^*\cdots T_1^*\eta'\ra$ and $T_1^*$ vanishes on $\eta'$, and similarly for $\Omega$. Otherwise, let $i$ be the largest index such that $T_i$ is an adjoint. Then $i < k$ and $T_{i+1}$ is not an adjoint, and $T_iT_{i+1} = \la\xi_{i+1},\xi_i\ra1$, and similarly $T'_iT'_{i+1} = \la\xi_{i+1},\xi_i\ra1$. Removing this pair from both words and applying the induction hypothesis gives the claim. Now $U_{\mathrm{p}}^l\zeta \in \cal{H}_B$, hence
\[
\psi(pU_{\mathrm{p}}^l) = \la pU_{\mathrm{p}}^l\zeta,\zeta\ra = \varphi(q)\la U_{\mathrm{p}}^l\zeta,\zeta\ra = \varphi(q)\omega\big(hU_{\mathrm{p}}^l\big) = \varphi(q)\frac{1}{\gamma}\int_0^\gamma \e^{\i lt_0s}\d s = \delta_{l0}\varphi(q) .
\]
\end{proof}

\begin{proof}[of Theorem~\ref{thm:periodic}]
\emph{Step 1: generation.} Let $\cal{M}_1 \subset \cal{M}^{\mathrm{per}}$ be the von Neumann algebra generated by $U_{\mathrm{p}}$ and by the operators $Y(\xi)$, $\xi \in \cal{D}$. It contains $B = \W^*(U_{\mathrm{p}})$. By Lemma~\ref{lem:folding}, part 2, it contains $Y(\xi)$ for any test vector $\xi$, since $\xi = \xi_1+\i\xi_2$ with $\xi_1 \ov{\mathrm{def}}{=} \tfrac{1}{2}(\xi+S_0\xi) \in \cal{D}$ and $\xi_2 \ov{\mathrm{def}}{=} \tfrac{1}{2\i}(\xi-S_0\xi) \in \cal{D}$. Fix $n \in \Z$ and $1 \leq j \leq m$. Partition $I_\gamma$ into the four intervals $A_p \ov{\mathrm{def}}{=} [\tfrac{(p-1)\gamma}{4},\tfrac{p\gamma}{4})$, $1 \leq p \leq 4$. For $1 \leq p,q \leq 4$, the closure of $A_p-A_q = \{s-t : s \in A_p,\ t \in A_q\}$ is an interval $J_{p,q}$ of length $\tfrac{\gamma}{2}$, so that the intervals $n'\gamma+J_{p,q}$, $n' \in \Z$, are separated by gaps of length $\tfrac{\gamma}{2}$. Choose a test vector $\xi$ with $\xi_{j'} = 0$ for $j' \neq j$, and with $\xi_j$ continuous, equal to $1$ on $n\gamma+J_{p,q}$ and supported in the set of points at distance at most $\tfrac{\gamma}{4}$ from $n\gamma+J_{p,q}$, so that $\xi_j$ vanishes on $n'\gamma+J_{p,q}$ for $n' \neq n$. For $s \in A_p$ and $t \in A_q$, we have $s-t \in J_{p,q}$, hence $\sqrt{w(s)}F^\xi_{n',j}(s,t) = \xi_j(n'\gamma+s-t) = \delta_{nn'}$. Using $C_{n',j}(bFc) = bC_{n',j}(F)c$, we obtain
\begin{align*}
\one_{A_p}\sqrt{w}C(\xi)\one_{A_q}
&= \sum_{n' \in \Z}C_{n',j}\big(\one_{A_p}(s)\sqrt{w(s)}F^\xi_{n',j}(s,t)\one_{A_q}(t)\big) \\
&= C_{n,j}\big(\one_{A_p}(s)\one_{A_q}(t)\big) = \one_{A_p}\ell_{n,j}\one_{A_q} .
\end{align*}
In the same way, by the second part of Lemma~\ref{lem:folding} and since $\ovl{F^\xi_{n',j}(t,s)} = \tfrac{\delta_{nn'}}{\sqrt{w(t)}}$ for $s \in A_q$ and $t \in A_p$,
\begin{align*}
\one_{A_p}\sqrt{w}C(S_0\xi)^*\one_{A_q}
&= \sum_{n' \in \Z}\e^{\frac{n'\gamma}{2}}\Big(\one_{A_q}C_{-n',j}\big((F^\xi_{n',j})^\sharp\big)\one_{A_p}\sqrt{w}\Big)^* \\
&= \e^{\frac{n\gamma}{2}}\big(\one_{A_q}\ell_{-n,j}\one_{A_p}\big)^* = \e^{\frac{n\gamma}{2}}\one_{A_p}\ell_{-n,j}^*\one_{A_q} .
\end{align*}
Hence $\one_{A_p}\sqrt{w}Y(\xi)\one_{A_q} = \one_{A_p}X_{n,j}\one_{A_q}$ belongs to $\cal{M}_1$. Summing over $1 \leq p,q \leq 4$, we obtain $X_{n,j} \in \cal{M}_1$. By Lemma~\ref{lem:periodic-target}, part 3, $\cal{M}_1 = \cal{M}^{\mathrm{per}}$, since $S(v_B) \in B$.

\emph{Step 2: matching the states.} Let $\pi_\sigma(\cal{P}) \subset \cal{P} \rtimes_{\sigma_{t_0}} \Z$ be the copy of $\cal{P}$, let $E$ be the conditional expectation of Theorem~\ref{thm:types}, that is the faithful normal conditional expectation $E \co \cal{P} \rtimes_{\sigma_{t_0}} \Z \to \pi_\sigma(\cal{P})$ with $E(u_g) = 0$ for $g \neq 0$ of \cite[Section 22.2 p.~315]{Str}, recalled before Theorem~\ref{thm:types}, and put $\psi_2 \ov{\mathrm{def}}{=} \varphi \circ \pi_\sigma^{-1} \circ E$, a faithful normal state. Only the existence and these properties of $E$ are used in this proof. No part of Theorem~\ref{thm:types} is used, in particular not its first part, which rests on \cite{HT21}. Let $\pi_2$ be its GNS representation, with cyclic vector $\xi_2$. Let $\mathfrak{F}$ be the free unital $*$-algebra generated by selfadjoint symbols $x_\xi$, $\xi \in \cal{D}$, and by two symbols $r,r'$ with $r^* = r'$. Let $\Theta_1 \co \mathfrak{F} \to \cal{M}^{\mathrm{per}}$ and $\Theta_2 \co \mathfrak{F} \to \cal{P} \rtimes_{\sigma_{t_0}} \Z$ be the unital $*$-homomorphisms with $\Theta_1(x_\xi) = Y(\xi)$, $\Theta_1(r) = U_{\mathrm{p}}$, $\Theta_1(r') = U_{\mathrm{p}}^*$, $\Theta_2(x_\xi) = \pi_\sigma(S(\xi))$, $\Theta_2(r) = u_{t_0}$ and $\Theta_2(r') = u_{t_0}^*$. Let $\mathfrak{F}_0$ be the linear span of the monomials $x_{\xi_1}\cdots x_{\xi_k}r^l$ and $x_{\xi_1}\cdots x_{\xi_k}r'^l$, with $k,l \geq 0$. By Lemma~\ref{lem:periodic-moments}, part 1, we have $U_{\mathrm{p}}Y(\xi)U_{\mathrm{p}}^* = Y(\e^{\i t_0u}\xi)$ and $U_{\mathrm{p}}^*Y(\xi)U_{\mathrm{p}} = Y(\e^{-\i t_0u}\xi)$, with $\e^{\pm\i t_0u}\xi \in \cal{D}$, and by Lemma~\ref{lem:fourier}, part 3, $u_{t_0}\pi_\sigma(S(\xi))u_{t_0}^* = \pi_\sigma(S(\e^{\i t_0u}\xi))$ and $u_{t_0}^*\pi_\sigma(S(\xi))u_{t_0} = \pi_\sigma(S(\e^{-\i t_0u}\xi))$. Moreover $U_{\mathrm{p}}U_{\mathrm{p}}^* = U_{\mathrm{p}}^*U_{\mathrm{p}} = 1$ and $u_{t_0}u_{t_0}^* = u_{t_0}^*u_{t_0} = 1$. For $l \in \Z$ and $\xi \in \cal{D}$ put $\alpha^l(\xi) \ov{\mathrm{def}}{=} \e^{\i lt_0u}\xi \in \cal{D}$. The words in the letters $x_\xi$, $r$ and $r'$ form a basis of $\mathfrak{F}$. For such a word $f = a_1\cdots a_N$, whose letters of the form $x_\xi$ are $x_{\xi_1},\ldots,x_{\xi_k}$ at the positions $i_1 < \cdots < i_k$, put $\mathrm{sgn}(r) \ov{\mathrm{def}}{=} 1$, $\mathrm{sgn}(r') \ov{\mathrm{def}}{=} -1$, $\mathrm{sgn}(x_\xi) \ov{\mathrm{def}}{=} 0$, $l_p \ov{\mathrm{def}}{=} \sum_{i=1}^{i_p-1}\mathrm{sgn}(a_i)$ for $1 \leq p \leq k$, $l_{\mathrm{tot}} \ov{\mathrm{def}}{=} \sum_{i=1}^{N}\mathrm{sgn}(a_i)$, and $\mathsf{R}(f) \ov{\mathrm{def}}{=} x_{\alpha^{l_1}(\xi_1)}\cdots x_{\alpha^{l_k}(\xi_k)}r^{l_{\mathrm{tot}}}$, where $r^{l} \ov{\mathrm{def}}{=} r'^{-l}$ for $l < 0$. We extend $\mathsf{R}$ linearly to a map $\mathsf{R} \co \mathfrak{F} \to \mathfrak{F}_0$. The relations $U_{\mathrm{p}}^lY(\xi)U_{\mathrm{p}}^{-l} = Y(\alpha^l(\xi))$ and $u_{t_0}^l\pi_\sigma(S(\xi))u_{t_0}^{-l} = \pi_\sigma(S(\alpha^l(\xi)))$ for $l \in \Z$, which follow from the preceding ones by induction on $|l|$, give, by moving the letters $r$ and $r'$ to the right one at a time, $\Theta_1(f) = \Theta_1(\mathsf{R}(f))$ and $\Theta_2(f) = \Theta_2(\mathsf{R}(f))$ for any $f \in \mathfrak{F}$. For a monomial $f_0 = x_{\xi_1}\cdots x_{\xi_k}r^l$ of $\mathfrak{F}_0$, Lemma~\ref{lem:periodic-moments}, part 2, gives $\psi(\Theta_1(f_0)) = \delta_{l0}\varphi(S(\xi_1)\cdots S(\xi_k))$, and
\[
\psi_2(\Theta_2(f_0)) = \varphi\big(S(\xi_1)\cdots S(\xi_k)\pi_\sigma^{-1}(E(u_{t_0}^l))\big) = \delta_{l0}\varphi\big(S(\xi_1)\cdots S(\xi_k)\big) ,
\]
by the bimodularity of $E$ and since $E(u_{t_0}^l) = E(u_{lt_0}) = 0$ for $l \neq 0$, and similarly for the monomials with $r'^l$. Hence $\psi \circ \Theta_1 = \psi_2 \circ \Theta_2$ on $\mathfrak{F}_0$. For any $f \in \mathfrak{F}$ we obtain $\psi(\Theta_1(f)) = \psi(\Theta_1(\mathsf{R}(f))) = \psi_2(\Theta_2(\mathsf{R}(f))) = \psi_2(\Theta_2(f))$, that is $\psi \circ \Theta_1 = \psi_2 \circ \Theta_2$ on $\mathfrak{F}$.

\emph{Step 3: the isomorphism.} The unital $*$-algebra $\Theta_1(\mathfrak{F})$ generates $\cal{M}^{\mathrm{per}}$ by Step 1. The unital $*$-algebra $\Theta_2(\mathfrak{F})$ generates $\cal{P} \rtimes_{\sigma_{t_0}} \Z$, since $\cal{P}$ is generated by the fields $S(\xi)$, $\xi \in \cal{D}$, by the density of $\cal{D}$ in $K_m$ (Lemma~\ref{lem:folding}, part 3) and the bound $\|S(\xi)\| \leq 2\|\xi\|$. The vector $\zeta$ is cyclic for $\cal{M}^{\mathrm{per}}$ acting on $\F^{\mathrm{per}}$, and $\psi(x) = \la x\zeta,\zeta\ra$ for $x \in \cal{M}^{\mathrm{per}}$. The GNS representation $\pi_2$ of the faithful normal state $\psi_2$ is faithful and normal \cite[Proposition III.3.12 p.~136]{Tak1}. By Lemma~\ref{lem:moments-iso}, applied to the identity representation of $\cal{M}^{\mathrm{per}}$ with the vector $\zeta$ and to $(\pi_2,\xi_2)$, there are a unitary $\Xi \co \F^{\mathrm{per}} \to \L^2(\cal{P} \rtimes_{\sigma_{t_0}} \Z,\psi_2)$ with $\Xi\zeta = \xi_2$ and a normal $*$-isomorphism $\Theta \co \cal{M}^{\mathrm{per}} \to \cal{P} \rtimes_{\sigma_{t_0}} \Z$ such that $\Theta(Y(\xi)) = \pi_\sigma(S(\xi))$ for $\xi \in \cal{D}$, $\Theta(U_{\mathrm{p}}) = u_{t_0}$, $\psi_2 \circ \Theta = \psi$ and $\pi_2(\Theta(x)) = \Xi x\Xi^*$ for $x \in \cal{M}^{\mathrm{per}}$. With Lemma~\ref{lem:periodic-target}, part 1, we obtain $\cal{P} \rtimes_{\sigma_{t_0}} \Z \simeq \cal{M}^{\mathrm{per}} \simeq T_\lambda$.
\end{proof}

\begin{cor}
\label{cor:periodic-explicit}
Keep the notation of the proof of Theorem~\ref{thm:periodic}, let $g_j$ be the vectors \eqref{eq:explicit} and define the normal functionals
\begin{equation}
\label{eq:periodic-functionals}
\rho_j^{\mathrm{per}}(x) \ov{\mathrm{def}}{=} \la x\zeta,C(g_j)\zeta\ra+\la xC(g_j)\zeta,\zeta\ra ,\quad x \in \cal{M}^{\mathrm{per}} ,\ 1 \leq j \leq m .
\end{equation}
Then the map $e_j \mapsto \tfrac{2}{c_*}\rho_j^{\mathrm{per}}$ is a complete isometry from $\OH_m$ into the predual of $\cal{M}^{\mathrm{per}} \simeq T_\lambda$.
\end{cor}

\begin{proof}
Let $\iota \co \F(H) \to \L^2(\cal{P} \rtimes_{\sigma_{t_0}} \Z,\psi_2)$ be the isometry defined by $\iota(a\Omega) \ov{\mathrm{def}}{=} \pi_2(\pi_\sigma(a))\xi_2$ for $a \in \cal{P}$, which is isometric since $\psi_2(\pi_\sigma(a^*a)) = \varphi(a^*a)$. For $X \in \cal{P} \rtimes_{\sigma_{t_0}} \Z$ and $a,b \in \cal{P}$, the bimodularity of $E$ gives
\[
\la\pi_2(X)\iota(a\Omega),\iota(b\Omega)\ra = \psi_2\big(\pi_\sigma(b)^*X\pi_\sigma(a)\big) = \varphi\big(b^*\pi_\sigma^{-1}(E(X))a\big) = \big\la\pi_\sigma^{-1}(E(X))a\Omega,b\Omega\big\ra .
\]
By density of $\cal{P}\Omega$ and continuity, $\la\pi_2(X)\iota(\eta),\iota(\eta')\ra = \la\pi_\sigma^{-1}(E(X))\eta,\eta'\ra$ for any $\eta,\eta' \in \F(H)$. In particular $\rho_j(\pi_\sigma^{-1}(E(X))) = \la\pi_2(X)\xi_2,\iota(g_j)\ra+\la\pi_2(X)\iota(g_j),\xi_2\ra$, since $\iota(\Omega) = \xi_2$.

We claim that $\Xi(C(\xi)\zeta) = \iota(\xi)$ for any $\xi \in H$. For $\xi \in \cal{D}$, we have $C(\xi)\zeta = Y(\xi)\zeta$, since $C(\xi)^*\zeta = 0$ by Lemma~\ref{lem:folding}, part 1, hence $\Xi(C(\xi)\zeta) = \pi_2(\pi_\sigma(S(\xi)))\xi_2 = \iota(S(\xi)\Omega) = \iota(\xi)$. Both sides of the claim are complex linear in $\xi$ and continuous, with $\|C(\xi)\zeta\| = \|\xi\|$, and $\cal{D}+\i\cal{D}$ is dense in $K_m+\i K_m$, hence in $H$. This proves the claim. Since $\Xi\zeta = \xi_2$, we obtain for $x \in \cal{M}^{\mathrm{per}}$, with $X \ov{\mathrm{def}}{=} \Theta(x)$ and $\pi_2(X) = \Xi x\Xi^*$,
\[
\rho_j\big(\pi_\sigma^{-1}(E(\Theta(x)))\big) = \la\Xi x\Xi^*\Xi\zeta,\Xi C(g_j)\zeta\ra+\la\Xi x\Xi^*\Xi C(g_j)\zeta,\Xi\zeta\ra = \rho_j^{\mathrm{per}}(x) .
\]
Thus $\rho_j^{\mathrm{per}} = \rho_j \circ \pi_\sigma^{-1} \circ E \circ \Theta$. We write $\chi$ for a normal functional, the letter $\omega$ denoting the vacuum state of $\cal{M}^{\mathrm{per}}$. The map $\chi \mapsto \chi \circ \Theta$ is a complete isometry. Indeed, $\Theta$ is a normal $*$-isomorphism, and so is $\Theta^{-1}$, since a $*$-isomorphism between von Neumann algebras preserves the order, hence the suprema of bounded increasing nets. Thus $\Theta$ and $\Theta^{-1}$ are normal unital completely positive maps, and their preadjoints $\chi \mapsto \chi \circ \Theta$ and $\chi' \mapsto \chi' \circ \Theta^{-1}$ are mutually inverse complete contractions by Section~\ref{sec:prelim}. By Theorem~\ref{thm:types}, part 2, and since the $*$-isomorphism $\Theta$ induces a complete isometry $\chi \mapsto \chi \circ \Theta$ from $(\cal{P} \rtimes_{\sigma_{t_0}} \Z)_*$ onto $(\cal{M}^{\mathrm{per}})_*$, the claim follows.
\end{proof}

\begin{remark}
\label{rem:periodic-vector}
\normalfont
The vector $C(g_j)\zeta$ can be written down. We use the identification $B = \L^\infty(I_\gamma)$ of Lemma~\ref{lem:periodic-target}, part 4, and the unitary identification $\F^{\mathrm{per}} \simeq \F(\Cbb v_B) \ot (\Cbb\Omega \oplus (\{v_B\}^\perp \ot \F^{\mathrm{per}}))$ introduced in its proof, in which $b\Omega \ot v_{n,j} \ot c\Omega$ denotes the vector $(b\Omega) \ot (v_{n,j} \ot c\Omega)$. For $b,b',c,c' \in B$ we have
\begin{align*}
\la b\Omega \ot v_{n,j} \ot c\Omega,b'\Omega \ot v_{n,j} \ot c'\Omega\ra
&= \la b\Omega,b'\Omega\ra\la v_{n,j},v_{n,j}\ra\la c\Omega,c'\Omega\ra
= \omega(b'^*b)\omega(c'^*c) \\
&= \int_{I_\gamma}\int_{I_\gamma}b(s)\ovl{b'(s)}c(t)\ovl{c'(t)}w(s)w(t)\d s\d t ,
\end{align*}
so that the closed subspace $\ovl{\Span}\{b\Omega \ot v_{n,j} \ot c\Omega : b,c \in B\}$ is identified with $\L^2(I_\gamma  \times I_\gamma,w(s)w(t)\d s\d t)$ by $b\Omega \ot v_{n,j} \ot c\Omega \mapsto b(s)c(t)$, the linear span of the functions $b(s)c(t)$ being dense in this space. These subspaces are pairwise orthogonal for distinct $(n,j)$, since the vectors $v_{n,j}$ are orthonormal. Since $\zeta = h^{\frac{1}{2}}\Omega$ and $b\ell_{n,j}c\zeta = (b\Omega) \ot v_{n,j} \ot (ch^{\frac{1}{2}}\Omega)$ in this identification, by the proof of Lemma~\ref{lem:periodic-target}, part 4, the vector $C_{n,j}(F)\zeta$ corresponds to the function $(s,t) \mapsto F(s,t)h(t)^{\frac{1}{2}}$, first for $F(s,t) = \sum_ab_a(s)c_a(t)$ and then, by continuity, for every $F$ in the closure of the paragraph on kernels. The kernel $F^{g_j}_{0,j}$ is discontinuous on the diagonal, so we argue by continuity. For test vectors $\xi$, the vector $C(\xi)\zeta$ corresponds to the family $(F^\xi_{n,j}h(t)^{\frac{1}{2}})_{n,j}$, and both maps $\xi \mapsto C(\xi)\zeta$ and $\xi \mapsto (F^\xi_{n,j}h(t)^{\frac{1}{2}})_{n,j}$ are isometric on $H$, the second one since $\sum_{n \in \Z}\tfrac{1}{\gamma}\int_{I_\gamma}\int_{I_\gamma}|\xi_j(n\gamma+s-t)|^2\d s\d t = \|\xi_j\|^2$. By density of the test vectors, the correspondence holds for $\xi = g_j$. The only nonzero coordinate of $g_j$ is the scalar function $u \mapsto \la g_j(u),\delta_j\ra = \sqrt{\tfrac{3}{2}}\one_{(-\infty,0)}(u)\e^{\frac{u}{4}}$, so that only the indices $(n,j)$, $n \in \Z$, contribute. Hence $C(g_j)\zeta$ is the orthogonal sum over $n \in \Z$ of the functions
\[
(s,t) \mapsto \frac{\la g_j(n\gamma+s-t),\delta_j\ra}{\sqrt{\gamma w(s)w(t)}} = \sqrt{\frac{3}{2\gamma}}\one_{(-\infty,0)}(n\gamma+s-t)\frac{\e^{\frac{n\gamma+s-t}{4}}}{\sqrt{w(s)w(t)}} ,
\]
placed in the copy of $\L^2(I_\gamma \times I_\gamma,w(s)w(t)\d s\d t)$ attached to $v_{n,j}$. The squared norm is $\sum_n\tfrac{1}{\gamma}\int_{I_\gamma}\int_{I_\gamma}\|g_j(n\gamma+s-t)\|^2\d s\d t = \|g_j\|^2 = 3$, in accordance with $\|C(g_j)\zeta\| = \|g_j\|$. The periodic proof of Theorem~\ref{thm:periodic} does not use \cite{Vae05}. The isomorphism $\cal{P}_\infty \rtimes_{\sigma_{t_0}} \Z \simeq T_\lambda$ is stated in the proof of \cite[Theorem 3.6(c) pp.~159--160]{Vae05}. For the identification of the dual actions, Vaes refers to a later paper of Shlyakhtenko, to the discussion preceding \cite[Proposition 6.9 p.~365]{Shl97} and to work of R\u{a}dulescu. In \cite[Corollary 6.8 p.~365]{Shl97} only the isomorphism of the cores is stated. Our proof uses none of these identifications. The proof of Theorem~\ref{thm:periodic} does not use \cite{HT21} either. Since $T_\lambda$ is a factor of type $\mathrm{III}_\lambda$ by \cite[Theorem 6.1 p.~357]{Shl97}, applied to the rotation of a plane, whose generator has the point spectrum $\{\lambda,\lambda^{-1}\}$, Theorem~\ref{thm:periodic} gives a second proof that $\cal{N}_{t_0\Z}$ is a factor of type $\mathrm{III}_\lambda$, independent of \cite[Theorem A p.~476]{HT21}.
\end{remark}

\begin{cor}
\label{cor:rotation}
Let $(V_t)_{t \in \R}$ be a strongly continuous orthogonal representation on a separable real Hilbert space $H_\R$. Suppose that its complexification has an eigenvector $\xi$ with $V_t\xi = \e^{\i bt}\xi$ for any $t \in \R$, for some real number $b \neq 0$. Then $\OH$ embeds completely isometrically into the predual of $\Gamma(H_\R,V_t)''$.
\end{cor}

\begin{proof}
We may suppose $\|\xi\| = 1$. The complex conjugate $\ovl{\xi}$ satisfies $V_t\ovl{\xi} = \e^{-\i bt}\ovl{\xi}$. Choosing $t$ with $\e^{\i bt} \neq \e^{-\i bt}$, the unitary $V_t$ has the distinct eigenvalues $\e^{\pm\i bt}$ on $\xi$ and $\ovl{\xi}$, hence $\la\xi,\ovl{\xi}\ra = 0$. The real vectors $f_1 \ov{\mathrm{def}}{=} \tfrac{1}{\sqrt{2}}(\xi+\ovl{\xi})$ and $f_2 \ov{\mathrm{def}}{=} \tfrac{1}{\sqrt{2}\i}(\xi-\ovl{\xi})$ are then orthonormal, and $V_tf_1 = \cos(bt)f_1-\sin(bt)f_2$, $V_tf_2 = \sin(bt)f_1+\cos(bt)f_2$. Thus the real plane $\Pi_b \ov{\mathrm{def}}{=} \R f_1+\R f_2$ is invariant, $(V_t)$ acts on it by rotations of least positive period $\tfrac{2\pi}{|b|}$, and its orthogonal complement is invariant since $V_t$ is orthogonal. By \cite[p.~354]{Shl97}, the free Araki--Woods algebra of $(\Pi_b,V_t)$ is $T_\lambda$ with $\lambda \ov{\mathrm{def}}{=} \e^{-|b|}$, since $(V_t)$ acts on $\Pi_b$ by rotations of least positive period $\tfrac{2\pi}{|b|} = \tfrac{2\pi}{|\log\lambda|}$. By \cite[Theorem 2.11 p.~339]{Shl97} and \cite[Proposition 2.3 p.~937-10]{Vae04}, $\Gamma(H_\R,V_t)''$ with its free quasi-free state $\psi$ is the free product of the von Neumann subalgebra $\cal{M}_{\Pi_b}$ generated by the fields $S(v)$, $v$ in the image of $\Pi_b$, and of the free Araki--Woods algebra of $\Pi_b^\perp$, with their free quasi-free states, and $(\cal{M}_{\Pi_b},\psi|_{\cal{M}_{\Pi_b}})$ is isomorphic to the free Araki--Woods algebra of $(\Pi_b,V_t)$ with its free quasi-free state, hence to $(T_\lambda,\varphi_\lambda)$. By \eqref{eq:Shl-modular}, $\Delta_\psi^{\i t}$ is the second quantization of $V_{-t}$, so that $\sigma_t^\psi(S(v)) = S(V_{-t}v)$ for $v$ in the real subspace. Since $V_{-t}$ preserves $\Pi_b$, the subalgebra $\cal{M}_{\Pi_b}$ is globally invariant under $\sigma^\psi$, and Takesaki's theorem \cite[p.~309]{Tak72} gives a faithful normal conditional expectation onto $\cal{M}_{\Pi_b}$. By Theorem~\ref{thm:periodic} with $m = \infty$ and Theorem~\ref{thm:types}, part 2, the predual of $T_\lambda$, hence that of $\cal{M}_{\Pi_b} \simeq T_\lambda$, contains $\OH$ completely isometrically, a $*$-isomorphism inducing a complete isometry between the preduals as in the proof of Corollary~\ref{cor:periodic-explicit}, and Lemma~\ref{lem:cond-exp} concludes.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:intro-types}]
The first part is Theorem~\ref{thm:types} with $m = \infty$. The second part is Theorem~\ref{thm:periodic} with $m = \infty$, Theorem~\ref{thm:types}, part 2, and Corollary~\ref{cor:rotation}.
\end{proof}



\section{Catalysts, blocks and reference systems}
\label{sec:trans}

This section begins the second part of the paper, devoted to obstructions. We introduce two tools which do not involve the operator Hilbert space. The first one is a catalytic distance between finite tuples of matrices, in which both tuples may be amplified by auxiliary densities before being compared by one unitary. Under the length and mass assumptions of Proposition~\ref{prop:compact}, a subsequence with summable successive catalytic distances on the indicated initial segments exists if and only if some subsequence admits eventual uniform approximation on each fixed initial segment by block diagonal tuples in the sense of $\beta_m$ in \eqref{eq:beta}. The block size bound may depend on the segment and the precision. Combined with Theorem~\ref{thm:uniform}, this criterion shows in Corollary~\ref{cor:chain} that matrix models of $\OH_2$ cannot be chained catalytically. The second tool, Proposition~\ref{prop:ref}, translates the duplication of one coefficient into a statement on canonical purifications in which a reference system is kept untouched. It is used in Section~\ref{sec:single}.

\subsection{A compactness criterion}

In this section a tuple of length $k \geq 1$ and size $n \geq 1$ is a family $\bd = (b_1,\ldots,b_k)$ of matrices of $\M_n$. Its mass is $\sum_{i=1}^{k}\|b_i\|_1$. For an integer $L \geq 1$ we denote by $\bd_{\leq L}$ the tuple $(b_1,\ldots,b_{\min(L,k)})$ of the first $\min(L,k)$ coordinates. Consider a tuple $\bd$ of length $k$ and size $n$ and a tuple $\cdt = (c_1,\ldots,c_k)$ of the same length $k$ and of size $n'$. We put
\begin{equation}
\label{eq:catalytic-distance}
 d(\bd,\cdt) \ov{\mathrm{def}}{=} \inf \sum_{i=1}^{k}\big\|U(b_i\ot h)U^*-c_i\ot g\big\|_1 ,
\end{equation}
where the infimum is taken over all integers $r,r' \geq 1$ with $nr = n'r'$, all densities $h \in \M_r$ and $g \in \M_{r'}$ and all unitaries $U \in \M_{nr}$. Here $b_i \ot h \in \M_n \ot \M_r$ and $c_i \ot g \in \M_{n'} \ot \M_{r'}$ are both regarded as elements of $\M_{nr}$ through fixed orthonormal bases. This quantity differs from the catalytic unitary distance $d_{\mathrm{u}}$ of finite lists of states used in \cite{ArhC}, in which one auxiliary density is used on both sides, the lists are extended by zero to a common size, and the maximum of the errors is taken instead of their sum. If $n' = nr$ for some integer $r \geq 1$ and if $\theta \in \M_r$ is a prescribed density, we also put
\begin{equation}
\label{eq:Delta-theta}
 \Delta_\theta(\bd,\cdt) \ov{\mathrm{def}}{=} \inf \sum_{i=1}^{k}\big\|U(c_i\ot g)U^*-b_i\ot\theta\ot g\big\|_1 ,
\end{equation}
where the infimum is taken over all integers $r' \geq 1$, all densities $g \in \M_{r'}$ and all unitaries $U \in \M_{n'r'}$. In \eqref{eq:Delta-theta} the same density $g$ appears in the input $\cdt \ot g \ov{\mathrm{def}}{=} (c_1 \ot g,\ldots,c_k \ot g)$ and in the target $(b_1 \ot \theta \ot g,\ldots,b_k \ot \theta \ot g)$. Thus $\Delta_\theta(\bd,\cdt)$ measures how well one unitary transforms the input into a tuple which is close, jointly for all coordinates and in trace norm, to a product in which the auxiliary density $g$ is returned and the density $\theta$ is created. No exact constraint is imposed on the partial traces of the output. For instance, for $\bd = (1)$, $\cdt = (e_{11})$ with $e_{11} \in \M_2$ and $\theta = \tfrac{1}{2}I_2$, the first part of Proposition~\ref{prop:compact} below, together with the zero padding identity $d(\bd,\bd \oplus 0) = 0$ established in its proof and applied with $p = 1$, since $\cdt = (1 \oplus 0_1) = \bd \oplus 0$, gives $\Delta_\theta(\bd,\cdt) = d(\bd,\cdt) = 0$, whereas no density $g$ of finite rank $q$ allows an exact equality $U(e_{11} \ot g)U^* = \theta \ot g$, the two sides having ranks $q$ and $2q$.

For a matrix $a$ we denote by $a^{\mathsf T}$ its transpose and we put $\bd^{\mathsf T} \ov{\mathrm{def}}{=} (b_1^{\mathsf T},\ldots,b_k^{\mathsf T})$. The quantities \eqref{eq:catalytic-distance} and \eqref{eq:Delta-theta} do not change if $\bd$ and $\cdt$ are replaced by $\bd^{\mathsf T}$ and $\cdt^{\mathsf T}$, with $\theta$ replaced by $\theta^{\mathsf T}$. Indeed we have $(U(b_i \ot h)U^*)^{\mathsf T} = \ovl{U}(b_i^{\mathsf T} \ot h^{\mathsf T})U^{\mathsf T}$, the matrix $\ovl{U}$ is unitary, and the density $h^{\mathsf T}$ has the same eigenvalues as $h$, hence is unitarily conjugate to $h$.

We shall use the reduced densities of the bipartite vectors of van Dam and Hayden \cite[(2)]{DH}. Their eigenvalues are the squares of the Schmidt coefficients. For any integer $l \geq 1$ put
\begin{equation}
\label{eq:harmonic}
 H_l \ov{\mathrm{def}}{=} \sum_{j=1}^{l}\frac{1}{j}
 \quad \text{and} \quad
 h_l \ov{\mathrm{def}}{=} \diag\bigg(\frac{1}{H_l},\frac{1}{2H_l},\ldots,\frac{1}{lH_l}\bigg) \in \M_l .
\end{equation}

\begin{lemma}
\label{lem:sorting}
Let $r \geq 1$ and $l \geq 1$ be integers and let $\rho,\rho' \in \M_r$ be densities. There exists a unitary $W \in \M_{rl}$ such that
\begin{equation}
\label{eq:sorting}
 \big\|W(\rho \ot h_l)W^*-\rho' \ot h_l\big\|_1 \leq \frac{4(r-1)}{H_l} .
\end{equation}
\end{lemma}

The same estimate is proved in the companion paper \cite[Lemma~2.7]{ArhC}; we include the proof to keep the present paper self-contained.

\begin{proof}
We first compare $\rho \ot h_l$ with $e_{11} \ot h_l$, where $e_{11} \in \M_r$ is a rank one projection. Let $p_1,\ldots,p_r \geq 0$ be the eigenvalues of $\rho$, so that $\sum_{i=1}^{r}p_i = 1$. The eigenvalues of $\rho \ot h_l$ are the numbers $\tfrac{p_i}{jH_l}$, where $1 \leq i \leq r$ and $1 \leq j \leq l$, counted with multiplicity. For any $t > 0$ the number of these eigenvalues which are greater than or equal to $t$ is
\[
 \sum_{i=1}^{r}\card\Big\{j \in \{1,\ldots,l\} : j \leq \frac{p_i}{tH_l}\Big\}
 \leq \sum_{i=1}^{r}\frac{p_i}{tH_l}
 = \frac{1}{tH_l} .
\]
Let $\lambda_1 \geq \lambda_2 \geq \cdots \geq \lambda_{rl}$ be these eigenvalues in decreasing order. For any $q \in \{1,\ldots,rl\}$ at least $q$ eigenvalues are greater than or equal to $\lambda_q$, so that $q \leq \tfrac{1}{\lambda_q H_l}$ if $\lambda_q > 0$. Consequently, we have $\lambda_q \leq \tfrac{1}{qH_l}$ for any $q \in \{1,\ldots,rl\}$. The eigenvalues of $e_{11} \ot h_l$ in decreasing order are $\mu_q \ov{\mathrm{def}}{=} \tfrac{1}{qH_l}$ for $1 \leq q \leq l$ and $\mu_q \ov{\mathrm{def}}{=} 0$ for $l < q \leq rl$. Let $W_0 \in \M_{rl}$ be a unitary which sends an orthonormal eigenbasis of $\rho \ot h_l$, ordered by decreasing eigenvalues, onto an orthonormal eigenbasis of $e_{11} \ot h_l$ ordered in the same way. Since $\mu_q - \lambda_q \geq 0$ for $q \leq l$ and since both sequences have sum one, we obtain
\[
 \big\|W_0(\rho \ot h_l)W_0^*-e_{11} \ot h_l\big\|_1
 = \sum_{q=1}^{l}(\mu_q-\lambda_q)+\sum_{q=l+1}^{rl}\lambda_q
 = 2\sum_{q=l+1}^{rl}\lambda_q .
\]
We bound the last sum. Put $a \ov{\mathrm{def}}{=} \lfloor \tfrac{l}{r} \rfloor$. The $ra \leq l$ eigenvalues $\tfrac{p_i}{jH_l}$ with $1 \leq i \leq r$ and $1 \leq j \leq a$ have total mass $\tfrac{H_a}{H_l}$, with $H_0 \ov{\mathrm{def}}{=} 0$. The sum of the $l$ largest eigenvalues is at least the sum of any $l$ of them. Hence
\[
 \sum_{q=l+1}^{rl}\lambda_q
 \leq 1-\frac{H_a}{H_l}
 = \frac{1}{H_l}\sum_{j=a+1}^{l}\frac{1}{j}
 \leq \frac{l-a}{(a+1)H_l} .
\]
Since $l$ and $r(a+1)$ are integers with $l < r(a+1)$, we have $l \leq r(a+1)-1$, that is $l-a \leq (r-1)(a+1)$. We conclude that $\|W_0(\rho \ot h_l)W_0^*-e_{11} \ot h_l\|_1 \leq \tfrac{2(r-1)}{H_l}$. The same bound holds for $\rho'$ with some unitary $W_0'$. Then $W \ov{\mathrm{def}}{=} W_0'^*W_0$ satisfies \eqref{eq:sorting} by the triangle inequality and the unitary invariance of the trace norm.
\end{proof}

Note that $H_l \geq \log(l+1)$, so that the right-hand side of \eqref{eq:sorting} tends to $0$ as $l \to \infty$ for fixed $r$.

\begin{prop}
\label{prop:compact}
\begin{enumerate}
\item The function $d$ is a pseudometric on the tuples of a fixed length $k$, of arbitrary sizes. If $n' = nr$ and $\theta \in \M_r$ is a density, then $d(\bd,\cdt) = \Delta_\theta(\bd,\cdt)$ for any tuple $\bd$ of size $n$ and any tuple $\cdt$ of size $n'$ and of the same length.
\item Let $(\bd^{(j)})_{j \geq 1}$ be a sequence of tuples, where $\bd^{(j)}$ has length $k_j$. Assume that either $k_j = k$ for all $j \geq 1$ (common length case), or $\lim_{j \to \infty}k_j = \infty$ (growing length case). Assume that for any $L \geq 1$ the masses of the tuples $\bd^{(j)}_{\leq L}$, $j \geq 1$, are bounded. Then the following assertions are equivalent.
\begin{enumerate}[(i)]
\item There exists a subsequence $(\bd^{(j_p)})_{p \geq 1}$ such that for any $L \geq 1$ and any $\eta > 0$ there exist integers $m \geq 1$ and $p_0 \geq 1$ with $\beta_m(\bd^{(j_p)}_{\leq L}) < \eta$ for any $p \geq p_0$.
\item There exists a subsequence $(\bd^{(j_p)})_{p \geq 1}$, with $k_{j_p} \geq p$ for any $p \geq 1$ in the growing length case, such that
\begin{equation}
\label{eq:summable}
 \sum_{p=1}^{\infty}d\big(\bd^{(j_p)}_{\leq p},\bd^{(j_{p+1})}_{\leq p}\big) < \infty .
\end{equation}
\end{enumerate}
\end{enumerate}
\end{prop}

In the case of a common length $k$ we have $\bd_{\leq p} = \bd$ for $p \geq k$, so that \eqref{eq:summable} is the summability of the successive distances. In the growing length case the condition $k_{j_p} \geq p$ ensures that the two tuples compared in the $p$-th term of \eqref{eq:summable} both have length $p$, so that their distance is defined.

\begin{proof}
1. Since the trace norm is unitarily invariant, we have $\|U(b_i \ot h)U^*-c_i \ot g\|_1 = \|b_i \ot h-U^*(c_i \ot g)U\|_1$. Hence $d(\bd,\cdt) = d(\cdt,\bd)$. Taking $r = r' = 1$, $h = g = 1$ and $U = I$ gives $d(\bd,\bd) = 0$.

We prove the triangle inequality. Let $\bd,\cdt,\ad$ be tuples of length $k$ and sizes $n,n',n''$. Let $\eta > 0$. Choose densities $h \in \M_r$, $g \in \M_{r'}$ and a unitary $U$ with $\sum_{i=1}^{k}\|U(b_i\ot h)U^*-c_i\ot g\|_1 \leq d(\bd,\cdt)+\eta$, and densities $h' \in \M_{s}$, $g' \in \M_{s'}$ and a unitary $V$ with $\sum_{i=1}^{k}\|V(c_i\ot h')V^*-a_i\ot g'\|_1 \leq d(\cdt,\ad)+\eta$. Since the trace norm satisfies $\|y \ot \rho\|_1 = \|y\|_1$ for any matrix $y$ and any density $\rho$, tensoring the first comparison by $h'$ and the second one by $g$ does not change the errors. Let $F$ be the unitary which exchanges the last two tensor factors in $\M_{n'} \ot \M_{r'} \ot \M_s$, so that $F(c_i \ot g \ot h')F^* = c_i \ot h' \ot g$. The unitary $Y \ov{\mathrm{def}}{=} (V \ot I_{r'})F(U \ot I_s)$ satisfies
\begin{align*}
\MoveEqLeft
 \sum_{i=1}^{k}\big\|Y(b_i \ot h \ot h')Y^*-a_i \ot g' \ot g\big\|_1 \\
 &\leq \sum_{i=1}^{k}\big\|(V \ot I_{r'})F\big(U(b_i \ot h)U^*\ot h'-c_i \ot g \ot h'\big)F^*(V \ot I_{r'})^*\big\|_1 \\
 &\quad+\sum_{i=1}^{k}\big\|V(c_i \ot h')V^* \ot g-a_i \ot g' \ot g\big\|_1
 \leq d(\bd,\cdt)+d(\cdt,\ad)+2\eta .
\end{align*}
Since $h \ot h'$ and $g' \ot g$ are densities, this proves $d(\bd,\ad) \leq d(\bd,\cdt)+d(\cdt,\ad)$.

We record two comparisons of cost zero. If $\theta \in \M_r$ is a density, then $d(\bd,\bd \ot \theta) = 0$, where $\bd \ot \theta \ov{\mathrm{def}}{=} (b_1 \ot \theta,\ldots,b_k \ot \theta)$. Indeed take $h \ov{\mathrm{def}}{=} \theta$ on the side of $\bd$, $g \ov{\mathrm{def}}{=} 1$ and $U \ov{\mathrm{def}}{=} I$. If $\bd \oplus 0$ denotes the tuple $(b_1 \oplus 0_p,\ldots,b_k \oplus 0_p)$ of size $n+p$, where $p \geq 1$, then $d(\bd,\bd \oplus 0) = 0$. Indeed, we use in \eqref{eq:catalytic-distance} the integers $r \ov{\mathrm{def}}{=} n+p$ and $r' \ov{\mathrm{def}}{=} n$, so that $nr = (n+p)r'$, and the rank one densities $h \ov{\mathrm{def}}{=} e_{11} \in \M_{n+p}$ and $g \ov{\mathrm{def}}{=} e_{11}' \in \M_n$, where $(e_a)$ and $(e'_a)$ denote the canonical bases. The matrix $b_i \ot e_{11}$ acts on the $n$-dimensional subspace spanned by the vectors $e'_a \ot e_1$, $1 \leq a \leq n$, of $\Cbb^n \ot \Cbb^{n+p}$ as $b_i$ in this basis, and vanishes on its orthogonal complement. In the same way $(b_i \oplus 0_p) \ot e'_{11}$ acts on the span of the vectors $e_a \ot e'_1$, $1 \leq a \leq n$, of $\Cbb^{n+p} \ot \Cbb^{n}$ as $b_i$, and vanishes on its orthogonal complement. Let $U$ be a unitary from $\Cbb^n \ot \Cbb^{n+p}$ onto $\Cbb^{n+p} \ot \Cbb^n$, both identified with $\Cbb^{n(n+p)}$, with $U(e'_a \ot e_1) = e_a \ot e'_1$ for $1 \leq a \leq n$, which maps the orthogonal complement of the first subspace onto that of the second one. Then $U(b_i \ot e_{11})U^* = (b_i \oplus 0_p) \ot e'_{11}$ for $1 \leq i \leq k$, so that the infimum \eqref{eq:catalytic-distance} vanishes.

Now, let $n' = nr$ and let $\theta \in \M_r$ be a density. Taking the density $g$ on the $\cdt$ side and $\theta \ot g$ on the $\bd$ side in \eqref{eq:catalytic-distance} shows that $d(\cdt,\bd) \leq \Delta_\theta(\bd,\cdt)$, hence $d(\bd,\cdt) \leq \Delta_\theta(\bd,\cdt)$. Conversely, let $\eta > 0$ and choose densities $h \in \M_{r_1}$, $g \in \M_{r_2}$ and a unitary $U$ with $nr_1 = n'r_2$ and
\[
 \sum_{i=1}^{k}\big\|U(b_i \ot h)U^*-c_i \ot g\big\|_1 \leq d(\bd,\cdt)+\eta .
\]
Then $r_1 = rr_2$, so that $h$ and $\theta \ot g$ are two densities of the same size $r_1$. Let $l \geq 1$. By Lemma~\ref{lem:sorting} there exists a unitary $W \in \M_{r_1l}$ with $\|W(\theta \ot g \ot h_l)W^*-h \ot h_l\|_1 \leq \tfrac{4(r_1-1)}{H_l}$. Using $\|b_i \ot y\|_1 = \|b_i\|_1\|y\|_1$, we obtain with the unitary $Y \ov{\mathrm{def}}{=} (U \ot I_l)(I_n \ot W)$
\[
 \sum_{i=1}^{k}\big\|Y(b_i \ot \theta \ot g \ot h_l)Y^*-c_i \ot g \ot h_l\big\|_1
 \leq d(\bd,\cdt)+\eta+\frac{4(r_1-1)}{H_l}\sum_{i=1}^{k}\|b_i\|_1 .
\]
This is a comparison of the type \eqref{eq:Delta-theta} with the returned density $g \ot h_l$, with comparison unitary $Y^*$. Letting first $l \to \infty$ and then $\eta \to 0$ gives $\Delta_\theta(\bd,\cdt) \leq d(\bd,\cdt)$.

2. We first prove that (ii) implies (i). Let $(\bd^{(j_p)})_{p \geq 1}$ satisfy \eqref{eq:summable}. Note that $d(\bd_{\leq L},\cdt_{\leq L}) \leq d(\bd_{\leq L'},\cdt_{\leq L'})$ if $L \leq L'$, since a comparison of the longer tuples restricts to a comparison of the shorter ones with a smaller sum. Let $L \geq 1$ and $\eta > 0$. Choose $p_0 \geq L$ such that $\sum_{p=p_0}^{\infty}d(\bd^{(j_p)}_{\leq p},\bd^{(j_{p+1})}_{\leq p}) < \eta$. For any $p > p_0$ the triangle inequality gives
\[
 d\big(\bd^{(j_{p_0})}_{\leq L},\bd^{(j_p)}_{\leq L}\big)
 \leq \sum_{p'=p_0}^{p-1}d\big(\bd^{(j_{p'})}_{\leq L},\bd^{(j_{p'+1})}_{\leq L}\big)
 \leq \sum_{p'=p_0}^{p-1}d\big(\bd^{(j_{p'})}_{\leq p'},\bd^{(j_{p'+1})}_{\leq p'}\big)
 < \eta .
\]
Let $m$ be the size of $\bd^{(j_{p_0})}$ and let $p > p_0$. There are densities $h,g$ and a unitary $U$ with $\sum_{i=1}^{\min(L,k_{j_p})}\|U^*(b_i^{(j_p)} \ot g)U-b_i^{(j_{p_0})} \ot h\|_1 < \eta$. Let $r$ be the size of $h$ and let $W \in \M_r$ be a unitary such that $WhW^* = \diag(\lambda_1,\ldots,\lambda_r)$. Then $(I_m \ot W)(b_i^{(j_{p_0})} \ot h)(I_m \ot W)^* = b_i^{(j_{p_0})} \ot \diag(\lambda_1,\ldots,\lambda_r)$ is block diagonal for the partition of the basis of $\Cbb^m \ot \Cbb^r$ into the $r$ sets $\{e_a \ot e_s : 1 \leq a \leq m\}$, $1 \leq s \leq r$, which have $m$ elements. Taking the density $g$ and the unitary $(I_m \ot W)U^*$ in \eqref{eq:beta}, we obtain $\beta_m(\bd^{(j_p)}_{\leq L}) < \eta$ for any $p > p_0$. This also holds for $p = p_0$. Indeed, the tuple $\bd^{(j_{p_0})}_{\leq L}$ has size $m$, hence is block diagonal for the partition of $\{1,\ldots,m\}$ into one block of size $m$, so that the choices $h \ov{\mathrm{def}}{=} 1$, $U \ov{\mathrm{def}}{=} I_m$ and $\ad \ov{\mathrm{def}}{=} \bd^{(j_{p_0})}_{\leq L}$ in \eqref{eq:beta} give $\beta_m(\bd^{(j_{p_0})}_{\leq L}) = 0 < \eta$. This is (i).

Now, we prove that (i) implies (ii). For integers $L,m \geq 1$ and $B > 0$, let $\mathcal B(L,m,B)$ be the set of tuples $\ad$ of length $L$, of arbitrary size, which are block diagonal for one partition with block sizes at most $m$, and with mass at most $B$. We claim that $\mathcal B(L,m,B)$ is totally bounded for $d$: for any $\gamma > 0$ there is a finite set $\mathcal F$ of tuples such that every $\ad \in \mathcal B(L,m,B)$ satisfies $d(\ad,\cdt) \leq (2B+1)\gamma$ for some $\cdt \in \mathcal F$.

Let $\ad \in \mathcal B(L,m,B)$ and write $\ad = \bigoplus_{t=1}^{T}\ad^{[t]}$, where $T \geq 1$ is the number of blocks and $\ad^{[t]}$ is the tuple of the restrictions of the $a_i$ to the $t$-th block, of size at most $m$. If $\ad = 0$, then $d(\ad,\mathbf 0) = 0$, where $\mathbf 0$ is the zero tuple of length $L$ and size one, by the zero padding identity applied to $\mathbf 0$. We therefore put $\mathbf 0$ into the finite set $\mathcal F$ constructed below, and we assume from now on that $\ad \neq 0$. Since $d(\ad,\ad \oplus 0) = 0$ and since the zero padding can be performed block by block, we may assume that all the blocks have size $m$. Removing the zero blocks does not change the class of $\ad$ for $d$, by the same identity, so that we may also assume that every $\ad^{[t]}$ is nonzero. Let $\mu_t > 0$ be the mass of $\ad^{[t]}$, so that $\sum_{t=1}^{T}\mu_t \leq B$, and put $\boldsymbol{\tau}^{[t]} \ov{\mathrm{def}}{=} \mu_t^{-1}\ad^{[t]}$. The set $\mathcal S$ of tuples of length $L$ and size $m$ with mass one is compact. Choose a finite $\gamma$-net $\boldsymbol\tau_1,\ldots,\boldsymbol\tau_P$ of $\mathcal S$ for the distance $(\boldsymbol x,\boldsymbol y) \mapsto \sum_{i=1}^{L}\|x_i-y_i\|_1$, and for any $t$ choose $\pi(t) \in \{1,\ldots,P\}$ with $\sum_{i=1}^{L}\|\tau^{[t]}_i-\tau_{\pi(t),i}\|_1 \leq \gamma$. With $U = I$ and trivial densities, the tuple $\ad' \ov{\mathrm{def}}{=} \bigoplus_{t=1}^{T}\mu_t\boldsymbol\tau_{\pi(t)}$ satisfies $d(\ad,\ad') \leq \sum_{t=1}^{T}\mu_t\gamma \leq B\gamma$. For $1 \leq q \leq P$ put $M_q \ov{\mathrm{def}}{=} \sum_{t : \pi(t) = q}\mu_t$. If $M_q > 0$, let $\rho_q$ be the diagonal density with diagonal entries $\tfrac{\mu_t}{M_q}$, $\pi(t) = q$. After a permutation of the blocks, which groups the blocks with the same value of $\pi(t)$, the part of $\ad'$ indexed by $\{t : \pi(t) = q\}$ is $\bigoplus_{t : \pi(t) = q}\mu_t\boldsymbol\tau_q = M_q(\rho_q \ot \boldsymbol\tau_q)$, and the tensor flip $\Cbb^{|\{t : \pi(t) = q\}|} \ot \Cbb^m \to \Cbb^m \ot \Cbb^{|\{t : \pi(t) = q\}|}$ transforms it into $M_q\boldsymbol\tau_q \ot \rho_q$. Both operations are unitary conjugations, so that $\ad'$ is unitarily conjugate to the tuple $\bigoplus_{q : M_q > 0}M_q\boldsymbol\tau_q \ot \rho_q$. Pad all the densities $\rho_q$ with zeros to a common size $r$ and let $l \geq 1$. By Lemma~\ref{lem:sorting} applied with $\rho' = e_{11}$, there are unitaries $W_q$ with $\|W_q(\rho_q \ot h_l)W_q^*-e_{11} \ot h_l\|_1 \leq \tfrac{4(r-1)}{H_l}$. The direct sum of the unitaries $I_m \ot W_q$ gives
\[
 d\bigg(\bigoplus_{q : M_q > 0}M_q\boldsymbol\tau_q \ot \rho_q,\bigoplus_{q : M_q > 0}M_q\boldsymbol\tau_q \ot e_{11}\bigg)
 \leq \sum_{q : M_q > 0}M_q\frac{4(r-1)}{H_l}
 \leq \frac{4B(r-1)}{H_l} ,
\]
where we have tensored both tuples by $h_l$. Letting $l \to \infty$ and removing the zero padding, we obtain $d(\ad',\boldsymbol\sigma(M)) = 0$, where for any $M = (M_1,\ldots,M_P) \in [0,B]^P$ we put $\boldsymbol\sigma(M) \ov{\mathrm{def}}{=} \bigoplus_{q=1}^{P}M_q\boldsymbol\tau_q$. For $M,M' \in [0,B]^P$ the identity unitary gives $d(\boldsymbol\sigma(M),\boldsymbol\sigma(M')) \leq \sum_{q=1}^{P}|M_q-M_q'|$, since each $\boldsymbol\tau_q$ has mass one. Choose a finite $\gamma$-net $\mathcal M$ of the compact set $\{M \in [0,B]^P : \sum_{q=1}^{P}M_q \leq B\}$ for the $\ell^1$-norm. Then $\mathcal F \ov{\mathrm{def}}{=} \{\mathbf 0\}\cup\{\boldsymbol\sigma(M) : M \in \mathcal M\}$ is finite and every $\ad \in \mathcal B(L,m,B)$ is at distance at most $B\gamma+\gamma \leq (2B+1)\gamma$ from $\mathcal F$. This proves the claim.

Let $(\bd^{(j_p)})_{p \geq 1}$ be a subsequence as in (i). Fix $L \geq 1$ and let $B_L$ be a bound for the masses of the tuples $\bd^{(j)}_{\leq L}$. Let $\eta \in (0,1]$. Choose $m$ and $p_0$ as in (i). For $p \geq p_0$, by the definition \eqref{eq:beta} of $\beta_m$ there exist a density $h$, a unitary $U$ and a block diagonal tuple $\ad$ with block sizes at most $m$ such that $\sum_{i=1}^{\min(L,k_{j_p})}\|U(b_i^{(j_p)} \ot h)U^*-a_i\|_1 < \eta$. Then $\ad$ has mass at most $B_L+1$ and $d(\bd^{(j_p)}_{\leq L},\ad) < \eta$, with the trivial density on the side of $\ad$. In the growing length case we consider only the indices $p$ with $k_{j_p} \geq L$. Thus the length $L' \ov{\mathrm{def}}{=} \min(L,k_{j_p})$ of the tuples $\bd^{(j_p)}_{\leq L}$ does not depend on $p$: it is $L$ in the growing length case and $\min(L,k)$ in the common length case. By the claim applied with the length $L'$ in place of $L$ and with $\gamma \ov{\mathrm{def}}{=} \tfrac{\eta}{2B_L+3}$, all but finitely many terms of the sequence $(\bd^{(j_p)}_{\leq L})_{p \geq 1}$ lie at distance at most $2\eta$ from a finite set of tuples, which depends on $\eta$.

We now extract the subsequence of (ii) by a diagonal procedure. Put $S_0 \ov{\mathrm{def}}{=} \{j_p : p \geq 1\}$. Let $l \geq 1$ and suppose that an infinite set $S_{l-1}$ has been constructed. Apply the preceding paragraph with $L \ov{\mathrm{def}}{=} l$ and $\eta \ov{\mathrm{def}}{=} 2^{-l-2}$. By the pigeonhole principle there is an infinite subset $S_l \subset S_{l-1}$ such that all the tuples $\bd^{(j)}_{\leq l}$, $j \in S_l$, lie at distance at most $2^{-l-1}$ from one tuple. Hence $d(\bd^{(j)}_{\leq l},\bd^{(j')}_{\leq l}) \leq 2^{-l}$ for any $j,j' \in S_l$. Choose increasing indices $j'_1 < j'_2 < \cdots$ with $j'_l \in S_l$ and, in the growing length case, with $k_{j'_l} \geq l$. This is possible since each $S_l$ is infinite and $\lim_{j \to \infty}k_j = \infty$. Since $j'_l,j'_{l+1} \in S_l$, we obtain $d(\bd^{(j'_l)}_{\leq l},\bd^{(j'_{l+1})}_{\leq l}) \leq 2^{-l}$ for any $l \geq 1$, which is \eqref{eq:summable}. This proves (ii).
\end{proof}

In particular, for a common length $k$ and any qubit density $\theta \in \M_2$, the first part of Proposition~\ref{prop:compact} gives $\Delta_\theta(\bd,\bd \ot e_{11}) = d(\bd,\bd \ot e_{11}) = 0$, where $e_{11} \in \M_2$ is a rank one projection. This is the embezzlement phenomenon of \cite{DH} in the present notation: the returned density $g$ in \eqref{eq:Delta-theta} absorbs the change from $e_{11}$ to $\theta$.

\subsection{Keeping a reference untouched}

Let $\cal{M}$ be a finite factor equipped with a faithful normal finite trace $\tau$. If $\cal{M} = \M_n$, then $\tau$ is the ordinary trace $\Tr$. The trace norm of $y \in \cal{M}$ is $\|y\|_1 \ov{\mathrm{def}}{=} \tau(|y|)$ and its Hilbert--Schmidt norm is $\|y\|_2 \ov{\mathrm{def}}{=} \tau(y^*y)^{\frac{1}{2}}$. On $\M_2 \ot \cal{M}$ and on $\M_2 \ot \M_2 \ot \cal{M}$ we use the traces $\Tr \ot \tau$ and $\Tr \ot \Tr \ot \tau$ and the corresponding norms. We put
\[
 P \ov{\mathrm{def}}{=} e_{11} \in \M_2
 \quad \text{and} \quad
 u \ov{\mathrm{def}}{=} \frac{1}{2}I_2 \in \M_2 .
\]
Recall that in a finite factor every partial isometry $w$ extends to a unitary. Indeed the projections $1-w^*w$ and $1-ww^*$ have the same trace, hence are equivalent, and a partial isometry $w'$ with $w'^*w' = 1-w^*w$ and $w'w'^* = 1-ww^*$ gives the unitary $w+w'$. For $b \in \cal{M}$ with $\|b\|_1 = 1$ we define
\begin{equation}
\label{eq:Gamma}
 \Gamma(b) \ov{\mathrm{def}}{=} \frac{1}{2}
 \begin{bmatrix}
 |b^*| & b \\
 b^* & |b|
 \end{bmatrix}
 \in \M_2 \ot \cal{M} .
\end{equation}
This is a density. Indeed, let $b = v|b|$ with a unitary $v \in \cal{M}$ extending the polar part of $b$. Then $|b^*| = v|b|v^*$ and $b^* = |b|v^*$, so that
\[
 2\Gamma(b)
 = \begin{bmatrix}
 v \\
 1
 \end{bmatrix}
 |b|
 \begin{bmatrix}
 v^* & 1
 \end{bmatrix}
 \geq 0
 \quad \text{and} \quad
 (\Tr \ot \tau)(\Gamma(b)) = \frac{1}{2}\big(\tau(|b^*|)+\tau(|b|)\big) = 1 .
\]
The factor $\M_2$ carrying the matrix structure of \eqref{eq:Gamma} is called the reference. For a unitary $U \in \M_2 \ot \cal{M}$ we denote by $U_{13}$ the unitary of $\M_2 \ot \M_2 \ot \cal{M}$ which acts as $U$ on the first and the third tensor factors and as the identity on the second one, the reference. The algebra $B \ov{\mathrm{def}}{=} \M_2 \ot \M_2 \ot \cal{M}$ acts by left multiplication on $\L^2(B)$, the completion of $B$ for $\|y\|_2 = ((\Tr\ot\Tr\ot\tau)(y^*y))^{\frac{1}{2}}$, and the right multiplications by elements of $B$ generate the commutant of this action. The canonical purification of a density $\rho \in B$ is the unit vector $\rho^{\frac{1}{2}} \in \L^2(B)$. Its vector state on $B$ is $y \mapsto (\Tr\ot\Tr\ot\tau)(\rho y)$. For matrices this is the usual purification \cite[Definition 2.9 p.~70]{Wat}, the second copy of the system being represented by right multiplication.

\begin{prop}
\label{prop:ref}
Let $\mathcal F$ be a nonempty family of elements of $\cal{M}$ with trace norm one and let $U \in \M_2 \ot \cal{M}$ be a unitary. Put
\[
 d_U \ov{\mathrm{def}}{=} \sup_{b \in \mathcal F}\big\|U(P\ot b)U^*-u\ot b\big\|_1
 \quad \text{and} \quad
 g_U \ov{\mathrm{def}}{=} \sup_{b \in \mathcal F}\big\|U_{13}(P\ot \Gamma(b))U_{13}^*-u\ot \Gamma(b)\big\|_1 .
\]
\begin{enumerate}
\item We have $d_U \leq g_U$ and $g_U \leq 2d_U+\sqrt{2d_U}$.
\item For any $b \in \mathcal F$, we have $\big\|U_{13}(P\ot\Gamma(b))^{\frac{1}{2}}U_{13}^*-(u\ot\Gamma(b))^{\frac{1}{2}}\big\|_2 \leq \sqrt{g_U}$.
\item Let $\eta \geq 0$. Suppose that for any $b \in \mathcal F$ there exists a unitary $V_b \in B$ such that $\|U_{13}(P\ot\Gamma(b))^{\frac{1}{2}}V_b-(u\ot\Gamma(b))^{\frac{1}{2}}\|_2 \leq \eta$. Then $g_U \leq 2\eta$.
\end{enumerate}
\end{prop}

\begin{proof}
We first establish two estimates. Let $a,b \in \cal{M}$ with polar decompositions $a = w|a|$ and $b = v|b|$, where $w,v \in \cal{M}$ are unitaries. Suppose that $\|a\|_1 \geq \|b\|_1$ and put $t \ov{\mathrm{def}}{=} \|a-b\|_1$. Since $\tau(|b|w^*v) = \tau(w^*v|b|) = \tau(w^*b)$, we have
\[
 \big\|(w-v)|b|^{\frac{1}{2}}\big\|_2^2
 = \tau\big(|b|(2-w^*v-v^*w)\big)
 = 2\|b\|_1-2\Re\tau(w^*b) .
\]
Moreover $\tau(w^*a) = \tau(|a|) = \|a\|_1$ and $|\tau(w^*(a-b))| \leq \|a-b\|_1 = t$, so that $\Re\tau(w^*b) \geq \|a\|_1-t$. We deduce that
\begin{equation}
\label{eq:polar-close}
 \big\|(w-v)|b|^{\frac{1}{2}}\big\|_2^2 \leq 2\|b\|_1-2\|a\|_1+2t \leq 2t .
\end{equation}
Now $|a|-|b| = w^*a-v^*b = w^*(a-b)+(w^*-v^*)v|b|$ and $(w^*-v^*)v = w^*(v-w)$. By H\"older's inequality and \eqref{eq:polar-close}, we obtain
\begin{equation}
\label{eq:modulus-close}
 \big\||a|-|b|\big\|_1
 \leq t+\big\|w^*(v-w)|b|^{\frac{1}{2}}\big\|_2\big\||b|^{\frac{1}{2}}\big\|_2
 \leq t+\sqrt{2t\|b\|_1}
 \leq t+\sqrt{2t\max(\|a\|_1,\|b\|_1)} .
\end{equation}
If $\|a\|_1 < \|b\|_1$, we exchange $a$ and $b$, so the final bound is valid in all cases. In fact $\||a|-|b|\|_1 \leq t+\sqrt{2t\min(\|a\|_1,\|b\|_1)}$. Since $a^* = w^*|a^*|$ and $b^* = v^*|b^*|$ are polar decompositions with $\|a^*-b^*\|_1 = t$, the estimate \eqref{eq:modulus-close} also holds with $|a^*|$ and $|b^*|$.

Second, let $a,b \in \cal{M}$ be positive and put $J \ov{\mathrm{def}}{=} \sqrt{a}-\sqrt{b}$. A direct computation gives $a-b = \sqrt{a}J+J\sqrt{b}$. Let $S \ov{\mathrm{def}}{=} \sgn(J)$, so that $\|S\| \leq 1$ and $SJ = JS = |J|$. By the traciality of $\tau$,
\[
 \|a-b\|_1 \geq \Re\tau(S(a-b)) = \tau(S\sqrt{a}J)+\tau(SJ\sqrt{b}) = \tau\big(|J|(\sqrt{a}+\sqrt{b})\big) .
\]
Let $Q_+ \ov{\mathrm{def}}{=} \one_{(0,\infty)}(J)$ and $Q_- \ov{\mathrm{def}}{=} \one_{(-\infty,0)}(J)$. Then $|J| = Q_+JQ_+-Q_-JQ_-$. Since $\sqrt{b} \geq 0$, we have $Q_+(\sqrt{a}+\sqrt{b})Q_+ \geq Q_+(\sqrt{a}-\sqrt{b})Q_+ = Q_+JQ_+ \geq 0$, and in the same way $Q_-(\sqrt{a}+\sqrt{b})Q_- \geq -Q_-JQ_- \geq 0$. Using $\tau(XY) \geq \tau(XZ)$ for $X \geq 0$ and $Y \geq Z$, we obtain $\tau(|J|(\sqrt{a}+\sqrt{b})) \geq \tau((Q_+JQ_+)^2)+\tau((Q_-JQ_-)^2) = \tau(J^2)$. Hence
\begin{equation}
\label{eq:Powers-Stormer}
 \big\|\sqrt{a}-\sqrt{b}\big\|_2^2 \leq \|a-b\|_1 ,
\end{equation}
which is the Powers--St\o rmer inequality \cite[Lemma 4.1 p.~21]{PS}. That lemma is stated for positive operators on a Hilbert space with the usual trace. The above argument uses only the traciality and the positivity of $\tau$, so that it applies in the finite factor $\cal{M}$ and, with the trace $\Tr\ot\Tr\ot\tau$, in $B$.

1. Let $b \in \mathcal F$. The upper right corner, with respect to the reference, of the element $X \ov{\mathrm{def}}{=} U_{13}(P\ot \Gamma(b))U_{13}^*-u\ot \Gamma(b)$ of $B$ is $\tfrac{1}{2}(U(P\ot b)U^*-u\ot b)$. A corner is obtained by multiplying $X$ on both sides by contractions, so that its trace norm is at most $\|X\|_1$. Hence $\tfrac{1}{2}d_U \leq g_U$. In fact $d_U \leq g_U$. Indeed, let $J_{\mathrm{ref}} \ov{\mathrm{def}}{=} I_2 \ot \diag(1,-1) \ot 1$ be the sign of the reference, which is the second tensor factor of $B = \M_2 \ot \M_2 \ot \cal{M}$. Since $X$ is selfadjoint, the element $\tfrac{1}{2}(X-J_{\mathrm{ref}}XJ_{\mathrm{ref}})$ is the off-diagonal part $\begin{bmatrix} 0 & Y \\ Y^* & 0 \end{bmatrix}$ of $X$ with respect to the reference, where $Y \ov{\mathrm{def}}{=} \tfrac{1}{2}(U(P\ot b)U^*-u\ot b)$. The trace norm of this off-diagonal part is $2\|Y\|_1$, its square modulus being $YY^* \oplus Y^*Y$. Since $J_{\mathrm{ref}}$ is unitary, we obtain $\|U(P\ot b)U^*-u\ot b\|_1 = 2\|Y\|_1 \leq \tfrac{1}{2}(\|X\|_1+\|J_{\mathrm{ref}}XJ_{\mathrm{ref}}\|_1) = \|X\|_1$, and $d_U \leq g_U$. Conversely, put $a \ov{\mathrm{def}}{=} U(P\ot b)U^*$ and $c \ov{\mathrm{def}}{=} u\ot b$. Both have trace norm one in $\M_2 \ot \cal{M}$, and $t \ov{\mathrm{def}}{=} \|a-c\|_1 \leq d_U$. Since $|a| = U(P\ot |b|)U^*$, $|a^*| = U(P\ot |b^*|)U^*$, $|c| = u \ot |b|$ and $|c^*| = u \ot |b^*|$, the four corners of $X$ are $\tfrac{1}{2}(|a^*|-|c^*|)$, $\tfrac{1}{2}(a-c)$, $\tfrac{1}{2}(a-c)^*$ and $\tfrac{1}{2}(|a|-|c|)$. The trace norm of $X$ is at most the sum of the trace norms of its four corners. By \eqref{eq:modulus-close} for $(a,c)$ and $(a^*,c^*)$, we deduce
\[
 \|X\|_1 \leq \frac{1}{2}\big(2(t+\sqrt{2t})+2t\big) = 2t+\sqrt{2t} \leq 2d_U+\sqrt{2d_U} .
\]
Taking the supremum over $b \in \mathcal F$ gives $g_U \leq 2d_U+\sqrt{2d_U}$.

2. The elements $U_{13}(P\ot\Gamma(b))U_{13}^*$ and $u\ot\Gamma(b)$ are densities of $B$, and the square root of the first one is $U_{13}(P\ot\Gamma(b))^{\frac{1}{2}}U_{13}^*$. The inequality \eqref{eq:Powers-Stormer} gives the assertion.

3. Put $\xi \ov{\mathrm{def}}{=} U_{13}(P\ot\Gamma(b))^{\frac{1}{2}}V_b$ and $\zeta \ov{\mathrm{def}}{=} (u\ot\Gamma(b))^{\frac{1}{2}}$. Since $V_b$ is unitary, we have $\xi\xi^* = U_{13}(P\ot\Gamma(b))U_{13}^*$ and $\zeta\zeta^* = u\ot\Gamma(b)$. Moreover $\|\xi\|_2 = \|\zeta\|_2 = 1$. Since $\xi\xi^*-\zeta\zeta^* = \xi(\xi-\zeta)^*+(\xi-\zeta)\zeta^*$, H\"older's inequality gives $\|\xi\xi^*-\zeta\zeta^*\|_1 \leq \|\xi-\zeta\|_2(\|\xi\|_2+\|\zeta\|_2) \leq 2\eta$. Taking the supremum over $b \in \mathcal F$ gives $g_U \leq 2\eta$.
\end{proof}

\begin{remark}
\label{rem:purification}
\normalfont
We make the content of Proposition~\ref{prop:ref} explicit in matrices. Identify $\L^2(\M_n)$ with $\Cbb^n \ot \Cbb^n$ through $e_{kl} \mapsto e_k \ot e_l$. For $y \in \M_n$ the right multiplication $e_{kl} \mapsto e_{kl}y = \sum_{q=1}^{n}y_{lq}e_{kq}$ becomes $I \ot y^{\mathsf T}$. Hence the right multiplication by a unitary $V$ corresponds to the unitary $V^{\mathsf T}$ on the second system, and the right multiplication by $U^*$ corresponds to $\ovl{U}$. The vector $\sqrt{u} = \tfrac{1}{\sqrt{2}}I_2$ represents the Bell vector $\tfrac{1}{\sqrt 2}(e_1 \ot e_1+e_2 \ot e_2)$. In part 3 the unitaries $V_b$ act on the purifying copy and may depend on $b$, whereas the unitary $U$ acting on the system is common to all $b \in \mathcal F$. For a diffuse factor $\cal{M}$ the assertion concerns commuting actions on $\L^2(B)$, as in the operator algebraic setting of \cite{LSWW}. It makes no assertion about arbitrary prescribed purifications.

Only the first column $(v_1,v_2)^{\mathsf T}$ of $U = [v_{ij}]_{1 \leq i,j \leq 2}$, which satisfies $v_1^*v_1+v_2^*v_2 = 1$, enters $d_U$. Indeed $U(P\ot b)U^* = [v_ibv_j^*]_{1 \leq i,j \leq 2}$, so that $\|U(P\ot b)U^*-u\ot b\|_1$ is the trace norm of $[v_ibv_j^*-\tfrac{1}{2}\delta_{ij}b]_{1 \leq i,j \leq 2}$, which lies between the maximum and the sum of the trace norms of its four entries. Conversely every such column extends to a unitary of $\M_2 \ot \cal{M}$. Indeed, put $w \ov{\mathrm{def}}{=} \begin{bmatrix} v_1 & 0 \\ v_2 & 0 \end{bmatrix} \in \M_2 \ot \cal{M}$. Then $w^*w = e_{11} \ot 1$ and $ww^* = \begin{bmatrix} v_1v_1^* & v_1v_2^* \\ v_2v_1^* & v_2v_2^* \end{bmatrix}$ are projections of the finite factor $\M_2 \ot \cal{M}$ with the same trace $(\Tr\ot\tau)(w^*w) = \tau(1)$. Hence $1-w^*w = e_{22} \ot 1$ and $1-ww^*$ have the same trace, so that they are equivalent, and a partial isometry $w'$ with $w'^*w' = e_{22} \ot 1$ and $w'w'^* = 1-ww^*$ gives the unitary $w+w'$. Its first column is $(v_1,v_2)^{\mathsf T}$, since $w'(e_{11} \ot 1) = 0$. Finally, for a pencil $(x_1,\ldots,x_K)$ of matrices of $\M_s$ and coefficients $b_1,\ldots,b_K \in \mathcal F$, the triangle inequality and $\|x \ot y\|_1 = \|x\|_1\|y\|_1$ give
\[
 \bigg\|\sum_{k=1}^{K}x_k \ot \big(U(P\ot b_k)U^*-u\ot b_k\big)\bigg\|_1 \leq d_U\sum_{k=1}^{K}\|x_k\|_1 .
\]
\end{remark}



\section{A comparison distribution}
\label{sec:law}

The obstructions of this part of the paper rest on a distribution which is determined by the matrix norms of $\OH_2$ alone. Since every sequence of matrix models of $\OH_2$ has the same limiting trace norms of pencils, namely the function $\Nf$ of \eqref{eq:N}, any quantity which depends only on these limits can be computed in one convenient model. In this section we introduce such a model, a pair of weighted Gaussian matrices whose weight has the exponent $-\tfrac{5}{3}$ of the covariance of Section~\ref{sec:semicircular}, together with its free limit in the free group factor. We show that its trace norms of pencils converge to $\Nf$ (Proposition~\ref{prop:law}), which gives sequences satisfying (G) (Corollary~\ref{cor:G-exists}), and we compute the limiting distribution of the modulus of one coefficient at the relevant scales.

\subsection{The weighted matrices}

Let $0 < \eps < 1$ be a cutoff, and let $L$, $\sigma$, $M$, $K$ and $c_*$ be defined by \eqref{eq:constants}, so that \eqref{eq:mass} and \eqref{eq:first-moment} hold. The distribution function of the probability measure $\tfrac{\sigma}{M}$ is $F_\sigma(t) = \tfrac{3}{2M}(\eps^{-\frac{2}{3}}-t^{-\frac{2}{3}})$ for $\eps \leq t \leq \tfrac{1}{\eps}$. Its quantile function is the continuous increasing function $Q_\sigma \co [0,1] \to [\eps,\tfrac{1}{\eps}]$ defined by
\begin{equation}
\label{eq:quantile}
 Q_\sigma(v) \ov{\mathrm{def}}{=} \Big[\eps^{-\frac{2}{3}}-v\big(\eps^{-\frac{2}{3}}-\eps^{\frac{2}{3}}\big)\Big]^{-\frac{3}{2}} ,
\end{equation}
which satisfies $F_\sigma(Q_\sigma(v)) = v$ for any $v \in [0,1]$. Let $N \geq 1$ be an integer, which denotes a matrix dimension in Sections~\ref{sec:law}--\ref{sec:choice}. It is unrelated to the function $\Nf$ of \eqref{eq:N}. Let $D \in \M_N$ be the diagonal matrix of midpoint quantiles
\begin{equation}
\label{eq:D}
 D_{jj} \ov{\mathrm{def}}{=} Q_\sigma\bigg(\frac{j-\frac{1}{2}}{N}\bigg) ,\quad 1 \leq j \leq N .
\end{equation}
Thus $\eps I_N \leq D \leq \eps^{-1}I_N$. This diagonal matrix is unrelated to the operator $D = \log\Delta$ of Section~\ref{sec:explicit}. For $i = 1,2$ let $G_i$ be independent random matrices of $\M_N$ whose entries are independent centered circular complex Gaussian variables with $\E|(G_i)_{kl}|^2 = \tfrac{1}{N}$. We put
\begin{equation}
\label{eq:model}
 H_i \ov{\mathrm{def}}{=} \sqrt{M}D^{\frac{1}{2}}G_iD^{\frac{1}{2}} ,\quad
 \tau_N \ov{\mathrm{def}}{=} \frac{M}{N}\Tr ,\quad
 \lambda_N \ov{\mathrm{def}}{=} \frac{M}{Nc_*L} ,\quad
 b_i \ov{\mathrm{def}}{=} \lambda_NH_i ,\quad i = 1,2 .
\end{equation}
The pair $\bd = (b_1,b_2)$ is the comparison model. We also write $G_i = \tfrac{1}{\sqrt 2}(X_i^0+\i Y_i^0)$ with $X_i^0 \ov{\mathrm{def}}{=} \tfrac{1}{\sqrt 2}(G_i+G_i^*)$ and $Y_i^0 \ov{\mathrm{def}}{=} \tfrac{1}{\sqrt 2\i}(G_i-G_i^*)$. Computing the covariances of the entries shows that $X_1^0,Y_1^0,X_2^0,Y_2^0$ are independent selfadjoint Gaussian matrices with the following normalization: for any selfadjoint $K_0 \in \M_N$ with $\Tr(K_0^2) = 1$ the real variable $\Tr(X_i^0K_0)$ is centered Gaussian of variance $\tfrac{1}{N}$, and the same holds for $Y_i^0$. These are Gaussian unitary ensemble (GUE) matrices, normalized as in \cite[Section 1.6 p.~19]{MS17}. In particular we have
\[
 H_1 = \frac{1}{\sqrt 2}(X+\i Y)
 \quad \text{with} \quad
 X \ov{\mathrm{def}}{=} \sqrt{M}D^{\frac{1}{2}}X_1^0D^{\frac{1}{2}} ,\quad
 Y \ov{\mathrm{def}}{=} \sqrt{M}D^{\frac{1}{2}}Y_1^0D^{\frac{1}{2}} .
\]

We will use the following norm estimate for Gaussian rectangles, here and in Sections~\ref{sec:gap} and \ref{sec:single}. A random $l \times p$ matrix $\Gamma$ is called a $q$-Gaussian rectangle, where $q > 0$, if for all vectors $\xi \in \Cbb^p$ and $\eta \in \Cbb^l$ the pair $(\Re\la\Gamma\xi,\eta\ra,\Im\la\Gamma\xi,\eta\ra)$ is a centered Gaussian vector of $\R^2$ with $\E|\la\Gamma\xi,\eta\ra|^2 \leq \tfrac{\|\xi\|^2\|\eta\|^2}{q}$. If the entries $\Gamma_{kl'}$, $1 \leq k \leq l$, $1 \leq l' \leq p$, of $\Gamma$ are independent centered complex Gaussian variables with $\E|\Gamma_{kl'}|^2 \leq \tfrac{1}{q}$, then $\Gamma$ is a $q$-Gaussian rectangle, since $\E|\la\Gamma\xi,\eta\ra|^2 = \sum_{k=1}^{l}\sum_{l'=1}^{p}|\eta_k|^2|\xi_{l'}|^2\E|\Gamma_{kl'}|^2$. A compression $V_1^*\Gamma V_2$ of a $q$-Gaussian rectangle by deterministic isometries $V_1,V_2$ is again a $q$-Gaussian rectangle. A deterministic subblock of $X_i^0$ or of $Y_i^0$ is an $N$-Gaussian rectangle, since $\E[(X_i^0)_{kl}\ovl{(X_i^0)_{k'l'}}] = \tfrac{1}{N}\delta_{kk'}\delta_{ll'}$, so that $\E|\la X_i^0\xi,\eta\ra|^2 = \tfrac{\|\xi\|^2\|\eta\|^2}{N}$, and since $\la X_i^0\xi,\eta\ra$, being real linear in $X_i^0$, is a centered Gaussian vector of $\R^2$. Note that a bound on the variances of the entries alone does not suffice: a matrix all of whose entries are equal to one centered Gaussian variable of variance $\tfrac{1}{q}$ has supremal bilinear variance $\tfrac{lp}{q}$ in size $l$ by $p$, which is too large if $lp > 1$.

\begin{lemma}
\label{lem:gaussian-norm}
Let $l,p \geq 1$ be integers, let $q > 0$ and let $\Gamma$ be an $l \times p$ $q$-Gaussian rectangle. Then
\[
 \mathbb P\bigg(\|\Gamma\| > 10\bigg(\sqrt{\frac{l}{q}}+\sqrt{\frac{p}{q}}\bigg)\bigg) \leq 4\e^{-(l+p)} .
\]
\end{lemma}

\begin{proof}
Let $\xi \in \Cbb^p$ and $\eta \in \Cbb^l$ be unit vectors and put $Y \ov{\mathrm{def}}{=} \la\Gamma\xi,\eta\ra$. The real variables $\Re Y$ and $\Im Y$ are centered Gaussian with variances at most $\tfrac{1}{q}$. Using $\mathbb P(|g| > t) \leq 2\e^{-\frac{t^2}{2v}}$ for a centered real Gaussian variable $g$ of variance $v > 0$, and zero tail for a centered Gaussian of variance zero, we obtain for any $u > 0$
\[
 \mathbb P(|Y| > u) \leq \mathbb P\Big(|\Re Y| > \frac{u}{\sqrt 2}\Big)+\mathbb P\Big(|\Im Y| > \frac{u}{\sqrt 2}\Big) \leq 4\e^{-\frac{qu^2}{4}} .
\]
Let $\mathcal N_1$ and $\mathcal N_2$ be $\tfrac{1}{4}$-nets of the unit spheres of $\Cbb^p$ and $\Cbb^l$. Since these spheres have real dimension $2p-1$ and $2l-1$, comparison of the volumes of disjoint balls gives nets with $\card\mathcal N_1 \leq 9^{2p}$ and $\card\mathcal N_2 \leq 9^{2l}$. For unit vectors $\xi,\eta$ choose $\xi_0 \in \mathcal N_1$ and $\eta_0 \in \mathcal N_2$ with $\|\xi-\xi_0\| \leq \tfrac{1}{4}$ and $\|\eta-\eta_0\| \leq \tfrac{1}{4}$. Then
\[
 |\la\Gamma\xi,\eta\ra| \leq |\la\Gamma\xi_0,\eta_0\ra|+|\la\Gamma(\xi-\xi_0),\eta\ra|+|\la\Gamma\xi_0,\eta-\eta_0\ra| \leq |\la\Gamma\xi_0,\eta_0\ra|+\frac{1}{2}\|\Gamma\| .
\]
Taking the supremum over $\xi,\eta$ gives $\|\Gamma\| \leq 2\max_{\xi_0 \in \mathcal N_1,\eta_0 \in \mathcal N_2}|\la\Gamma\xi_0,\eta_0\ra|$. Put $u \ov{\mathrm{def}}{=} 5(\sqrt{\tfrac{l}{q}}+\sqrt{\tfrac{p}{q}})$, so that $qu^2 \geq 25(l+p)$. A union bound gives
\[
 \mathbb P(\|\Gamma\| > 2u) \leq 9^{2(l+p)} \cdot 4\e^{-\frac{25(l+p)}{4}} = 4\e^{(2\log 9-\frac{25}{4})(l+p)} \leq 4\e^{-(l+p)} ,
\]
since $2\log 9 < 4.4$.
\end{proof}

In particular, for $i = 1,2$ the event $\{\|G_i\| \leq 20\}$ has probability at least $1-4\e^{-2N}$. On this event we have $\|H_i\| \leq \sqrt{M}\|D\|\|G_i\| \leq 20\sqrt{M}\eps^{-1}$.

\subsection{The free model}

Fix the group von Neumann algebra $A \ov{\mathrm{def}}{=} \VN(\mathbb F_\infty)$ with its normalized trace $\varphi$ and free generators $u_0,u_1,u_2,\ldots$. Each $u_j$ is a Haar unitary, so that $u_j = \e^{2\pi\i\vartheta_j}$ with a selfadjoint $\vartheta_j \in A$ whose distribution for $\varphi$ is the uniform law on $[0,1)$, by Borel functional calculus. Let $Q_\sigma$ be the quantile function \eqref{eq:quantile} and let $Q_{\mathrm{sc}}$ be the quantile function of the standard semicircle law. We put
\[
 \Lambda \ov{\mathrm{def}}{=} Q_\sigma(\vartheta_0)
 \quad \text{and} \quad
 s_j \ov{\mathrm{def}}{=} Q_{\mathrm{sc}}(\vartheta_j) ,\quad j \geq 1 .
\]
Then $\Lambda$ is positive with distribution $\tfrac{\sigma}{M}$ for $\varphi$, and the $s_j$ are standard semicircular variables of variance one. Since $Q_\sigma$ and $Q_{\mathrm{sc}}$ are continuous and strictly increasing, each $\vartheta_j$ is a Borel function of $\Lambda$ or of $s_j$, so that $\W^*(\Lambda) = \W^*(u_0)$ and $\W^*(s_j) = \W^*(u_j)$. These von Neumann algebras generate $A$ and they are free, since the von Neumann algebras generated by the free generators of $\mathbb F_\infty$ are free \cite[Section 6.5, Propositions 4 and 5 pp.~169--170]{MS17}. We put
\begin{equation}
\label{eq:free-model}
 \tau \ov{\mathrm{def}}{=} M\varphi ,\quad
 X_j \ov{\mathrm{def}}{=} \sqrt{M}\Lambda^{\frac{1}{2}}s_j\Lambda^{\frac{1}{2}} ,\quad j \geq 1 ,\quad
 h_k \ov{\mathrm{def}}{=} \frac{1}{\sqrt 2}\big(X_{2k-1}+\i X_{2k}\big) ,\quad k \geq 1 .
\end{equation}
The enumeration is fixed once and for all: the semicircular variables $s_{2k-1}$ and $s_{2k}$ correspond to the GUE matrices $X_k^0$ and $Y_k^0$, and $h_k$ corresponds to $H_k$. Let $\mathcal C \ov{\mathrm{def}}{=} \W^*(\Lambda)$ and let $E_{\mathcal C} \co A \to \mathcal C$ be the $\varphi$-preserving conditional expectation. The map $\Lambda \mapsto t$ identifies $\mathcal C$ with $\L^\infty(\sigma)$, and under this identification $\tau(w) = \int_{\R}w(t)\d\sigma(t)$ for $w \in \mathcal C$. Under this identification, the map $\eta$ of \eqref{eq:eta} becomes $\eta(w) = \tau(\Lambda w)\Lambda$, since $\tau(\Lambda w) = \int_{\R}tw(t)\d\sigma(t)$. The map $\eta \co \mathcal C \to \mathcal C$ is completely positive. For a $\mathcal C$-valued cumulant of order two we write $\mathrm k_2^{\mathcal C}(a_1w,a_2) \ov{\mathrm{def}}{=} \mathrm k_2^{\mathcal C}(a_1w \ot a_2)$, see \cite[Section 9.2]{MS17}.

\begin{lemma}
\label{lem:Bsemi}
\begin{enumerate}
\item The family $(X_j)_{j \geq 1}$ is $\mathcal C$-valued semicircular: its only nonzero $\mathcal C$-valued cumulants are $\mathrm k^{\mathcal C}_2(X_jw,X_k) = \delta_{jk}\eta(w)$, $w \in \mathcal C$, $j,k \geq 1$.
\item For any integer $d \geq 1$, the system $(A,\iota,E_{\mathcal C},X_1,\ldots,X_d)$, where $\iota \co \L^\infty(\sigma) \to A$ is the identification of $\L^\infty(\sigma)$ with $\mathcal C$, is a $\sigma$-semicircular system with $d$ variables in the sense of Definition~\ref{def:system}, and the associated functional $\int_{\R}E_{\mathcal C}(\cdot)\d\sigma$ is the trace $\tau$.
\item Let $x = (x_1,x_2)$ be a pencil of size $s$ and put $Z \ov{\mathrm{def}}{=} \sum_{i=1}^{2}x_i \ot h_i \in \M_s \ot A$. Then $Z = \sum_{j=1}^{4}y_j(x) \ot X_j$, where the tuple $y(x) \in \M_s^4$ is defined by $y_{2k-1}(x) \ov{\mathrm{def}}{=} \tfrac{1}{\sqrt{2}}x_k$ and $y_{2k}(x) \ov{\mathrm{def}}{=} \tfrac{\i}{\sqrt{2}}x_k$ for $k = 1,2$. Moreover $\Phi_{y(x)} = \Phi_x$, $\Phi_{y(x)}^* = \Phi_x^*$ and $\Nf(y(x)) = \Nf(x)$.
\item The operators $|h_1|$ and $|X_1|$ have the same distribution for $\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. We apply \cite[Theorem 3.5 p.~1518]{NSS} to each finite subfamily of $(s_j)_{j \geq 1}$, with the intermediate algebra $\mathcal C$, the scalar algebra $\Cbb 1$ and the conditional expectation $\varphi|_{\mathcal C} \co \mathcal C \to \Cbb 1$. The faithfulness condition required there holds since $\varphi$ is a faithful trace. Since the $s_j$ are free from $\mathcal C$, \cite[Theorem 3.5]{NSS} shows that their $\mathcal C$-valued cumulants are obtained from their scalar cumulants by evaluating the interior arguments $w_1,\ldots,w_{k-1} \in \mathcal C$ through $\varphi$. For a free family of standard semicircular variables the only nonzero scalar cumulants are $\mathrm k_2(s_j,s_k) = \delta_{jk}$. Hence the only nonzero $\mathcal C$-valued cumulants of the $s_j$ are $\mathrm k^{\mathcal C}_2(s_jw,s_k) = \delta_{jk}\varphi(w)1$. The $\mathcal C$-valued cumulants are $\mathcal C$-bimodule maps on the balanced tensor powers of $A$ over $\mathcal C$ \cite[Remark 9(1) p.~240]{MS17}. Hence elements of $\mathcal C$ may be moved between neighbouring arguments and factored out at both ends. Applied to $X_j = \sqrt{M}\Lambda^{\frac{1}{2}}s_j\Lambda^{\frac{1}{2}}$, this gives the vanishing of all cumulants of order different from two and
\[
 \mathrm k^{\mathcal C}_2(X_jw,X_k)
 = M\Lambda^{\frac{1}{2}}\mathrm k^{\mathcal C}_2\big(s_j\Lambda^{\frac{1}{2}}w\Lambda^{\frac{1}{2}},s_k\big)\Lambda^{\frac{1}{2}}
 = \delta_{jk}M\varphi\big(\Lambda^{\frac{1}{2}}w\Lambda^{\frac{1}{2}}\big)\Lambda
 = \delta_{jk}\tau(\Lambda w)\Lambda .
\]

2. The map $E_{\mathcal C}$ is a normal unital completely positive $\mathcal C$-bimodule map with $E_{\mathcal C} \circ \iota = \iota$, and $\int_{\R}E_{\mathcal C}(B)\d\sigma = \tau(E_{\mathcal C}(B)) = M\varphi(E_{\mathcal C}(B)) = \tau(B)$ for $B \in A$, which is tracial. Let $n \geq 1$, let $j_1,\ldots,j_n \in \{1,\ldots,d\}$ and $w_1,\ldots,w_{n-1} \in \mathcal C$. By the first part and the moment--cumulant formula \cite[Definition 7 and (9.16) p.~240]{MS17}, the moment $E_{\mathcal C}(X_{j_1}w_1X_{j_2}\cdots w_{n-1}X_{j_n})$ is the sum, over the noncrossing pairings $\pi$ of $\{1,\ldots,n\}$ which pair only equal indices, of the nested evaluations of the cumulants $\mathrm k^{\mathcal C}_2(X_jb,X_k) = \delta_{jk}\eta(b)$, the elements of $\mathcal C$ between paired positions being inserted in the inner argument and those between consecutive blocks being multiplied, by the bimodularity of the cumulants \cite[Remark 9(1) p.~240]{MS17}. Let $q$ be the partner of $1$ in $\pi$. The restrictions of $\pi$ to $\{2,\ldots,q-1\}$ and to $\{q+1,\ldots,n\}$ are arbitrary noncrossing pairings of these intervals, and the nested evaluation of $\pi$ is
\[
\delta_{j_1j_q}\eta\big(w_1\mathrm{ev}_{\pi'}w_{q-1}\big)w_q\mathrm{ev}_{\pi''} ,
\]
where $\mathrm{ev}_{\pi'}$ and $\mathrm{ev}_{\pi''}$ are the nested evaluations of the two restrictions, with the conventions of Definition~\ref{def:system}. Summing over $q$, $\pi'$ and $\pi''$ gives \eqref{eq:first-return}.

3. Since $h_k = \tfrac{1}{\sqrt 2}(X_{2k-1}+\i X_{2k})$, we have $x_k \ot h_k = y_{2k-1}(x) \ot X_{2k-1}+y_{2k}(x) \ot X_{2k}$. For $V \in \M_s$ we have $y_{2k-1}(x)Vy_{2k-1}(x)^*+y_{2k}(x)Vy_{2k}(x)^* = \tfrac{1}{2}x_kVx_k^*+\tfrac{1}{2}(\i x_k)V(-\i x_k^*) = x_kVx_k^*$, and in the same way $y_{2k-1}(x)^*Vy_{2k-1}(x)+y_{2k}(x)^*Vy_{2k}(x) = x_k^*Vx_k$. Hence $\Phi_{y(x)} = \Phi_x$ and $\Phi_{y(x)}^* = \Phi_x^*$, and $\Nf(y(x)) = \Nf(x)$ since $\Nf$ depends only on $\Phi$ (Section~\ref{sec:pencils}).

4. Recall that $h_1 = \tfrac{1}{\sqrt 2}(X_1+\i X_2)$. By the first part, the only nonzero $\mathcal C$-valued cumulants of the pair $(h_1,h_1^*)$ are of order two, with
\[
 \mathrm k^{\mathcal C}_2(h_1w,h_1^*) = \mathrm k^{\mathcal C}_2(h_1^*w,h_1) = \eta(w) = \mathrm k^{\mathcal C}_2(X_1w,X_1)
 \quad \text{and} \quad
 \mathrm k^{\mathcal C}_2(h_1w,h_1) = \mathrm k^{\mathcal C}_2(h_1^*w,h_1^*) = 0 .
\]
By the moment--cumulant formula, the $\mathcal C$-valued moments of $(h_1^*h_1)^n$ and of $X_1^{2n}$, $n \geq 1$, are sums over noncrossing pairings of $\{1,\ldots,2n\}$ of nested evaluations of these cumulants. In the alternating word $h_1^*h_1\cdots h_1^*h_1$ every noncrossing pairing connects two positions of opposite parity, that is a letter $h_1$ with a letter $h_1^*$. Hence both sums are the sums over all noncrossing pairings of $\{1,\ldots,2n\}$ of the same nested evaluations of $\eta$. Thus $\tau((h_1^*h_1)^n) = \tau(X_1^{2n})$ for any $n \geq 1$. Since $|h_1|$ and $|X_1|$ are bounded positive operators, their distributions for $\tau$ coincide.
\end{proof}

\subsection{The comparison law}

For a pencil $x$ of size $s$ we use the element $Z = \sum_{i=1}^{2}x_i \ot h_i$ and the tuple $y(x)$ of Lemma~\ref{lem:Bsemi}, and the matrices $Z_N \ov{\mathrm{def}}{=} \sum_{i=1}^{2}x_i \ot H_i \in \M_s \ot \M_N$. We put $f_x \ov{\mathrm{def}}{=} f_{y(x)}$, with the function $f_y$ of \eqref{eq:fx} computed in the system of Lemma~\ref{lem:Bsemi}, part 2, and
\begin{equation}
\label{eq:Neps}
\Nf_\eps(x) \ov{\mathrm{def}}{=} \frac{1}{c_*L}(\Tr\ot\tau)(|Z|) .
\end{equation}
Let $\nu_\eps$ be the distribution of $|h_1|$ for $\tau$, that is the positive Borel measure on $[0,\infty)$ of total mass $M$ defined by $\nu_\eps(E) \ov{\mathrm{def}}{=} \tau(\one_E(|h_1|))$. These objects depend on the cutoff $\eps$.

\begin{prop}
\label{prop:law}
Let $x$ be a pencil of size $s$.
\begin{enumerate}
\item For any fixed $\eps \in (0,1)$ we have $\|Z_{\bd}(x)\|_1 \to \Nf_\eps(x)$ in probability as $N \to \infty$, where $\bd$ is the comparison model \eqref{eq:model} and $Z_{\bd}(x)$ is defined in \eqref{eq:Z}.
\item We have $\lim_{\eps \to 0}\Nf_\eps(x) = \Nf(x)$.
\item For any $\eps \in (0,1)$ and any $r > 0$ we have $\nu_\eps((r,\infty)) \leq \tfrac{2\kappa^{\frac{3}{2}}}{r}$. Moreover $\int_0^\infty t\d\nu_\eps(t) = \tau(|h_1|)$ satisfies $\tfrac{\tau(|h_1|)}{c_*L} \to 1$ as $\eps \to 0$.
\item Let $r = r(\eps) > 0$ satisfy $r\eps^{\frac{2}{3}} \to 0$ and $r\eps^{-\frac{2}{3}} \to \infty$ as $\eps \to 0$. Then for any $0 < \alpha < \beta \leq \infty$, we have
\begin{equation}
\label{eq:tail}
 \lim_{\eps \to 0}r\nu_\eps\big((r\alpha,r\beta)\big) = K\bigg(\frac{1}{\alpha}-\frac{1}{\beta}\bigg) ,
\end{equation}
with $\tfrac{1}{\infty} \ov{\mathrm{def}}{=} 0$, and the same limit holds for closed or half-open intervals. The distribution of $X_1$ for $\tau$ is symmetric with no atom at zero, and its restriction to $(0,\infty)$ is $\tfrac{1}{2}\nu_\eps$.
\end{enumerate}
\end{prop}

\begin{proof}
We proceed in three steps.

\smallskip
\noindent\emph{Step 1: the fixed cutoff.} Fix $\eps \in (0,1)$. The deterministic matrices $D^{\frac{1}{2}}$ satisfy $\|D^{\frac{1}{2}}\| \leq \eps^{-\frac{1}{2}}$, and for any integer $k \geq 0$
\[
 \frac{1}{N}\Tr\big(D^{\frac{k}{2}}\big) = \frac{1}{N}\sum_{j=1}^{N}Q_\sigma\bigg(\frac{j-\frac{1}{2}}{N}\bigg)^{\frac{k}{2}} \xra[N \to \infty]{} \int_0^1Q_\sigma(v)^{\frac{k}{2}}\d v = \varphi\big(\Lambda^{\frac{k}{2}}\big) ,
\]
since $Q_\sigma$ is continuous on $[0,1]$ and $Q_\sigma$ pushes the Lebesgue measure of $[0,1]$ to $\tfrac{\sigma}{M}$. Hence $D^{\frac{1}{2}}$ converges in distribution to $\Lambda^{\frac{1}{2}}$. By \cite[Theorem 4 p.~107]{MS17}, the family formed by the independent GUE matrices $X_1^0,Y_1^0,X_2^0,Y_2^0$ and the deterministic matrix $D^{\frac{1}{2}}$ converges almost surely in distribution, for $\tfrac{1}{N}\Tr$, to the family $(s_1,s_2,s_3,s_4,\Lambda^{\frac{1}{2}})$ for $\varphi$. In other words, for any noncommutative polynomial $\pi$ in five variables, we have almost surely
\[
 \frac{1}{N}\Tr\big(\pi(X_1^0,Y_1^0,X_2^0,Y_2^0,D^{\frac{1}{2}})\big) \xra[N \to \infty]{} \varphi\big(\pi(s_1,s_2,s_3,s_4,\Lambda^{\frac{1}{2}})\big) .
\]
Multiplying by $M$ and expanding, we deduce that, for any noncommutative polynomial $\pi$ in two variables,
\[
 (\Tr\ot\tau_N)\big(\pi(Z_N,Z_N^*)\big) \xra[N \to \infty]{} (\Tr\ot\tau)\big(\pi(Z,Z^*)\big) \quad \text{almost surely.}
\]
Indeed, $(\Tr\ot\tau_N)(\pi(Z_N,Z_N^*))$ is a finite linear combination, with coefficients given by traces of products of the $x_i$ and the $x_i^*$, of the numbers $\tau_N(\pi'(H_1,H_1^*,H_2,H_2^*))$ for polynomials $\pi'$.

We pass to continuous functions. Put $R \ov{\mathrm{def}}{=} (20\sqrt{M}\eps^{-1}\sum_{i=1}^{2}\|x_i\|)^2$. On the event $E_N \ov{\mathrm{def}}{=} \{\|G_1\| \leq 20,\ \|G_2\| \leq 20\}$, which satisfies $\mathbb P(E_N) \geq 1-8\e^{-2N}$ by Lemma~\ref{lem:gaussian-norm}, we have $\|Z_N^*Z_N\| \leq R$. Since $\|s_j\| = 2$ and $\|\Lambda\| \leq \eps^{-1}$, we have $\|X_j\| \leq 2\sqrt{M}\eps^{-1}$, hence $\|h_i\| \leq 2\sqrt{2}\sqrt{M}\eps^{-1}$, and also $\|Z^*Z\| \leq R$. Let $g \co [0,R] \to \R$ be continuous, extended by $g(R)$ on $(R,\infty)$, and let $\delta > 0$. By the Weierstrass theorem there is a polynomial $\pi$ with $\sup_{t \in [0,R]}|g(t)-\pi(t)| \leq \delta$. Since $(\Tr\ot\tau_N)(I) = (\Tr\ot\tau)(1) = sM$, we obtain on $E_N$
\begin{align*}
 \MoveEqLeft
 \Big|(\Tr\ot\tau_N)\big(g(Z_N^*Z_N)\big)-(\Tr\ot\tau)\big(g(Z^*Z)\big)\Big| \\
 &\leq 2\delta sM+\Big|(\Tr\ot\tau_N)\big(\pi(Z_N^*Z_N)\big)-(\Tr\ot\tau)\big(\pi(Z^*Z)\big)\Big| .
\end{align*}
The last term tends to $0$ almost surely and $\mathbb P(E_N^c) \to 0$. Since $\delta$ is arbitrary, we obtain
\[
 (\Tr\ot\tau_N)\big(g(Z_N^*Z_N)\big) \xra[N \to \infty]{} (\Tr\ot\tau)\big(g(Z^*Z)\big) \quad \text{in probability.}
\]
 For $g(t) = \sqrt{t}$ on $[0,R]$ the extended function of $Z_N^*Z_N$ equals $|Z_N|$ on $E_N$. The probability of disagreement tends to zero as $N \to \infty$. Since
\[
 \|Z_{\bd}(x)\|_1 = \lambda_N(\Tr\ot\Tr)(|Z_N|) \ov{\eqref{eq:model}}{=} \frac{1}{c_*L}(\Tr\ot\tau_N)(|Z_N|) ,
\]
this proves the first part.

For later use we record the class of expressions to which this argument applies. Since several noncommuting matrices have no joint continuous functional calculus, we only use one-variable functional calculus, applied successively. Let $s,m_0 \geq 1$ be integers with $m_0 \geq 2$. If $m_0 > 2$, we adjoin independent GUE matrices $X_k^0,Y_k^0$, $3 \leq k \leq m_0$, normalized as above and independent of $G_1,G_2$, so that the enumeration fixed after \eqref{eq:free-model} extends to $s_1,\ldots,s_{2m_0}$. Let $\mathscr E_{s,m_0}$ be the smallest class of formal expressions which contains the elements $e_{kl} \ot y$, where $1 \leq k,l \leq s$ and $y$ is one of the $2m_0+2$ formally selfadjoint symbols $1,s_1,\ldots,s_{2m_0},\Lambda^{\frac{1}{2}}$, and which is closed under sums, products, adjoints, multiplication by complex scalars and the operation $Y \mapsto g(Y)$, where $Y \in \mathscr E_{s,m_0}$ is formally selfadjoint and $g \co \R \to \Cbb$ is continuous. For $Y \in \mathscr E_{s,m_0}$ we denote by $Y_N \in \M_s \ot \M_N$ the matrix obtained by substituting $X_k^0$ for $s_{2k-1}$ and $Y_k^0$ for $s_{2k}$, $1 \leq k \leq m_0$, and $D^{\frac{1}{2}}$ for $\Lambda^{\frac{1}{2}}$, and by $Y_\infty \in \M_s \ot A$ the corresponding operator. Let $E_N^{(m_0)}$ be the event on which $\|X_k^0\| \leq 20$ and $\|Y_k^0\| \leq 20$ for $1 \leq k \leq m_0$. Each of the matrices $X_k^0,Y_k^0$ is an $N \times N$ $N$-Gaussian rectangle, as observed before Lemma~\ref{lem:gaussian-norm}, so that this lemma gives $\mathbb P(\|X_k^0\| > 20) \leq 4\e^{-2N}$ and the same for $Y_k^0$. Hence $\mathbb P(E_N^{(m_0)}) \geq 1-8m_0\e^{-2N}$. By induction on the construction, each $Y \in \mathscr E_{s,m_0}$ has a constant $R_Y > 0$, depending only on $Y$ and $\eps$, with $\|Y_\infty\| \leq R_Y$ and $\|Y_N\| \leq R_Y$ on $E_N^{(m_0)}$, and for each $\delta > 0$ there is an element $\pi$ of the $*$-algebra generated by the elements $e_{kl} \ot y$, that is a matrix of noncommutative polynomials, with $\|Y_\infty-\pi_\infty\| \leq \delta$ and $\|Y_N-\pi_N\| \leq \delta$ on $E_N^{(m_0)}$. For the generators this holds with $\pi = Y$, since $\|s_j\| = 2$, $\|X_k^0\|,\|Y_k^0\| \leq 20$ on $E_N^{(m_0)}$ and $\|\Lambda^{\frac{1}{2}}\|,\|D^{\frac{1}{2}}\| \leq \eps^{-\frac{1}{2}}$. For sums, adjoints and scalar multiples the claim is clear. For a product $YY'$ we telescope, $YY'-\pi\pi' = (Y-\pi)Y'+\pi(Y'-\pi')$, and use the bounds $R_{Y'}$ and $R_Y+\delta$. For $g(Y)$ with $Y$ formally selfadjoint, we may replace the approximating element $\pi$ of $Y$ by its formal real part $\tfrac{1}{2}(\pi+\pi^*)$, which approximates $Y$ as well, so that $\pi_N$ and $\pi_\infty$ are selfadjoint with norms at most $R_Y+1$ for $\delta \leq 1$. Let $\delta' > 0$ and choose, by the Weierstrass theorem, a polynomial $p$ in one variable with $|g(t)-p(t)| \leq \delta'$ for $|t| \leq R_Y+1$. For selfadjoint operators $V,V'$ with norms at most $R_Y+1$ we have $\|g(V)-g(V')\| \leq 2\delta'+\|p(V)-p(V')\| \leq 2\delta'+C_{p,R_Y}\|V-V'\|$, where $C_{p,R_Y}$ depends only on $p$ and $R_Y$, by telescoping the monomials of $p$. Applied to $(V,V') = (Y_N,\pi_N)$ and to $(V,V') = (Y_\infty,\pi_\infty)$, this shows that $g(Y)$ is approximated by the polynomial expression $p(\pi)$ within $3\delta'+C_{p,R_Y}\delta$, and we choose first $\delta'$ and then $\delta$ small. In these approximation estimates on $E_N^{(m_0)}$ and for the limit operators, the functions $g$ are only evaluated on the spectra of selfadjoint operators of norms at most $R_Y+1$, so that their values outside $[-R_Y-1,R_Y+1]$ play no role. By \cite[Theorem 4 p.~107]{MS17}, applied to the $2m_0$ independent GUE matrices and to $D^{\frac{1}{2}}$, the normalized traces of matrices of polynomials converge almost surely. Combining this with the polynomial approximations, with $|(\Tr\ot\tau_N)(Y_N-\pi_N)| \leq sM\delta$ on $E_N^{(m_0)}$, $|(\Tr\ot\tau)(Y_\infty-\pi_\infty)| \leq sM\delta$, and with $\mathbb P(E_N^{(m_0)}) \to 1$, we obtain that $(\Tr\ot\tau_N)(Y_N) \to (\Tr\ot\tau)(Y_\infty)$ in probability as $N \to \infty$, for any $Y \in \mathscr E_{s,m_0}$.

\smallskip
\noindent\emph{Step 2: pencils.} Let $x$ be a pencil of size $s$. By Lemma~\ref{lem:Bsemi}, parts 2 and 3, the element $Z$ is the element \eqref{eq:Z-general} of the $\sigma$-semicircular system $(A,\iota,E_{\mathcal C},X_1,\ldots,X_4)$ for the tuple $y(x)$. By Proposition~\ref{prop:dyson-limit},
\[
\Nf_\eps(x) = \frac{\mathfrak{n}_\eps(y(x))}{c_*L} \xra[\eps \to 0]{} \Nf(y(x)) = \Nf(x) .
\]
This proves the second part. Lemmas~\ref{lem:dyson} and \ref{lem:fx} apply to this system. In particular, for $a > 0$, the element $W = \i G(\i a)$ of Lemma~\ref{lem:dyson} is block diagonal, with the diagonal blocks $W_{11} = (\Id \ot E_{\mathcal C})(a(a^2+ZZ^*)^{-1})$ and $W_{22} = (\Id \ot E_{\mathcal C})(a(a^2+Z^*Z)^{-1})$, and the matrices $P_a,Q_a$ of Lemma~\ref{lem:dyson}, part 3, computed with $\Phi_{y(x)} = \Phi_x$, satisfy \eqref{eq:dyson}, \eqref{eq:fx-formula} and \eqref{eq:modulus-integral}.

\smallskip
\noindent\emph{Step 3: one coefficient.} We first consider $s = 1$ and $x = (1,0)$, so that $Z = h_1$, $\Phi_x(V) = \Phi_x^*(V) = V$ and $f_x(a) = \int_0^\infty\tfrac{t^2}{a^2+t^2}\d\nu_\eps(t)$. The pairs $(h_1,\Lambda)$ and $(h_1^*,\Lambda)$ have the same joint distribution, since $h_1^* = \tfrac{1}{\sqrt 2}(X_1-\i X_2)$ and $(X_1,-X_2,\Lambda)$ has the same joint distribution as $(X_1,X_2,\Lambda)$ by Lemma~\ref{lem:Bsemi}, part 1. Hence $E_{\mathcal C}(a(a^2+h_1h_1^*)^{-1}) = E_{\mathcal C}(a(a^2+h_1^*h_1)^{-1})$, that is $W_{11} = W_{22}$, and therefore $P_a = Q_a$. We put $q_a \ov{\mathrm{def}}{=} aQ_a > 0$, so that $Q_a = \tfrac{q_a}{a}$. Then \eqref{eq:dyson} and \eqref{eq:fx-formula}, with $\Phi_{y(x)}(V) = \Phi_{y(x)}^*(V) = V$, become
\begin{equation}
\label{eq:scalar}
 q_a = \int_{\R}\frac{t}{a+tq_a}\d\sigma(t)
 \quad \text{and} \quad
 f_{(1,0)}(a) = \frac{q_a}{a}\int_{\R}\frac{ta}{a+tq_a}\d\sigma(t) = q_a^2 .
\end{equation}
We bound $q_a$. Extending the integral to $(0,\infty)$ and substituting $t = \tfrac{a}{q_a}v$, we obtain
\[
 q_a \leq \int_0^\infty\frac{t^{-\frac{2}{3}}}{a+tq_a}\d t
 = a^{-\frac{2}{3}}q_a^{-\frac{1}{3}}\int_0^\infty\frac{v^{-\frac{2}{3}}}{1+v}\d v
 = \kappa a^{-\frac{2}{3}}q_a^{-\frac{1}{3}} ,
\]
since $\int_0^\infty\tfrac{v^{-\frac{2}{3}}}{1+v}\d v = \pi/\sin(\tfrac{\pi}{3}) = \tfrac{2\pi}{\sqrt 3} = \kappa$. Hence $q_a^{\frac{4}{3}} \leq \kappa a^{-\frac{2}{3}}$, that is
\begin{equation}
\label{eq:scalar-bound}
 f_{(1,0)}(a) = q_a^2 \leq \frac{\kappa^{\frac{3}{2}}}{a} ,\quad a > 0 .
\end{equation}
For $t > a$ we have $\tfrac{t^2}{a^2+t^2} > \tfrac{1}{2}$, so that $\tfrac{1}{2}\nu_\eps((a,\infty)) \leq f_{(1,0)}(a) \leq \tfrac{\kappa^{\frac{3}{2}}}{a}$. This is the first assertion of the third part.

Now, let $r = r(\eps)$ be as in the fourth part and let $b > 0$. Substituting $a = rb$ and $t = r^{\frac{3}{2}}u$ in \eqref{eq:scalar}, the number $\tilde q \ov{\mathrm{def}}{=} r^{\frac{1}{2}}q_{rb}$ satisfies
\[
 \tilde q = \int_{\eps r^{-\frac{3}{2}}}^{\eps^{-1}r^{-\frac{3}{2}}}\frac{u^{-\frac{2}{3}}}{b+u\tilde q}\d u .
\]
By the assumptions on $r$, the lower bound $\eps r^{-\frac{3}{2}} = (r\eps^{-\frac{2}{3}})^{-\frac{3}{2}}$ tends to $0$ and the upper bound $\eps^{-1}r^{-\frac{3}{2}} = (r\eps^{\frac{2}{3}})^{-\frac{3}{2}}$ tends to $\infty$. For fixed $b$, the right-hand side is a decreasing function of $\tilde q$ which converges, uniformly on compact subsets of $(0,\infty)$ by dominated convergence, to $\int_0^\infty\tfrac{u^{-\frac{2}{3}}}{b+u\tilde q}\d u = \kappa b^{-\frac{2}{3}}\tilde q^{-\frac{1}{3}}$. The unique positive root of $\tilde q = \kappa b^{-\frac{2}{3}}\tilde q^{-\frac{1}{3}}$ is $q_\star \ov{\mathrm{def}}{=} \kappa^{\frac{3}{4}}b^{-\frac{1}{2}}$. We compare the two equations. Denote by $\mathcal F_\eps(q)$ the right-hand side of the equation satisfied by $\tilde q$, regarded as a function of $q > 0$, and put $\mathcal F(q) \ov{\mathrm{def}}{=} \kappa b^{-\frac{2}{3}}q^{-\frac{1}{3}}$. The functions $q \mapsto q-\mathcal F_\eps(q)$ and $q \mapsto q-\mathcal F(q)$ are strictly increasing on $(0,\infty)$, and they vanish at $\tilde q$ and at $q_\star$ respectively. Let $0 < \theta < 1$. Since $q_\star(1+\theta)-\mathcal F(q_\star(1+\theta)) > 0 > q_\star(1-\theta)-\mathcal F(q_\star(1-\theta))$ and since $\mathcal F_\eps \to \mathcal F$ pointwise on $(0,\infty)$, we have $q_\star(1+\theta)-\mathcal F_\eps(q_\star(1+\theta)) > 0 > q_\star(1-\theta)-\mathcal F_\eps(q_\star(1-\theta))$ for $\eps$ small enough, and then $q_\star(1-\theta) < \tilde q < q_\star(1+\theta)$ by monotonicity. Hence $\tilde q \to q_\star = \kappa^{\frac{3}{4}}b^{-\frac{1}{2}}$ as $\eps \to 0$. Consequently, we have
\begin{equation}
\label{eq:interior-scale}
 rf_{(1,0)}(rb) = \tilde q^2 \xra[\eps \to 0]{} \frac{\kappa^{\frac{3}{2}}}{b} ,\quad b > 0 .
\end{equation}

We deduce \eqref{eq:tail}. Let $\mu_r$ be the positive measure on $[0,\infty)$ defined by $\int g\d\mu_r \ov{\mathrm{def}}{=} r\int_0^\infty g(\tfrac{t}{r})\d\nu_\eps(t)$, and let $m_r$ be the finite measure $\tfrac{t^2}{1+t^2}\d\mu_r(t)$ on the compactification $[0,\infty]$, without mass at $\infty$. For any $b > 0$ the function $g_b(t) \ov{\mathrm{def}}{=} \tfrac{1+t^2}{b^2+t^2}$ is continuous on $[0,\infty]$, and \eqref{eq:interior-scale} reads
\[
 \int_{[0,\infty]}g_b\d m_r = r\int_0^\infty\frac{t^2}{r^2b^2+t^2}\d\nu_\eps(t) = rf_{(1,0)}(rb) \xra[\eps \to 0]{} \frac{\kappa^{\frac{3}{2}}}{b} = \int_0^\infty g_b(t)\frac{K}{1+t^2}\d t ,
\]
since $\int_0^\infty\tfrac{K}{b^2+t^2}\d t = \tfrac{K\pi}{2b} = \tfrac{\kappa^{\frac{3}{2}}}{b}$. For $b > 0$ put $e_b(t) \ov{\mathrm{def}}{=} \tfrac{1}{b^2+t^2}$. Since $g_b = 1+(1-b^2)e_b$, the linear span $\mathcal G$ of the functions $g_b$, $b > 0$, contains $g_1 = 1$ and, for $b \neq 1$, the function $e_b = \tfrac{g_b-1}{1-b^2}$. It does not contain $e_1$: as rational functions of $u = t^2$, all the elements of $\mathcal G$ are regular at $u = -1$, whereas $e_1$ has a pole there. However, for $b > 0$ and $t \geq 0$,
\[
 |e_b(t)-e_1(t)| = \frac{|1-b^2|}{(b^2+t^2)(1+t^2)} \leq \frac{|1-b^2|}{b^2} ,
\]
so that $e_1$ belongs to the uniform closure $\ovl{\mathcal G}$ of $\mathcal G$ in $\C([0,\infty])$. Thus $\ovl{\mathcal G}$ is the uniform closure of the span of $1$ and of the functions $e_b$, $b > 0$. For $b \neq c$ we have $e_be_c = \tfrac{e_b-e_c}{c^2-b^2}$, and $e_b^2$ is the uniform limit of $\tfrac{e_b-e_c}{c^2-b^2}$ as $c \to b$. Hence $\ovl{\mathcal G}$ is an algebra. It contains the constants and separates the points of $[0,\infty]$, since $e_1$ is injective on $[0,\infty]$. By the Stone--Weierstrass theorem $\ovl{\mathcal G} = \C([0,\infty])$. The convergence of $\int g\d m_r$ holds for each $g \in \mathcal G$ by linearity. Since the masses $m_r([0,\infty]) = \int g_1\d m_r$ are bounded, it extends to every $g \in \ovl{\mathcal G}$ by uniform approximation, so that the measures $m_r$ converge weakly on $[0,\infty]$ to the measure $\tfrac{K}{1+t^2}\d t$, which has no atoms. Let $0 < \alpha < \beta \leq \infty$. The function $\tfrac{1+t^2}{t^2}$ is continuous and bounded on $[\alpha,\infty]$, hence $\mu_r((\alpha,\beta)) = \int_{(\alpha,\beta)}\tfrac{1+t^2}{t^2}\d m_r(t) \to \int_\alpha^\beta\tfrac{K}{t^2}\d t = K(\tfrac{1}{\alpha}-\tfrac{1}{\beta})$, and the same holds for closed or half-open intervals. Since $\mu_r((\alpha,\beta)) = r\nu_\eps((r\alpha,r\beta))$, this proves \eqref{eq:tail}.

The distribution of $X_1$ is symmetric since $(-s_1,\Lambda)$ and $(s_1,\Lambda)$ have the same joint distribution. By Lemma~\ref{lem:Bsemi}, part 4, the distribution of $|X_1|$ is $\nu_\eps$. Since $\Lambda\geq\eps 1$ and the standard semicircle law has no atom at zero, faithfulness gives $\ker s_1=\{0\}$. Multiplication on both sides by the invertible $\Lambda^{\frac{1}{2}}$ shows that $X_1$ has trivial kernel. Thus $\nu_\eps(\{0\})=0$. Hence the restriction of the distribution of $X_1$ to $(0,\infty)$ is $\tfrac{1}{2}\nu_\eps$.

It remains to prove the second assertion of the third part. For $s = 1$ and $x = (1,0)$ we have $Z = h_1$ and $\Nf((1,0)) = 1$, so that the second part gives $\tfrac{\tau(|h_1|)}{c_*L} = \Nf_\eps((1,0)) \to 1$ as $\eps \to 0$. We also record that
\[
\tau(h_1^*h_1) = \bigg(\int_{\R}t\d\sigma(t)\bigg)^2 \ov{\eqref{eq:first-moment}}{\leq} 9\eps^{-\frac{2}{3}} ,
\]
by the computation in the proof of Lemma~\ref{lem:fx}, part 2, applied with $y = y((1,0))$, for which $\sum_{j=1}^{4}\|y_j\|_2^2 = 1$.
This completes the proof of the third and fourth parts.
\end{proof}

\begin{cor}
\label{cor:G-exists}
There exists a sequence of pairs satisfying (G). More precisely, there exist integers $N_j \to \infty$, cutoffs $\eps_j \to 0$ and realizations $\bd^{(j)}$ of the comparison model \eqref{eq:model} with parameters $(N_j,\eps_j)$ such that the sequence $(\bd^{(j)})_{j \geq 1}$ satisfies (G).
\end{cor}

\begin{proof}
Let $(x^{(q)})_{q \geq 1}$ be an enumeration of the pencils of all sizes whose entries have rational real and imaginary parts, starting with $x^{(1)} = (1,0)$ and $x^{(2)} = (0,1)$ of size one. Let $j \geq 1$. By the second part of Proposition~\ref{prop:law}, there is $\eps_j \in (0,\tfrac{1}{j})$ such that $|\Nf_{\eps_j}(x^{(q)})-\Nf(x^{(q)})| \leq \tfrac{1}{2j}$ for $1 \leq q \leq j$. By the first part, for $N_j$ large enough the probability that $|\|Z_{\bd}(x^{(q)})\|_1-\Nf_{\eps_j}(x^{(q)})| \leq \tfrac{1}{2j}$ for all $1 \leq q \leq j$ is positive. Choose $N_j \geq j$ and a realization $\bd^{(j)}$ in this event. Then $\|Z_{\bd^{(j)}}(x^{(q)})\|_1 \to \Nf(x^{(q)})$ as $j \to \infty$ for any $q \geq 1$. In particular $\|b_i^{(j)}\|_1 \to 1$ for $i = 1,2$, so that the masses are bounded, say by $\Theta$. As in the proof of Proposition~\ref{prop:test}, the functions $y \mapsto \|Z_{\bd^{(j)}}(y)\|_1$ on pencils of size $s$ are $\Theta$-Lipschitz for $\sum_{i=1}^{2}\|y_i-y_i'\|_1$, and $\Nf$ is continuous. By density, $\|Z_{\bd^{(j)}}(x)\|_1 \to \Nf(x)$ for any pencil $x$. By Proposition~\ref{prop:test}, the sequence $(\bd^{(j)})$ satisfies (G).
\end{proof}



\section{Recovering an integrated distribution}
\label{sec:words}

We now show that the trace norms of rectangular pencils determine the integrals over all scales of the traces of words in a family of seventeen bounded observables attached to a pair. The observables are sixteen spectral bands of the left modulus $|b_1^*|$ at the scale $s$ and one compression involving the second coefficient (Proposition~\ref{prop:windows}). The starting point is a logarithmic determinant identity which recovers the integrated traces of words in the entries of a bounded transform of the column $(b_1,b_2)^{\mathsf T}$ (Lemma~\ref{lem:cycle}). Example~\ref{ex:orbit} shows that these integrated distributions do not determine the simultaneous unitary orbit of a pair.

\subsection{The column and the oriented cycle}

We return to arbitrary pairs $\bd = (b_1,b_2)$ of matrices of $\M_n$. A matrix field is a Borel measurable map $s \mapsto F(s)$ from $(0,\infty)$ into a matrix algebra $\M_{n'}$, where $n'$ may be a fixed multiple of $n$. For a matrix field $F$ such that $s \mapsto \Tr(F(s))$ is integrable we put
\begin{equation}
\label{eq:integrated-trace}
 \ttau(F) \ov{\mathrm{def}}{=} \int_0^\infty\Tr\big(F(s)\big)\d s ,
\end{equation}
and for a matrix field $F$ with $\ttau(F^*F) < \infty$ we put $\|F\|_{\L^2(\ttau)} \ov{\mathrm{def}}{=} \ttau(F^*F)^{\frac{1}{2}}$. We call it the integrated Hilbert--Schmidt norm. By the Cauchy--Schwarz inequality for $\Tr$ and for $\d s$, we have $|\ttau(F^*G)| \leq \|F\|_{\L^2(\ttau)}\|G\|_{\L^2(\ttau)}$. Moreover, if $\sup_{s > 0}\|F(s)\| \leq c$, then $\|FG\|_{\L^2(\ttau)} \leq c\|G\|_{\L^2(\ttau)}$ and $\|GF\|_{\L^2(\ttau)} \leq c\|G\|_{\L^2(\ttau)}$.

Consider the column $\columnb \ov{\mathrm{def}}{=}
\begin{bmatrix}
b_1 \\
b_2
\end{bmatrix} \in \M_{2n,n}$. For $s > 0$ we put
\begin{equation}
\label{eq:column}
 H(s) \ov{\mathrm{def}}{=} s^{-2}\columnb\columnb^* \in \M_2(\M_n) ,
 \quad
 T(s) \ov{\mathrm{def}}{=} H(s)\big(1+H(s)\big)^{-1} = \columnb\big(s^2+\columnb^*\columnb\big)^{-1}\columnb^* .
\end{equation}
We denote by $H_{kl}(s)$ and $T_{kl}(s)$, $k,l \in \{1,2\}$, the blocks of these $2 \times 2$ block matrices. Thus $H_{kl}(s) = s^{-2}b_kb_l^*$, $0 \leq T(s) \leq 1$ and $T_{kl}^* = T_{lk}$. If $\sigma_1,\ldots,\sigma_n$ are the singular values of $\columnb$, then $T(s)$ has the eigenvalues $\tfrac{\sigma_k^2}{s^2+\sigma_k^2}$ for $1 \leq k \leq n$ together with $n$ additional zeros, and $\ttau(T) = \sum_{k=1}^{n}\int_0^\infty\tfrac{\sigma_k^2}{s^2+\sigma_k^2}\d s = \tfrac{\pi}{2}\|\columnb\|_1$. Note that $\|\columnb\|_1 \leq \|b_1\|_1+\|b_2\|_1$ is at most the mass of $\bd$.

\begin{lemma}
\label{lem:cycle}
Let $(\bd^{(j)})_{j \geq 1}$ be a sequence of pairs with bounded masses. Suppose that for any rectangular pencil $x$ the limit $\lim_{j \to \infty}\|Z_{\bd^{(j)}}(x)\|_1$ exists. Then for any integer $p \geq 1$ and any indices $k_1,l_1,\ldots,k_p,l_p \in \{1,2\}$, the limit
\[
 \lim_{j \to \infty}\ttau\big(T^{(j)}_{k_1l_1}T^{(j)}_{k_2l_2}\cdots T^{(j)}_{k_pl_p}\big)
\]
exists, where $T^{(j)}$ is the field \eqref{eq:column} of $\bd^{(j)}$. This limit depends only on the limits of the trace norms of the pencils.
\end{lemma}

\begin{proof}
Let $B$ be a bound for the masses. Let $l \geq 1$ be an integer, put $\columnb_l \ov{\mathrm{def}}{=} I_l \ot \columnb \in \M_{2ln,ln}$ and $T_l \ov{\mathrm{def}}{=} I_l \ot T$. Let $D \in \M_l \ot \M_2$ be selfadjoint with $\|D\| < 1$, acting on the exterior indices, that is as $D \ot I_n$, which we suppress from the notation. We claim that
\begin{equation}
\label{eq:cycle}
 \pi\Big(\big\|(1+D)^{\frac{1}{2}}\columnb_l\big\|_1-\|\columnb_l\|_1\Big)
 = \sum_{p=1}^{\infty}\frac{(-1)^{p+1}}{p}\ttau\big((DT_l)^p\big) .
\end{equation}
Integration by parts gives $\int_0^\infty\log(1+\tfrac{u^2}{s^2})\d s = \pi u$ for any $u \geq 0$. Applying this to the singular values of a matrix $Y$, we obtain $\pi\|Y\|_1 = \int_0^\infty\log\det(1+s^{-2}Y^*Y)\d s$. With $Y_1 \ov{\mathrm{def}}{=} (1+D)^{\frac{1}{2}}\columnb_l$ and $Y_0 \ov{\mathrm{def}}{=} \columnb_l$, we have $Y_1^*Y_1 = \columnb_l^*(1+D)\columnb_l$. Taking the ratio of the two determinants before expanding and using $\det(1+AB) = \det(1+BA)$, we obtain
\[
 \frac{\det(s^2+Y_1^*Y_1)}{\det(s^2+Y_0^*Y_0)}
 = \det\Big(1+\big(s^2+\columnb_l^*\columnb_l\big)^{-1}\columnb_l^*D\columnb_l\Big)
 = \det\big(1+DT_l(s)\big) .
\]
The matrix $DT_l(s)$ is not selfadjoint in general, and we identify its eigenvalues. Put $X_s \ov{\mathrm{def}}{=} T_l(s)^{\frac{1}{2}}DT_l(s)^{\frac{1}{2}}$, which is selfadjoint with $\|X_s\| \leq \|D\| < 1$, since $0 \leq T_l(s) \leq 1$. Since $(DT_l(s))^p = DT_l(s)^{\frac{1}{2}}X_s^{p-1}T_l(s)^{\frac{1}{2}}$ for $p \geq 1$, the trace property gives $\Tr((DT_l(s))^p) = \Tr(X_s^p)$ for every $p \geq 1$, and the identity $\det(1+YZ) = \det(1+ZY)$ with $Y = DT_l(s)^{\frac{1}{2}}$ and $Z = T_l(s)^{\frac{1}{2}}$ gives $\det(1+DT_l(s)) = \det(1+X_s)$. Let $\mu_1,\ldots,\mu_{2ln}$ be the eigenvalues of $X_s$, which lie in $(-1,1)$. Then $\det(1+DT_l(s)) = \prod_k(1+\mu_k) > 0$, and its real logarithm is
\[
 \log\det(1+DT_l(s)) = \sum_k\log(1+\mu_k) = \sum_k\sum_{p=1}^{\infty}\frac{(-1)^{p+1}}{p}\mu_k^p = \sum_{p=1}^{\infty}\frac{(-1)^{p+1}}{p}\Tr\big((DT_l(s))^p\big) .
\]
Moreover $|\Tr((DT_l(s))^p)| = |\Tr(X_s^p)| \leq \|X_s\|^{p-1}\|X_s\|_1 \leq \|D\|^p\Tr(T_l(s))$, since $\|X_s\|_1 \leq \|D\|\Tr(T_l(s))$ by H\"older's inequality. Since $\ttau(T_l) = \tfrac{\pi}{2}l\|\columnb\|_1 \leq \tfrac{\pi}{2}lB$, the Fubini theorem allows us to integrate term by term, which proves \eqref{eq:cycle}.

The left-hand side of \eqref{eq:cycle} is a difference of trace norms of rectangular pencils. Indeed, with the column vectors $e_1,e_2 \in \Cbb^2$, we have $\columnb_l = \sum_{k=1}^{2}(I_l \ot e_k) \ot b_k$, so that $(1+D)^{\frac{1}{2}}\columnb_l = Z_{\bd}(x)$ for the pencil $x = ((1+D)^{\frac{1}{2}}(I_l \ot e_1),(1+D)^{\frac{1}{2}}(I_l \ot e_2))$ of $2l \times l$ matrices, and $\columnb_l = Z_{\bd}(I_l \ot e_1,I_l \ot e_2)$. Hence the left-hand side converges along the sequence. For $p \geq 1$ the function $c_{j,p}(D) \ov{\mathrm{def}}{=} \tfrac{(-1)^{p+1}}{p}\ttau((DT^{(j)}_l)^p)$ is a homogeneous polynomial of degree $p$ in the entries of $D$, and $|c_{j,p}(D)| \leq \tfrac{\pi}{2}lB\|D\|^p$. For $D = 0$ all coefficients vanish. Fix a selfadjoint $D$ with $0 < \|D\| < 1$ and consider $tD$ for real $t$ with $|t| < \|D\|^{-1}$. Along any subsequence there is a further subsequence along which $c_{j,p}(D)$ converges for every $p$, by a diagonal extraction. By dominated convergence of the power series in $t$, the limit of the left-hand side of \eqref{eq:cycle} at $tD$ is then the power series $\sum_{p=1}^{\infty}t^p\lim c_{j,p}(D)$. Here we used the homogeneity $c_{j,p}(tD) = t^pc_{j,p}(D)$ and the summable bound $\tfrac{\pi}{2}lB(|t|\|D\|)^p$. Since the left-hand side of \eqref{eq:cycle} at $tD$ converges along the whole sequence, the function $t \mapsto \sum_{p=1}^{\infty}t^p\lim c_{j,p}(D)$ does not depend on the subsequence, and by the uniqueness of the coefficients of a power series, these limits do not depend on the subsequence either. Hence $c_{j,p}(D)$ converges as $j \to \infty$ for any selfadjoint $D$ with $0 < \|D\| < 1$ and any $p \geq 1$, and its limit is determined by the limits of the trace norms of pencils. For an arbitrary selfadjoint $D \neq 0$ we apply this to $D' \ov{\mathrm{def}}{=} \tfrac{D}{2\|D\|}$ and use $c_{j,p}(D) = (2\|D\|)^pc_{j,p}(D')$, by homogeneity of degree $p$. A sequence of polynomials of degree at most $p$ on the finite-dimensional real vector space of selfadjoint matrices which converges pointwise has convergent coefficients, since the coefficients are linear combinations of finitely many values. Moreover a complex polynomial in the entries of $D \in \M_l \ot \M_2$ is determined by its restriction to the selfadjoint matrices, since $\M_l \ot \M_2$ is the complexification of this real space. Indeed, writing $D = \sum_\alpha z_\alpha B_\alpha$ in a real basis $(B_\alpha)_\alpha$ of the selfadjoint matrices, the polynomial contains only $z_\alpha$ and no conjugate variables. Its coefficients in these coordinates are the same for real and complex $z_\alpha$. Consequently, $c_{j,p}(D)$ converges for any $D \in \M_l \ot \M_2$.

Now, fix $p \geq 1$ and indices $k_1,l_1,\ldots,k_p,l_p$. Take $l \ov{\mathrm{def}}{=} p$, index the basis of $\Cbb^p$ by $\Z/p\Z$, and put
\[
 D \ov{\mathrm{def}}{=} \sum_{r=1}^{p}e_{r,r+1} \ot e_{l_{r-1}k_r} \in \M_p \ot \M_2 ,
\]
with $l_0 \ov{\mathrm{def}}{=} l_p$. Since $e_{ab}T = \sum_{c=1}^{2}e_{ac} \ot T_{bc}$ for the matrix units $e_{ab}$ of $\M_2$, only products along the oriented cycle $r \mapsto r+1$ survive in $(DT_p)^p$. Explicitly, since $D$ acts as $D \ot I_n$ and $T_p = I_p \ot T$, we have
\[
 DT_p = \sum_{r=1}^{p}\sum_{c=1}^{2}e_{r,r+1} \ot e_{l_{r-1}c} \ot T_{k_rc} \in \M_p \ot \M_2 \ot \M_n ,
\]
and a product $e_{r_1,r_1+1}e_{r_2,r_2+1}$ of matrix units of $\M_p$ is nonzero only if $r_2 = r_1+1$ in $\Z/p\Z$. The second matrix unit at step $r$ is $e_{l_{r-1}c_r}$ and its coefficient is $T_{k_rc_r}$. Multiplication by the next matrix unit forces $c_r = l_r$, including the last step by the trace. Hence the terms of $(DT_p)^p$ with starting vertex $r_0 \in \Z/p\Z$ have the total trace
\[
 \Tr\Big(e_{r_0r_0} \ot e_{l_{r_0-1}l_{r_0-1}} \ot T_{k_{r_0}l_{r_0}}T_{k_{r_0+1}l_{r_0+1}}\cdots T_{k_{r_0+p-1}l_{r_0+p-1}}\Big)
 = \Tr\big(T_{k_1l_1}T_{k_2l_2}\cdots T_{k_pl_p}\big) ,
\]
where the indices of $k$ and $l$ are read in $\Z/p\Z$, by the cyclicity of the trace of $\M_n$, the traces of $e_{r_0r_0} \in \M_p$ and of $e_{l_{r_0-1}l_{r_0-1}} \in \M_2$ being equal to one. Each of the $p$ choices of starting vertex thus contributes the same cyclic trace, even when letters repeat. This gives
\[
 \Tr\big((DT_p)^p\big) = p\Tr\big(T_{k_1l_1}T_{k_2l_2}\cdots T_{k_pl_p}\big) .
\]
Integrating over $s$, we obtain $c_{j,p}(D) = \tfrac{(-1)^{p+1}}{p}\ttau((DT_p^{(j)})^p) = (-1)^{p+1}\ttau(T^{(j)}_{k_1l_1}\cdots T^{(j)}_{k_pl_p})$. Hence $\ttau(T^{(j)}_{k_1l_1}\cdots T^{(j)}_{k_pl_p})$ converges as $j \to \infty$, and its limit depends only on the limits of the trace norms of the pencils. Since $T_{kl}^* = T_{lk}$, these are all the words in the blocks of $T$ and their adjoints.
\end{proof}

\subsection{Bounded observables}

Let $1 = a_0 < a_1 < \cdots < a_{16} = 2$ be the points with $\tfrac{1}{a_{k-1}}-\tfrac{1}{a_k} = \tfrac{1}{32}$, that is $a_k = \tfrac{32}{32-k}$ for $0 \leq k \leq 16$. They divide $[1,2]$ into sixteen successive intervals of equal mass $\tfrac{1}{32}$ for the measure $t^{-2}\d t$. We put $I_k \ov{\mathrm{def}}{=} [a_{k-1},a_k)$ for $1 \leq k \leq 15$ and $I_{16} \ov{\mathrm{def}}{=} [a_{15},a_{16}]$. The smallest distance between two successive points is $a_1-a_0 = \tfrac{1}{31}$. Let $C_0 \geq 1$ be a constant, which will be fixed in Section~\ref{sec:gap}. Let $f \co \R \to \R$ be the continuous function defined by $f(y) \ov{\mathrm{def}}{=} y$ for $|y| \leq C_0$, $f(y) \ov{\mathrm{def}}{=} \sgn(y)(2C_0-|y|)$ for $C_0 \leq |y| \leq 2C_0$ and $f(y) \ov{\mathrm{def}}{=} 0$ for $|y| \geq 2C_0$. It is $1$-Lipschitz, $\|f\|_\infty = C_0$ and $f(0) = 0$. For a square matrix $A$, which need not be selfadjoint, we write $\sym A \ov{\mathrm{def}}{=} \tfrac{1}{2}(A+A^*)$. For instance, for the pair $(1,\i)$ of $1 \times 1$ matrices the entry $H_{21}(s) = \tfrac{\i}{s^2}$ of the matrix $H(s)$ of \eqref{eq:column} is not selfadjoint, whereas $\sym(H_{21}(s)) = 0$ is. For a pair $\bd$ and $s > 0$ we define
\begin{equation}
\label{eq:window}
 E_k \ov{\mathrm{def}}{=} \one_{I_k}\big(\sqrt{H_{11}}\big) ,\quad 1 \leq k \leq 16 ,\quad
 E \ov{\mathrm{def}}{=} \sum_{k=1}^{16}E_k ,\quad
 S \ov{\mathrm{def}}{=} f\big(E\sym(H_{21})E\big) ,
\end{equation}
where all the operators depend on $s$, and we call $\mathcal Z \ov{\mathrm{def}}{=} (\mathcal Z_1,\ldots,\mathcal Z_{17}) \ov{\mathrm{def}}{=} (E_1,\ldots,E_{16},S)$ the system of $\bd$. Note that $\sqrt{H_{11}(s)} = \tfrac{|b_1^*|}{s}$, so that $E(s) = \one_{[1,2]}(\tfrac{|b_1^*|}{s})$. All the matrices of the system are selfadjoint and supported by $E$, that is $\mathcal Z_\nu = E\mathcal Z_\nu E$ for $1 \leq \nu \leq 17$, since $f(0) = 0$. If $\sigma_1,\ldots,\sigma_n$ are the singular values of $b_1$, the substitution $s = \tfrac{\sigma_k}{y}$ gives
\begin{equation}
\label{eq:tauE}
 \ttau(E) = \sum_{k=1}^{n}\int_0^\infty\one_{[1,2]}\Big(\frac{\sigma_k}{s}\Big)\d s = \sum_{k=1}^{n}\sigma_k\int_1^2\frac{\d y}{y^2} = \frac{\|b_1\|_1}{2} .
\end{equation}
In the same way $\ttau(E_k) = \tfrac{\|b_1\|_1}{32}$ for $1 \leq k \leq 16$. We also use a second construction for a pair $(X,Y)$ of selfadjoint matrices of $\M_n$, namely
\begin{equation}
\label{eq:real}
 E_k \ov{\mathrm{def}}{=} \one_{I_k}\Big(\frac{X}{s}\Big) ,\quad 1 \leq k \leq 16 ,\quad
 E \ov{\mathrm{def}}{=} \sum_{k=1}^{16}E_k ,\quad
 S \ov{\mathrm{def}}{=} f\Big(E\frac{Y}{s}E\Big) .
\end{equation}
In this case $\ttau(E) = \tfrac{1}{2}\Tr(X_+)$, where $X_+$ is the positive part of $X$. The mass of $(X,Y)$ is $\|X\|_1+\|Y\|_1$.

Let $h \in \M_r$ be a density with eigenvalues $\lambda_1,\ldots,\lambda_r$. The system of the amplified pair $\bd \ot h = (b_1 \ot h,b_2 \ot h)$ is unitarily conjugate, by $I_n \ot W$ with $W$ diagonalizing $h$ followed by the permutation grouping the vectors $e_i \ot e_q$ first by $q$ and then by $i$, to the direct sum over $1 \leq q \leq r$ of the systems of $\lambda_q\bd$. Since $H(s)$ for $\lambda_q\bd$ equals $H(\tfrac{s}{\lambda_q})$ for $\bd$ if $\lambda_q > 0$, the system of $\lambda_q\bd$ at the parameter $s$ is the system of $\bd$ at the parameter $\tfrac{s}{\lambda_q}$. If $\lambda_q = 0$, the system of $\lambda_q\bd$ is zero, since $E = 0$ and $f(0) = 0$. Consequently, for any word $w$ of length at least one in the matrices of the system, the substitution $s = \lambda_q s'$ gives
\[
 \ttau\big(w(\mathcal Z_{\bd \ot h})\big) = \sum_{q : \lambda_q > 0}\lambda_q\ttau\big(w(\mathcal Z_{\bd})\big) = \ttau\big(w(\mathcal Z_{\bd})\big) .
\]
Thus amplification preserves all integrated moments of the system. Conjugating $\bd$ by a unitary $U$, that is replacing $b_i$ by $Ub_iU^*$, conjugates the system by $U$. The same properties hold for \eqref{eq:real}.

We use three elementary facts of matrix analysis.

\begin{lemma}
\label{lem:calculus}
Let $X,Y$ be selfadjoint operators on a finite-dimensional Hilbert space $\mathcal K$.
\begin{enumerate}
\item If $g \co \R \to \Cbb$ is Lipschitz with constant $c$, then $\|g(X)-g(Y)\|_2 \leq c\|X-Y\|_2$.
\item If $X,Y \geq 0$, then $\|(1+X)^{-1}-(1+Y)^{-1}\|_2 \leq \rank(X-Y)^{\frac{1}{2}}$.
\item If $g \in \C_0(\R)$ and $\theta > 0$, there is a constant $C_{g,\theta}$ depending only on $g$ and $\theta$ such that $\|g(X)-g(Y)\|_2 \leq C_{g,\theta}\rank(X-Y)^{\frac{1}{2}}+2\theta(\dim\mathcal K)^{\frac{1}{2}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Let $(\xi_k)$ and $(\zeta_l)$ be orthonormal eigenbases of $X$ and $Y$ with eigenvalues $(x_k)$ and $(y_l)$. The matrix entries of $g(X)-g(Y)$ are $\la(g(X)-g(Y))\xi_k,\zeta_l\ra = (g(x_k)-g(y_l))\la\xi_k,\zeta_l\ra$, and those of $X-Y$ are $(x_k-y_l)\la\xi_k,\zeta_l\ra$. Summing the squares of the moduli, we obtain $\|g(X)-g(Y)\|_2^2 \leq c^2\sum_{k,l}|x_k-y_l|^2|\la\xi_k,\zeta_l\ra|^2 = c^2\|X-Y\|_2^2$.

2. We have $(1+X)^{-1}-(1+Y)^{-1} = (1+X)^{-1}(Y-X)(1+Y)^{-1}$, which has rank at most $\rank(X-Y)$. Since $0 \leq (1+X)^{-1},(1+Y)^{-1} \leq 1$, the difference has operator norm at most one. Since $\|A\|_2 \leq \rank(A)^{\frac{1}{2}}\|A\|$ for any operator $A$, the assertion follows.

3. The functions $x \mapsto (x+\i)^{-1}$ and $x \mapsto (x-\i)^{-1}$ generate a selfadjoint subalgebra of $\C_0(\R)$ which separates the points and vanishes nowhere. By the Stone--Weierstrass theorem, there is a polynomial $r$ without constant term in these two functions with $\|g-r\|_\infty \leq \theta$. For $z = \pm\i$ the resolvent identity $(X-z)^{-1}-(Y-z)^{-1} = (X-z)^{-1}(Y-X)(Y-z)^{-1}$ shows that each resolvent changes by an operator of rank at most $\rank(X-Y)$ and of norm at most $2$, and all resolvents have norm at most $1$. Telescoping each monomial of $r$, we obtain $\|r(X)-r(Y)\|_2 \leq C_r\rank(X-Y)^{\frac{1}{2}}$, where $C_r$ is twice the sum over the monomials of $r$ of the modulus of the coefficient times the degree. Moreover $\|g(X)-r(X)\|_2 \leq \theta(\dim\mathcal K)^{\frac{1}{2}}$ and the same holds for $Y$. We can take $C_{g,\theta} \ov{\mathrm{def}}{=} C_r$.
\end{proof}

We now introduce a truncation of the column. For $R \geq 1$ let $g_R \co [0,1] \to [0,R]$ be the function defined by $g_R(t) \ov{\mathrm{def}}{=} \min(\tfrac{t}{1-t},R)$ for $t < 1$ and $g_R(1) \ov{\mathrm{def}}{=} R$. Since $H = T(1-T)^{-1}$, we have
\begin{equation}
\label{eq:HR}
 H^{[R]} \ov{\mathrm{def}}{=} g_R(T) = \min(H,R) .
\end{equation}
The derivative of $t \mapsto \tfrac{t}{1-t}$ is $(1-t)^{-2}$, which is at most $(1+R)^2$ for $t \leq \tfrac{R}{1+R}$. Hence $g_R$ is Lipschitz with constant $(1+R)^2$. Moreover $g_R(t) \leq (1+R)t$ for $t \in [0,1]$. The rank $r_R(s)$ of $H(s)-H^{[R]}(s) = (H(s)-R)_+$ is the number of singular values $\sigma_k$ of $\columnb$ with $\sigma_k > \sqrt{R}s$. Hence
\begin{equation}
\label{eq:rankR}
 \int_0^\infty r_R(s)\d s = \sum_{k=1}^{n}\int_0^\infty\one_{(\sqrt{R}s,\infty)}(\sigma_k)\d s = \frac{\|\columnb\|_1}{\sqrt{R}} .
\end{equation}

We next estimate the dependence of $T$ on $\bd$. Let $\bd,\bd'$ be pairs of $n \times n$ matrices with masses at most $B$ and put $\delta \ov{\mathrm{def}}{=} \sum_{i=1}^{2}\|b_i-b'_i\|_1$. Then $\|\columnb-\columnb'\|_1 \leq \delta$. Consider the selfadjoint matrix
\[
 A \ov{\mathrm{def}}{=}
 \begin{bmatrix}
 0 & \columnb^* \\
 \columnb & 0
 \end{bmatrix} \in \M_{3n} ,
\]
whose modulus is $|A| = |\columnb| \oplus |\columnb^*|$, and define $A'$ in the same way. Then $\|A-A'\|_1 = 2\|\columnb-\columnb'\|_1 \leq 2\delta$ and $\|A\|_1,\|A'\|_1 \leq 2B$. By \eqref{eq:modulus-close} and since $|\columnb^*|-|\columnb'^*|$ is a diagonal block of $|A|-|A'|$, we obtain $\||\columnb^*|-|\columnb'^*|\|_1 \leq 2\delta+\sqrt{8\delta B}$. The Powers--St\o rmer inequality \eqref{eq:Powers-Stormer} gives
\begin{equation}
\label{eq:root-modulus}
 \Big\|\sqrt{|\columnb^*|}-\sqrt{|\columnb'^*|}\Big\|_2^2 \leq 2\delta+\sqrt{8\delta B} .
\end{equation}
For $u,v \geq 0$ we have
\begin{equation}
\label{eq:root}
 \int_0^\infty\bigg|\frac{u^2}{s^2+u^2}-\frac{v^2}{s^2+v^2}\bigg|^2\d s \leq \frac{\pi}{2}\big|\sqrt{u}-\sqrt{v}\big|^2 .
\end{equation}
Indeed, put $\phi_s(y) \ov{\mathrm{def}}{=} \tfrac{y^4}{s^2+y^4}$ for $y \geq 0$, so that the integrand is $|\phi_s(\sqrt u)-\phi_s(\sqrt v)|^2$. We have $\partial_y\phi_s(y) = \tfrac{4y^3s^2}{(s^2+y^4)^2}$, and the substitution $s = y^2z$ gives $\int_0^\infty|\partial_y\phi_s(y)|^2\d s = \int_0^\infty\tfrac{16z^4}{(1+z^2)^4}\d z = \tfrac{\pi}{2}$ for any $y > 0$. Minkowski's integral inequality applied to $\phi_s(\sqrt u)-\phi_s(\sqrt v) = \int_{\sqrt v}^{\sqrt u}\partial_y\phi_s(y)\d y$ gives \eqref{eq:root}. Now $T(s) = \psi_s(|\columnb^*|)$ with $\psi_s(u) \ov{\mathrm{def}}{=} \tfrac{u^2}{s^2+u^2}$. Writing the entries of $T(s)-T'(s)$ in eigenbases of $|\columnb^*|$ and $|\columnb'^*|$ as in the proof of Lemma~\ref{lem:calculus}, part 1, integrating with \eqref{eq:root} and using \eqref{eq:root-modulus}, we obtain
\begin{equation}
\label{eq:Tcont}
 \|T-T'\|_{\L^2(\ttau)}^2 \leq \frac{\pi}{2}\Big\|\sqrt{|\columnb^*|}-\sqrt{|\columnb'^*|}\Big\|_2^2 \leq \frac{\pi}{2}\big(2\delta+\sqrt{8\delta B}\big) .
\end{equation}

\begin{prop}
\label{prop:windows}
\begin{enumerate}
\item Let $(\bd^{(j)})_{j \geq 1}$ be a sequence of pairs with bounded masses such that $\lim_{j \to \infty}\|Z_{\bd^{(j)}}(x)\|_1$ exists for any rectangular pencil $x$. Let $p \geq 1$ and $\nu_1,\ldots,\nu_p \in \{1,\ldots,17\}$. Then the limit $\lim_{j \to \infty}\ttau(\mathcal Z_{\nu_1}^{(j)}\cdots\mathcal Z_{\nu_p}^{(j)})$ exists, where $\mathcal Z^{(j)}$ is the system \eqref{eq:window} of $\bd^{(j)}$. It depends only on the limits of the trace norms of the pencils.
\item Let $B > 0$. There is a function $\omega_B \co (0,\infty) \to (0,\infty)$ with $\lim_{\delta \to 0}\omega_B(\delta) = 0$, depending only on $B$ and $C_0$, with the following property. For any $n \geq 1$ and any pairs $\bd,\bd'$ of $n \times n$ matrices with masses at most $B$ and with $\sum_{i=1}^{2}\|b_i-b'_i\|_1 \leq \delta$, the systems of \eqref{eq:window} satisfy
\begin{equation}
\label{eq:windows-continuity}
 \|E-E'\|_{\L^2(\ttau)}+\sum_{\nu=1}^{17}\|\mathcal Z_\nu-\mathcal Z'_\nu\|_{\L^2(\ttau)} \leq \omega_B(\delta) .
\end{equation}
The same holds for the systems \eqref{eq:real} of pairs $(X,Y)$, $(X',Y')$ of selfadjoint matrices with masses at most $B$ and with $\|X-X'\|_1+\|Y-Y'\|_1 \leq \delta$. Replacing $\omega_B(\delta)$ by $\inf_{\delta' \geq \delta}\omega_B(\delta')$, we may and do assume that $\omega_B$ is nondecreasing. This infimum is still a valid bound in \eqref{eq:windows-continuity}, since two pairs with $\sum_{i=1}^{2}\|b_i-b'_i\|_1 \leq \delta$ satisfy the same inequality with $\delta'$ in place of $\delta$ for any $\delta' \geq \delta$, and in the same way for the systems \eqref{eq:real}, but its positivity is not apparent from this definition. Since it is nondecreasing in $\delta$, a zero at some $\delta_1 > 0$ would give a zero on the whole interval $(0,\delta_1]$. In fact it is positive, since it bounds the left-hand side of \eqref{eq:windows-continuity} for the pairs $(0,0)$ and $(\min(\delta,B),0)$ of $1 \times 1$ matrices, which have masses at most $B$ and satisfy $\sum_{i=1}^{2}\|b_i-b'_i\|_1 \leq \delta$, and for which $\|E-E'\|_{\L^2(\ttau)}^2 = \ttau(E') = \tfrac{1}{2}\min(\delta,B) > 0$ by \eqref{eq:tauE}, but we do not use this. Replacing it further by $\delta+\inf_{\delta' \geq \delta}\omega_B(\delta')$, which is at most $\delta+\omega_B(\delta)$ and hence tends to zero as $\delta \to 0$, we may and do assume that $\omega_B$ is positive and nondecreasing, with values in $(0,\infty)$. We also put $\omega_B(0) \ov{\mathrm{def}}{=} 0$: for $\delta = 0$ the two pairs coincide, so that the two systems coincide and both sides of \eqref{eq:windows-continuity} vanish.
\end{enumerate}
\end{prop}

\begin{proof}
We first prove the second part for \eqref{eq:window}. Let $\bd,\bd'$ be as in the statement. Throughout the proof $C$ denotes an absolute constant which may change from line to line.

\emph{The bands.} Let $0 < \eta \leq \tfrac{1}{62}$, which is half the smallest distance between two successive points $a_k$, and put $N_\eta \ov{\mathrm{def}}{=} \bigcup_{k=0}^{16}(a_k-\eta,a_k+\eta)$, a disjoint union of seventeen intervals. For $1 \leq k \leq 16$ let $\chi_{k,\eta} \co [0,\infty) \to [0,1]$ be the continuous function equal to $\one_{I_k}$ outside $N_\eta$ and affine on each component of $N_\eta$. It vanishes outside $[1-\eta,2+\eta]$ and is Lipschitz with constant $\tfrac{1}{2\eta}$, and $|\one_{I_k}-\chi_{k,\eta}| \leq \one_{N_\eta}$. Put $u(s) \ov{\mathrm{def}}{=} \sqrt{H_{11}(s)} = \tfrac{|b_1^*|}{s}$. Since $E_k$ and $\chi_{k,\eta}(u)$ commute, the substitution $s = \tfrac{\sigma}{y}$ for each singular value $\sigma$ of $b_1$ gives
\begin{equation}
\label{eq:band-smoothing}
 \big\|E_k-\chi_{k,\eta}(u)\big\|_{\L^2(\ttau)}^2 \leq \ttau\big(\one_{N_\eta}(u)\big) = \|b_1\|_1\int_{N_\eta}\frac{\d y}{y^2} \leq 34\eta\Big(1-\frac{1}{62}\Big)^{-2}\|b_1\|_1 \leq 36\eta B ,
\end{equation}
since $N_\eta$ has total length $34\eta$ and is contained in $[1-\tfrac{1}{62},\infty)$.
Put $V \ov{\mathrm{def}}{=} H_{11}(1+H_{11})^{-1}$, so that $\chi_{k,\eta}(u) = \tilde\chi_{k,\eta}(V)$ with $\tilde\chi_{k,\eta}(v) \ov{\mathrm{def}}{=} \chi_{k,\eta}(\sqrt{\tfrac{v}{1-v}})$ for $v \in [0,1)$ and $\tilde\chi_{k,\eta}(1) \ov{\mathrm{def}}{=} 0$. Since $\chi_{k,\eta}$ vanishes outside $[\tfrac{1}{2},\tfrac{5}{2}]$ and since the derivative of $v \mapsto \sqrt{\tfrac{v}{1-v}}$ is bounded on $[\tfrac{1}{5},\tfrac{25}{29}]$, the function $\tilde\chi_{k,\eta}$ is Lipschitz on $[0,1]$ with constant $\tfrac{C}{\eta}$.

Let $R \geq 1$, put $X_R \ov{\mathrm{def}}{=} (H^{[R]})_{11} \geq 0$ and $V_R \ov{\mathrm{def}}{=} X_R(1+X_R)^{-1}$. The block $H_{11}-X_R$ of $H-H^{[R]}$ has rank at most $r_R(s)$. Since $V-V_R = (1+X_R)^{-1}-(1+H_{11})^{-1}$, Lemma~\ref{lem:calculus}, parts 1 and 2, gives
\begin{equation}
\label{eq:band-truncation}
 \big\|\tilde\chi_{k,\eta}(V)-\tilde\chi_{k,\eta}(V_R)\big\|_2 \leq \frac{C}{\eta}\|V-V_R\|_2 \leq \frac{C}{\eta}r_R(s)^{\frac{1}{2}} .
\end{equation} For the second pair, the function $x \mapsto \tfrac{x}{1+x}$ is $1$-Lipschitz on $[0,\infty)$ and taking a block does not increase the Hilbert--Schmidt norm. With Lemma~\ref{lem:calculus}, part 1, and \eqref{eq:HR}, we obtain
\[
 \|V_R-V'_R\|_2 \leq \|X_R-X'_R\|_2 \leq \big\|g_R(T)-g_R(T')\big\|_2 \leq (1+R)^2\|T-T'\|_2 .
\]
Integrating, using \eqref{eq:rankR} with $\|\columnb\|_1 \leq B$ and the triangle inequality in $\L^2(\ttau)$, we obtain
\begin{equation}
\label{eq:band-continuity}
 \|E_k-E'_k\|_{\L^2(\ttau)} \leq 2(36\eta B)^{\frac{1}{2}}+\frac{2C}{\eta}\Big(\frac{B}{\sqrt{R}}\Big)^{\frac{1}{2}}+\frac{C}{\eta}(1+R)^2\|T-T'\|_{\L^2(\ttau)} .
\end{equation}
The same bound holds for $E = \one_{[1,2]}(u)$, with the corresponding smoothed function. Choosing first $\eta$, then $R$, and using \eqref{eq:Tcont}, we obtain a modulus of continuity for the bands which depends only on $B$.

\emph{The compression.} Put $A \ov{\mathrm{def}}{=} \sym(H_{21})$ and $A_R \ov{\mathrm{def}}{=} \sym((H^{[R]})_{21})$. Then $\|A_R\| \leq R$ and $\rank(A-A_R) \leq 2r_R(s)$. Let $\mathcal K(s)$ be the range of $E(s)$. Since $f(0) = 0$, the operator $f(EAE)$ is the operator $f(EAE|_{\mathcal K})$ on $\mathcal K$ extended by zero, and the same holds for $A_R$. Let $\theta \in (0,1]$. Lemma~\ref{lem:calculus}, part 3, on $\mathcal K$ gives $\|f(EAE)-f(EA_RE)\|_2 \leq C_{f,\theta}(2r_R)^{\frac{1}{2}}+2\theta(\rank E)^{\frac{1}{2}}$. Integrating, with $\ttau(E) \leq \tfrac{B}{2}$ and \eqref{eq:rankR}, we obtain
\begin{equation}
\label{eq:compression-truncation}
 \big\|S-f(EA_RE)\big\|_{\L^2(\ttau)} \leq 2C_{f,\theta}\Big(\frac{B}{\sqrt{R}}\Big)^{\frac{1}{2}}+2\theta B^{\frac{1}{2}} .
\end{equation}
Since $f$ is $1$-Lipschitz, Lemma~\ref{lem:calculus}, part 1, gives
\begin{align*}
 \big\|f(EA_RE)-f(E'A'_RE')\big\|_2
 &\leq \big\|(E-E')A_RE\big\|_2+\big\|E'(A_R-A'_R)E\big\|_2+\big\|E'A'_R(E-E')\big\|_2 \\
 &\leq 2R\|E-E'\|_2+(1+R)^2\|T-T'\|_2 ,
\end{align*}
since $\|A_R-A'_R\|_2 \leq \|g_R(T)-g_R(T')\|_2$. Integrating, we obtain
\[
 \|S-S'\|_{\L^2(\ttau)} \leq 4C_{f,\theta}\Big(\frac{B}{\sqrt{R}}\Big)^{\frac{1}{2}}+4\theta B^{\frac{1}{2}}+2R\|E-E'\|_{\L^2(\ttau)}+(1+R)^2\|T-T'\|_{\L^2(\ttau)} .
\]
Choosing first $\theta$, then $R$, and using the estimate for $E$ and \eqref{eq:Tcont}, we obtain \eqref{eq:windows-continuity} for \eqref{eq:window}.

\emph{The real system \eqref{eq:real}.} Let $(X,Y)$ and $(X',Y')$ be as in the statement. Since $X_+ = \tfrac{1}{2}(X+|X|)$, the estimate \eqref{eq:modulus-close} applied to the selfadjoint matrices $X,X'$ gives $\|X_+-X'_+\|_1 \leq \tfrac{1}{2}(\|X-X'\|_1+\||X|-|X'|\|_1) \leq \delta+\sqrt{2\delta B}$, and the same holds for $Y_\pm$. Put $T_X \ov{\mathrm{def}}{=} \psi_s(X_+)$ and $T_\pm \ov{\mathrm{def}}{=} \psi_s(Y_\pm)$ with $\psi_s(u) = \tfrac{u^2}{s^2+u^2}$. As in \eqref{eq:Tcont}, with the Powers--St\o rmer inequality, we have $\|T_X-T'_X\|_{\L^2(\ttau)}^2 \leq \tfrac{\pi}{2}(\delta+\sqrt{2\delta B})$ and the same bound for $T_\pm$. Since the intervals $I_k$ lie in $(0,\infty)$, we have $E_k = \one_{I_k}(\tfrac{X_+}{s})$, and $\chi_{k,\eta}(\tfrac{X_+}{s}) = \tilde\chi_{k,\eta}(T_X)$. Hence the argument for the bands applies without truncation, since $\tilde\chi_{k,\eta}$ is Lipschitz on $[0,1]$, with the threshold error $\ttau(\one_{N_\eta}(\tfrac{X_+}{s})) \leq 36\eta\Tr(X_+) \leq 36\eta B$.

For the compression, let $R \geq 1$ and let $c_R(\tfrac{Y}{s})$ be the clipping of $\tfrac{Y}{s}$ at $\pm R$, that is the function $y \mapsto \max(-R,\min(y,R))$ applied to $\tfrac{Y}{s}$. The difference $\tfrac{Y}{s}-c_R(\tfrac{Y}{s})$ has rank equal to the number of eigenvalues $\mu$ of $Y$ with $|\mu| > Rs$, whose integral over $s \in (0,\infty)$ is $\tfrac{\|Y\|_1}{R}$. Lemma~\ref{lem:calculus}, part 3, applies on the range of $E$ as above. Let $\varphi_\eta \co [0,\infty) \to [0,1]$ be the continuous function equal to $0$ on $[0,\eta]$, to $1$ on $[2\eta,\infty)$ and affine on $[\eta,2\eta]$, and put $k_{R,\eta}(w) \ov{\mathrm{def}}{=} \min(w,R)\varphi_\eta(w)$ for $w \geq 0$. Put $Y_R \ov{\mathrm{def}}{=} k_{R,\eta}(\tfrac{Y_+}{s})-k_{R,\eta}(\tfrac{Y_-}{s})$. The eigenvalues of $c_R(\tfrac{Y}{s})$ and $Y_R$ differ only for the eigenvalues $\mu$ of $Y$ with $|\mu| < 2\eta s$, and then by at most $\tfrac{|\mu|}{s}$. Hence, with sums over the nonzero eigenvalues $\mu$ of $Y$ counted with multiplicity, the zero eigenvalues contributing zero,
\[
 \Big\|c_R\Big(\frac{Y}{s}\Big)-Y_R\Big\|_{\L^2(\ttau)}^2 \leq \sum_{\mu \neq 0}\int_0^\infty\frac{\mu^2}{s^2}\one_{(0,2\eta s)}(|\mu|)\d s = \sum_{\mu \neq 0}\mu^2\frac{2\eta}{|\mu|} = 2\eta\|Y\|_1 .
\]
As a function of $v \in [0,1)$, the function $k_{R,\eta}(\sqrt{\tfrac{v}{1-v}})$ vanishes near $0$, is constant equal to $R$ near $1$ and is Lipschitz on $[0,1]$ with a constant $c_{R,\eta}$ depending only on $R$ and $\eta$. Since $Y_+$ and $Y_-$ have orthogonal supports and $k_{R,\eta}(0) = 0$, Lemma~\ref{lem:calculus}, part 1, gives $\|Y_R-Y'_R\|_2 \leq c_{R,\eta}(\|T_+-T'_+\|_2+\|T_--T'_-\|_2)$. The argument for the compression of \eqref{eq:window} now applies with $Y_R$ in place of $A_R$, using $\|Y_R\| \leq R$ and the $1$-Lipschitz property of $f$ for the additional error $\|c_R(\tfrac{Y}{s})-Y_R\|_{\L^2(\ttau)}$.

We now prove the first part. Let $B$ be a bound for the masses of the $\bd^{(j)}$. We fix five parameters
\[
 \theta_1 \in (0,1] ,\quad R \geq 1 ,\quad \eta \in \Big(0,\frac{1}{62}\Big] ,\quad R_E \geq 1 ,\quad \theta \in \Big(0,\frac{1}{4}\Big] .
\]
The bands are approximated with the truncation level $R_E$, the smoothing width $\eta$ and the precision $\theta$. The compression is approximated with the truncation level $R$, the precision $\theta_1$ in Lemma~\ref{lem:calculus}, part 3, and the precision $\theta$ for the polynomials. We construct for every pair $\bd$ of mass at most $B$ approximants of the matrices of its system by polynomials without constant term in the blocks of $T$, with errors in $\L^2(\ttau)$ and operator norms controlled independently of $\bd$. The operator norms will also be bounded independently of the five parameters.

\emph{Approximation of the bands.} By the proof of the second part, applied with the truncation level $R_E$, we have $\|E_k-\tilde\chi_{k,\eta}(V_{R_E})\|_{\L^2(\ttau)} \leq \epsi_1 \ov{\mathrm{def}}{=} (36\eta B)^{\frac{1}{2}}+\tfrac{C}{\eta}(\tfrac{B}{\sqrt{R_E}})^{\frac{1}{2}}$, where $X_{R_E} \ov{\mathrm{def}}{=} (H^{[R_E]})_{11}$ and $V_{R_E} \ov{\mathrm{def}}{=} X_{R_E}(1+X_{R_E})^{-1}$. We have $\tilde\chi_{k,\eta}(V_{R_E}) = F_k(X_{R_E})$ with $F_k(x) \ov{\mathrm{def}}{=} \chi_{k,\eta}(\sqrt{x})$, which vanishes on $[0,\tfrac{1}{4}]$. Hence the function $x \mapsto \tfrac{F_k(x)}{x}$, extended by $0$ at $x = 0$, is continuous on $[0,R_E]$, since it vanishes on $(0,\tfrac{1}{4}]$. By the Weierstrass theorem there is a polynomial $q_k$ with real coefficients such that $|\tfrac{F_k(x)}{x}-q_k(x)| \leq \tfrac{\theta}{R_E}$ for $x \in [0,R_E]$. Put $p_k(x) \ov{\mathrm{def}}{=} xq_k(x)$. Then $|F_k(x)-p_k(x)| \leq \tfrac{\theta x}{R_E} \leq \theta$ on $[0,R_E]$, so that $\|p_k(X_{R_E})\| \leq 1+\theta$ and
\begin{align*}
 \big\|F_k(X_{R_E})-p_k(X_{R_E})\big\|_2^2
 &\leq \frac{\theta^2}{R_E^2}\Tr(X_{R_E}^2) \leq \frac{\theta^2}{R_E}\Tr(X_{R_E}) \\
 &\leq \frac{\theta^2(1+R_E)}{R_E}\Tr(T) \leq 2\theta^2\Tr(T) ,
\end{align*}
since $\Tr(X_{R_E}) \leq \Tr(g_{R_E}(T)) \leq (1+R_E)\Tr(T)$. Write $p_k(x) = \sum_{e=1}^{\deg p_k}\gamma_{k,e}x^e$, which has no constant term. Put $C_{q_k,R_E} \ov{\mathrm{def}}{=} \sum_{e=1}^{\deg p_k}|\gamma_{k,e}|e(R_E+1)^{e-1}$. The function $t \mapsto \tfrac{g_{R_E}(t)}{t}$ is continuous on $[0,1]$, with value $1$ at $0$. Hence there is a polynomial $P_E$ with real coefficients such that $P_E(0) = 0$ and $|g_{R_E}(t)-P_E(t)| \leq \theta't$ for $t \in [0,1]$, where $\theta' \ov{\mathrm{def}}{=} \tfrac{\theta}{1+\max_kC_{q_k,R_E}}$. Put $\hat X \ov{\mathrm{def}}{=} (P_E(T))_{11}$, which is selfadjoint. Then $\|X_{R_E}-\hat X\|_2^2 \leq \|g_{R_E}(T)-P_E(T)\|_2^2 \leq \theta'^2\Tr(T)$ and $\|\hat X\| \leq R_E+\theta' \leq R_E+1$. Telescoping the monomials of $p_k$ in operator norm and in Hilbert--Schmidt norm, all factors having norm at most $R_E+1$, we obtain
\begin{gather*}
 \big\|p_k(X_{R_E})-p_k(\hat X)\big\| \leq C_{q_k,R_E}\theta' \leq \theta ,\\
 \big\|p_k(X_{R_E})-p_k(\hat X)\big\|_2 \leq C_{q_k,R_E}\|X_{R_E}-\hat X\|_2 \leq \theta\Tr(T)^{\frac{1}{2}} .
\end{gather*}
Put $\hat E_k \ov{\mathrm{def}}{=} p_k(\hat X)$. It is selfadjoint and $\|\hat E_k\| \leq 1+2\theta \leq \tfrac{3}{2}$. Integrating with $\ttau(T) \leq \tfrac{\pi}{2}B$ and using $(1+\sqrt 2)(\tfrac{\pi}{2})^{\frac{1}{2}} < 4$, we obtain
\[
 \|E_k-\hat E_k\|_{\L^2(\ttau)} \leq \epsi_1+4\theta B^{\frac{1}{2}} .
\]
In the same way we obtain an approximant $\hat E$ of $E$ with $\|\hat E\| \leq \tfrac{3}{2}$ and the same error bound. These approximants are polynomials without constant term in the blocks of $T$, and the bounds $\tfrac{3}{2}$ do not depend on the parameters or on $\bd$.

\emph{Approximation of the compression.} By the proof of the second part, applied with the truncation level $R$ and the precision $\theta_1$, we have $\|S-f(EA_RE)\|_{\L^2(\ttau)} \leq \epsi_2 \ov{\mathrm{def}}{=} 2C_{f,\theta_1}(\tfrac{B}{\sqrt R})^{\frac{1}{2}}+2\theta_1B^{\frac{1}{2}}$. Choose a polynomial $P$ with real coefficients such that $P(0) = 0$ and $|g_R(t)-P(t)| \leq \theta t$ for $t \in [0,1]$, and put $\hat A \ov{\mathrm{def}}{=} \sym((P(T))_{21})$. Then $\|\hat A\| \leq R+1$ and $\|A_R-\hat A\|_2 \leq \|g_R(T)-P(T)\|_2 \leq \theta\Tr(T)^{\frac{1}{2}}$. Since $f$ is $1$-Lipschitz and $\|\hat E\| \leq \tfrac{3}{2}$, we have
\[
 \big\|f(EA_RE)-f(\hat E\hat A\hat E)\big\|_2
 \leq R\|E-\hat E\|_2+\frac{3}{2}\|A_R-\hat A\|_2+\frac{3}{2}(R+1)\|E-\hat E\|_2 ,
\]
where the norm of the second occurrence of the selfadjoint approximant $\hat E$ appears as a factor. The spectrum of $\hat E\hat A\hat E$ lies in $[-R_1,R_1]$ with $R_1 \ov{\mathrm{def}}{=} \tfrac{9}{4}(R+1)$. Since $f(y) = y$ for $|y| \leq C_0$, the function $y \mapsto \tfrac{f(y)}{y}$, extended by $1$ at $y = 0$, is continuous on $[-R_1,R_1]$. Hence there is a polynomial $q_f$ with real coefficients such that $|f(y)-yq_f(y)| \leq \tfrac{\theta|y|}{R_1}$ for $|y| \leq R_1$. Put $\hat S \ov{\mathrm{def}}{=} \hat E\hat A\hat Eq_f(\hat E\hat A\hat E)$, which is selfadjoint with $\|\hat S\| \leq C_0+\theta \leq C_0+1$, and $\|f(\hat E\hat A\hat E)-\hat S\|_2 \leq \tfrac{\theta}{R_1}\|\hat E\hat A\hat E\|_2 \leq \theta\|\hat E\|_2$. Integrating, with $\|\hat E\|_{\L^2(\ttau)} \leq \ttau(E)^{\frac{1}{2}}+\|E-\hat E\|_{\L^2(\ttau)}$ and $\ttau(E) \leq \tfrac{B}{2}$, we obtain
\[
 \|S-\hat S\|_{\L^2(\ttau)} \leq \epsi_3 \ov{\mathrm{def}}{=} \epsi_2+\Big(\frac{5R}{2}+\frac{3}{2}+\theta\Big)\big(\epsi_1+4\theta B^{\frac{1}{2}}\big)+\frac{3}{2}\theta\Big(\frac{\pi B}{2}\Big)^{\frac{1}{2}}+\theta\Big(\frac{B}{2}\Big)^{\frac{1}{2}} .
\]
The error $\epsi_3$, as well as the errors $\epsi_1+4\theta B^{\frac{1}{2}}$ of the bands, tends to zero if we choose first $\theta_1$, then $R$, then $\eta$, then $R_E$, then $\theta$, the polynomials being chosen afterwards. Indeed $\theta_1$ controls the term $2\theta_1B^{\frac{1}{2}}$, then $R$ controls $2C_{f,\theta_1}(\tfrac{B}{\sqrt R})^{\frac{1}{2}}$, then $\eta$ controls $(\tfrac{5R}{2}+2)(36\eta B)^{\frac{1}{2}}$, then $R_E$ controls $(\tfrac{5R}{2}+2)\tfrac{C}{\eta}(\tfrac{B}{\sqrt{R_E}})^{\frac{1}{2}}$, and finally $\theta$ controls the remaining terms.

\emph{Limits of integrated words.} Put $\hat{\mathcal Z} \ov{\mathrm{def}}{=} (\hat E_1,\ldots,\hat E_{16},\hat S)$. All the matrices $\mathcal Z_\nu$, $\hat{\mathcal Z}_\nu$, $E$ and $\hat E$ have operator norm at most $C_{\mathrm{op}} \ov{\mathrm{def}}{=} C_0+1$. Put $C_{\mathrm{HS}} \ov{\mathrm{def}}{=} (\tfrac{(1+C_0^2)B}{2})^{\frac{1}{2}}+1$. Since the bands $E_k$ are subprojections of $E$ and $\|S\| \leq C_0$, we have $\|\mathcal Z_\nu\|_{\L^2(\ttau)}^2 \leq (1+C_0^2)\ttau(E) \leq \tfrac{(1+C_0^2)B}{2}$ and $\|E\|_{\L^2(\ttau)}^2 = \ttau(E) \leq \tfrac{B}{2}$. We assume from now on that the parameters are chosen so that $\epsi_1+4\theta B^{\frac{1}{2}} \leq 1$ and $\epsi_3 \leq 1$. This is possible, since these errors tend to zero for the above order of choices. Then the triangle inequality gives $\|\hat{\mathcal Z}_\nu\|_{\L^2(\ttau)} \leq \|\mathcal Z_\nu\|_{\L^2(\ttau)}+\|\mathcal Z_\nu-\hat{\mathcal Z}_\nu\|_{\L^2(\ttau)} \leq C_{\mathrm{HS}}$, and the same inequality with $E$ and $\hat E$ in place of $\mathcal Z_\nu$ and $\hat{\mathcal Z}_\nu$ gives $\|\hat E\|_{\L^2(\ttau)} \leq C_{\mathrm{HS}}$. Thus all these matrices have integrated Hilbert--Schmidt norm at most $C_{\mathrm{HS}}$, a constant which depends only on $B$ and $C_0$. Let $p \geq 2$ and $\nu_1,\ldots,\nu_p \in \{1,\ldots,17\}$. Telescoping and using the cyclicity of the trace and the Cauchy--Schwarz inequality for $\ttau$, we obtain
\[
 \Big|\ttau\big(\mathcal Z_{\nu_1}\cdots\mathcal Z_{\nu_p}\big)-\ttau\big(\hat{\mathcal Z}_{\nu_1}\cdots\hat{\mathcal Z}_{\nu_p}\big)\Big|
 \leq \sum_{r=1}^{p}\big\|\mathcal Z_{\nu_r}-\hat{\mathcal Z}_{\nu_r}\big\|_{\L^2(\ttau)}C_{\mathrm{op}}^{p-2}C_{\mathrm{HS}} ,
\]
since in each term the other $p-1 \geq 1$ factors are bounded in operator norm by $C_{\mathrm{op}}$ and one of them in $\L^2(\ttau)$ by $C_{\mathrm{HS}}$. A word of length one is treated by inserting $E$ as a second factor, since $\ttau(\mathcal Z_\nu) = \ttau(E\mathcal Z_\nu)$, and by comparing with $\ttau(\hat E\hat{\mathcal Z}_\nu)$. Accordingly, for a word $w = \mathcal Z_\nu$ of length one we put $w(\hat{\mathcal Z}) \ov{\mathrm{def}}{=} \hat E\hat{\mathcal Z}_\nu$. Hence for any word $w$ in the system, $|\ttau(w(\mathcal Z))-\ttau(w(\hat{\mathcal Z}))| \leq \epsi_w$, uniformly over pairs of mass at most $B$, where $\epsi_w$ depends only on $w$, $B$, $C_0$ and the five parameters, and tends to zero for the above order of choices. Expanding the polynomials, $\ttau(w(\hat{\mathcal Z}))$ is a finite linear combination of integrated words of length at least one in the blocks of $T$. By Lemma~\ref{lem:cycle}, the limit of $\ttau(w(\hat{\mathcal Z}^{(j)}))$ as $j \to \infty$ exists. The integrated traces of words are complex numbers in general, so that we use the Cauchy criterion. Put $z_j \ov{\mathrm{def}}{=} \ttau(w(\mathcal Z^{(j)}))$ and $\hat z_j \ov{\mathrm{def}}{=} \ttau(w(\hat{\mathcal Z}^{(j)}))$ for $j \geq 1$. For any $j,k \geq 1$ the triangle inequality gives
\[
 |z_j-z_k| \leq |z_j-\hat z_j|+|\hat z_j-\hat z_k|+|\hat z_k-z_k| \leq 2\epsi_w+|\hat z_j-\hat z_k| .
\]
Since $(\hat z_j)_{j \geq 1}$ converges, we obtain $\limsup_{j,k \to \infty}|z_j-z_k| \leq 2\epsi_w$. Choosing the five parameters in the above order so that $\epsi_w \to 0$, we see that $(z_j)_{j \geq 1}$ is a Cauchy sequence of complex numbers, hence converges. Finally, let $(\bd'^{(j)})_{j \geq 1}$ be another sequence satisfying the hypotheses of the first part, with the same limits of the trace norms of the pencils. The sequence $\bd^{(1)},\bd'^{(1)},\bd^{(2)},\bd'^{(2)},\ldots$ obtained by interleaving also satisfies these hypotheses, so that its integrated words converge. Hence the limits of the integrated words of $(\bd^{(j)})$ and of $(\bd'^{(j)})$ coincide, and they depend only on the limits of the trace norms of the pencils.
\end{proof}

\begin{remark}
\label{rem:probability}
\normalfont
For random pairs, convergence in probability of the integrated words follows from convergence in probability of the trace norms of the pencils by the subsequence criterion. Indeed, from any subsequence one extracts a further subsequence along which the trace norms of a countable dense family of pencils, including the two coordinates, converge almost surely. Along this subsequence the masses are bounded almost surely, and the triangle inequality extends the convergence to all pencils, that is to all square pencils, hence, by the zero padding described after Proposition~\ref{prop:test}, which does not change $\|Z_{\bd}(x)\|_1$, to all rectangular pencils, as required in Proposition~\ref{prop:windows}, part 1. Proposition~\ref{prop:windows} then applies pathwise. Given any two sequences of indices $j_m,k_m \to \infty$ as $m \to \infty$, first extract a common subsequence of the indices $m$ along which the pencil norms for both sequences converge almost surely to the same limits on this countable family. Interleave the two extracted sequences and apply the proposition pathwise. The differences of integrated words converge almost surely to zero along this common subsequence. The subsequence criterion gives the Cauchy property in probability.
\end{remark}

\begin{example}
\label{ex:orbit}
\normalfont
The pairs $(e_{11},e_{22})$ and $(e_{12},e_{21})$ of matrices of $\M_2$ have identical matrix norms but different values of $\beta_1$.
\end{example}

\begin{proof}
Let $F \ov{\mathrm{def}}{=} e_{12}+e_{21}$ be the flip. Then $e_{11}F = e_{12}$ and $e_{22}F = e_{21}$. The map $b \mapsto bF$ on $(\M_2)_*$ is the preadjoint of the complete isometry $z \mapsto Fz$ of $\M_2$, hence a complete isometry. Thus the two pairs have the same matrix norms at every level. The first pair is diagonal, hence $\beta_1(e_{11},e_{22}) = 0$. For the second pair, let $h$ be a density, $U$ a unitary and $a$ a diagonal matrix with $\eta \ov{\mathrm{def}}{=} \|U(e_{12}\ot h)U^*-a\|_1 \leq 1$. Put $c \ov{\mathrm{def}}{=} U(e_{12}\ot h)U^*$. Then $|c| = U(e_{22}\ot h)U^*$ and $|c^*| = U(e_{11}\ot h)U^*$, so that $\||c|-|c^*|\|_1 = 2$. Since $a$ is normal, we have $|a| = |a^*|$. The estimate \eqref{eq:modulus-close} applied to $(c,a)$ and to $(c^*,a^*)$, with $\|c\|_1 = 1$ and $\|a\|_1 \leq 1+\eta$, gives
\[
 2 = \big\||c|-|c^*|\big\|_1 \leq \big\||c|-|a|\big\|_1+\big\||a^*|-|c^*|\big\|_1 \leq 2\Big(\eta+\sqrt{2\eta(1+\eta)}\Big) .
\]
The function $\eta \mapsto \eta+\sqrt{2\eta(1+\eta)}$ is increasing on $[0,\infty)$ and takes the value one at a unique point $\eta_0$. Squaring $1-\eta = \sqrt{2\eta(1+\eta)}$ gives $\eta^2+4\eta-1 = 0$, so that $\eta_0 = \sqrt{5}-2 > \tfrac{1}{5}$. Hence $\eta \geq \eta_0$, and this also holds if $\eta > 1$, since $\eta_0 < 1$. Since the first coordinate contributes only one of the two terms of \eqref{eq:beta}, we conclude that $\beta_1(e_{12},e_{21}) \geq \sqrt{5}-2 > \tfrac{1}{5}$. Thus the integrated distributions recovered in this section, which only depend on the matrix norms, do not determine the simultaneous unitary orbit of a pair.
\end{proof}



\section{A spectral gap for the product trace}
\label{sec:gap}

In this section we show that, for every sequence of matrix models of $\OH_2$, the intertwining operator between two independent copies of the system of Section~\ref{sec:words} has a limiting distribution, for the normalized product trace, which is supported away from zero (Theorem~\ref{thm:gap}). The limiting moments depend only on the function $\Nf$, by Proposition~\ref{prop:windows}, so that they can be computed in two independent copies of the Gaussian comparison model of Section~\ref{sec:law}. In this model we sample a scale according to the rank of the window, we condition on the first coefficient, and we use the conditional Gaussian law of the compression built from the second coefficient to exclude approximate intertwiners by small ball estimates and nets. The gap concerns limiting moments: no lower bound in operator norm or as an operator inequality at finite sizes is claimed (Remark~\ref{rem:no-uniform-gap}).

\subsection{The statement}

Let $\bd$ and $\bd'$ be pairs of $n \times n$ and $n' \times n'$ matrices with $\|b_1\|_1 > 0$ and $\|b'_1\|_1 > 0$, and let $\mathcal Z = (E_1,\ldots,E_{16},S)$ and $\mathcal Z' = (E'_1,\ldots,E'_{16},S')$ be their systems \eqref{eq:window}, the first one depending on a parameter $s > 0$ and the second one on an independent parameter $t > 0$. A corner field of $\bd$ is a bounded measurable matrix field $F$ with $F(s) = E(s)F(s)E(s)$ for any $s > 0$, two corner fields being identified if they agree for almost every $s$, and we put
\[
 \phi_{\bd}(F) \ov{\mathrm{def}}{=} \frac{\ttau(F)}{\ttau(E)} .
\]
For $s,t > 0$ let $\mathcal K(s,t)$ be the space of matrices $V \in \M_{n,n'}$ with $V = E(s)VE'(t)$, equipped with the Hilbert--Schmidt inner product. For $X \in \M_n$ with $X = E(s)XE(s)$ and $Y \in \M_{n'}$ with $Y = E'(t)YE'(t)$ we denote by $X \ot Y^{\mathsf T}$ the operator $V \mapsto XVY$ on $\mathcal K(s,t)$. This notation is consistent with the identification of $E(s)\Cbb^n \ot \ovl{E'(t)\Cbb^{n'}}$ with $\mathcal K(s,t)$ by $v \ot \ovl{w} \mapsto vw^*$, and we have $\Tr_{\mathcal K(s,t)}(X \ot Y^{\mathsf T}) = \Tr(X)\Tr(Y)$. A product corner field is a measurable family $D = (D(s,t))_{s,t > 0}$ of operators $D(s,t)$ on the spaces $\mathcal K(s,t)$, measurability meaning that the operator $\tilde D(s,t)$ on the Hilbert--Schmidt space $\M_{n,n'}$, equal to $D(s,t)$ on $\mathcal K(s,t)$ and to zero on its orthogonal complement, is a Borel function of $(s,t)$, with $\sup_{s,t > 0}\|D(s,t)\| < \infty$, two such fields being identified if they agree for almost every $(s,t)$, and we put
\[
 (\phi_{\bd}\ot\phi_{\bd'}^{\oppo})(D) \ov{\mathrm{def}}{=} \frac{1}{\ttau(E)\ttau'(E')}\int_0^\infty\int_0^\infty\Tr_{\mathcal K(s,t)}\big(D(s,t)\big)\d s\d t ,
\]
where $\ttau'$ is the integrated trace for the parameter $t$. The integral converges absolutely, since $|\Tr_{\mathcal K(s,t)}(D(s,t))| \leq \|D(s,t)\|\rank E(s)\rank E'(t)$ and $\int_0^\infty\int_0^\infty\rank E(s)\rank E'(t)\d s\d t = \ttau(E)\ttau'(E')$. For an unbounded positive field absolute integrability may fail, so that we only use bounded fields. We consider the operator
\begin{equation}
\label{eq:specgap}
 \specgap(s,t) \ov{\mathrm{def}}{=} \sum_{\nu=1}^{17}\big(\mathcal Z_\nu(s) \ot E'(t)^{\mathsf T}-E(s) \ot \mathcal Z'_\nu(t)^{\mathsf T}\big)^2
\end{equation}
on $\mathcal K(s,t)$. Its quadratic form is
\begin{equation}
\label{eq:specgap-form}
 \la\specgap(s,t)V,V\ra = \sum_{\nu=1}^{17}\big\|\mathcal Z_\nu(s)V-V\mathcal Z'_\nu(t)\big\|_2^2 ,\quad V \in \mathcal K(s,t) ,
\end{equation}
since each operator $V \mapsto \mathcal Z_\nu V-V\mathcal Z'_\nu$ is selfadjoint on $\mathcal K(s,t)$. Since $\|E_k\| \leq 1$ and $\|S\| \leq \|f\|_\infty = C_0$, we have $0 \leq \specgap(s,t) \leq 16 \cdot 4+4C_0^2$. The family $\specgap = (\specgap(s,t))_{s,t > 0}$ is a product corner field. Indeed, for $X = E(s)XE(s)$ and $Y = E'(t)YE'(t)$ the map $V \mapsto XVY$ on $\M_{n,n'}$ vanishes on the orthogonal complement of $\mathcal K(s,t)$, which consists of the matrices $V$ with $E(s)VE'(t) = 0$, and takes its values in $\mathcal K(s,t)$. Hence the extension by zero $\tilde\specgap(s,t)$ is given on the whole of $\M_{n,n'}$ by the formula \eqref{eq:specgap}. The bands $E_k(s) = \one_{I_k}(\tfrac{|b_1^*|}{s})$, the window $E(s)$ and the compression $S(s) = f(E(s)\sym(H_{21}(s))E(s))$ are Borel functions of $s$, since $H_{21}(s) = s^{-2}b_2b_1^*$ is continuous in $s$ and $f$ is continuous, and the same holds for the second system in the variable $t$. Thus $\tilde\specgap(s,t)$ is a Borel function of $(s,t)$. We fix a constant
\begin{equation}
\label{eq:B0}
 B_0 > 4(16+C_0^2) ,
\end{equation}
so that $0 \leq 1-\tfrac{\specgap}{B_0} \leq 1$ on every space $\mathcal K(s,t)$. The operators $\mathcal Z_\nu \ot E'^{\mathsf T}$ and $E \ot \mathcal Z'^{\mathsf T}_\mu$ commute, since left and right multiplications commute. Expanding $(1-\tfrac{\specgap}{B_0})^p$ for an integer $p \geq 1$, we obtain a finite linear combination, with universal coefficients, of operators $w_1(\mathcal Z) \ot \tilde w_2(\mathcal Z')^{\mathsf T}$, where $w_1,w_2$ are words of length at least one in the $17$ letters of the system and where $E$ is used as the unit of a corner. Since $(Y_1Y_2)^{\mathsf T} = Y_2^{\mathsf T}Y_1^{\mathsf T}$, we record in $w_2$ the indices of the transposed letters in multiplication order. Their product is the transpose of the reversed word $\tilde w_2$. Consequently, we have
\begin{equation}
\label{eq:product-moments}
 (\phi_{\bd}\ot\phi_{\bd'}^{\oppo})\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big) = \sum_{(w_1,w_2)}\gamma_{w_1,w_2}\phi_{\bd}(w_1(\mathcal Z))\phi_{\bd'}(\tilde w_2(\mathcal Z')) ,
\end{equation}
where $\tilde w_2$ is the reversed word, the sum runs over the finitely many pairs $(w_1,w_2)$ of words of lengths between $1$ and $2p$ in the $17$ letters, after writing $E = \sum_{k=1}^{16}E_k$, and the coefficients $\gamma_{w_1,w_2}$ depend only on $p$ and $B_0$. Since all the letters have operator norm at most $C_0$, we have $|\phi_{\bd}(w(\mathcal Z))| \leq C_0^{|w|}$ for a word $w$ of length $|w|$.

The operator \eqref{eq:specgap} depends on the two pairs, although this dependence is not shown in the notation. When a sequence of pairs is considered, we make it explicit as follows. Let $(\bd^{(j)})_{j \geq 1}$ be a sequence of pairs $\bd^{(j)} = (b_1^{(j)},b_2^{(j)})$ of $n_j \times n_j$ matrices and let $j_0 \geq 0$ be an integer such that $\|b_1^{(j)}\|_1 > 0$ for any $j > j_0$. For $j > j_0$ we denote by $\specgap^{(j)} = (\specgap^{(j)}(s,t))_{s,t > 0}$ the product corner field \eqref{eq:specgap} computed with $\bd = \bd' = \bd^{(j)}$, the first system $\mathcal Z = \mathcal Z^{(j)}$ being taken at the parameter $s$ and the second one, $\mathcal Z' = \mathcal Z^{(j)}$, at the independent parameter $t$. Thus $\specgap^{(j)}(s,t)$ acts on the space $\mathcal K^{(j)}(s,t)$ of matrices $V \in \M_{n_j}$ with $V = E^{(j)}(s)VE^{(j)}(t)$.

\begin{thm}
\label{thm:gap}
There exist absolute constants $C_0 \geq 1$ and $c > 0$ with the following property. Let $B_0$ satisfy \eqref{eq:B0} and let $(\bd^{(j)})_{j \geq 1}$ be a sequence satisfying (G). Then there is an integer $j_0 \geq 0$ such that $\|b_1^{(j)}\|_1 > 0$ for any $j > j_0$, and for any integer $p \geq 1$ the limit below exists and satisfies
\begin{equation}
\label{eq:gap}
 \lim_{j \to \infty,\ j > j_0}(\phi_{\bd^{(j)}}\ot\phi_{\bd^{(j)}}^{\oppo})\Big(\Big(1-\frac{\specgap^{(j)}}{B_0}\Big)^p\Big) \leq \Big(1-\frac{c}{B_0}\Big)^p .
\end{equation}
Moreover the limit does not depend on the sequence.
\end{thm}

In what follows we often write $\specgap$ instead of $\specgap^{(j)}$ when the pair is clear from the context. We first explain why the limit exists and why it is universal. Let $(\bd^{(j)})$ satisfy (G). Since $\|b_1^{(j)}\|_1 \to 1$ by (G) at the matrix level one, that is for the pencil $x = (1,0)$ of size one, there is an integer $j_0 \geq 0$ such that $\|b_1^{(j)}\|_1 > 0$ for any $j > j_0$. We discard the finitely many indices $j \leq j_0$, so that the normalized states $\phi_{\bd^{(j)}}$ and the operators $\specgap^{(j)}$ are defined for all the remaining indices. The constant $j_0$ plays no other role: the limits below do not depend on finitely many terms. By Proposition~\ref{prop:test}, $\|Z_{\bd^{(j)}}(x)\|_1 \to \Nf(x)$ for any rectangular pencil $x$. In particular $\ttau(E^{(j)}) = \tfrac{1}{2}\|b_1^{(j)}\|_1 \to \tfrac{1}{2}$ by \eqref{eq:tauE}, and the masses are bounded. By Proposition~\ref{prop:windows}, part 1, for any word $w$ the limit $\Lambda(w) \ov{\mathrm{def}}{=} \lim_{j \to \infty}\phi_{\bd^{(j)}}(w(\mathcal Z^{(j)}))$ exists and depends only on the function $\Nf$. The numbers $\Lambda(w)$, and the numbers $\Lambda_p$ below, are unrelated to the positive operator $\Lambda$ of Section~\ref{sec:law}, which does not appear in the present section. Hence, by \eqref{eq:product-moments}, the left-hand side of \eqref{eq:gap} exists and equals
\begin{equation}
\label{eq:Lambda-p}
 \Lambda_p \ov{\mathrm{def}}{=} \sum_{(w_1,w_2)}\gamma_{w_1,w_2}\Lambda(w_1)\Lambda(\tilde w_2) ,
\end{equation}
which is the same number for all sequences satisfying (G). The same argument shows that $(\phi_{\bd^{(j)}}\ot\phi_{\bd'^{(j)}}^{\oppo})((1-\tfrac{\specgap}{B_0})^p) \to \Lambda_p$ for two sequences $(\bd^{(j)})$ and $(\bd'^{(j)})$ satisfying (G), which may be different.

\begin{cor}
\label{cor:law}
Let $(\bd^{(j)})$ satisfy (G) and let $j_0$ be as in Theorem~\ref{thm:gap}. As $j \to \infty$, $j > j_0$, the distributions of $\specgap^{(j)}$ for the normalized product traces $\phi_{\bd^{(j)}}\ot\phi_{\bd^{(j)}}^{\oppo}$ converge weakly to a probability measure $\mu$ on $[0,B_0]$ which does not depend on the sequence, and $\mu([0,c)) = 0$.
\end{cor}

\begin{proof}
For $j > j_0$ the distribution $\mu_j$ of $\specgap^{(j)}$ for $\phi_{\bd^{(j)}}\ot\phi_{\bd^{(j)}}^{\oppo}$ is the probability measure on $[0,B_0]$ defined by $\int g\d\mu_j \ov{\mathrm{def}}{=} (\phi_{\bd^{(j)}}\ot\phi_{\bd^{(j)}}^{\oppo})(g(\specgap^{(j)}))$ for $g \in \C([0,B_0])$. It is well defined, since $0 \leq \specgap^{(j)}(s,t) \leq B_0$ and $(\phi_{\bd^{(j)}}\ot\phi_{\bd^{(j)}}^{\oppo})$ is a state on the bounded product corner fields, and the Riesz representation theorem applies. By the above, for any integer $p \geq 0$ the moment $\int(1-\tfrac{x}{B_0})^p\d\mu_j(x)$ converges to $\Lambda_p$, with $\Lambda_0 \ov{\mathrm{def}}{=} 1$. The polynomials in $1-\tfrac{x}{B_0}$ are dense in $\C([0,B_0])$, hence $\mu_j$ converges weakly to a probability measure $\mu$ determined by the numbers $\Lambda_p$, which do not depend on the sequence. If $\mu([0,c')) > 0$ for some $c' < c$, then $\int(1-\tfrac{x}{B_0})^p\d\mu(x) \geq \mu([0,c'))(1-\tfrac{c'}{B_0})^p$, which contradicts \eqref{eq:gap} for large $p$. Letting $c'$ increase to $c$ gives $\mu([0,c)) = 0$.
\end{proof}

\begin{remark}
\label{rem:no-uniform-gap}
\normalfont
Theorem~\ref{thm:gap} concerns limiting moments, that is a distributional spectral gap in the limit. It should be distinguished from the spectral gap on the traceless Hilbert--Schmidt subspace for the selfadjoint random unitary channels of \cite{Has07} with a fixed even number of terms greater than two. This latter gap holds with probability tending to one as the dimension grows and yields, for sufficiently small fixed recovery error, lower bounds on the compression dimension proportional to the input dimension, as in \cite[Propositions~4 and~5]{WCDHW}. A lower bound $\specgap(s,t) \geq c$ as an operator inequality, for all parameters $(s,t)$, or even for almost all of them, at every finite stage, is false. Indeed, let $(\bd^{(j)})$ satisfy (G) and append to $b_1^{(j)}$ and $b_2^{(j)}$ the direct summands $a_j$ and $0$, where $a_j > 0$ tends to zero. Since $\|Z_{(a_j,0)}(x)\|_1 = a_j\|x_1\|_1$, the new sequence still satisfies (G) by Proposition~\ref{prop:test}. For the pair of parameters $(s,t)$ with $\tfrac{a_j}{s},\tfrac{a_j}{t} \in I_1$ the two scalar summands lie in the same band of the two corners, and on them $S = S' = 0$. The matrix unit $V$ between these two summands satisfies $\mathcal Z_\nu V = V\mathcal Z'_\nu$ for $1 \leq \nu \leq 17$. The set of such pairs $(s,t)$ has positive measure, but the mass of these witnesses vanishes in the limit.

Even without appended summands, the operator $\specgap^{(j)}(s,t)$ of Theorem~\ref{thm:gap}, which is computed with the same pair $\bd^{(j)}$ at the two parameters, is not bounded below near the diagonal $s = t$. Indeed, fix $j > j_0$ and $s > 0$ such that $E^{(j)}(s) \neq 0$ and such that no number $a_ks$, $0 \leq k \leq 16$, is a singular value of $b_1^{(j)}$. Such parameters $s$ exist, since $b_1^{(j)} \neq 0$ and since these conditions exclude only finitely many values of $s$ in the set where $E^{(j)}(s) \neq 0$, which is a finite union of nondegenerate intervals. Since the singular values $\sigma$ of $b_1^{(j)}$ are the eigenvalues of $|b_1^{(j)*}|$ and since no $\tfrac{\sigma}{s}$ is an endpoint $a_k$, we have $E_k^{(j)}(t) = E_k^{(j)}(s)$ for $1 \leq k \leq 16$ and $t$ close to $s$, hence $E^{(j)}(t) = E^{(j)}(s)$. Thus the projection $V \ov{\mathrm{def}}{=} E^{(j)}(s)$ belongs to $\mathcal K^{(j)}(s,t)$ and satisfies $E_k^{(j)}(s)V-VE_k^{(j)}(t) = 0$ for $1 \leq k \leq 16$. Moreover $S^{(j)}(t) \to S^{(j)}(s)$ as $t \to s$, since $f$ is continuous and $H_{21}(t) = \tfrac{s^2}{t^2}H_{21}(s)$. By \eqref{eq:specgap-form}, we obtain $\la\specgap^{(j)}(s,t)V,V\ra = \|S^{(j)}(s)V-VS^{(j)}(t)\|_2^2 \to 0$, whereas $\|V\|_2^2 = \rank E^{(j)}(s) \geq 1$. Thus the smallest eigenvalue of $\specgap^{(j)}(s,t)$ tends to zero as $t \to s$. Such a vector carries the weight $\tfrac{1}{\rank E^{(j)}(s)\rank E^{(j)}(t)}$ of the normalized trace on $\mathcal K^{(j)}(s,t)$, and the distributional statement of Corollary~\ref{cor:law} is not affected.
\end{remark}

\subsection{Reduction to two independent Gaussian copies}
\label{subsec:diagonal}

By the universality of $\Lambda_p$, the left-hand side of \eqref{eq:gap} may be computed with any pair of sequences whose single-corner moments converge to the universal values $\Lambda(w)$. We use two independent copies of the comparison model \eqref{eq:model}. Let $(x^{(q)})_{q \geq 1}$ be the enumeration of pencils of the proof of Corollary~\ref{cor:G-exists}. For a cutoff $\eps \in (0,1)$ and a dimension $N \geq 1$, let $\bd$ and $\bd'$ be two independent copies of the comparison model \eqref{eq:model} with parameters $(\eps,N)$, and let $(v,v')$ be the parameters \eqref{eq:scale} of their scales $s,t$, sampled conditionally on the four Gaussian matrices with the product density $\rho_N(v)\rho'_N(v')$ of Subsection~\ref{subsec:sampling}, by a randomization independent of the matrices. Here $\rho'_N$ is the density \eqref{eq:sampling} of the second copy. Let $c$ be the constant fixed at the beginning of the proof of Theorem~\ref{thm:gap} in Subsection~\ref{subsec:proof-gap}, and let $\theta(\eps) \ov{\mathrm{def}}{=} \limsup_{N \to \infty}\mathbb P(\specgap(s,t) \not\geq c)$, where the probability includes the sampling of the scales $s,t$ described in Subsection~\ref{subsec:sampling}, and where $\specgap(s,t) \not\geq c$ means that the operator $\specgap(s,t)-c$ is not positive. Here $\specgap(s,t)$ is the operator \eqref{eq:specgap} of the pair $(\bd,\bd')$ on $\mathcal K(s,t)$, and the probability is taken over the four Gaussian matrices and the sampled scales. Since $b_1 \neq 0$ and $b'_1 \neq 0$ almost surely, the densities $\rho_N$ and $\rho'_N$ are defined almost surely. Since $\tau_N(\one_{[r,2r]}(|H_1^*|)) = \tfrac{M}{N}\rank E(s)$, the density $\rho_N(v)$ is the product of $r\rank E(s)$ by a factor which does not depend on $v$, and the same holds for $\rho'_N$. Hence the sampled windows $E(s)$ and $E'(t)$ are nonzero almost surely, so that $\mathcal K(s,t) \neq \{0\}$ almost surely. We will show that $\theta(\eps) \to 0$ as $\eps \to 0$. By Proposition~\ref{prop:law} we may choose cutoffs $\eps_k \downarrow 0$ and then dimensions $N_k \geq k$ such that, for each of the two copies, with probability at least $1-\tfrac{1}{k}$ the trace norms of the pencils $x^{(1)},\ldots,x^{(k)}$ are within $\tfrac{1}{k}$ of their values under $\Nf$, and such that $\mathbb P(\specgap(s,t) \not\geq c) \leq \theta(\eps_k)+\tfrac{1}{k}$. Denote by $\bd_k$ and $\bd'_k$ the two independent copies with parameters $(\eps_k,N_k)$.

For each pencil $x^{(q)}$ the trace norm $\|Z_{\bd_k}(x^{(q)})\|_1$ converges in probability to $\Nf(x^{(q)})$ as $k \to \infty$. By Remark~\ref{rem:probability} and Proposition~\ref{prop:windows}, part 1, for any word $w$ the normalized moment $\phi_{\bd_k}(w(\mathcal Z_k))$ converges in probability to $\Lambda(w)$. Indeed, from any subsequence we can extract a further subsequence along which $\|Z_{\bd_k}(x^{(q)})\|_1 \to \Nf(x^{(q)})$ almost surely for all $q \geq 1$. Along it the masses are bounded almost surely, the triangle inequality gives the convergence for all pencils, that is for all square pencils, hence, by the zero padding described after Proposition~\ref{prop:test}, which does not change $\|Z_{\bd_k}(x)\|_1$, for all rectangular pencils, as required in Proposition~\ref{prop:windows}, part 1, and Proposition~\ref{prop:windows} applies pathwise. The same holds for $\bd'_k$. Since the normalized moments are bounded by $C_0^{|w|}$, the right-hand side of \eqref{eq:product-moments} for $(\bd_k,\bd'_k)$ converges in probability to $\Lambda_p$ and is bounded, so that
\begin{equation}
\label{eq:expectation-limit}
 \lim_{k \to \infty}\E\Big[(\phi_{\bd_k}\ot\phi_{\bd'_k}^{\oppo})\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big)\Big] = \Lambda_p .
\end{equation}
The independence of the two copies is not used in \eqref{eq:expectation-limit}. It is used in the conditioning argument of Subsection~\ref{subsec:proof-gap}. There we condition on the first coefficient $G_1$ of the first copy, on the randomization of its scale and on the whole second copy, and the second coefficient $G_2$ of the first copy must remain Gaussian and independent of this $\sigma$-algebra.

\subsection{Sampling a scale}
\label{subsec:sampling}

For a pair $\bd$ with $\|b_1\|_1 > 0$ and a corner field $F$, we have
\[
 \phi_{\bd}(F) = \int_0^\infty\frac{\rank E(s)}{\ttau(E)}\tr_{E(s)}\big(F(s)\big)\d s ,
\]
where $\tr_{E(s)}$ is the normalized trace on the range of $E(s)$, with the convention $\tr_{E(s)} = 0$ if $E(s) = 0$. Since $\int_0^\infty\rank E(s)\d s = \ttau(E)$, the function $s \mapsto \tfrac{\rank E(s)}{\ttau(E)}$ is a probability density. Thus $\phi_{\bd}(F)$ is the expectation of the normalized trace of $F$ in a corner sampled with this density. The same holds for $\phi_{\bd}\ot\phi_{\bd'}^{\oppo}$ with the product density in $(s,t)$.

For the comparison model \eqref{eq:model} we parametrize the scale by
\begin{equation}
\label{eq:scale}
 s = \lambda_Nr ,\quad r \ov{\mathrm{def}}{=} \e^{vL} = \eps^{-v} ,\quad q \ov{\mathrm{def}}{=} \frac{N}{Mr} ,\quad v \in \R .
\end{equation}
Since $b_1 = \lambda_NH_1$, we have $E(s) = \one_{[1,2]}(\tfrac{|b_1^*|}{s}) = \one_{[r,2r]}(|H_1^*|)$. Since $\d s = \lambda_NrL\d v$ and $\ttau(E) = \tfrac{\lambda_N}{2}\Tr(|H_1|)$, the sampling density of $v$ is
\begin{equation}
\label{eq:sampling}
 \rho_N(v) \ov{\mathrm{def}}{=} \frac{2rL\tau_N(\one_{[r,2r]}(|H_1^*|))}{\tau_N(|H_1|)} .
\end{equation}
Let $u_0 \ov{\mathrm{def}}{=} \tfrac{3}{4}\one_{(-\frac{2}{3},\frac{2}{3})}$ be the uniform probability density on $(-\tfrac{2}{3},\tfrac{2}{3})$. We claim that
\begin{equation}
\label{eq:TV}
 \lim_{\eps \to 0}\limsup_{N \to \infty}\E\int_{\R}|\rho_N(v)-u_0(v)|\d v = 0 .
\end{equation}
Fix $\eps$. Since $|H_1^*|$ and $|H_1|$ have the same nonzero eigenvalues with the same multiplicities and since $r > 0$, we have $\tau_N(\one_{[r,2r]}(|H_1^*|)) = \tau_N(\one_{[r,2r]}(|H_1|))$. Suppose that $r$ and $2r$ are not atoms of $\nu_\eps$, which holds for all but countably many $v$, since the finite measure $\nu_\eps$ has at most countably many atoms. Let $\theta > 0$, a small parameter which is unrelated to the probability $\theta(\eps)$ of Subsection~\ref{subsec:diagonal}. There are continuous functions $\varphi_-,\varphi_+ \co [0,\infty) \to [0,1]$ with $\varphi_- \leq \one_{[r,2r]} \leq \varphi_+$ and $\int(\varphi_+-\varphi_-)\d\nu_\eps \leq \theta$. Step 1 of the proof of Proposition~\ref{prop:law}, applied with $x = (1,0)$, for which $Z_N = H_1$ and $Z = h_1$, and with the continuous functions $t \mapsto \varphi_\pm(\sqrt t)$, gives $\tau_N(\varphi_\pm(|H_1|)) \to \tau(\varphi_\pm(|h_1|)) = \int\varphi_\pm\d\nu_\eps$ in probability. Since $\tau_N(\varphi_-(|H_1|)) \leq \tau_N(\one_{[r,2r]}(|H_1|)) \leq \tau_N(\varphi_+(|H_1|))$ and $\int\varphi_-\d\nu_\eps \leq \nu_\eps([r,2r]) \leq \int\varphi_+\d\nu_\eps$, the probability that $|\tau_N(\one_{[r,2r]}(|H_1^*|))-\nu_\eps([r,2r])| > 2\theta$ tends to zero. Hence $\tau_N(\one_{[r,2r]}(|H_1^*|)) \to \nu_\eps([r,2r])$ in probability as $N \to \infty$. In the same way, with the function $t \mapsto \sqrt t$, we have $\tau_N(|H_1|) \to \tau(|h_1|)$ in probability. Hence $\rho_N(v) \to \rho_\eps(v) \ov{\mathrm{def}}{=} \tfrac{2rL\nu_\eps([r,2r])}{\tau(|h_1|)}$ in probability for almost every $v$. By Proposition~\ref{prop:law}, parts 3 and 4, with $\alpha = 1$ and $\beta = 2$, we have $\rho_\eps(v) \to (2L\cdot\tfrac{K}{2})/(c_*L) = \tfrac{K}{c_*} = \tfrac{3}{4}$ as $\eps \to 0$ for any fixed $v \in (-\tfrac{2}{3},\tfrac{2}{3})$. Since $\int\rho_N = \int u_0 = 1$, we have $\int|\rho_N-u_0| = 2-2\int\min(\rho_N,u_0)$. The functions $\min(\rho_N,u_0)$ are bounded by $u_0$. By dominated convergence in $v$ and in probability, $\lim_{N \to \infty}\E\int\min(\rho_N,u_0) = \int\min(\rho_\eps,u_0)$, and then $\int\min(\rho_\eps,u_0) \to \int u_0 = 1$ as $\eps \to 0$. This proves \eqref{eq:TV}. Consequently, for any event $\mathfrak A$ depending measurably on $v$ and on the matrices, we have
\begin{equation}
\label{eq:TV-events}
 \mathbb P_{\rho_N}(\mathfrak A) \leq \mathbb P_{u_0}(\mathfrak A)+\E\int_{\R}|\rho_N-u_0|\d v ,
\end{equation}
where $\mathbb P_{\rho_N}$ refers to the sampling of $v$ with the density $\rho_N$ and $\mathbb P_{u_0}$ to an independent uniform $v$. In what follows every high probability assertion at the sampled scale is therefore proved for $v$ uniform on $(-\tfrac{2}{3},\tfrac{2}{3})$ and independent of the matrices, the total variation error being added through \eqref{eq:TV-events} in the bound for $\theta(\eps)$ in Subsection~\ref{subsec:proof-gap}.

We record the ranks in the window. Put $d \ov{\mathrm{def}}{=} \rank E(s)$ and $d_k \ov{\mathrm{def}}{=} \rank E_k(s)$ for $1 \leq k \leq 16$. Under an independent uniform parameter $v$ the rank $d$ may vanish; on the event $\{d = 0\}$ we put $\tfrac{d_k}{d} \ov{\mathrm{def}}{=} 0$, and we count the scales with $d = 0$ as bad scales below. Since $\tfrac{d}{q} = r\tau_N(\one_{[r,2r]}(|H_1^*|))$, the same argument gives, for $v$ uniform on $(-\tfrac{2}{3},\tfrac{2}{3})$,
\begin{equation}
\label{eq:ranks}
 \frac{d}{q} \to \frac{K}{2} ,\quad \frac{d_k}{q} \to \frac{K}{32} ,\quad 1 \leq k \leq 16 ,
\end{equation}
in probability in the iterated limit, first $N \to \infty$ and then $\eps \to 0$, that is
\[
 \lim_{\eps \to 0}\limsup_{N \to \infty}\mathbb P_{u_0}\bigg(\Big|\frac{d}{q}-\frac{K}{2}\Big| > \delta\bigg) = 0 \quad \text{for any } \delta > 0 ,
\]
and the same statement holds with $\tfrac{d_k}{q}$ and $\tfrac{K}{32}$ in place of $\tfrac{d}{q}$ and $\tfrac{K}{2}$, for $1 \leq k \leq 16$. Here we used that the band $I_k$ has mass $\tfrac{1}{32}$ for $t^{-2}\d t$, so that the limit in \eqref{eq:tail} is $\tfrac{K}{32}$. In particular $\tfrac{d_k}{d} \to \tfrac{1}{16}$. Note that $q = \tfrac{N}{Mr} \geq \tfrac{2}{3}N\eps^{\frac{4}{3}}$ for $|v| < \tfrac{2}{3}$, so that $q \to \infty$ as $N \to \infty$ at fixed cutoff.

For the real system \eqref{eq:real} of a pair $(\lambda_NX,\lambda_NY)$ of selfadjoint matrices, with $X$ as in Section~\ref{sec:law}, the same parametrization is used. The window at the scale $s = \lambda_Nr$ is then the spectral projection $E(s) = \one_{[r,2r]}(X)$, and $\ttau(E) = \tfrac{\lambda_N}{2}\Tr(X_+)$, so that the sampling density becomes $\tfrac{2rL\tau_N(\one_{[r,2r]}(X))}{\tau_N(X_+)}$. By the last assertion of Proposition~\ref{prop:law}, the limiting numerator and denominator of the sampling density are both halved, while the Jacobian is unchanged and the two limits for $\tfrac{d}{q}$ and $\tfrac{d_k}{q}$ are $\tfrac{K}{4}$ and $\tfrac{K}{64}$, and the limit of the sampling density is still $\tfrac{3}{4}$. If $X_+ = 0$ we use the uniform law of $v$ and count this event as exceptional. For the weighted GUE model this event has probability at most $2^{-N}$, since then every diagonal entry of $X$ is nonpositive, and these entries are independent symmetric random variables.


\subsection{Bounds on the weights}
\label{subsec:dyadic-bounds}
With the notation \eqref{eq:scale}, we put
\begin{equation}
\label{eq:weights}
 W \ov{\mathrm{def}}{=} \frac{D}{r^{\frac{3}{2}}} ,
 \quad
 G'_i \ov{\mathrm{def}}{=} \sqrt{Mr}G_i ,
 \quad
 A_i \ov{\mathrm{def}}{=} \frac{H_i}{r} = W^{\frac{1}{2}}G'_iW^{\frac{1}{2}} ,\quad i = 1,2 .
\end{equation}
For a deterministic $v$, or conditionally on an independently chosen $v$, the entries of $G'_i$ are independent centered circular Gaussian variables of variance $\tfrac{Mr}{N} = \tfrac{1}{q}$. For a scale sampled with the density of \eqref{eq:sampling} we first transfer the first-colour events by \eqref{eq:TV-events}. Here and below we call $G_1$ the first colour and $G_2$ the second colour, and a first-colour event is an event which is measurable with respect to $G_1$ and to the sampling randomization of $v$. Only the second colour retains this conditional Gaussian description given the first colour and the sampling randomization. For the GUE version we use the same notation with $G_1$ replaced by $X_1^0$, so that $G'_1$ becomes $\sqrt{Mr}X_1^0$ and $A_1$ becomes $W^{\frac{1}{2}}\sqrt{Mr}X_1^0W^{\frac{1}{2}} = \tfrac{X}{r}$, with the matrix $X$ of Section~\ref{sec:law}. For the real system \eqref{eq:real} of the pair $(\lambda_NX,\lambda_NY)$ the first colour is $X_1^0$ and the second colour is $Y_1^0$, and not $X_2^0$, see the paragraph \emph{Choice of $C_0$} below and Section~\ref{sec:single}. For the circular system at the scale $s = \lambda_Nr$ we have $H(s) = \begin{bmatrix} A_1A_1^* & A_1A_2^* \\ A_2A_1^* & A_2A_2^* \end{bmatrix}$, so that $E(s) = \one_{[1,2]}(|A_1^*|)$ and $S(s) = f(E\sym(A_2A_1^*)E)$. For the real system we use instead the positive spectral window and the observable of \eqref{eq:real}. For $u > 0$ we put $D_u \ov{\mathrm{def}}{=} \one_{[u,2u)}(W)$. The diagonal entries of $W$ are the numbers $r^{-\frac{3}{2}}Q_\sigma(\tfrac{2j-1}{2N})$, $1 \leq j \leq N$, and they lie in $[\eps^{1+\frac{3v}{2}},\eps^{-1+\frac{3v}{2}}]$. We call
\[
 \mathcal S_W \ov{\mathrm{def}}{=} \big[\eps r^{-\frac{3}{2}},\eps^{-1}r^{-\frac{3}{2}}\big] = \big[\eps^{1+\frac{3v}{2}},\eps^{-1+\frac{3v}{2}}\big]
\]
the support interval of $W$, where the equality follows from $r^{-\frac{3}{2}} = \eps^{\frac{3v}{2}}$. It contains all the diagonal entries of $W$, since $\eps \leq Q_\sigma \leq \eps^{-1}$, and $[u,2u) \subset \mathcal S_W$ if and only if $[ur^{\frac{3}{2}},2ur^{\frac{3}{2}}) \subset [\eps,\tfrac{1}{\eps}]$. Since $\tfrac{\sigma}{M}([y,2y)) = \tfrac{3}{2M}(1-2^{-\frac{2}{3}})y^{-\frac{2}{3}}$ for $[y,2y) \subset [\eps,\eps^{-1}]$, counting the midpoint quantiles gives
\begin{equation}
\label{eq:dyadic-ranks}
 \Big|\rank D_u-\frac{3}{2}\big(1-2^{-\frac{2}{3}}\big)qu^{-\frac{2}{3}}\Big| \leq 2
\end{equation}
whenever $[u,2u)$ is contained in the support interval of $W$. We use the dyadic values $u = 2^{m'}$, $m' \in \Z$. We consider sufficiently small cutoffs so that the support contains at least four full dyadic intervals. A partial dyadic interval at either end of the support is merged with its full neighbour, and the merged block is labelled by the value $u$ of this full neighbour $[u,2u)$. A merged block is then contained in $[\tfrac{u}{2},2u)$ or in $[u,4u)$. After this merging, $D_u$ denotes the merged block labelled by $u$, that is the spectral projection of $W$ on the union of $[u,2u)$ and of the adjacent partial dyadic interval, if any, and the blocks $D_u$ with labels $u$ form a decomposition of the identity, since $\mathcal S_W$ contains the spectrum of $W$. The estimate \eqref{eq:dyadic-ranks} concerns $\one_{[u,2u)}(W)$, which coincides with $D_u$ for the blocks which are not merged. Hence every block $D_u$, merged or not, satisfies $\rank D_u \leq Cqu^{-\frac{2}{3}}$ for $N$ large, since for a clipped interval the midpoint count is at most one plus $N$ times the mass of its intersection with the support for the rescaled probability law, bounded above using the power density on the full dyadic interval, and $\|D_uW^{\frac{1}{2}}\| \leq 2u^{\frac{1}{2}}$, since $W \leq 4u$ on its range. Each rank tends to infinity with $N$ at fixed cutoff and fixed $v$.

\begin{lemma}
\label{lem:weight}
There are absolute constants $a,b > 0$ with the following property. For any $\varkappa \in (0,\tfrac{1}{3})$ there is $\eps_\varkappa > 0$ such that for any $\eps \in (0,\eps_\varkappa)$ and any $v \in [-\tfrac{2}{3}+\varkappa,\tfrac{2}{3}-\varkappa]$, with probability tending to one as $N \to \infty$, the projections $E_{[1,4]} \ov{\mathrm{def}}{=} \one_{[1,4]}(|A_1^*|)$ and $F_{[1,4]} \ov{\mathrm{def}}{=} \one_{[1,4]}(|A_1|)$ satisfy
\begin{equation}
\label{eq:elliptic}
 aE_{[1,4]} \leq E_{[1,4]}WE_{[1,4]} \leq bE_{[1,4]} ,
 \quad
 aF_{[1,4]} \leq F_{[1,4]}WF_{[1,4]} \leq bF_{[1,4]} .
\end{equation}
The same holds for the GUE model, with $E_{[1,4]} = F_{[1,4]}$ the spectral projection of $|A_1|$ on $[1,4]$. The inequalities \eqref{eq:elliptic} pass to every subprojection of $E_{[1,4]}$ and $F_{[1,4]}$.
\end{lemma}

\begin{proof}
We write $E \ov{\mathrm{def}}{=} E_{[1,4]}$ and $F \ov{\mathrm{def}}{=} F_{[1,4]}$ in this proof. Let $t_0 \in (0,1)$ and $R \geq 2$ be dyadic absolute constants fixed below. For $|v| \leq \tfrac{2}{3}-\varkappa$ the exponents $1+\tfrac{3v}{2}$ and $-1+\tfrac{3v}{2}$ are at least $\tfrac{3\varkappa}{2}$ in absolute value. Hence there is $\eps_\varkappa > 0$ such that for $\eps < \eps_\varkappa$ the support interval of $W$ contains $[\tfrac{t_0}{8},8R]$. Then the dyadic blocks $D_u$ with $\tfrac{t_0}{2} \leq u \leq 2R$ are full and unmerged, the merged block at the upper end lies in the range of $J \ov{\mathrm{def}}{=} \one_{[R,\infty)}(W)$, since it is contained in $[u,\infty)$ for its label $u$, and $u \geq R$ because the upper end of the support is at least $4R$, and $\rank D_1 \geq c_1q$ for an absolute $c_1 > 0$ by \eqref{eq:dyadic-ranks}, for $N$ large. We have $\rank J \leq CqR^{-\frac{2}{3}}$, by \eqref{eq:dyadic-ranks} summed over the dyadic blocks above $R$. For dyadic $u,u'$ the matrix $D_uG'_1D_{u'}$ is a compression of $G'_1$ by deterministic projections, hence a $q$-Gaussian rectangle, and Lemma~\ref{lem:gaussian-norm} gives
\begin{equation}
\label{eq:dyadic-norms}
 \|D_uG'_1D_{u'}\| \leq 10\bigg(\sqrt{\frac{\rank D_u}{q}}+\sqrt{\frac{\rank D_{u'}}{q}}\bigg) \leq C\big(u^{-\frac{1}{3}}+u'^{-\frac{1}{3}}\big)
\end{equation}
outside an event of probability at most $4\e^{-(\rank D_u+\rank D_{u'})}$, and the same bound holds with $D_{u'}$ replaced by $J$ and $u'$ replaced by $R$. At fixed cutoff and fixed $v$ there are finitely many dyadic blocks and each rank tends to infinity with $N$. Hence all these estimates hold simultaneously with probability tending to one as $N \to \infty$. For the GUE model the same holds, since a deterministic subblock of $X_1^0$ is an $N$-Gaussian rectangle.

\emph{A lower bound on $D_1G'_1J$.} We claim that, with probability tending to one, $\|D_1G'_1y\| \geq c_J\|y\|$ for any $y \in J\Cbb^N$, where $c_J > 0$ is absolute. Since the index sets of $D_1$ and $J$ are disjoint, the entries of $D_1G'_1J$ are independent centered circular Gaussian variables of variance $\tfrac{1}{q}$, also in the GUE case. Let $y \in J\Cbb^N$ be a unit vector. Then $q\|D_1G'_1y\|^2$ is a sum of $m_1 \ov{\mathrm{def}}{=} \rank D_1$ independent standard exponential variables $\mathcal E_1,\ldots,\mathcal E_{m_1}$. By the exponential Markov inequality,
\[
 \mathbb P\Big(\sum_{l=1}^{m_1}\mathcal E_l \leq \frac{m_1}{2}\Big) \leq \e^{\frac{m_1}{2}}\E\big[\e^{-\sum_{l=1}^{m_1}\mathcal E_l}\big] = \Big(\frac{\e^{\frac{1}{2}}}{2}\Big)^{m_1} .
\]
Let $0 < \varrho \leq 1$ and let $\mathcal N$ be a $\varrho$-net of the unit sphere of $J\Cbb^N$ with $\card\mathcal N \leq (\tfrac{3}{\varrho})^{2\rank J}$. On the event where $\|D_1G'_1J\| \leq C'$, with $C'$ absolute by \eqref{eq:dyadic-norms}, and where $q\|D_1G'_1y_0\|^2 \geq \tfrac{m_1}{2}$ for all $y_0 \in \mathcal N$, we have $\|D_1G'_1y\| \geq \sqrt{\tfrac{c_1}{2}}-C'\varrho$ for any unit $y \in J\Cbb^N$. The constant $C'$ does not depend on $R \geq 1$, which matters since $R$ is chosen below in terms of $\varrho$, hence of $C'$. Indeed, \eqref{eq:dyadic-norms} with $u = 1$ and with $J$ and $R$ in place of $D_{u'}$ and $u'$ bounds $\|D_1G'_1J\|$ by an absolute constant times $1+R^{-\frac{1}{3}} \leq 2$. Explicitly, let $C_{\mathrm{rk}}$ denote the constant $C$ of the bound $\rank D_u \leq Cqu^{-\frac{2}{3}}$ stated after \eqref{eq:dyadic-ranks}, which is valid for every block $D_u$, merged or not. Then $\rank D_1 \leq C_{\mathrm{rk}}q$ and, the sum running over all the dyadic numbers $u \geq R$,
\[
 \rank J \leq \sum_{u \geq R}C_{\mathrm{rk}}qu^{-\frac{2}{3}} = \frac{C_{\mathrm{rk}}qR^{-\frac{2}{3}}}{1-2^{-\frac{2}{3}}} \leq 3C_{\mathrm{rk}}qR^{-\frac{2}{3}} \leq 3C_{\mathrm{rk}}q ,
\]
so that Lemma~\ref{lem:gaussian-norm} gives $\|D_1G'_1J\| \leq 10(\sqrt{C_{\mathrm{rk}}}+\sqrt{3C_{\mathrm{rk}}})$ outside an event of probability at most $4\e^{-(\rank D_1+\rank J)}$, and we may take $C' \ov{\mathrm{def}}{=} 10(\sqrt{C_{\mathrm{rk}}}+\sqrt{3C_{\mathrm{rk}}})$. In particular the bound $\rank J \leq CqR^{-\frac{2}{3}}$ stated at the beginning of this proof holds with $C = 3C_{\mathrm{rk}}$, also for the merged block at the upper end, to which \eqref{eq:dyadic-ranks} does not apply directly, and we use it with this value of $C$ in the cardinality estimate below, that is in the exponent $2CqR^{-\frac{2}{3}}$ and in the choice of $R$. Elsewhere in this proof, as in \eqref{eq:dyadic-norms}, the letter $C$ denotes an absolute constant which may change from one occurrence to the next. Increase $C'$ if necessary so that $2C' \geq \sqrt{\tfrac{c_1}{2}}$. Choose $\varrho \ov{\mathrm{def}}{=} \tfrac{1}{2C'}\sqrt{\tfrac{c_1}{2}}$ and $c_J \ov{\mathrm{def}}{=} \tfrac{1}{2}\sqrt{\tfrac{c_1}{2}}$. The probability of the second event failing is at most $(\tfrac{3}{\varrho})^{2CqR^{-\frac{2}{3}}}(\tfrac{\e^{\frac{1}{2}}}{2})^{c_1q}$. We now choose the dyadic constant $R$ so large that $2CR^{-\frac{2}{3}}\log\tfrac{3}{\varrho} \leq \tfrac{c_1}{2}\log\tfrac{2}{\e^{\frac{1}{2}}}$. Then this probability is at most $(\tfrac{\e^{\frac{1}{2}}}{2})^{\frac{c_1q}{2}}$, which tends to zero. This proves the claim.

\emph{The upper bound on $F$.} Let $\xi \in F\Cbb^N$. Since $W \geq 1$ on the range of $D_1$, we have $\|D_1G'_1W^{\frac{1}{2}}\xi\| \leq \|D_1W^{\frac{1}{2}}G'_1W^{\frac{1}{2}}\xi\| = \|D_1A_1\xi\| \leq \|A_1\xi\| \leq 4\|\xi\|$. Write $W^{\frac{1}{2}}\xi = JW^{\frac{1}{2}}\xi+\sum_{u < R}D_uW^{\frac{1}{2}}\xi$, the sum being over the dyadic blocks below $R$. By \eqref{eq:dyadic-norms} and $\|D_uW^{\frac{1}{2}}\| \leq 2u^{\frac{1}{2}}$, we have
\[
 \sum_{u < R}\big\|D_1G'_1D_uW^{\frac{1}{2}}\xi\big\| \leq \sum_{u < R}C(1+u^{-\frac{1}{3}})2u^{\frac{1}{2}}\|\xi\| \leq C_R\|\xi\| ,
\]
since the dyadic sums $\sum_{u < 1}(u^{\frac{1}{2}}+u^{\frac{1}{6}})$ converge. By the claim, $c_J\|JW^{\frac{1}{2}}\xi\| \leq \|D_1G'_1JW^{\frac{1}{2}}\xi\| \leq (4+C_R)\|\xi\|$. Since $\|(1-J)W^{\frac{1}{2}}\xi\| \leq R^{\frac{1}{2}}\|\xi\|$, we obtain $\|W^{\frac{1}{2}}\xi\| \leq b^{\frac{1}{2}}\|\xi\|$ with an absolute $b$. This is $FWF \leq bF$.

\emph{The lower bound on $E$.} Let $u < 1$ be dyadic and $\xi \in F\Cbb^N$. Writing $W^{\frac{1}{2}}\xi$ as above and using \eqref{eq:dyadic-norms}, the bound $\|JW^{\frac{1}{2}}\xi\| \leq c_J^{-1}(4+C_R)\|\xi\|$ and $\|D_uW^{\frac{1}{2}}\| \leq 2u^{\frac{1}{2}}$, we obtain
\[
 \|D_uA_1\xi\| \leq 2u^{\frac{1}{2}}\Big(C(u^{-\frac{1}{3}}+R^{-\frac{1}{3}})\|JW^{\frac{1}{2}}\xi\|+\sum_{u' < R}C(u^{-\frac{1}{3}}+u'^{-\frac{1}{3}})2u'^{\frac{1}{2}}\|\xi\|\Big) \leq C'_Ru^{\frac{1}{6}}\|\xi\| .
\]
The map $A_1$ sends $F\Cbb^N$ onto $E\Cbb^N$, and $\|A_1\xi\| \geq \|\xi\|$ for $\xi \in F\Cbb^N$. Hence every $\zeta \in E\Cbb^N$ is of the form $A_1\xi$ with $\|\xi\| \leq \|\zeta\|$, and we obtain $\|D_uE\| \leq C'_Ru^{\frac{1}{6}}$. Summing over the dyadic $u < t_0$, we obtain $\|\one_{(0,t_0)}(W)E\| \leq C''_Rt_0^{\frac{1}{6}}$. We now choose the dyadic constant $t_0$ so small that $C''_Rt_0^{\frac{1}{6}} \leq \tfrac{1}{2}$. For a unit vector $\zeta \in E\Cbb^N$ we then have $\|\one_{[t_0,\infty)}(W)\zeta\|^2 \geq \tfrac{3}{4}$, hence $\la W\zeta,\zeta\ra \geq \tfrac{3t_0}{4}$. This is $EWE \geq aE$ with $a \ov{\mathrm{def}}{=} \tfrac{3t_0}{4}$.

The two other inequalities follow by applying the same arguments to $A_1^* = W^{\frac{1}{2}}G'^*_1W^{\frac{1}{2}}$, which exchanges the roles of $E$ and $F$, since $G'^*_1$ has the same distribution as $G'_1$. If $P \leq E$ is a subprojection, then $PWP = P(EWE)P$ lies between $aP$ and $bP$.
\end{proof}

Note that the constants $t_0$ and $R$ are chosen in the order $R$, then $t_0$, and that $C_R$ in the upper bound on $F$ does not depend on $t_0$.

For the circular model we now describe the conditional structure of the compression. In the GUE case we only use Lemma~\ref{lem:weight} here. The real system has a different observable, treated in Section~\ref{sec:single}. Let $\mathfrak F_1$ be the $\sigma$-algebra generated by $G_1$ and by the randomization used to sample the scale. The scale, the window $E = \one_{[1,2]}(|A_1^*|)$, its bands $E_k$ and the matrix $A_1$ are $\mathfrak F_1$-measurable, and $G_2$ is independent of $\mathfrak F_1$. Hence, conditionally on $\mathfrak F_1$, the uncut compression
\[
 S_0 \ov{\mathrm{def}}{=} E\sym(A_2A_1^*)E ,
\]
which is real linear in $G_2$, is a centered real Gaussian vector in the real space of selfadjoint matrices $D_0$ with $D_0 = ED_0E$. Such a matrix $D_0$ is unrelated to the dyadic blocks $D_u$, $u > 0$, and to the diagonal matrix $D$ of \eqref{eq:D}. Conditioning only on the projections $E_k$ would not suffice, since a mixture of Gaussian laws need not be Gaussian. Here and below conditional moments and covariances are those of the Gaussian law with the first colour and the sampling randomization fixed. For such an $\mathfrak F_1$-measurable selfadjoint $D_0$, we have $\Tr(D_0S_0) = \Re\Tr(D_0A_2A_1^*) = \Re\Tr(W^{\frac{1}{2}}A_1^*D_0W^{\frac{1}{2}}G'_2)$. For an $\mathfrak F_1$-measurable random matrix $K_0$, the variable $\Tr(K_0G'_2)$ is, conditionally on $\mathfrak F_1$, a centered circular complex Gaussian variable with
\[
 \E\big[|\Tr(K_0G'_2)|^2 \bigm| \mathfrak F_1\big] = \frac{\|K_0\|_2^2}{q} ,
\]
so that its real part has conditional variance $\tfrac{\|K_0\|_2^2}{2q}$. The scale is sampled with a density depending on $G_1$ only, by a randomization independent of $(G_1,G_2)$, so that $G_2$ remains independent of $\mathfrak F_1$ and keeps its Gaussian law conditionally on $\mathfrak F_1$, both for the rank-biased sampling of Subsection~\ref{subsec:sampling} and for an independent uniform parameter $v$. Consequently, we have
\begin{equation}
\label{eq:variance}
 \mathrm{Var}\big(\Tr(D_0S_0) \mid \mathfrak F_1\big) = \frac{1}{2q}\big\|W^{\frac{1}{2}}A_1^*D_0W^{\frac{1}{2}}\big\|_2^2 .
\end{equation}
Let $F_{[1,2]} \ov{\mathrm{def}}{=} \one_{[1,2]}(|A_1|)$ and $Y_0 \ov{\mathrm{def}}{=} A_1^*ED_0E$, so that $Y_0 = F_{[1,2]}Y_0E$. On the event of Lemma~\ref{lem:weight}, which is $\mathfrak F_1$-measurable, the inequalities \eqref{eq:elliptic} hold for the subprojections $E \leq E_{[1,4]}$ and $F_{[1,2]} \leq F_{[1,4]}$, and we obtain
\[
 \big\|W^{\frac{1}{2}}Y_0W^{\frac{1}{2}}\big\|_2^2 = \Tr\big(Y_0^*(F_{[1,2]}WF_{[1,2]})Y_0(EWE)\big) \in \big[a^2\|Y_0\|_2^2,b^2\|Y_0\|_2^2\big] .
\]
Since the singular values of $A_1^*$ on the range of $E$ lie in $[1,2]$, we have $\|D_0\|_2 \leq \|Y_0\|_2 \leq 2\|D_0\|_2$. Hence, on the event of Lemma~\ref{lem:weight}, the conditional covariance of $S_0$ lies between $\tfrac{c_2}{q}$ and $\tfrac{C_2}{q}$ times the identity, with
\begin{equation}
\label{eq:c2C2}
 c_2 \ov{\mathrm{def}}{=} \frac{a^2}{2} ,\quad C_2 \ov{\mathrm{def}}{=} 2b^2 .
\end{equation}

\emph{Choice of $C_0$.} Take $C_3 = K$ throughout Sections~\ref{sec:gap}--\ref{sec:single}. Suppose moreover that $d \leq C_3q$ with this choice of $C_3$. If $d = 0$ then $S_0 = 0$, so suppose that $d \geq 1$. For this estimate and all applications of nets in random corners below we use the following measurable choice. On each stratum of fixed ranks, apply Gram--Schmidt in order to the projections of the standard basis vectors, omitting zero residuals. The finitely many pivot patterns give Borel sets, and on each of them the construction is continuous in the projection. At rank zero the frame is empty. In the resulting frames, taken band by band when required, use fixed nets in the coordinate spaces for each rank profile. These choices depend only on the projections, so they are measurable for the conditioning used below. On the event of Lemma~\ref{lem:weight}, for any $\mathfrak F_1$-measurable unit vector $\zeta$ in the range of $E$, the variable $\la S_0\zeta,\zeta\ra = \Tr(S_0\zeta\zeta^*)$ is conditionally centered Gaussian with variance at most $\tfrac{C_2}{q}$. Let $\mathcal N$ be a $\tfrac{1}{4}$-net of the unit sphere of $E\Cbb^N$ with $\card\mathcal N \leq 9^{2d}$. Since $S_0$ is selfadjoint, $|\la S_0\zeta,\zeta\ra-\la S_0\zeta_0,\zeta_0\ra| \leq 2\|S_0\|\|\zeta-\zeta_0\|$, so that $\|S_0\| \leq 2\max_{\zeta_0 \in \mathcal N}|\la S_0\zeta_0,\zeta_0\ra|$. A union bound gives $\mathbb P(\|S_0\| > 2u_1 \mid \mathfrak F_1) \leq 9^{2C_3q} \cdot 2\e^{-\frac{qu_1^2}{2C_2}}$, which is at most $2\e^{-q}$ for an absolute $u_1$. Explicitly, it suffices that $u_1^2 \geq 2C_2(1+2C_3\log 9)$, since then $9^{2C_3q}\e^{-\frac{qu_1^2}{2C_2}} \leq \e^{-q}$. We fix the absolute constant $C_0 \ov{\mathrm{def}}{=} \max(2u_1,1)$. The same estimate, with the same constant, holds for the real observables used in Section~\ref{sec:single}, under the same rank condition $d \leq C_3q$. Indeed, there the window $E$ is a spectral projection of $\tfrac{X}{r} = W^{\frac{1}{2}}X'W^{\frac{1}{2}}$ and the uncut observable is $S_0 = EW^{\frac{1}{2}}Y'W^{\frac{1}{2}}E$, where $X' \ov{\mathrm{def}}{=} \sqrt{Mr}X_1^0$ and $Y' \ov{\mathrm{def}}{=} \sqrt{Mr}Y_1^0$ are independent for each deterministic scale, as used in Section~\ref{sec:single}. In general let $\mathfrak F_X$ be generated by $X$ and the auxiliary randomness used to choose the scale, the latter being independent of $(X,Y)$. Thus $r$ is $\mathfrak F_X$-measurable and $Y_1^0$ is independent of $\mathfrak F_X$. For every $\mathfrak F_X$-measurable selfadjoint $K_0$, conditionally on $\mathfrak F_X$ the real variable $\Tr(Y'K_0)$ is centered Gaussian with variance $\tfrac{\|K_0\|_2^2}{q}$, by the normalization of Section~\ref{sec:law}. For a selfadjoint $D_0 = ED_0E$ which is $\mathfrak F_X$-measurable, we have $\Tr(D_0S_0) = \Tr(Y'W^{\frac{1}{2}}D_0W^{\frac{1}{2}})$, so that its conditional variance given $\mathfrak F_X$ is $\tfrac{1}{q}\|W^{\frac{1}{2}}D_0W^{\frac{1}{2}}\|_2^2 = \tfrac{1}{q}\Tr(D_0(EWE)D_0(EWE))$. On the event of Lemma~\ref{lem:weight} in its GUE version, $EWE \leq bE$, hence this variance is at most $\tfrac{b^2}{q}\|D_0\|_2^2 \leq \tfrac{C_2}{q}\|D_0\|_2^2$. In particular $\la S_0\zeta,\zeta\ra$ has conditional variance at most $\tfrac{C_2}{q}$ for every unit vector $\zeta$ in the range of $E$ which is $\mathfrak F_X$-measurable, and the union bound above applies verbatim. This general form is not needed below, since in Section~\ref{sec:single}, including Subsection~\ref{sec:fixed}, the real system is only used at deterministic scales. On the first-colour event of Lemma~\ref{lem:weight} with $d \leq C_3q$, this gives conditional probability at least $1-2\e^{-q}$ for $\|S_0\| \leq C_0$, in which case $S = f(S_0) = S_0$. The probability of the first-colour event under the sampling law will be controlled in the iterated limit.

\subsection{Rectangular intertwiners}

We give a quantitative argument, since no comparison of the dimensions of the two corners is available.

\begin{lemma}
\label{lem:rect}
Let $c_3 > 0$. There are $c > 0$ and a function $\rho \co \N \to [0,1]$ with $\rho(d) \to 0$ as $d \to \infty$, depending only on $c_3$ and $C_0$, with the following property. Let $d \geq d' \geq 1$ and let $\mathfrak F$ be a $\sigma$-algebra. Suppose that decompositions $I_d = \sum_{k=1}^{16}E_k$ and $I_{d'} = \sum_{k=1}^{16}E'_k$ into orthogonal projections with $\rank E_k \leq \tfrac{d}{12}$ and $\rank E'_k \leq \tfrac{d'}{12}$, and a selfadjoint $S'_0 \in \M_{d'}$, are $\mathfrak F$-measurable. Suppose that, conditionally on $\mathfrak F$, the selfadjoint matrix $S_0 \in \M_d$ is Gaussian with an $\mathfrak F$-measurable mean and with covariance at least $\tfrac{c_3}{d}$ times the identity, for the Hilbert--Schmidt structure of the real space of selfadjoint matrices. Then, conditionally on $\mathfrak F$, the probability of the event that $\|S_0\| \leq C_0$, $\|S'_0\| \leq C_0$ and that some nonzero $V \in \M_{d,d'}$ satisfies
\begin{equation}
\label{eq:rect-failure}
 \sum_{k=1}^{16}\|E_kV-VE'_k\|_2^2+\|S_0V-VS'_0\|_2^2 < c\|V\|_2^2
\end{equation}
is at most $\rho(d)$.
\end{lemma}

In the proof of Theorem~\ref{thm:gap} the lemma is applied on an event $\mathfrak A \in \mathfrak F$ on which its hypotheses hold, the integers $d \geq d' \geq 1$ being $\mathfrak F$-measurable random variables. This is legitimate. Indeed, in the applications the only randomness which is not $\mathfrak F$-measurable is a Gaussian matrix independent of $\mathfrak F$, namely the second colour $G_2$ of one copy, of which $S_0$ is a real affine function with $\mathfrak F$-measurable coefficients. Hence the conditional law of $S_0$ given $\mathfrak F$ is obtained by freezing the $\mathfrak F$-measurable data, and the proof below, which is carried out for fixed values of $d$, $d'$, of the projections $E_k$, $E'_k$ and of $S'_0$, gives almost surely on $\mathfrak A$
\[
 \mathbb P\Big(\|S_0\| \leq C_0,\ \|S'_0\| \leq C_0,\ \exists V \neq 0 \text{ satisfying } \eqref{eq:rect-failure} \Bigm| \mathfrak F\Big) \leq \rho(d) .
\]
The measurable choice of frames and nets fixed after \eqref{eq:c2C2} identifies the ranges of the windows with $\Cbb^d$ and $\Cbb^{d'}$ in an $\mathfrak F$-measurable way and ensures that the net points used in Step~2 are $\mathfrak F$-measurable, so that the small ball estimate \eqref{eq:small-ball} applies to each of them conditionally on $\mathfrak F$.

\begin{proof}
We argue conditionally on $\mathfrak F$, so that the projections $E_k$, $E'_k$ and the matrix $S'_0$ are fixed. A matrix $V \in \M_{d,d'}$ is called band-preserving if $V = \sum_{k=1}^{16}E_kVE'_k$. Throughout the proof $C$ denotes a constant depending only on $c_3$.

\emph{Step 1: a fixed partial isometry.} Let $V$ be a band-preserving partial isometry of rank $k \geq 1$, with range $\mathcal R \subset \Cbb^d$ of dimension $k$. Consider the real linear map $\Phi_V \co A \mapsto AV$ from the real space of selfadjoint matrices of $\M_d$, of dimension $d^2$, to $\M_{d,d'}$. We have $AV = 0$ if and only if $A$ vanishes on $\mathcal R$, that is $A = 0 \oplus A'$ with $A'$ selfadjoint on $\mathcal R^\perp$. Hence $\Phi_V$ has rank $h \ov{\mathrm{def}}{=} d^2-(d-k)^2 = k^2+2k(d-k) \geq dk$. In a basis adapted to $\mathcal R \oplus \mathcal R^\perp$, write $A = \begin{bmatrix} A_{11} & A_{12} \\ A_{12}^* & A_{22}\end{bmatrix}$. Then $\|AV\|_2^2 = \|AVV^*\|_2^2 = \|A_{11}\|_2^2+\|A_{12}^*\|_2^2$, while $\|A\|_2^2 = \|A_{11}\|_2^2+2\|A_{12}\|_2^2$ on the orthogonal complement of the kernel, where $A_{22} = 0$. Hence the nonzero singular values of $\Phi_V$ are at least $\tfrac{1}{\sqrt 2}$. Let $P$ be the orthogonal projection of the real Hilbert space $\M_{d,d'}$, with scalar product $\Re\Tr(X^*Y)$ for $X,Y \in \M_{d,d'}$, onto the range of $\Phi_V$. The vector $P(S_0V-VS'_0)$ is Gaussian in this space of dimension $h$, with covariance at least $\tfrac{c_3}{2d}$ times the identity. Its density is therefore at most $(\tfrac{\pi c_3}{d})^{-\frac{h}{2}}$ everywhere, whatever the mean. Since the volume of a Euclidean ball of radius $\varrho$ in dimension $h$ is at most $(\tfrac{C_4\varrho}{\sqrt h})^h$ for an absolute $C_4$, we obtain for $\varsigma > 0$
\begin{equation}
\label{eq:small-ball}
 \mathbb P\big(\|S_0V-VS'_0\|_2 < \varsigma\sqrt{k}\big) \leq \Big(C\varsigma\sqrt{\frac{dk}{h}}\Big)^h \leq (C\varsigma)^h \leq (C\varsigma)^{dk}
\end{equation}
if $C\varsigma \leq 1$, using $h \geq dk$.

\emph{Step 2: nets.} Fix $0<\varsigma\leq 1$. Use the coordinate frames specified after \eqref{eq:c2C2} when applying this step to random projections. Fix partial ranks $k_1,\ldots,k_{16} \geq 0$ with $\sum_{l=1}^{16}k_l = k$, and put $d_l \ov{\mathrm{def}}{=} \rank E_l$ and $d'_l \ov{\mathrm{def}}{=} \rank E'_l$. A band-preserving partial isometry $V$ with $\rank(E_lVE'_l) = k_l$ for each $l$ has blocks $E_lVE'_l = X_lY_l^*$ with isometries $X_l \co \Cbb^{k_l} \to E_l\Cbb^d$ and $Y_l \co \Cbb^{k_l} \to E'_l\Cbb^{d'}$. A maximal $\varsigma$-separated set of isometries $\Cbb^{k_l} \to E_l\Cbb^d$, for the operator norm, is a $\varsigma$-net of the set of these isometries. Since the balls of radius $\tfrac{\varsigma}{2}$ around its points are disjoint and contained in the ball of radius $\tfrac{3}{2}$ of a real normed space of dimension $2k_ld_l$, its cardinality is at most $(\tfrac{3}{\varsigma})^{2k_ld_l}$. Hence the nets for all the frames have joint cardinality at most
\[
 \Big(\frac{3}{\varsigma}\Big)^{2\sum_{l=1}^{16}k_l(d_l+d'_l)} \leq \Big(\frac{3}{\varsigma}\Big)^{\frac{kd}{3}} ,
\]
using $d_l \leq \tfrac{d}{12}$ and $d'_l \leq \tfrac{d'}{12} \leq \tfrac{d}{12}$. For net points $\tilde X_l,\tilde Y_l$ the matrix $\tilde V \ov{\mathrm{def}}{=} \sum_{l=1}^{16}\tilde X_l\tilde Y_l^*$ is a band-preserving partial isometry with the same partial ranks. If $\|X_l-\tilde X_l\| \leq \varsigma$ and $\|Y_l-\tilde Y_l\| \leq \varsigma$, then $\|X_lY_l^*-\tilde X_l\tilde Y_l^*\|_2 \leq \|(X_l-\tilde X_l)Y_l^*\|_2+\|\tilde X_l(Y_l-\tilde Y_l)^*\|_2 \leq 2\varsigma\sqrt{k_l}$, and since the blocks are orthogonal, $\|V-\tilde V\|_2 \leq 2\varsigma\sqrt{k}$. On the event $\{\|S_0\| \leq C_0,\ \|S'_0\| \leq C_0\}$ the compression error therefore changes by at most $4C_0\varsigma\sqrt{k}$. Thus, on this event, if some band-preserving partial isometry with these partial ranks satisfies $\|S_0V-VS'_0\|_2 < \varsigma\sqrt k$, then some net point satisfies $\|S_0\tilde V-\tilde VS'_0\|_2 < (1+4C_0)\varsigma\sqrt k$. By \eqref{eq:small-ball} and a union bound, the probability of the latter event, which does not involve the norm event, is at most
\[
 \Big(\frac{3}{\varsigma}\Big)^{\frac{kd}{3}}\big(C(1+4C_0)\varsigma\big)^{dk} \leq \e^{-c_4kd} ,
\]
for $\varsigma > 0$ small enough, depending only on $c_3$ and $C_0$, and some $c_4 > 0$. There are at most $(k+1)^{16}$ profiles of partial ranks. Summing over the profiles and over $1 \leq k \leq d'$, we obtain an exceptional event of probability at most $\rho(d) \ov{\mathrm{def}}{=} \min(1,\sum_{k=1}^{\infty}(k+1)^{16}\e^{-c_4kd})$, which tends to zero as $d \to \infty$. Outside this event, on the norm event, every band-preserving partial isometry $V$ of rank $k \geq 1$ satisfies $\|S_0V-VS'_0\|_2 \geq \varsigma\sqrt{k} = \varsigma\|V\|_2$.

\emph{Step 3: band-preserving matrices.} We now work outside the exceptional event and on the norm event. Let $V$ be band-preserving with singular value decomposition $V = \sum_{j=1}^{r_V}\sigma_ju_jw_j^*$, where $r_V \ov{\mathrm{def}}{=} \rank V$, the $\sigma_j > 0$ are the nonzero singular values of $V$ and $(u_j)$, $(w_j)$ are orthonormal families. For $t > 0$ let $V_t \ov{\mathrm{def}}{=} \sum_{j : \sigma_j^2 > t}u_jw_j^*$ be its polar truncation. Since $V$ is block diagonal for the bands, we can take a singular value decomposition in each block, so that $V_t$ is a band-preserving partial isometry, and $\int_0^\infty\rank(V_t)\d t = \sum_{j=1}^{r_V}\sigma_j^2 = \|V\|_2^2$. Consider the selfadjoint matrices
\[
 \mathbf H \ov{\mathrm{def}}{=}
 \begin{bmatrix}
 0 & V \\
 V^* & 0
 \end{bmatrix}
 ,\quad
 D_0 \ov{\mathrm{def}}{=}
 \begin{bmatrix}
 S_0 & 0 \\
 0 & S'_0
 \end{bmatrix}
\]
of $\M_{d+d'}$ and the functions $g_t(x) \ov{\mathrm{def}}{=} \sgn(x)\one_{(t,\infty)}(x^2)$. In this step $D_0$ denotes this block diagonal matrix, which is unrelated to the selfadjoint matrices $D_0 = ED_0E$ of Subsection~\ref{subsec:dyadic-bounds}. Then $g_t(\mathbf H)$ is the selfadjoint dilation of $V_t$, and $\|[D_0,\mathbf H]\|_2^2 = 2\|S_0V-VS'_0\|_2^2$, $\|[D_0,g_t(\mathbf H)]\|_2^2 = 2\|S_0V_t-V_tS'_0\|_2^2$. For real numbers $x,y$ we have
\begin{equation}
\label{eq:scalar-coarea}
 \int_0^\infty|g_t(x)-g_t(y)|^2\d t \leq |x-y|(|x|+|y|) .
\end{equation}
Indeed, if $x$ and $y$ have the same sign, the integral is $|x^2-y^2| = |x-y|(|x|+|y|)$. If $x > 0 > y$ or $x < 0 < y$, it equals $x^2+y^2+2\min(x^2,y^2) \leq (|x|+|y|)^2 = |x-y|(|x|+|y|)$. If $x = 0$, the integral is $y^2 = |x-y|(|x|+|y|)$, since $g_t(0) = 0$, and the case $y = 0$ is symmetric. Let $(e_\alpha)_{1 \leq \alpha \leq d+d'}$ be an orthonormal eigenbasis of $\mathbf H$ with eigenvalues $(\lambda_\alpha)_{1 \leq \alpha \leq d+d'}$. All the sums over $\alpha,\beta$ below run over $1 \leq \alpha,\beta \leq d+d'$. The entries of $[D_0,g(\mathbf H)]$ are $(D_0)_{\alpha\beta}(g(\lambda_\beta)-g(\lambda_\alpha))$. Summing \eqref{eq:scalar-coarea} against $|(D_0)_{\alpha\beta}|^2$ and applying the Cauchy--Schwarz inequality, we obtain
\[
 \int_0^\infty\|[D_0,g_t(\mathbf H)]\|_2^2\d t
 \leq \bigg(\sum_{\alpha,\beta}|(D_0)_{\alpha\beta}|^2|\lambda_\alpha-\lambda_\beta|^2\bigg)^{\frac{1}{2}}\bigg(\sum_{\alpha,\beta}|(D_0)_{\alpha\beta}|^2(|\lambda_\alpha|+|\lambda_\beta|)^2\bigg)^{\frac{1}{2}} .
\]
The first sum is $\|[D_0,\mathbf H]\|_2^2$, and the second one is at most $2(\|D_0|\mathbf H|\|_2^2+\||\mathbf H|D_0\|_2^2) \leq 4\|D_0\|^2\|\mathbf H\|_2^2$. Hence
\begin{equation}
\label{eq:coarea}
 \int_0^\infty\|[D_0,g_t(\mathbf H)]\|_2^2\d t
 \leq 2\|D_0\|\|\mathbf H\|_2\|[D_0,\mathbf H]\|_2 .
\end{equation}
By Step 2, the left-hand side is at least $2\varsigma^2\int_0^\infty\rank(V_t)\d t = 2\varsigma^2\|V\|_2^2$. Since $\|D_0\| \leq C_0$ and $\|\mathbf H\|_2 = \sqrt 2\|V\|_2$, the right-hand side is at most $4C_0\|V\|_2\|S_0V-VS'_0\|_2$. Hence
\[
 \|S_0V-VS'_0\|_2 \geq \frac{\varsigma^2}{2C_0}\|V\|_2 \quad \text{for any band-preserving } V .
\]

\emph{Step 4: arbitrary matrices.} Let $V \in \M_{d,d'}$ and let $\Vd \ov{\mathrm{def}}{=} \sum_{k=1}^{16}E_kVE'_k$ be its pinching, which is band-preserving. It should not be confused with the polar truncations of Step 3. For each $k$ we have $E_kV-VE'_k = \sum_{1 \leq l \leq 16, l \neq k}E_kVE'_l-\sum_{1 \leq l \leq 16, l \neq k}E_lVE'_k$, the diagonal blocks cancelling. The blocks $E_kVE'_l$ are orthogonal for the Hilbert--Schmidt inner product. Hence $\|E_kV-VE'_k\|_2^2 = \sum_{1 \leq l \leq 16, l \neq k}(\|E_kVE'_l\|_2^2+\|E_lVE'_k\|_2^2)$, and summing over $k$, each off-band block contributes twice to the sum of squared norms:
\[
 \sum_{k=1}^{16}\|E_kV-VE'_k\|_2^2 = 2\sum_{\substack{1 \leq k,l \leq 16 \\ k \neq l}}\|E_kVE'_l\|_2^2 = 2\|V-\Vd\|_2^2 .
\]
Moreover $\|V\|_2^2 = \|\Vd\|_2^2+\|V-\Vd\|_2^2$, and replacing $V$ by $\Vd$ changes the compression error by at most $2C_0\|V-\Vd\|_2$. Put $x \ov{\mathrm{def}}{=} \|V-\Vd\|_2$, $y \ov{\mathrm{def}}{=} \|\Vd\|_2$ and $c_{\mathrm{bp}} \ov{\mathrm{def}}{=} \tfrac{\varsigma^2}{2C_0}$, so that $c_{\mathrm{bp}} \leq \tfrac{1}{2}$ since $\varsigma \leq 1 \leq C_0$. By Step 3, the left-hand side $\Sigma$ of the inequality in the statement satisfies $\Sigma \geq 2x^2+\max(0,c_{\mathrm{bp}}y-2C_0x)^2$. If $2C_0x \leq \tfrac{c_{\mathrm{bp}}}{2}y$, then $\Sigma \geq 2x^2+\tfrac{c_{\mathrm{bp}}^2}{4}y^2 \geq \tfrac{c_{\mathrm{bp}}^2}{4}(x^2+y^2)$, since $\tfrac{c_{\mathrm{bp}}^2}{4} \leq 2$. Otherwise $y < \tfrac{4C_0}{c_{\mathrm{bp}}}x$ and $\Sigma \geq 2x^2 \geq \tfrac{2}{1+16C_0^2c_{\mathrm{bp}}^{-2}}(x^2+y^2)$. In both cases $\Sigma \geq c\|V\|_2^2$ with $c \ov{\mathrm{def}}{=} \min(\tfrac{c_{\mathrm{bp}}^2}{4},\tfrac{2}{1+16C_0^2c_{\mathrm{bp}}^{-2}})$, which depends only on $c_3$ and $C_0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:gap}}
\label{subsec:proof-gap}

\begin{proof}[of Theorem~\ref{thm:gap}]
Let $C_0$ be the absolute constant fixed after \eqref{eq:c2C2}. Put $\alpha \ov{\mathrm{def}}{=} \tfrac{K}{4}$, $C_3 \ov{\mathrm{def}}{=} K$ and $c_3 \ov{\mathrm{def}}{=} \alpha c_2$, and let $c > 0$ and $\rho$ be given by Lemma~\ref{lem:rect} for this $c_3$. This number $\alpha$ is unrelated to the endpoints $\alpha,\beta$ of \eqref{eq:tail}. In this proof the function $\rho$ of Lemma~\ref{lem:rect} is always written with an integer argument, as in $\rho(d)$, and it should not be confused with the sampling densities $\rho_N$, $\rho'_N$ and $\rho_\eps$ of Subsection~\ref{subsec:sampling}. Consider the two independent copies $\bd,\bd'$ of the model \eqref{eq:model} with parameters $(\eps,N)$, and the parameters $(v,v')$ of their scales $s,t$, sampled as in Subsection~\ref{subsec:sampling}. We denote by unprimed and primed symbols the objects of the two copies. In this proof a prime always refers to the second copy; the rescaled matrices $G'_i$, $X'$ and $Y'$ of \eqref{eq:weights} and of the paragraph \emph{Choice of $C_0$} are not used. By the description of $\phi_{\bd}\ot\phi_{\bd'}^{\oppo}$ in Subsection~\ref{subsec:sampling}, we have
\[
 (\phi_{\bd}\ot\phi_{\bd'}^{\oppo})\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big) = \E_{s,t}\Big[\tr_{\mathcal K(s,t)}\Big(\Big(1-\frac{\specgap(s,t)}{B_0}\Big)^p\Big)\Big] ,
\]
where $\E_{s,t}$ is the expectation over the sampled scales. On the event $\{\specgap(s,t) \geq c\}$ the normalized trace is at most $(1-\tfrac{c}{B_0})^p$, and it is at most one in all cases. Hence
\begin{equation}
\label{eq:gap-failure}
 \E\Big[(\phi_{\bd}\ot\phi_{\bd'}^{\oppo})\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big)\Big] \leq \Big(1-\frac{c}{B_0}\Big)^p+\mathbb P\big(\specgap(s,t) \not\geq c\big) ,
\end{equation}
where the probability is over the matrices and the sampled scales.

We define a good event $\mathfrak G_\varkappa(\eps,N)$, depending on a parameter $\varkappa \in (0,\tfrac{1}{3})$. Let $\mathfrak G_1$ be the event that $v,v' \in [-\tfrac{2}{3}+\varkappa,\tfrac{2}{3}-\varkappa]$, that the conclusions of Lemma~\ref{lem:weight} hold for both copies, that
\[
 \alpha q \leq d \leq C_3q ,\quad \alpha q' \leq d' \leq C_3q' ,\quad \max_{1 \leq k \leq 16}d_k \leq \frac{d}{12} ,\quad \max_{1 \leq k \leq 16}d'_k \leq \frac{d'}{12} ,
\]
and let $\mathfrak G_2$ be the event that $\|S_0\| \leq C_0$ and $\|S'_0\| \leq C_0$. Put $\mathfrak G_\varkappa(\eps,N) \ov{\mathrm{def}}{=} \mathfrak G_1 \cap \mathfrak G_2 \cap \{\specgap(s,t) \geq c\}$. Since $\{\specgap(s,t) \not\geq c\} \subset \mathfrak G_\varkappa(\eps,N)^c$, we have $\theta(\eps) \leq \limsup_{N \to \infty}\mathbb P(\mathfrak G_\varkappa(\eps,N)^c)$ for any $\varkappa$.

We bound $\mathbb P(\mathfrak G_1^c)$ and $\mathbb P(\mathfrak G_2^c \cap \mathfrak G_1)$, first for independent uniform parameters $v,v'$. The parameters fall outside $[-\tfrac{2}{3}+\varkappa,\tfrac{2}{3}-\varkappa]^2$ with probability at most $2 \cdot \tfrac{3}{4} \cdot 2\varkappa = 3\varkappa$. Let $\eps < \eps_\varkappa$. For each fixed $v$ in this interval, the conclusion of Lemma~\ref{lem:weight} holds with probability tending to one as $N \to \infty$, and by dominated convergence in $v$ the probability of failure with $v$ in this trimmed interval tends to zero under the uniform law. The event of Lemma~\ref{lem:weight} is a Borel set of pairs formed by the parameter $v$ and the matrices. Indeed, $E_{[1,4]} = \one_{[r,4r]}(|H_1^*|)$ and $F_{[1,4]} = \one_{[r,4r]}(|H_1|)$ are spectral projections on intervals whose endpoints depend continuously on $v$, hence Borel functions of $v$ and of $G_1$, the matrix $W$ depends continuously on $v$, and \eqref{eq:elliptic} is the positivity of four matrices which are Borel functions of these data, a closed condition. A similar argument is given for the real system in Section~\ref{sec:single}. Hence the Fubini theorem applies. By \eqref{eq:ranks}, since $\alpha < \tfrac{K}{2} < C_3$ and $\tfrac{1}{16} < \tfrac{1}{12}$, the rank conditions hold with probability tending to one in the iterated limit. Consequently, $\limsup_{\eps \to 0}\limsup_{N \to \infty}\mathbb P_{u_0}(\mathfrak G_1^c) \leq 3\varkappa$. Write $\mathfrak G_1 = A \cap A'$ for the respective first and second copy conditions. These events $A$ and $A'$ are unrelated to the matrices $A_i$ of \eqref{eq:weights}. Since $A$ belongs to $\mathfrak F_1$ and $d \leq C_3q$ on $A$, we have
\[
 \mathbb P(\mathfrak G_1 \cap \{\|S_0\| > C_0\})
 \leq \E\big[\one_A\mathbb P(\|S_0\| > C_0 \mid \mathfrak F_1)\big]
 \leq 2\exp\big(-\frac{2}{3}N\eps^{\frac{4}{3}}\big).
\]
The same bound for the second copy gives $\mathbb P(\mathfrak G_2^c \cap \mathfrak G_1) \to 0$ as $N \to \infty$ at fixed $\eps$.

We now bound the probability of $\mathfrak G_1 \cap \mathfrak G_2 \cap \{\specgap(s,t) \not\geq c\}$. Split $\mathfrak G_1$ into $\mathfrak G_1 \cap \{d \geq d'\}$ and $\mathfrak G_1 \cap \{d < d'\}$. On the first part, let $\mathfrak F$ be the $\sigma$-algebra generated by the first coefficient $G_1$ of the first copy, by the randomization of its scale and by the whole second copy, including its scale. The event $\mathfrak G_1 \cap \{d \geq d'\}$, the bands $E_k$ and $E'_k$ and the matrix $S'_0$ are $\mathfrak F$-measurable, and by independence of the two copies, $G_2$ is independent of $\mathfrak F$. By \eqref{eq:variance} and \eqref{eq:c2C2}, on $\mathfrak G_1$ the matrix $S_0$ is conditionally Gaussian, centered, with covariance at least $\tfrac{c_2}{q} \geq \tfrac{\alpha c_2}{d} = \tfrac{c_3}{d}$ times the identity, since $d \geq \alpha q$. On $\mathfrak G_2$ we have $S = S_0$ and $S' = S'_0$. Thus by \eqref{eq:specgap-form} the intersection of $\mathfrak G_2$ with the failure of $\specgap(s,t) \geq c$ is precisely the event estimated in Lemma~\ref{lem:rect} on this part of $\mathfrak G_1$. We apply the lemma separately for each pair of ranks in the measurable frames fixed after \eqref{eq:c2C2}. We set $\rho(0) \ov{\mathrm{def}}{=} 1$ for use outside the good event. Hence Lemma~\ref{lem:rect} gives
\[
 \mathbb P\big(\mathfrak G_1 \cap \{d \geq d'\} \cap \mathfrak G_2 \cap \{\specgap(s,t) \not\geq c\}\big) \leq \E\big[\one_{\mathfrak G_1}\rho(d)\big] \leq \sup_{d \geq \alpha q_{\min}}\rho(d) ,
\]
where $q_{\min} \ov{\mathrm{def}}{=} \tfrac{2}{3}N\eps^{\frac{4}{3}}$, and the right-hand side tends to zero as $N \to \infty$. The Gaussian law is never conditioned on its own norm. On $\mathfrak G_1 \cap \{d < d'\}$ we exchange the roles of the two copies and replace $V$ by $V^*$, which does not change the quadratic form \eqref{eq:specgap-form}, and we condition on the first coefficient and the scale of the second copy and on the whole first copy.

We now collect the three contributions for the rank-biased sampling of the two scales. Since
\[
 \mathfrak G_\varkappa(\eps,N)^c \subset \mathfrak G_1^c \cup \big(\mathfrak G_1 \cap \mathfrak G_2^c\big) \cup \big(\mathfrak G_1 \cap \mathfrak G_2 \cap \{\specgap(s,t) \not\geq c\}\big) ,
\]
we have
\[
 \mathbb P\big(\mathfrak G_\varkappa(\eps,N)^c\big) \leq \mathbb P(\mathfrak G_1^c)+4\exp\Big(-\frac{2}{3}N\eps^{\frac{4}{3}}\Big)+2\sup_{d \geq \alpha q_{\min}}\rho(d) .
\]
Indeed, the second term bounds $\mathbb P(\mathfrak G_1 \cap \{\|S_0\| > C_0\})+\mathbb P(\mathfrak G_1 \cap \{\|S'_0\| > C_0\})$ by the estimate above and the same estimate for the second copy, and the third term bounds the probabilities of the intersections of $\mathfrak G_2 \cap \{\specgap(s,t) \not\geq c\}$ with the two parts $\mathfrak G_1 \cap \{d \geq d'\}$ and $\mathfrak G_1 \cap \{d < d'\}$, the second one by $\E[\one_{\mathfrak G_1}\rho(d')] \leq \sup_{d \geq \alpha q_{\min}}\rho(d)$, since $d' \geq \alpha q' \geq \alpha q_{\min}$ on $\mathfrak G_1$. Here the bounds of the last two terms hold for the rank-biased sampling itself, and not only for independent uniform parameters, since the conditioning arguments above only use that the second colour of the conditioned copy is independent of the $\sigma$-algebra generated by the first colour of this copy, by the randomization of its scale and by the other copy, and the scale of each copy is sampled with a density depending only on its first colour, by a randomization independent of the matrices. Only the first term $\mathbb P(\mathfrak G_1^c)$ is transferred to independent uniform parameters, by \eqref{eq:TV-events} applied to the two sampled scales. The last two terms tend to zero as $N \to \infty$ at fixed $\eps$, since $q_{\min} \to \infty$ and $\rho(d) \to 0$ as $d \to \infty$.

Conditionally on the matrices the scale density is $\rho_N(v)\rho'_N(v')$. Splitting the difference of the two product densities at $u_0(v)\rho'_N(v')$ and integrating its absolute value gives an upper bound $\|\rho_N-u_0\|_{\L^1(\R)}+\|\rho'_N-u_0\|_{\L^1(\R)}$. Taking expectations, collecting these bounds and using \eqref{eq:TV-events} for the two sampled scales, we obtain
\[
 \theta(\eps) \leq \limsup_{N \to \infty}\mathbb P\big(\mathfrak G_\varkappa(\eps,N)^c\big) \leq \limsup_{N \to \infty}\mathbb P_{u_0}(\mathfrak G_1^c)+2\limsup_{N \to \infty}\E\int_{\R}|\rho_N-u_0|\d v ,
\]
so that $\limsup_{\eps \to 0}\theta(\eps) \leq 3\varkappa$ by \eqref{eq:TV}. Since $\varkappa$ is arbitrary, $\theta(\eps) \to 0$ as $\eps \to 0$. Along the diagonal $(\eps_k,N_k)$ of Subsection~\ref{subsec:diagonal}, \eqref{eq:gap-failure} gives
\[
 \E\Big[(\phi_{\bd_k}\ot\phi_{\bd'_k}^{\oppo})\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big)\Big] \leq \Big(1-\frac{c}{B_0}\Big)^p+\theta(\eps_k)+\frac{1}{k} .
\]
Letting $k \to \infty$ and using \eqref{eq:expectation-limit}, we obtain $\Lambda_p \leq (1-\tfrac{c}{B_0})^p$, which is \eqref{eq:gap}. The constants $C_0$ and $c$ are absolute, since $a$, $b$, $K$, $c_2$, $C_2$ and $c_3$ are.
\end{proof}



\section{Small blocks and hyperfinite preduals}
\label{sec:blocks}

In this section we deduce from the spectral gap of Theorem~\ref{thm:gap} the uniform lower bound of Theorem~\ref{thm:uniform}: for any sequence $(\bd^{(j)})$ satisfying (G) and any fixed $m \geq 1$, the pairs $\bd^{(j)}$ stay at a distance at least $\delta$ from the tuples which are block diagonal with blocks of size at most $m$, even after amplification by an arbitrary density and conjugation by a unitary, in the sense of the quantity $\beta_m$ of \eqref{eq:beta}. The constant $\delta > 0$ is absolute. We then give a first proof of Theorem~\ref{thm:main} for von Neumann algebras generated by an upward directed family of finite-dimensional $*$-subalgebras (Proposition~\ref{prop:main-afd}), we prove Corollary~\ref{cor:inf} on almost isometric embeddings, and we prove Theorem~\ref{thm:sf} for semifinite algebras by a separate argument with two spectral bands. The proof of Theorem~\ref{thm:main} for general injective von Neumann algebras is given in Section~\ref{sec:recovery}.

\subsection{Coupling the blocks}

The idea of the proof of Theorem~\ref{thm:uniform} is the following. If a pair of a sequence satisfying (G) is close to a block diagonal pair with blocks of size at most $m$, then the system of Section~\ref{sec:words} is close to a block diagonal system. Two blocks of the same shape, taken at two scales, give an almost exact intertwiner between the two copies of the system. Since the blocks have bounded size, the number of shapes up to a small error is bounded, so that such pairs of blocks carry a substantial part of the product trace. This produces a state on the product corner fields which gives a small value to the operator $\specgap$ of \eqref{eq:specgap} and which is dominated, up to a factor depending on $m$, by the normalized product trace. A high moment then contradicts Theorem~\ref{thm:gap}.

\begin{proof}[of Theorem~\ref{thm:uniform}]
Let $C_0$, $c$ and $B_0$ be as in Theorem~\ref{thm:gap}, where we decrease $c$ if necessary so that $0 < c < B_0$, and let $\omega_4$ be the modulus of Proposition~\ref{prop:windows}, part 2, for $B = 4$. Let $(\bd^{(j)})$ satisfy (G) and let $m \geq 1$. Discard finitely many initial indices so that $\|b_1^{(j)}\|_1 \geq \tfrac{1}{2}$. Let $\delta \in (0,\tfrac{1}{4}]$ be a constant, to be chosen below independently of $m$ and of the sequence. Suppose that $\beta_m(\bd^{(j)}) < \delta$ for infinitely many $j$. We derive a contradiction.

\emph{Step 1: the two systems.} Along a subsequence, which we do not relabel, choose by \eqref{eq:beta} a density $h_j$, a unitary $U_j$ and a pair $\ad^{(j)}$ which is block diagonal for one partition with block sizes at most $m$, such that
\[
 \sum_{i=1}^{2}\big\|U_j(b_i^{(j)}\ot h_j)U_j^*-a_i^{(j)}\big\|_1 < \delta .
\]
We fix $j$ and drop it from the notation. Put $\tilde\bd \ov{\mathrm{def}}{=} (U(b_1\ot h)U^*,U(b_2\ot h)U^*)$. Let $(E,\mathcal Z_\nu)$ be the system \eqref{eq:window} of $\tilde\bd$ and $(F,\mathcal Y_\nu)$ the system of $\ad$. By the discussion following \eqref{eq:real}, amplification and conjugation preserve all integrated moments, so that $\phi_{\tilde\bd}(w(\mathcal Z)) = \phi_{\bd}(w(\mathcal Z_{\bd}))$ for any word $w$, and $\ttau(E) = \tfrac{1}{2}\|b_1\|_1$. Since $\|b_i^{(j)}\|_1 \to 1$ by (G), after discarding finitely many indices the masses of $\tilde\bd$ and $\ad$ are at most $4$, and $\tfrac{1}{4} \leq \ttau(E) \leq 1$. Moreover $|\ttau(E)-\ttau(F)| = \tfrac{1}{2}|\|\tilde b_1\|_1-\|a_1\|_1| \leq \tfrac{\delta}{2}$, so that $\ttau(F) \geq \tfrac{1}{4}-\tfrac{\delta}{2} \geq \tfrac{1}{8}$ for $\delta \leq \tfrac{1}{4}$. By Proposition~\ref{prop:windows}, part 2,
\begin{equation}
\label{eq:omega}
 \ttau\big((E-F)^2\big)+\sum_{\nu=1}^{17}\ttau\big((\mathcal Z_\nu-\mathcal Y_\nu)^2\big) \leq \omega_\star(\delta) \ov{\mathrm{def}}{=} \omega_4(\delta)^2 ,
\end{equation}
where $\omega_\star(\delta) \to 0$ as $\delta \to 0$, independently of $m$ and of the sequence. The index $\star$ distinguishes this modulus from the pieces $\omega$ introduced in Step 2. Let $\ad = \bigoplus_{l=1}^{n_{\mathrm{bl}}}\ad^{[l]}$ be the block decomposition of $\ad$, with $n_{\mathrm{bl}} \geq 1$ blocks $\ad^{[l]}$ of sizes $m_l \leq m$. The column, the operators $H$, $T$ and all functions of them are block diagonal. Hence for any $s > 0$ we have $F(s) = \bigoplus_{l=1}^{n_{\mathrm{bl}}}F^{[l]}(s)$ and $\mathcal Y_\nu(s) = \bigoplus_{l=1}^{n_{\mathrm{bl}}}\mathcal Y^{[l]}_\nu(s)$, where $F^{[l]}(s)$ is a projection of rank at most $m$ and $\mathcal Y^{[l]}_\nu(s) = F^{[l]}(s)\mathcal Y^{[l]}_\nu(s)F^{[l]}(s)$.

\emph{Step 2: classes of pieces.} A piece is a pair $\omega = (s,l)$ with $F^{[l]}(s) \neq 0$, and its rank is $\rho_\omega \ov{\mathrm{def}}{=} \rank F^{[l]}(s) \in \{1,\ldots,m\}$. On the set of pieces, we consider the probability measure $\mathbf P$ defined by $\d\mathbf P(s,l) \ov{\mathrm{def}}{=} \tfrac{\rho_{(s,l)}}{\ttau(F)}\d s \otimes \#(\d l)$, where $\#$ is the counting measure on $\{1,\ldots,n_{\mathrm{bl}}\}$. Its total mass is $\tfrac{1}{\ttau(F)}\int_0^\infty\rank F(s)\d s = 1$. For each piece choose an orthonormal basis $(e_1^\omega,\ldots,e_{\rho_\omega}^\omega)$ of the range of $F^{[l]}(s)$ by the measurable frame construction following \eqref{eq:c2C2}. In this basis the restrictions of the seventeen matrices $\mathcal Y^{[l]}_\nu(s)$ are selfadjoint $\rho_\omega \times \rho_\omega$ matrices of operator norm at most $C_0$. Let $\gamma \in (0,1]$. For each $\rho \in \{1,\ldots,m\}$ fix a finite $\gamma$-net, for the maximum of the operator norms, of the compact set of $17$-tuples of selfadjoint $\rho \times \rho$ matrices of norm at most $C_0$. A class is a pair consisting of a rank $\rho$ and a point of the corresponding net. Assign to each piece the class given by its rank and the first net point, in a fixed enumeration, within $\gamma$ of its restricted tuple. Let $J = J(m,\gamma)$ be the total number of classes, and for a class $\mathfrak k$ let $p_\mathfrak k$ be the $\mathbf P$-probability of the set of pieces of class $\mathfrak k$. Call a class retained if $p_\mathfrak k \geq \tfrac{1}{2J}$. The discarded classes have total probability at most $J \cdot \tfrac{1}{2J} = \tfrac{1}{2}$, so that $P_{\mathrm{ret}} \ov{\mathrm{def}}{=} \sum_{\mathfrak k \text{ retained}}p_\mathfrak k \geq \tfrac{1}{2}$.

\emph{Step 3: the coupling.} Draw a retained class $\mathfrak k$ with probability $\tfrac{p_\mathfrak k}{P_{\mathrm{ret}}}$, and then, conditionally on $\mathfrak k$, two independent pieces $\omega = (s,l)$ and $\omega' = (t,l')$ with the law $\mathbf P(\cdot \mid \mathfrak k)$. Both pieces have the same rank $\rho$. We put
\[
 V \ov{\mathrm{def}}{=} \frac{1}{\sqrt\rho}\sum_{\alpha=1}^{\rho}e_\alpha^{\omega}\big(e_\alpha^{\omega'}\big)^* ,
\]
so that $\sqrt{\rho}V$ identifies the indicated bases from the second piece to the first one. Then $\|V\|_2 = 1$, $V = F(s)VF(t)$, $VV^* = \tfrac{1}{\rho}P_\omega$ and $V^*V = \tfrac{1}{\rho}P_{\omega'}$, where $P_\omega$ is the range projection of $F^{[l]}(s)$. Let $Y^\omega_\nu$ and $Y^{\omega'}_\nu$ be the matrices of the restrictions of $\mathcal Y_\nu(s)$ and $\mathcal Y_\nu(t)$ in the chosen bases. Since $\mathcal Y_\nu(s)$ is block diagonal, we have $\mathcal Y_\nu(s)V-V\mathcal Y_\nu(t) = \tfrac{1}{\sqrt\rho}\sum_{\alpha,\alpha'=1}^{\rho}(Y^\omega_\nu-Y^{\omega'}_\nu)_{\alpha\alpha'}e_\alpha^\omega(e_{\alpha'}^{\omega'})^*$, hence
\begin{equation}
\label{eq:intertwine-blocks}
 \big\|\mathcal Y_\nu(s)V-V\mathcal Y_\nu(t)\big\|_2 = \frac{1}{\sqrt\rho}\big\|Y^\omega_\nu-Y^{\omega'}_\nu\big\|_2 \leq \big\|Y^\omega_\nu-Y^{\omega'}_\nu\big\| \leq 2\gamma ,
\end{equation}
since both restricted tuples are within $\gamma$ of the same net point.

We compare with the system of $\tilde\bd$. The law of the first piece $\omega$ is $\tfrac{\mathbf P(\cdot \cap \text{retained})}{P_{\mathrm{ret}}} \leq 2\mathbf P$. Since $VV^* = \tfrac{1}{\rho}P_\omega$, we obtain for any $\nu$
\[
 \E\big\|(\mathcal Z_\nu(s)-\mathcal Y_\nu(s))V\big\|_2^2
 \leq 2\int\frac{1}{\rho_\omega}\Tr\big((\mathcal Z_\nu-\mathcal Y_\nu)(s)P_\omega(\mathcal Z_\nu-\mathcal Y_\nu)(s)\big)\d\mathbf P(\omega)
 \leq \frac{2}{\ttau(F)}\ttau\big((\mathcal Z_\nu-\mathcal Y_\nu)^2\big) ,
\]
where we used $\sum_lP_{(s,l)} = F(s) \leq 1$. In the same way, $\E\|V(\mathcal Z_\nu(t)-\mathcal Y_\nu(t))\|_2^2 \leq \tfrac{2}{\ttau(F)}\ttau((\mathcal Z_\nu-\mathcal Y_\nu)^2)$, and the same bounds hold with $\mathcal Z_\nu-\mathcal Y_\nu$ replaced by $E-F$. Put $W_\star \ov{\mathrm{def}}{=} E(s)VE(t) \in \mathcal K(s,t)$, the space of Section~\ref{sec:gap} for the pair $\tilde\bd$ with itself. The map $V \mapsto E(s)VE(t)$ is the product of the two commuting orthogonal projections of left and right multiplication on the Hilbert--Schmidt space. Hence, using $FV = V$ and $VF = V$,
\[
 1-\|W_\star\|_2^2 = \|V-W_\star\|_2^2 \leq \|(1-E(s))V\|_2^2+\|V(1-E(t))\|_2^2 = \|(F-E)(s)V\|_2^2+\|V(F-E)(t)\|_2^2 .
\]
Moreover $\mathcal Z_\nu = E\mathcal Z_\nu E$, so that $\mathcal Z_\nu(s)W_\star-W_\star\mathcal Z_\nu(t) = E(s)(\mathcal Z_\nu(s)V-V\mathcal Z_\nu(t))E(t)$, and by \eqref{eq:intertwine-blocks}
\[
 \big\|\mathcal Z_\nu(s)W_\star-W_\star\mathcal Z_\nu(t)\big\|_2 \leq \big\|(\mathcal Z_\nu-\mathcal Y_\nu)(s)V\big\|_2+2\gamma+\big\|V(\mathcal Y_\nu-\mathcal Z_\nu)(t)\big\|_2 .
\]
Taking expectations, using \eqref{eq:omega} and $\ttau(F) \geq \tfrac{1}{8}$, we obtain
\begin{equation}
\label{eq:coupling-bounds}
 \mu \ov{\mathrm{def}}{=} \E\|W_\star\|_2^2 \geq 1-32\omega_\star(\delta) ,
 \quad
 \E\sum_{\nu=1}^{17}\big\|\mathcal Z_\nu(s)W_\star-W_\star\mathcal Z_\nu(t)\big\|_2^2 \leq 3 \cdot 17 \cdot 4\gamma^2+96\omega_\star(\delta) .
\end{equation}
In this proof, $\mu$ denotes the number $\E\|W_\star\|_2^2$ of \eqref{eq:coupling-bounds}. It is not related to the limit distribution $\mu$ of Corollary~\ref{cor:law}, and the distribution of $\specgap$ for the state $\psi$ of Step 4 is denoted $\nu_\psi$ in Step 5. We now choose $\gamma \in (0,1]$ and $\delta \in (0,\tfrac{1}{4}]$, depending only on $c$, $C_0$ and the resulting absolute modulus, so that $\mu \geq \tfrac{1}{2}$ and $\tfrac{1}{\mu}(204\gamma^2+96\omega_\star(\delta)) \leq \tfrac{c}{2}$. These choices do not depend on $m$. Only $J = J(m,\gamma)$ depends on $m$.

\emph{Step 4: a state with a small gap.} For a product corner field $D$ of $\tilde\bd$ we put $\psi(D) \ov{\mathrm{def}}{=} \tfrac{1}{\mu}\E\la D(s,t)W_\star,W_\star\ra$. This defines a state on the bounded product corner fields. By \eqref{eq:specgap-form} and \eqref{eq:coupling-bounds}, we have $\psi(\specgap) \leq \tfrac{c}{2}$. We claim that for any positive product corner field $D$,
\begin{equation}
\label{eq:dom}
 \psi(D) \leq \frac{4Jm^2}{\mu}\bigg(\frac{\ttau(E)}{\ttau(F)}\bigg)^2(\phi_{\tilde\bd}\ot\phi_{\tilde\bd}^{\oppo})(D) .
\end{equation}
Indeed, let $\tilde D(s,t)$ be the positive operator on the Hilbert--Schmidt space $\M_{nr}$, where $nr$ is the size of $\tilde\bd$, equal to $D(s,t)$ on $\mathcal K(s,t)$ and to zero on its orthogonal complement. Then $\la D(s,t)W_\star,W_\star\ra = \la\tilde D(s,t)V,V\ra$. For two pieces $\omega,\omega'$ let $\mathcal S_{\omega,\omega'}$ be the subspace $\{P_\omega XP_{\omega'}\}$ of the Hilbert--Schmidt space and $Q_{\omega,\omega'}$ the orthogonal projection onto it. Since $V$ is a unit vector of $\mathcal S_{\omega,\omega'}$, we have $\la\tilde DV,V\ra \leq \Tr(Q_{\omega,\omega'}\tilde DQ_{\omega,\omega'})$. Given a retained class $\mathfrak k$, the joint law of $(\omega,\omega')$ has density at most $\tfrac{1}{p_\mathfrak k^2}$ with respect to $\mathbf P \ot \mathbf P$, and the class is drawn with probability $\tfrac{p_\mathfrak k}{P_{\mathrm{ret}}}$. Hence the joint law of $(\omega,\omega')$ has density at most $\tfrac{1}{P_{\mathrm{ret}}p_\mathfrak k} \leq 4J$ with respect to $\mathbf P \ot \mathbf P$. Writing $\d\mathbf P(\omega) = \tfrac{\rho_\omega}{\ttau(F)}\d s\#(\d l)$, using $\rho_\omega\rho_{\omega'} \leq m^2$ and extending the sum to all block indices, where a zero block contributes the zero projection, that is $Q_{(s,l),(t,l')} = 0$ if $F^{[l]}(s) = 0$ or $F^{[l']}(t) = 0$, we obtain
\[
 \mu\psi(D) \leq \frac{4Jm^2}{\ttau(F)^2}\int_0^\infty\int_0^\infty\sum_{l,l'=1}^{n_{\mathrm{bl}}}\Tr\big(Q_{(s,l),(t,l')}\tilde D(s,t)Q_{(s,l),(t,l')}\big)\d s\d t .
\]
For fixed $(s,t)$ the subspaces $\mathcal S_{(s,l),(t,l')}$ are mutually orthogonal, since the pieces are. Hence the sum over $(l,l')$ is at most $\Tr(\tilde D(s,t)) = \Tr_{\mathcal K(s,t)}(D(s,t))$, even though these subspaces need not be contained in $\mathcal K(s,t)$. This proves \eqref{eq:dom}.

\emph{Step 5: conclusion.} Let $\nu_\psi$ be the distribution of $\specgap$ for $\psi$, a probability measure on $[0,B_0]$ with $\int x\d\nu_\psi(x) = \psi(\specgap) \leq \tfrac{c}{2}$. Let $p \geq 1$ be an integer. Since the function $x \mapsto (1-\tfrac{x}{B_0})^p$ is convex on $[0,B_0]$, the Jensen inequality and \eqref{eq:dom} applied to the positive field $(1-\tfrac{\specgap}{B_0})^p$ give
\[
 \Big(1-\frac{c}{2B_0}\Big)^p \leq \psi\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big)
 \leq C(m,\gamma)(\phi_{\tilde\bd}\ot\phi_{\tilde\bd}^{\oppo})\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big) ,
\]
where $C(m,\gamma) \ov{\mathrm{def}}{=} 4J(m,\gamma)m^2 \cdot 2 \cdot 8^2$ bounds the constant of \eqref{eq:dom}, since $\mu \geq \tfrac{1}{2}$, $\ttau(E) \leq 1$ and $\ttau(F) \geq \tfrac{1}{8}$. By \eqref{eq:product-moments} and the invariance of the normalized moments, the right-hand side equals $C(m,\gamma)(\phi_{\bd^{(j)}}\ot\phi_{\bd^{(j)}}^{\oppo})((1-\tfrac{\specgap}{B_0})^p)$. We now let $j \to \infty$ along the subsequence, at fixed $p$. By Theorem~\ref{thm:gap}, which applies since $(\bd^{(j)})$ satisfies (G), we obtain $(1-\tfrac{c}{2B_0})^p \leq C(m,\gamma)(1-\tfrac{c}{B_0})^p$ for any $p \geq 1$. Since $\big(1-\tfrac{c}{2B_0}\big)\big/\big(1-\tfrac{c}{B_0}\big) > 1$, this is impossible for large $p$. Hence $\beta_m(\bd^{(j)}) \geq \delta$ for all but finitely many $j$, which proves \eqref{eq:uniform}.
\end{proof}

No finite-stage gap uniform in the dimension is used in this proof. The factor $C(m,\gamma)$ may grow with $m$, but it is bounded along the sequence for fixed $m$, and the limit is taken before $p \to \infty$.

\begin{cor}
\label{cor:chain}
No sequence satisfying (G) has a subsequence with summable successive distances $d$ of \eqref{eq:catalytic-distance}. Consequently, for a sequence $(\bd^{(j)})$ satisfying (G) with sizes $n_{j+1} = n_jr_j$, and for any densities $\theta_j \in \M_{r_j}$, the series $\sum_{j \geq 1}\Delta_{\theta_j}(\bd^{(j)},\bd^{(j+1)})$ diverges.
\end{cor}

\begin{proof}
Suppose that $(\bd^{(j)})$ satisfies (G) and that a subsequence $(\bd^{(j_p)})$ satisfies
\[
 \sum_{p=1}^{\infty}d\big(\bd^{(j_p)},\bd^{(j_{p+1})}\big) < \infty .
\]
 The masses are bounded by (G). By Proposition~\ref{prop:compact}, part 2, implication (ii) $\Rightarrow$ (i), for the common length $2$, there is a further subsequence such that for $\eta \ov{\mathrm{def}}{=} \tfrac{\delta}{2}$ there exist $m \geq 1$ and $p_0$ with $\beta_m(\bd^{(j_p)}) < \tfrac{\delta}{2}$ for $p \geq p_0$. This subsequence still satisfies (G), and this contradicts Theorem~\ref{thm:uniform}. For the second assertion, the identity $d = \Delta_{\theta_j}$ of Proposition~\ref{prop:compact}, part 1, shows that the convergence of the series would give summable successive distances $d$.
\end{proof}


\subsection{Normal functionals}

We now give the first proof of Theorem~\ref{thm:main}, for the algebras generated by an upward directed family of finite-dimensional $*$-subalgebras. These algebras are injective (Remark~\ref{rem:afd-injective}), so that the following result is a particular case of Theorem~\ref{thm:main}. Its proof does not use Section~\ref{sec:recovery}.

\begin{prop}
\label{prop:main-afd}
\begin{enumerate}
\item Let $\cal{M}$ be a hyperfinite factor with separable predual. There is no linear complete isometry of $\OH_2$ into the predual $\cal{M}_*$.
\item More generally, let $\cal{M}$ be a von Neumann algebra which is the weak$^*$ closure of the union of an upward directed family of finite-dimensional $*$-subalgebras. There is no linear complete isometry of $\OH_2$ into $\cal{M}_*$.
\end{enumerate}
\end{prop}

The second part requires neither a separable predual nor a factor.

\begin{remark}
\label{rem:afd-injective}
\normalfont
A von Neumann algebra $\cal{M}$ as in the second part of Proposition~\ref{prop:main-afd} is injective. Indeed, let $\cal{M}$ act on a Hilbert space $H$ and let $(A_\gamma)_{\gamma \in \Gamma}$ be an upward directed family of finite-dimensional $*$-subalgebras whose union is weak$^*$ dense in $\cal{M}$. Replacing $A_\gamma$ by $A_\gamma+\Cbb1$, we may assume that each $A_\gamma$ contains the unit. For $\gamma \in \Gamma$ let $\mu_\gamma$ be the normalized Haar measure of the compact unitary group $\mathcal U(A_\gamma)$ and put $\Phi_\gamma(T) \ov{\mathrm{def}}{=} \int_{\mathcal U(A_\gamma)}uTu^*\d\mu_\gamma(u)$ for $T \in B(H)$, the integral being taken in the weak$^*$ topology. Then $\Phi_\gamma$ is a contraction from $B(H)$ into the commutant $A_\gamma'$ by invariance of $\mu_\gamma$, since $A_\gamma$ is the linear span of its unitaries, and $\Phi_\gamma(T) = T$ for $T \in A_\gamma'$. Let $\Phi$ be a point-weak$^*$ cluster point of the net $(\Phi_\gamma)_{\gamma \in \Gamma}$, which exists by compactness of the product of the closed balls of $B(H)$. For $\gamma_0 \in \Gamma$ and $\gamma \geq \gamma_0$ we have $\Phi_\gamma(T) \in A_\gamma' \subset A_{\gamma_0}'$, and $A_{\gamma_0}'$ is weak$^*$ closed. Hence $\Phi(T) \in \bigcap_{\gamma_0 \in \Gamma}A_{\gamma_0}' = \cal{M}'$. Moreover $\Phi(T) = T$ for $T \in \cal{M}'$. Thus $\Phi$ is a projection of norm one from $B(H)$ onto $\cal{M}'$, so that $\cal{M}'$ is injective, and $\cal{M} = \cal{M}''$ is injective by \cite[Proposition XV.3.2 (iii)]{Tak3}.
\end{remark}

We first describe the infinite tensor products used in the proof. Let $I$ be a set and, for $k \in I$, let $n_k \geq 1$ and let $\omega_k$ be a faithful state on $\M_{n_k}$. Let $A \ov{\mathrm{def}}{=} \ovl{\bigotimes}_{k \in I}(\M_{n_k},\omega_k)$ be the von Neumann algebra generated by the infinite tensor product in the GNS representation of the product state $\omega \ov{\mathrm{def}}{=} \ot_{k \in I}\omega_k$ on a Hilbert space $\mathcal H$, with cyclic unit vector $\Omega$. For a finite set $J \subset I$ we denote by $D_J \ov{\mathrm{def}}{=} \ot_{k \in J}\M_{n_k} \subset A$ the local algebra, which is a full matrix algebra $\M_{n(J)}$ with $n(J) \ov{\mathrm{def}}{=} \prod_{k \in J}n_k$, and by $J^c$ the complement of $J$ in $I$. We have $A = D_J \otvn A_{J^c}$, where $A_{J^c}$ is the infinite tensor product over $J^c$, and we denote by $\omega_{J^c}$ the restriction of $\omega$ to $A_{J^c}$. We put
\[
 P_J \ov{\mathrm{def}}{=} \Id_{D_J} \ot \omega_{J^c} \co A \to D_J \subset A ,
\]
the slice map by the tail state. It is a normal unital completely positive projection onto $D_J$.

\begin{lemma}
\label{lem:local}
Let $J \subset I$ be finite.
\begin{enumerate}
\item The restriction map $\varphi \mapsto \varphi|_{D_J}$ from $A_*$ to $(D_J)_*$ is completely contractive, and the extension map $\psi \mapsto \psi \circ P_J$ from $(D_J)_*$ to $A_*$ is a complete isometry. The restriction of $\psi \circ P_J$ to $D_J$ is $\psi$.
\item For any $\varphi \in A_*$, we have $\lim_J\|\varphi \circ P_J-\varphi\| = 0$, the limit being taken along the finite subsets of $I$ directed by inclusion.
\item If $J \subset J'$ are finite, then the representing matrix, for the trace of $D_{J'} = D_J \ot D_{J' \setminus J}$, of the restriction of $\psi \circ P_J$ to $D_{J'}$ is $b \ot h_{J,J'}$, where $b$ is the representing matrix of $\psi$, that is $\psi(x) = \Tr(bx)$ for $x \in D_J$, and $h_{J,J'}$ is the density of the state $\omega$ on $D_{J' \setminus J}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The restriction map is the preadjoint of the inclusion $D_J \to A$, which is a normal $*$-homomorphism, hence a complete contraction. The extension map is the preadjoint of the normal unital completely positive map $P_J$, hence a complete contraction. Since $P_J$ is the identity on $D_J$, restriction after extension is the identity. Hence $\|\psi\|_{\M_s((D_J)_*)} \leq \|\psi\circ P_J\|_{\M_s(A_*)} \leq \|\psi\|_{\M_s((D_J)_*)}$ at every matrix level $s$.

2. The normal functionals $\omega_{\xi,\eta} \co z \mapsto \la z\xi,\eta\ra$, $\xi,\eta \in \mathcal H$, span a norm dense subspace of $A_*$. Since $\Omega$ is cyclic for the union of the local algebras, the vectors $b\Omega$ with $b$ in some $D_{J_0}$ are dense in $\mathcal H$, and $\|\omega_{\xi,\eta}-\omega_{\xi',\eta'}\| \leq \|\xi-\xi'\|\|\eta\|+\|\xi'\|\|\eta-\eta'\|$. Hence the functionals $\varphi_{a,b} \co z \mapsto \la zb\Omega,a\Omega\ra$ with $a,b \in D_{J_0}$ for some finite $J_0$ span a norm dense subspace of $A_*$. For such a functional and any finite $J \supset J_0$, we have $\varphi_{a,b} \circ P_J = \varphi_{a,b}$. Indeed, for $z = x \ot y$ with $x \in D_J$ and $y$ in a local algebra of $A_{J^c}$, the product structure of $\Omega$ gives $\la(x \ot y)b\Omega,a\Omega\ra = \la xb\Omega,a\Omega\ra\omega_{J^c}(y) = \la P_J(z)b\Omega,a\Omega\ra$, and both sides are normal in $z$. Since $\|\varphi \circ P_J\| \leq \|\varphi\|$ for all $J$, the assertion follows for all $\varphi \in A_*$ by an approximation argument.

3. For $x \in D_J$ and $y \in D_{J' \setminus J}$ we have $(\psi \circ P_J)(x \ot y) = \psi(x)\omega(y) = \Tr(bx)\Tr(h_{J,J'}y) = \Tr((b \ot h_{J,J'})(x \ot y))$.
\end{proof}

\begin{proof}[of Proposition~\ref{prop:main-afd}]
\emph{Step 1: infinite tensor products.} Let $A$ be as above. Suppose that $u \co \OH_2 \to A_*$ is a linear complete isometry and put $\varphi_i \ov{\mathrm{def}}{=} u(e_i)$ for $i = 1,2$. By Lemma~\ref{lem:local}, part 2, we can choose finite sets $J_1 \subset J_2 \subset \cdots$ of $I$ such that $\|\varphi_i \circ P_J-\varphi_i\| \leq 2^{-l}$ for $i = 1,2$ and for any finite $J \supset J_l$. No countability assumption on $I$ is needed. Put $n(l) \ov{\mathrm{def}}{=} n(J_l)$, and let $b_i^{(l)} \in \M_{n(l)}$ be the representing matrix of $\varphi_i|_{D_{J_l}}$, that is $\varphi_i(z) = \Tr(b_i^{(l)}z)$ for $z \in D_{J_l}$. It need not be a density, since $\varphi_i$ need not be positive.

We show that $(\bd^{(l)})_{l \geq 1}$ satisfies (G). Let $s \geq 1$ and $x \in \M_s(\OH_2)$ with $\|x\|_{\M_s(\OH_2)} = 1$, so that $\|x_i\| \leq 1$ by \eqref{eq:p-entries}. By Lemma~\ref{lem:local}, part 1, and since $\varphi_i|_{D_{J_l}} \circ P_{J_l} = \varphi_i \circ P_{J_l}$,
\[
 \bigg\|\sum_{i=1}^{2}x_i \ot b_i^{(l)}\bigg\|_{\M_s((D_{J_l})_*)} = \bigg\|\sum_{i=1}^{2}x_i \ot (\varphi_i \circ P_{J_l})\bigg\|_{\M_s(A_*)} .
\]
Since $\|y \ot \varphi\|_{\M_s(A_*)} = \|y\|\|\varphi\|$ and $\|\sum_{i=1}^{2}x_i \ot \varphi_i\|_{\M_s(A_*)} = \|x\|_{\M_s(\OH_2)} = 1$, the right-hand side differs from $1$ by at most $\sum_{i=1}^{2}\|x_i\|\|\varphi_i \circ P_{J_l}-\varphi_i\| \leq 2^{1-l}$. This is (G). The masses satisfy $\|b_i^{(l)}\|_1 \leq \|\varphi_i\| = 1$.

Now fix $l \geq 1$ and let $l' > l$. By Lemma~\ref{lem:local}, part 3, the restriction of $\varphi_i \circ P_{J_l}$ to $D_{J_{l'}}$ has the representing matrix $b_i^{(l)} \ot h_{l,l'}$, where $h_{l,l'} \ov{\mathrm{def}}{=} h_{J_l,J_{l'}}$. By part 1 of the same lemma, restriction is contractive, so that
\[
 \sum_{i=1}^{2}\big\|b_i^{(l')}-b_i^{(l)} \ot h_{l,l'}\big\|_1 \leq \sum_{i=1}^{2}\big\|\varphi_i-\varphi_i \circ P_{J_l}\big\| \leq 2^{1-l} .
\]
Let $W$ be a unitary such that $Wh_{l,l'}W^*$ is diagonal. Then $(I \ot W)(b_i^{(l)} \ot h_{l,l'})(I \ot W)^*$ is block diagonal for one partition with blocks of size $m \ov{\mathrm{def}}{=} n(l)$. Taking the scalar density $h = 1$ and the unitary $I \ot W$ in \eqref{eq:beta}, we obtain $\beta_m(\bd^{(l')}) \leq 2^{1-l}$ for any $l' > l$. Choose $l$ with $2^{1-l} < \delta$, where $\delta$ is the constant of Theorem~\ref{thm:uniform}. The sequence $(\bd^{(l')})_{l' > l}$ satisfies (G), and $\liminf_{l' \to \infty}\beta_m(\bd^{(l')}) < \delta$, which contradicts \eqref{eq:uniform}. Hence there is no complete isometry $u$.

\emph{Step 2: the factor $R_\infty$.} For $0 < \lambda < 1$ the Powers factor $R_\lambda$ is the infinite tensor product of copies of $(\M_2,\omega_\lambda)$, where $\omega_\lambda(x) \ov{\mathrm{def}}{=} \Tr(h_\lambda x)$ for $x \in \M_2$, with $h_\lambda \ov{\mathrm{def}}{=} \tfrac{1}{1+\lambda}\diag(\lambda,1)$, and $R_\infty \cong R_{\lambda_1} \otvn R_{\lambda_2}$ whenever $\tfrac{\log\lambda_1}{\log\lambda_2} \notin \mathbb{Q}$, see \cite[1.8 and 1.9 p.~3]{HM}, where item 1.9 refers to \cite{Con85,Haa87}, and \cite[Example 1.6 p.~103]{Haa87}. For $\lambda_1 = \tfrac{1}{2}$ and $\lambda_2 = \tfrac{1}{3}$ the ratio $\tfrac{\log 2}{\log 3}$ is irrational, since $2^p \neq 3^q$ for positive integers $p,q$. Grouping the $k$-th sites of the two products, we obtain $R_\infty$ as an infinite tensor product of copies of $\M_4$ with the faithful states $\omega_{\lambda_1} \ot \omega_{\lambda_2}$. By Step 1, there is no complete isometry of $\OH_2$ into $(R_\infty)_*$.

\emph{Step 3: hyperfinite factors with separable predual.} Let $\cal{M}$ be a hyperfinite factor with separable predual. Then $\cal{M} \otvn R_\infty \cong R_\infty$ by \cite[Lemma 3.8 p.~20]{HM}. The proof of this absorption result invokes the uniqueness of the hyperfinite factor of type $\mathrm{III}_1$ with separable predual. Connes proved this uniqueness for factors whose bicentralizer is trivial \cite[Section IV, Theorem~1 p.~204]{Con85}, and this hypothesis is part of his statement. Haagerup completed the proof of the uniqueness of the hyperfinite factor of type $\mathrm{III}_1$ with separable predual \cite[Corollary~2.4 p.~105]{Haa87}. Let $\psi$ be a normal state on $R_\infty$. The map $\varphi \mapsto \varphi \ot \psi$ from $\cal{M}_*$ to $(\cal{M} \otvn R_\infty)_*$ is the preadjoint of the slice map $\Id_{\cal{M}} \ot \psi$, which is normal, unital and completely positive, hence it is completely contractive. The restriction to $\cal{M} \ot 1$, which is the preadjoint of the normal $*$-homomorphism $x \mapsto x \ot 1$, is a completely contractive left inverse. Hence $\varphi \mapsto \varphi \ot \psi$ is a complete isometry. A $*$-isomorphism $\pi \co \cal{M} \otvn R_\infty \to R_\infty$ induces the complete isometry $\varphi \mapsto \varphi \circ \pi^{-1}$ of the preduals. Composing, a complete isometry $\OH_2 \to \cal{M}_*$ would give a complete isometry $\OH_2 \to (R_\infty)_*$, which is impossible by Step 2. This proves the first part of Proposition~\ref{prop:main-afd}.

\emph{Step 4: approximately finite-dimensional algebras.} We prove the second part of Proposition~\ref{prop:main-afd}. Let $\cal{M}$ be the weak$^*$ closure of the union of an upward directed family $(A_\gamma)_{\gamma \in \Gamma}$ of finite-dimensional $*$-subalgebras. Replacing $A_\gamma$ by $A_\gamma+\Cbb1$, which is again a finite-dimensional $*$-subalgebra, we may assume that each $A_\gamma$ contains the unit of $\cal{M}$. Suppose that $u \co \OH_2 \to \cal{M}_*$ is a linear complete isometry and put $f_i \ov{\mathrm{def}}{=} u(e_i)$ for $i = 1,2$. For $s \geq 1$ and a pair $x = (x_1,x_2)$ of matrices of $\M_s$, which we identify with $\sum_{i=1}^{2}x_i \ot e_i \in \M_s(\OH_2)$, we put $p(x) \ov{\mathrm{def}}{=} \|x\|_{\M_s(\OH_2)}$ and
\[
 \Upsilon_x \co \cal{M} \to \M_s ,\quad a \mapsto \sum_{i=1}^{2}f_i(a)x_i .
\]
By the definition of the matrix norms of $\cal{M}_*$, we have $\|\Upsilon_x\|_\cb = \|\sum_{i=1}^{2}x_i \ot f_i\|_{\M_s(\cal{M}_*)} = p(x)$. Moreover $p(x) \leq \|x_1\|+\|x_2\|$, since $\|x_i \ot e_i\|_{\M_s(\OH_2)} = \|x_i\|$, and $\|\Upsilon_x-\Upsilon_y\|_\cb \leq \sum_{i=1}^{2}\|x_i-y_i\|\|f_i\| = \sum_{i=1}^{2}\|x_i-y_i\|$, since $\|f_i\| = \|e_i\| = 1$.

\emph{Step 4a: countably many witnesses.} Let $\mathscr X$ be the countable set of pairs of matrices of all sizes $s \geq 1$ with entries in $\mathbb Q+\i\mathbb Q$. Let $x \in \mathscr X$ be of size $s$ and let $k \geq 1$ be an integer. By the definition of the completely bounded norm there are an integer $q \geq 1$ and an element $V$ of the unit ball of $\M_q(\cal{M})$ with $\|(\Id_{\M_q} \ot \Upsilon_x)(V)\| > p(x)-\tfrac{1}{2k}$. The weak$^*$ closure of the $*$-algebra $\M_q \ot \bigcup_{\gamma \in \Gamma}A_\gamma$ is $\M_q(\cal{M})$. By the Kaplansky density theorem \cite[Theorem II.4.8 p.~82]{Tak1}, $V$ is the strong limit of a net of elements of the unit ball of this $*$-algebra. Since $f_1,f_2$ are normal, their amplifications are weak$^*$ continuous, and a bounded net converging strongly converges weak$^*$. The output of $\Id_{\M_q} \ot \Upsilon_x$ lies in the finite-dimensional space $\M_q \ot \M_s$, where all the norms are equivalent. Hence there is an element $V_{x,k}$ of the unit ball of $\M_q \ot \bigcup_{\gamma}A_\gamma$ with $\|(\Id_{\M_q} \ot \Upsilon_x)(V_{x,k})\| > p(x)-\tfrac{1}{k}$. Its finitely many entries lie in finitely many of the algebras $A_\gamma$, hence in a single one, since the family is directed.

\emph{Step 4b: a separable C$^*$-algebra.} Enumerate the countably many witnesses $V_{x,k}$, $x \in \mathscr X$, $k \geq 1$, as $V^{(1)},V^{(2)},\ldots$. Since the family is directed, we can choose by induction indices $\gamma_1,\gamma_2,\ldots$ such that $A_{\gamma_{n-1}} \subseteq A_{\gamma_n}$ and the entries of $V^{(n)}$ lie in $A_{\gamma_n}$, for $n \geq 1$, with the auxiliary initial algebra $A_{\gamma_0} \ov{\mathrm{def}}{=} \Cbb1$. We put $A_n \ov{\mathrm{def}}{=} A_{\gamma_n}$. This increasing sequence need not be cofinal. Let $\mathsf D$ be the norm closure of $\bigcup_{n \geq 1}A_n$, a separable unital C$^*$-subalgebra of $\cal{M}$. Let $\Upsilon_x^{\mathsf D}$ be the restriction of $\Upsilon_x$ to $\mathsf D$. Then $\|\Upsilon_x^{\mathsf D}\|_\cb \leq \|\Upsilon_x\|_\cb = p(x)$, and for $x \in \mathscr X$ and $k \geq 1$ the witness $V_{x,k}$ belongs to the unit ball of $\M_q(\mathsf D)$, so that $\|\Upsilon_x^{\mathsf D}\|_\cb \geq p(x)-\tfrac{1}{k}$. Hence $\|\Upsilon_x^{\mathsf D}\|_\cb = p(x)$ for $x \in \mathscr X$. Both sides are $1$-Lipschitz in $x$ for the norm $\|x_1\|+\|x_2\|$ at fixed size, by the estimates of Step 4, and $\mathscr X$ is dense. Hence $\|\Upsilon_x^{\mathsf D}\|_\cb = p(x)$ for all pairs $x$ of all sizes.

\emph{Step 4c: a von Neumann algebra with separable predual.} We construct a faithful representation of $\mathsf D$ on a separable Hilbert space to which the restrictions $f_i|_{\mathsf D}$ extend normally. Let $(a_n)_{n \geq 1}$ be a dense sequence in the set of positive elements of norm one of $\mathsf D$, and for each $n$ let $\chi_n$ be a state of $\mathsf D$ with $\chi_n(a_n) = 1$. Every positive element $a$ of norm one is at distance less than $\tfrac{1}{2}$ from some $a_n$, so that $\chi_n(a) > \tfrac{1}{2}$. Hence the direct sum $\pi_0$ of the GNS representations of the states $\chi_n$ is faithful: if $\pi_0(a) = 0$ for some $a \neq 0$, then $\pi_0(\tfrac{a^*a}{\|a^*a\|}) = 0$, which is impossible. For $i = 1,2$ write $f_i|_{\mathsf D} = \omega_{i,1}-\omega_{i,2}+\i(\omega_{i,3}-\omega_{i,4})$ with positive functionals $\omega_{i,l}$, by the Jordan decomposition of the real and imaginary parts, and let $(\pi_{i,l},\mathcal H_{i,l},\xi_{i,l})$ be the GNS representation of $\omega_{i,l}$, omitted if $\omega_{i,l} = 0$. Since $\mathsf D$ is separable, all these GNS spaces are separable. Let $\pi \ov{\mathrm{def}}{=} \pi_0 \oplus \bigoplus_{i,l}\pi_{i,l}$ on the separable Hilbert space $\mathcal H$, and put $\cal{N} \ov{\mathrm{def}}{=} \pi(\mathsf D)''$. The representation $\pi$ is faithful, hence completely isometric. Let $\tilde f_i$ be the normal functional $z \mapsto \la z\hat\xi_{i,1},\hat\xi_{i,1}\ra-\la z\hat\xi_{i,2},\hat\xi_{i,2}\ra+\i(\la z\hat\xi_{i,3},\hat\xi_{i,3}\ra-\la z\hat\xi_{i,4},\hat\xi_{i,4}\ra)$ on $\cal{N}$, where $\hat\xi_{i,l} \in \mathcal H$ is the vector $\xi_{i,l}$ placed in the summand $\mathcal H_{i,l}$. For an omitted summand put $\hat\xi_{i,l} = 0$ in $\mathcal H$. Then $\tilde f_i \circ \pi = f_i|_{\mathsf D}$.

Let $\tilde\Upsilon_x \co \cal{N} \to \M_s$, $z \mapsto \sum_{i=1}^{2}\tilde f_i(z)x_i$. Restricting to $\pi(\mathsf D)$ and using that $\pi$ is completely isometric, we obtain $\|\tilde\Upsilon_x\|_\cb \geq \|\Upsilon_x^{\mathsf D}\|_\cb = p(x)$. Conversely, let $q \geq 1$ and let $V$ be an element of the unit ball of $\M_q(\cal{N})$. By the Kaplansky density theorem \cite[Theorem II.4.8 p.~82]{Tak1}, applied to the $*$-algebra $\M_q(\pi(\mathsf D))$ acting on $\mathcal H^q$, whose weak closure is $\M_q(\cal{N})$, $V$ is the strong limit of a net $(V_\beta)$ of elements of the unit ball of $\M_q(\pi(\mathsf D))$. The entries of $(\Id_{\M_q} \ot \tilde\Upsilon_x)(V_\beta)$ are finite linear combinations of vector functionals evaluated at the entries of $V_\beta$, hence converge, and the outputs lie in the finite-dimensional space $\M_q \ot \M_s$. Since $\|(\Id_{\M_q} \ot \tilde\Upsilon_x)(V_\beta)\| \leq \|\Upsilon_x^{\mathsf D}\|_\cb = p(x)$ for each $\beta$, we obtain $\|(\Id_{\M_q} \ot \tilde\Upsilon_x)(V)\| \leq p(x)$. Hence $\|\tilde\Upsilon_x\|_\cb = p(x)$ for all pairs $x$ of all sizes, that is $e_i \mapsto \tilde f_i$ is a complete isometry of $\OH_2$ into $\cal{N}_*$. In particular $\cal{N} \neq \Cbb1$. The von Neumann algebra $\cal{N}$ acts on the separable Hilbert space $\mathcal H$, hence has separable predual, and it is generated by the increasing sequence $(\pi(A_n))_{n \geq 1}$ of finite-dimensional unital $*$-subalgebras, since $\bigcup_{n}A_n$ is norm dense in $\mathsf D$.

\emph{Step 4d: a Bernoulli crossed product.} Let $(\zeta_n)_{n \geq 1}$ be a dense sequence of the unit sphere of $\mathcal H$, and let $\varphi$ be the normal state $z \mapsto \sum_{n \geq 1}2^{-n}\la z\zeta_n,\zeta_n\ra$ on $\cal{N}$. It is faithful: if $\varphi(z^*z) = \sum_{n \geq 1}2^{-n}\|z\zeta_n\|^2 = 0$, then $z\zeta_n = 0$ for all $n$, hence $z = 0$. Let $G \ov{\mathrm{def}}{=} \bigoplus_{n \geq 1}\Z/2\Z$, written multiplicatively with unit $e$, and for $n \geq 1$ let $G_n$ be the subgroup of the elements supported in the first $n$ coordinates, so that $\card G_n = 2^n$ and $G = \bigcup_{n}G_n$. Let
\[
 (\cal{B},\omega) \ov{\mathrm{def}}{=} \ovl{\bigotimes}_{g \in G}(\cal{N},\varphi)
\]
be the infinite tensor product, acting in the GNS representation of the product state $\omega$ on a Hilbert space $\mathcal K$ with product unit vector $\Omega$. The space $\mathcal K$ is separable, since $G$ is countable and the GNS space $\L^2(\cal{N},\varphi)$ is separable. For $g \in G$ we denote by $\iota_g \co \cal{N} \to \cal{B}$ the embedding at the site $g$, and for a finite set $S \subset G$ by $\cal{B}_S$ the subalgebra generated by the sites of $S$. The vector $\Omega$ is separating for $\cal{B}$. Indeed the GNS vector of the faithful state $\varphi$ is separating for $\cal{N}$, hence cyclic for its commutant, so that the linear span of the vectors obtained by applying finite products of the canonical sitewise embeddings of operators from the individual GNS commutants to $\Omega$ is dense in $\mathcal K$. These operators commute with $\cal{B}$, so that $\Omega$ is cyclic for $\cal{B}'$, that is separating for $\cal{B}$. For $h \in G$ the permutation of the sites $g \mapsto hg$ defines a unitary $V_h$ on $\mathcal K$ with $V_h\Omega = \Omega$ and an automorphism $\alpha_h \ov{\mathrm{def}}{=} V_h(\cdot)V_h^*$ of $\cal{B}$ with $\alpha_h \circ \iota_g = \iota_{hg}$ and $\omega \circ \alpha_h = \omega$.

The action $\alpha$ is ergodic, that is $\cal{B}^\alpha = \Cbb1$. Indeed, let $a,b \in \cal{B}_S$ for a finite set $S \subset G$. For $h$ outside the finite set $SS^{-1}$, the sets $S$ and $hS$ are disjoint, so that $\la V_hb\Omega,a\Omega\ra = \omega(a^*\alpha_h(b)) = \omega(a^*)\omega(b) = \la b\Omega,\Omega\ra\la\Omega,a\Omega\ra$ by the product structure of $\omega$. Since the vectors $a\Omega$, with $a$ in some $\cal{B}_S$, are dense in $\mathcal K$ and $\|V_h\| = 1$, we deduce that $\la V_h\xi,\zeta\ra \to \la\xi,\Omega\ra\la\Omega,\zeta\ra$ for all $\xi,\zeta \in \mathcal K$ as $h$ leaves every finite subset of $G$. If $\xi$ is invariant under all the $V_h$, then $\|\xi\|^2 = \la V_h\xi,\xi\ra \to |\la\xi,\Omega\ra|^2$, so that $\xi \in \Cbb\Omega$. If $b \in \cal{B}^\alpha$, then $V_hb\Omega = \alpha_h(b)V_h\Omega = b\Omega$, so that $b\Omega = c\Omega$ for some $c \in \Cbb$, and $b = c1$ since $\Omega$ is separating.

On $\ell^2(G,\mathcal K) = \ell^2(G) \ot \mathcal K$ we put $(\rho(b)\xi)(t) \ov{\mathrm{def}}{=} \alpha_{t^{-1}}(b)\xi(t)$ and $(\lambda_g\xi)(t) \ov{\mathrm{def}}{=} \xi(g^{-1}t)$ for $b \in \cal{B}$, $g,t \in G$ and $\xi \in \ell^2(G,\mathcal K)$. Then $\rho$ is a faithful normal representation, $g \mapsto \lambda_g$ is a unitary representation of $G$, and $\lambda_g\rho(b)\lambda_g^* = \rho(\alpha_g(b))$. Let $\cal{Q}$ be the von Neumann algebra generated by $\rho(\cal{B})$ and the unitaries $\lambda_g$, the crossed product. It acts on a separable Hilbert space, hence has separable predual. Any $T \in \cal{Q}$ is a bounded operator matrix $[T_{t,t'}]_{t,t' \in G}$ with entries in $B(\mathcal K)$. The compression $E(T) \ov{\mathrm{def}}{=} T_{e,e}$ is normal, unital and completely positive, and $E(\rho(b)\lambda_g) = b$ if $g = e$ and $E(\rho(b)\lambda_g) = 0$ otherwise. Hence $E$ maps the linear span of the elements $\rho(b)\lambda_g$, which is an ultraweakly dense $*$-subalgebra of $\cal{Q}$, into $\cal{B}$. Since $E$ is normal and $\cal{B}$ is weakly closed, we obtain $E(\cal{Q}) \subset \cal{B}$. For $T \in \cal{Q}$ put $b_g(T) \ov{\mathrm{def}}{=} E(T\lambda_g^*) \in \cal{B}$. We extend $\alpha_t = V_t(\cdot)V_t^*$ to $B(\mathcal K)$ by the same formula. For $T = \rho(b)\lambda_g$ we have $T_{t,t'} = \alpha_{t^{-1}}(b)$ if $t' = g^{-1}t$ and $T_{t,t'} = 0$ otherwise, so that
\begin{equation}
\label{eq:crossed-entries}
 T_{t,t'} = \alpha_{t^{-1}}\big(b_{tt'^{-1}}(T)\big) ,\quad t,t' \in G .
\end{equation}
By linearity and normality of both sides, \eqref{eq:crossed-entries} holds for all $T \in \cal{Q}$. In particular $T$ is determined by the family $(b_g(T))_{g \in G}$. Moreover $E(\rho(a)X) = aE(X)$, $E(X\rho(a)) = E(X)a$ and $E(\lambda_hX\lambda_h^*) = X_{h^{-1},h^{-1}} = \alpha_h(E(X))$ for $a \in \cal{B}$, $X \in \cal{Q}$ and $h \in G$, by \eqref{eq:crossed-entries}.

The algebra $\cal{Q}$ is a factor. Indeed, let $T$ be central and $g \in G$. Since $G$ is abelian, $\lambda_h^*\lambda_g^* = \lambda_g^*\lambda_h^*$, so that $b_g(T) = b_g(\lambda_hT\lambda_h^*) = E(\lambda_hT\lambda_g^*\lambda_h^*) = \alpha_h(b_g(T))$ for any $h \in G$. By ergodicity, $b_g(T) = c_g1$ for a scalar $c_g$. For $a \in \cal{B}$, the equality $\rho(a)T = T\rho(a)$ gives $ab_g(T) = E(\rho(a)T\lambda_g^*) = E(T\rho(a)\lambda_g^*) = E(T\lambda_g^*\rho(\alpha_g(a))) = b_g(T)\alpha_g(a)$, that is $c_ga = c_g\alpha_g(a)$. Let $g \neq e$ and let $x \in \cal{N}$ be non-scalar. With $a \ov{\mathrm{def}}{=} \iota_e(x)$, the slice map onto the site $e$ by the product state of the other sites sends $a$ to $x$ and $\alpha_g(a) = \iota_g(x)$ to $\varphi(x)1$. Hence $a \neq \alpha_g(a)$, and $c_g = 0$. By \eqref{eq:crossed-entries}, $T = c_e1$.

The factor $\cal{Q}$ is hyperfinite. For $n \geq 1$ let $\cal{B}_n$ be the subalgebra of $\cal{B}$ generated by the copies $\iota_g(\pi(A_n))$, $g \in G_n$, which is finite-dimensional and invariant under $\alpha_h$ for $h \in G_n$, since $G_n$ is a subgroup. The linear span $\cal{Q}_n$ of the elements $\rho(b)\lambda_h$ with $b \in \cal{B}_n$ and $h \in G_n$ is a finite-dimensional unital $*$-subalgebra of $\cal{Q}$, since $\lambda_h\rho(b) = \rho(\alpha_h(b))\lambda_h$. The sequence $(\cal{Q}_n)$ is increasing. Its union contains all the unitaries $\lambda_g$, and the von Neumann algebra it generates contains $\rho(\cal{B})$, since every site $g$ belongs to $G_n$ for $n$ large and the algebras $\pi(A_n)$ generate $\cal{N}$. Hence $\cal{Q}$ is the weak closure of $\bigcup_{n}\cal{Q}_n$.

Finally, let $\iota \ov{\mathrm{def}}{=} \rho \circ \iota_e \co \cal{N} \to \cal{Q}$ and let $\Pi_e \co \cal{Q} \to \cal{N}$ be the composition of $E$ with the slice map $\cal{B} \to \cal{N}$ onto the site $e$ by the product state of the other sites. Both maps are normal and completely positive, $\iota$ is a $*$-homomorphism, and $\Pi_e \circ \iota = \Id_{\cal{N}}$. Hence the preadjoint $(\Pi_e)_* \co \cal{N}_* \to \cal{Q}_*$ is a complete contraction with the completely contractive left inverse $\iota_*$, that is a complete isometry. Composing with the complete isometry of Step 4c gives a complete isometry of $\OH_2$ into the predual of the hyperfinite factor $\cal{Q}$ with separable predual, which is impossible by Step 3.
\end{proof}

\subsection{Almost isometric embeddings}

We prove Corollary~\ref{cor:inf}. For an injective linear map $u$ from $\OH_2$ into an operator space we write $u^{-1}$ for the inverse map defined on the range $u(\OH_2)$, and we call $\|u\|_\cb\|u^{-1}\|_\cb$ the distortion of $u$. We use the following theorem of Ozawa \cite[Theorem 1 p.~310]{Oza00}: for any integer $k \geq 1$, the set $ST_k$ of $k$-dimensional subspaces of preduals of von Neumann algebras, with their operator space structures, is compact for the completely bounded Banach--Mazur distance
\[
 \dist_\cb(E_0,E_1) \ov{\mathrm{def}}{=} \inf\big\{\|v\|_\cb\|v^{-1}\|_\cb : v \co E_0 \to E_1 \text{ a linear isomorphism}\big\} ,
\]
in the sense that every sequence in $ST_k$ has a subsequence $(E_p)$ such that $\dist_\cb(E_p,E) \to 1$ for some $E \in ST_k$.

\begin{prop}
\label{prop:almost}
Let $(\bd^{(j)})$ be a sequence of pairs of $n_j \times n_j$ matrices satisfying (G), and let $u_j \co \OH_2 \to (\M_{n_j})_*$ be the linear map defined by $u_j(e_i) \ov{\mathrm{def}}{=} b_i^{(j)}$. Then $u_j$ is injective for all but finitely many $j$, and
\[
 \lim_{j \to \infty}\|u_j\|_\cb = 1 ,\quad \lim_{j \to \infty}\|u_j^{-1}\|_\cb = 1 .
\]
\end{prop}

\begin{proof}
By (G) at the level $s = 1$, there is $\epsi_j \to 0$ such that $|\|x_1b_1^{(j)}+x_2b_2^{(j)}\|_1-(|x_1|^2+|x_2|^2)^{\frac{1}{2}}| \leq \epsi_j(|x_1|^2+|x_2|^2)^{\frac{1}{2}}$ for any $(x_1,x_2) \in \Cbb^2$. Hence $u_j$ is injective as soon as $\epsi_j < 1$, and $\|u_j\| \geq 1-\epsi_j$, $\|u_j^{-1}\| \geq (1+\epsi_j)^{-1}$. Thus $\liminf_j\|u_j\|_\cb \geq 1$ and $\liminf_j\|u_j^{-1}\|_\cb \geq 1$. It suffices to show that every subsequence has a further subsequence along which $\limsup\|u_j\|_\cb \leq 1$ and $\limsup\|u_j^{-1}\|_\cb \leq 1$.

Let $E_j \ov{\mathrm{def}}{=} u_j(\OH_2)$, a $2$-dimensional subspace of the predual $(\M_{n_j})_*$ for $j$ large. Given a subsequence, Ozawa's theorem gives a further subsequence, indexed by $p$, a space $F \in ST_2$ and linear isomorphisms $v_p \co E_{j_p} \to F$ with $\|v_p\|_\cb\|v_p^{-1}\|_\cb \to 1$. After multiplication of $v_p$ by a positive scalar we may assume that $\|v_p\|_\cb = 1$, so that $\|v_p^{-1}\|_\cb \to 1$. Put $w_p \ov{\mathrm{def}}{=} v_pu_{j_p} \co \OH_2 \to F$. For $s \geq 1$ and $x \in \M_s(\OH_2)$, we have
\begin{equation}
\label{eq:wp-bounds}
 \|v_p^{-1}\|_\cb^{-1}\big\|(\Id_{\M_s} \ot u_{j_p})(x)\big\| \leq \big\|(\Id_{\M_s} \ot w_p)(x)\big\| \leq \big\|(\Id_{\M_s} \ot u_{j_p})(x)\big\| ,
\end{equation}
and by (G) both bounds tend to $\|x\|_{\M_s(\OH_2)}$ as $p \to \infty$. The vectors $w_p(e_1),w_p(e_2)$ are bounded in the finite-dimensional space $F$. After a further extraction they converge to vectors $f_1,f_2$, and we define $w \co \OH_2 \to F$ by $w(e_i) \ov{\mathrm{def}}{=} f_i$. For any linear map $y \co \OH_2 \to F$ we have $y = \sum_{i=1}^{2}e_i^*(\cdot)y(e_i)$, where the coordinate functionals $e_i^*$ satisfy $\|e_i^*\|_\cb = \|e_i^*\| = 1$. Hence
\begin{equation}
\label{eq:wp-convergence}
 \|w_p-w\|_\cb \leq \sum_{i=1}^{2}\big\|(w_p-w)(e_i)\big\| \xra[p \to \infty]{} 0 .
\end{equation}
Passing to the limit in \eqref{eq:wp-bounds}, we obtain $\|(\Id_{\M_s} \ot w)(x)\| = \|x\|_{\M_s(\OH_2)}$ for any $s \geq 1$ and $x \in \M_s(\OH_2)$. Thus $w$ is a complete isometry, and since $\dim F = 2$, it is a complete isometry of $\OH_2$ onto $F$. Put $\Delta_p \ov{\mathrm{def}}{=} w^{-1}(w_p-w) \co \OH_2 \to \OH_2$. Then $\|\Delta_p\|_\cb \leq \|w_p-w\|_\cb \to 0$, and $w_p = w(\Id+\Delta_p)$. For $\|\Delta_p\|_\cb < 1$ the Neumann series gives $\|(\Id+\Delta_p)^{-1}\|_\cb \leq (1-\|\Delta_p\|_\cb)^{-1}$. Since $u_{j_p} = v_p^{-1}w_p$ and $u_{j_p}^{-1} = (\Id+\Delta_p)^{-1}w^{-1}v_p$ on $E_{j_p}$, we obtain
\[
 \|u_{j_p}\|_\cb \leq \|v_p^{-1}\|_\cb\big(1+\|w_p-w\|_\cb\big) \xra[p \to \infty]{} 1 ,
 \quad
 \|u_{j_p}^{-1}\|_\cb \leq \frac{\|v_p\|_\cb}{1-\|\Delta_p\|_\cb} \xra[p \to \infty]{} 1 .
\]
This completes the proof.
\end{proof}

\begin{remark}
\label{rem:some-predual}
\normalfont
The proof of Proposition~\ref{prop:almost}, applied to a sequence $(\bd^{(j)})$ given by Corollary~\ref{cor:G-exists}, shows that the limit space $F \in ST_2$ is completely isometric to $\OH_2$. Hence $\OH_2$ is completely isometric to a subspace of the predual of some von Neumann algebra. In the proof of \cite[Theorem 1 p.~310]{Oza00}, the limit is a subspace of an ultraproduct $\prod_{\mathcal U}(\M_{n_j})_*$ of preduals along a free ultrafilter $\mathcal U$ on $\N$, which is itself the predual of a von Neumann algebra \cite[p.~311]{Oza00}. Since $n_j = N_j \geq j$ in the construction of Corollary~\ref{cor:G-exists}, we have $n_j \to \infty$, and this predual is not separable. Indeed, for $t \in (0,1]$ the classes $\xi_t$ of the sequences $(e_{a_j(t)a_j(t)})_{j}$ with $a_j(t) \ov{\mathrm{def}}{=} \lceil tn_j\rceil$ satisfy $\|\xi_t-\xi_{t'}\| = 2$ for $t \neq t'$, since $a_j(t) \neq a_j(t')$ as soon as $n_j|t-t'| \geq 1$. By Theorem~\ref{thm:main}, this von Neumann algebra is not injective, and it cannot be replaced by an injective von Neumann algebra. Theorem~\ref{thm:intro-explicit}, proved in Section~\ref{sec:explicit}, gives a target with separable predual which is a factor of type $\mathrm{III}_1$, without ultraproduct. A $\sigma$-finite factor of type $\mathrm{III}$ whose predual contains $\OH$ completely isometrically is given in \cite[Corollary 6.4 p.~22]{Arh}, from an ultraproduct and a free product.
\end{remark}

\begin{proof}[of Corollary~\ref{cor:inf}]
Let $\cal{M}$ be a von Neumann algebra such that, for any $n \geq 1$, there is a linear complete isometry $\iota_n \co (\M_n)_* \to \cal{M}_*$. By Corollary~\ref{cor:G-exists} there is a sequence $(\bd^{(j)})$ satisfying (G), and by Proposition~\ref{prop:almost} the associated maps $u_j$ are injective for all $j$ larger than some $j_0$ and satisfy $\|u_j\|_\cb\|u_j^{-1}\|_\cb \to 1$. We discard the indices $j \leq j_0$. The maps $\iota_{n_j}u_j \co \OH_2 \to \cal{M}_*$ are injective, and since $\iota_{n_j}$ is a complete isometry, $\|\iota_{n_j}u_j\|_\cb = \|u_j\|_\cb$ and $\|(\iota_{n_j}u_j)^{-1}\|_\cb = \|u_j^{-1}\|_\cb$. Since every distortion is at least one, the infimum equals one.

We check the hypothesis for an infinite tensor product $A = \ovl{\bigotimes}_{k \in I}(\M_{n_k},\omega_k)$ as in Lemma~\ref{lem:local} such that $\sup_Jn(J) = \infty$, for instance $A = R_\infty$. Let $n \geq 1$ and choose a finite $J$ with $n(J) \geq n$. The corner map $\iota \co (\M_n)_* \to (\M_{n(J)})_*$, $b \mapsto b \oplus 0$, is the preadjoint of the compression $z \mapsto z_{11}$ to the upper left $n \times n$ corner, which is unital completely positive, and the compression $b' \mapsto b'_{11}$ is a left inverse of $\iota$ which is the preadjoint of the $*$-homomorphism $a \mapsto a \oplus 0$. Hence $\iota$ is a complete isometry. Composing with the complete isometry $\psi \mapsto \psi \circ P_J$ of Lemma~\ref{lem:local} gives $\iota_n$. For an arbitrary infinite-dimensional factor the hypothesis is checked in Remark~\ref{rem:almost}, part 1.

Suppose now that $\cal{M}$ is injective or semifinite, and that the infimum is attained by an injective linear map $u \co \OH_2 \to \cal{M}_*$, so that $\|u\|_\cb\|u^{-1}\|_\cb = 1$. Since $u$ is injective and $\OH_2 \neq \{0\}$, we have $\|u\|_\cb > 0$. Put $v \ov{\mathrm{def}}{=} \|u\|_\cb^{-1}u$. Then $\|v\|_\cb = 1$ and $\|v^{-1}\|_\cb = \|u\|_\cb\|u^{-1}\|_\cb = 1$, where $v^{-1}$ is defined on $v(\OH_2) = u(\OH_2)$. For any $s \geq 1$ and $x \in \M_s(\OH_2)$ we obtain
\[
 \|x\|_{\M_s(\OH_2)} = \big\|(\Id_{\M_s} \ot v^{-1})(\Id_{\M_s} \ot v)(x)\big\|_{\M_s(\OH_2)} \leq \big\|(\Id_{\M_s} \ot v)(x)\big\|_{\M_s(\cal{M}_*)} \leq \|x\|_{\M_s(\OH_2)} .
\]
Hence $v$ is a linear complete isometry of $\OH_2$ into $\cal{M}_*$. If $\cal{M}$ is injective, this is excluded by Theorem~\ref{thm:main}, and if $\cal{M}$ is semifinite, it is excluded by Theorem~\ref{thm:sf}, proved in Subsection~\ref{subsec:two-bands} below independently of Corollary~\ref{cor:inf}. Hence the infimum is not attained in both cases.
\end{proof}

\begin{remark}
\label{rem:almost}
\normalfont
1. The hypothesis of Corollary~\ref{cor:inf} holds for every infinite-dimensional factor $\cal{M}$. Indeed, let $n \geq 1$. The factor $\cal{M}$ contains $n$ mutually orthogonal nonzero projections $q_1,\ldots,q_n$. To see this, let $\mathcal A$ be a maximal abelian $*$-subalgebra of $\cal{M}$. Suppose that $\mathcal A$ is finite-dimensional, with minimal projections $e_1,\ldots,e_k$. Then $e_i\cal{M}e_i = \Cbb e_i$ for each $i$: otherwise the von Neumann algebra $e_i\cal{M}e_i$ would contain a projection $0 < f < e_i$, and $\mathcal A+\Cbb f$ would generate an abelian $*$-subalgebra strictly larger than $\mathcal A$, since $f$ commutes with $\mathcal A$. Let $x \in e_i\cal{M}e_j$ be nonzero. Then $x^*x \in e_j\cal{M}e_j = \Cbb e_j$, so that, after multiplication of $x$ by a positive scalar, $x^*x = e_j$. Then $xx^*$ is a nonzero projection of $e_i\cal{M}e_i = \Cbb e_i$, so that $xx^* = e_i$. For any $y \in e_i\cal{M}e_j$ we obtain $y = e_iy = xx^*y = x(x^*y)$ with $x^*y \in e_j\cal{M}e_j = \Cbb e_j$, so that $y \in \Cbb x$. Hence $\dim e_i\cal{M}e_j \leq 1$ for all $i,j$, and $\dim\cal{M} \leq k^2$, since $\sum_{i=1}^{k}e_i = 1$. This is impossible. Hence $\mathcal A$ is an infinite-dimensional abelian von Neumann algebra, and it contains $n$ mutually orthogonal nonzero projections. By the comparability theorem \cite[Theorem V.1.8 p.~293]{Tak1}, the projections $q_k$ are totally preordered by the relation $\precsim$ of Murray--von Neumann subequivalence. Let $q_{k_0}$ be a smallest one. For each $k$ there is a projection $p_k \leq q_k$ equivalent to $q_{k_0}$. Let $v_1,\ldots,v_n \in \cal{M}$ be partial isometries with $v_k^*v_k = p_1$ and $v_kv_k^* = p_k$, and let $\psi$ be a normal state on $\cal{M}$ with $\psi(p_1) = 1$, for instance a vector state given by a unit vector in the range of $p_1$. The map $\Theta \co \cal{M} \to \M_n$, $z \mapsto [\psi(v_k^*zv_l)]_{1 \leq k,l \leq n}$, is normal, completely positive and unital, since $v_k^*v_l = \delta_{kl}p_1$. The map $\pi \co \M_n \to \cal{M}$, $a \mapsto \sum_{k,l=1}^{n}a_{kl}v_kv_l^*$, is a normal $*$-homomorphism, possibly nonunital, with $\Theta \circ \pi = \Id_{\M_n}$. Hence the preadjoint $\iota_n \ov{\mathrm{def}}{=} \Theta_*$ is a complete contraction with the completely contractive left inverse $\pi_*$, that is a complete isometry. Consequently, for every infinite-dimensional injective factor $\cal{M}$, the infimum of the distortions of the embeddings of $\OH_2$ into $\cal{M}_*$ is one and is not attained, by Corollary~\ref{cor:inf}.

2. The proof of Proposition~\ref{prop:main-afd} does not contradict Corollary~\ref{cor:inf}. For $k \geq 1$ let $u_k \co \OH_2 \to (R_\infty)_*$ satisfy $\|u_k\|_\cb = 1$ and $\|u_k^{-1}\|_\cb \leq 1+\eta_k$, with $\eta_k \to 0$. Choose finite sets $J_k$ with $t_k \ov{\mathrm{def}}{=} \sum_{i=1}^{2}\|u_k(e_i)\circ P_{J_k}-u_k(e_i)\| \to 0$, by Lemma~\ref{lem:local}, part 2, and put $v_k \ov{\mathrm{def}}{=} u_k(\cdot) \circ P_{J_k}$. Since the coordinate functionals have completely bounded norm one, $\|u_k-v_k\|_\cb \leq t_k$. On the unit sphere of $\M_s(\OH_2)$ the matrix norms of $v_k$ therefore lie between $(1+\eta_k)^{-1}-t_k$ and $1+t_k$. By Lemma~\ref{lem:local}, part 1, they are also the matrix norms of $e_i \mapsto \bd^{(k)}_i$ in $\M_s((D_{J_k})_*)$, where $\bd^{(k)}_i$ is the representing matrix of the restriction of $u_k(e_i)$ to $D_{J_k}$. Hence the pairs $\bd^{(k)}$ satisfy (G), and Theorem~\ref{thm:uniform} applies to them: for each fixed $m$, $\liminf_{k \to \infty}\beta_m(\bd^{(k)}) \geq \delta$, in particular $\beta_m(\bd^{(k)}) > \tfrac{\delta}{2}$ for all but finitely many $k$. Consequently the sizes $n(J_k)$ tend to infinity: along a subsequence with sizes at most $m$ we would have $\beta_m(\bd^{(k)}) = 0$. What fails for this sequence is the conclusion used in the proof of Proposition~\ref{prop:main-afd}, namely that later terms are close to amplifications of one earlier term of fixed size. The restrictions of a single hypothetical complete isometry into $(R_\infty)_*$ would have this property. The displayed approximations cannot have it with errors below $\tfrac{\delta}{2}$ for all sufficiently late terms at one fixed earlier size.
\end{remark}


\subsection{The obstruction in a semifinite algebra}
\label{subsec:two-bands}

We prove Theorem~\ref{thm:sf}. The argument compares two adjacent spectral bands of the first modulus at a common scale. We introduce a test which bounds the integrated positive part of the difference between the traces of the two band projections \eqref{eq:sf-defect}, and we show that its limits along sequences of pairs are recovered from the trace norms of rectangular pencils, that is, they are determined by the limits of these trace norms (Lemma~\ref{lem:sf-transfer}). In the comparison model this test is asymptotically small (Lemma~\ref{lem:sf-random}). In a semifinite realization this forces the traces of the two band projections to coincide at almost every scale, which is incompatible with a Mellin transform computation. The test will be applied to bounded elements of finite von Neumann algebras whose traces need not be normalized.

\paragraph{Notation.} Throughout this subsection $\mathfrak A$ denotes a von Neumann algebra equipped with a faithful normal finite trace $\tau$. We do not assume $\tau(1) = 1$. For integers $h,k \geq 1$ we denote by $\M_{h,k}(\mathfrak A) \ov{\mathrm{def}}{=} \M_{h,k} \ot \mathfrak A$ the space of $h \times k$ matrices with entries in $\mathfrak A$, we put $\M_h(\mathfrak A) \ov{\mathrm{def}}{=} \M_{h,h}(\mathfrak A)$ and $\tau_h \ov{\mathrm{def}}{=} \Tr_{\M_h} \ot \tau$, which is a faithful normal finite trace on the von Neumann algebra $\M_h(\mathfrak A)$. For $C \in \M_{h,k}(\mathfrak A)$ we put $|C| \ov{\mathrm{def}}{=} (C^*C)^{\frac{1}{2}} \in \M_k(\mathfrak A)$ and $\|C\|_1 \ov{\mathrm{def}}{=} \tau_k(|C|)$. Recall the trace property for rectangular matrices: $\tau_h(XY) = \tau_k(YX)$ for any $X \in \M_{h,k}(\mathfrak A)$ and $Y \in \M_{k,h}(\mathfrak A)$. By the polar decomposition, $\tau_h(|C^*|) = \tau_k(|C|)$. For a pair $\bd = (b_1,b_2) \in \mathfrak A^2$ the mass of $\bd$ is $\|b_1\|_1+\|b_2\|_1$. A rectangular pencil $x = (x_1,x_2)$ of $h \times k$ scalar matrices gives $Z_{\bd}(x) \ov{\mathrm{def}}{=} x_1 \ot b_1+x_2 \ot b_2 \in \M_{h,k}(\mathfrak A)$. Since $|x_i \ot b_i| = |x_i| \ot |b_i|$, the triangle inequality gives
\begin{equation}
\label{eq:sf-pencil-bound}
 \big\|Z_{\bd}(x)\big\|_1 \leq \|x_1\|_1\|b_1\|_1+\|x_2\|_1\|b_2\|_1 .
\end{equation}
We use \eqref{eq:column} in $\M_2(\mathfrak A)$ with the column $\columnb = \begin{bmatrix} b_1 \\ b_2 \end{bmatrix} \in \M_{2,1}(\mathfrak A)$ and the scale $s > 0$. Thus $H(s) = s^{-2}\columnb\columnb^*$, $H_{kl}(s) = s^{-2}b_kb_l^*$ for $k,l \in \{1,2\}$, and $T(s) = H(s)(1+H(s))^{-1} = \columnb(s^2+\columnb^*\columnb)^{-1}\columnb^*$, where the second equality follows from $\columnb f(\columnb^*\columnb) = f(\columnb\columnb^*)\columnb$ with $f(t) \ov{\mathrm{def}}{=} (s^2+t)^{-1}$ for $t \geq 0$. In the preceding sentence $f$ denotes this function of $t$ at the fixed scale $s$, and not the cutoff function $f$ of \eqref{eq:window}. The truncation $H^{[R]}(s) = g_R(T(s)) = \min(H(s),R)$ of \eqref{eq:HR} is defined for any real number $R \geq 1$ by the functional calculus of the positive contraction $T(s)$. We put
\[
 I_1 \ov{\mathrm{def}}{=} \Big[1,\frac{32}{31}\Big) ,\quad I_2 \ov{\mathrm{def}}{=} \Big[\frac{32}{31},\frac{16}{15}\Big) .
\]
These are the first two intervals of the subdivision of $[1,2]$ used in \eqref{eq:window}. They have the same mass for the measure $y^{-2}\d y$, since
\begin{equation}
\label{eq:sf-band-mass}
 \int_{I_1}\frac{\d y}{y^2} = 1-\frac{31}{32} = \frac{1}{32} ,\quad \int_{I_2}\frac{\d y}{y^2} = \frac{31}{32}-\frac{15}{16} = \frac{1}{32} .
\end{equation}
For $s > 0$ and $R \geq 1$ we put
\begin{equation}
\label{eq:sf-block}
 P(s) \ov{\mathrm{def}}{=} \one_{I_1}\Big(\frac{|b_1^*|}{s}\Big),\quad
 Q(s) \ov{\mathrm{def}}{=} \one_{I_2}\Big(\frac{|b_1^*|}{s}\Big),\quad
 Y_R(s) \ov{\mathrm{def}}{=} Q(s)\sym\big((H^{[R]}(s))_{21}\big)P(s),
\end{equation}
where $\sym X \ov{\mathrm{def}}{=} \tfrac{1}{2}(X+X^*)$ for $X \in \mathfrak A$. Note that $((H^{[R]}(s))_{21})^* = (H^{[R]}(s))_{12}$, since $H^{[R]}(s)$ is selfadjoint. For a real number $R \geq 1$ and an integer $p \geq 1$ we put
\begin{equation}
\label{eq:sf-test}
 J_{R,p}(\bd) \ov{\mathrm{def}}{=}
 \int_0^\infty \tau\bigg(\Big(P(s)-\frac{Y_R(s)^*Y_R(s)}{R^2}\Big)^p\bigg)\d s .
\end{equation}

We first check that \eqref{eq:sf-test} is well defined and record three properties. Fix $s > 0$ and write $P = P(s)$, $Q = Q(s)$ and $Y = Y_R(s)$. Since $0 \leq H^{[R]}(s) \leq R$, the entries of $H^{[R]}(s)$ have norm at most $R$, so that $\|Y\| \leq R$. Since $Y = YP$, we have $Y^*Y = PY^*YP \leq R^2P$. Hence the operator $X \ov{\mathrm{def}}{=} P-R^{-2}Y^*Y$ satisfies $X = PXP$ and $0 \leq X \leq P$. Thus $X$ is a positive contraction of the von Neumann algebra $P\mathfrak AP$, and $0 \leq X^p \leq X \leq P$. Consequently, we have
\begin{equation}
\label{eq:sf-integrand}
 0 \leq \tau\Big(\big(P(s)-R^{-2}Y_R(s)^*Y_R(s)\big)^p\Big) \leq \tau\big(P(s)\big) ,\quad s > 0 .
\end{equation}

\emph{Measurability.} The map $s \mapsto T(s)$ is norm continuous on $(0,\infty)$, since $s \mapsto (s^2+\columnb^*\columnb)^{-1}$ is norm continuous by the resolvent identity. Hence $s \mapsto f(T(s))$ is norm continuous for any continuous function $f$ on $[0,1]$, by uniform approximation of $f$ by polynomials. In the same way $s \mapsto \varphi(\tfrac{|b_1^*|}{s})$ is norm continuous for any bounded continuous function $\varphi$ on $[0,\infty)$. For $m \in \{1,2\}$ choose continuous functions $\varphi_{m,n} \co [0,\infty) \to [0,1]$, $n \geq 1$, with $\lim_{n \to \infty}\varphi_{m,n}(y) = \one_{I_m}(y)$ for any $y \geq 0$. This is possible since $I_m$ is a half-open interval. Then $\varphi_{m,n}(\tfrac{|b_1^*|}{s}) \to \one_{I_m}(\tfrac{|b_1^*|}{s})$ strongly as $n \to \infty$, by the spectral theorem and dominated convergence. Products of uniformly bounded strongly convergent sequences converge strongly, and a bounded strongly convergent sequence converges $\sigma$-weakly. Since $\tau$ is normal, the integrand of \eqref{eq:sf-test} is a pointwise limit of continuous functions of $s$, hence Borel measurable. The same argument applies to all the scalar functions of $s$ considered below.

\emph{The mass of the bands.} Let $\nu$ be the spectral distribution of $|b_1^*|$ under $\tau$, that is $\nu(B) \ov{\mathrm{def}}{=} \tau(\one_B(|b_1^*|))$ for any Borel set $B \subset [0,\infty)$. Then $\int_{[0,\infty)}u\d\nu(u) = \tau(|b_1^*|) = \|b_1\|_1$. For $m \in \{1,2\}$ and $s > 0$ we have $\tau(\one_{I_m}(\tfrac{|b_1^*|}{s})) = \int_{(0,\infty)}\one_{I_m}(\tfrac{u}{s})\d\nu(u)$, since $0 \notin I_m$. By Tonelli's theorem and the change of variables $s = \tfrac{u}{y}$, $\big|\tfrac{\d s}{\d y}\big| = \tfrac{u}{y^2}$, at each $u > 0$, we obtain
\begin{equation}
\label{eq:sf-band-integral}
\begin{split}
 \int_0^\infty \tau\Big(\one_{I_m}\Big(\frac{|b_1^*|}{s}\Big)\Big)\d s
 &= \int_{(0,\infty)}\bigg(\int_0^\infty\one_{I_m}\Big(\frac{u}{s}\Big)\d s\bigg)\d\nu(u) \\
 &= \int_{(0,\infty)}u\bigg(\int_{I_m}\frac{\d y}{y^2}\bigg)\d\nu(u)
 \ov{\eqref{eq:sf-band-mass}}{=} \frac{\|b_1\|_1}{32} .
\end{split}
\end{equation}
In particular $\int_0^\infty\tau(P(s))\d s = \int_0^\infty\tau(Q(s))\d s = \tfrac{1}{32}\|b_1\|_1$, and by \eqref{eq:sf-integrand} the number $J_{R,p}(\bd)$ belongs to $[0,\tfrac{1}{32}\|b_1\|_1]$.

\emph{A dimension defect.} Let $r(s)$ and $l(s)$ be the right and left support projections of $Y_R(s)$, that is the support projections of $Y_R(s)^*Y_R(s)$ and of $Y_R(s)Y_R(s)^*$. By the polar decomposition $Y_R(s) = w|Y_R(s)|$, we have $r(s) = w^*w$ and $l(s) = ww^*$, so that $\tau(r(s)) = \tau(l(s))$. Since $Y_R(s) = Y_R(s)P(s)$ and $Y_R(s) = Q(s)Y_R(s)$, we have $r(s) \leq P(s)$ and $l(s) \leq Q(s)$. With $P = P(s)$, $r = r(s)$ and $Y = Y_R(s)$, we can write
\[
 P-R^{-2}Y^*Y = (P-r)+\big(r-R^{-2}Y^*Y\big) ,
\]
where $P-r$ is a projection, $r-R^{-2}Y^*Y = r(r-R^{-2}Y^*Y)r$ is positive since $Y^*Y \leq R^2r$, and the two summands live in the orthogonal corners defined by $P-r$ and $r$. Hence $(P-R^{-2}Y^*Y)^p = (P-r)+(r-R^{-2}Y^*Y)^p \geq P-r$. Taking traces, we obtain
\[
 \tau\Big(\big(P(s)-R^{-2}Y_R(s)^*Y_R(s)\big)^p\Big) \geq \tau\big(P(s)\big)-\tau\big(r(s)\big) = \tau\big(P(s)\big)-\tau\big(l(s)\big) \geq \tau\big(P(s)\big)-\tau\big(Q(s)\big) .
\]
Since the left-hand side is nonnegative by \eqref{eq:sf-integrand}, integration over $s \in (0,\infty)$ gives
\begin{equation}
\label{eq:sf-defect}
 \int_0^\infty \big(\tau(P(s))-\tau(Q(s))\big)_+\d s
 \leq J_{R,p}(\bd) ,
\end{equation}
where $t_+ \ov{\mathrm{def}}{=} \max(t,0)$ for $t \in \R$. We will keep $R$ and $p$ fixed while passing between models.

\begin{lemma}
\label{lem:sf-transfer}
For any $j \geq 1$ let $\mathfrak A_j$ be a von Neumann algebra equipped with a faithful normal finite trace, again denoted by $\tau$, and let $\bd^{(j)} = (b_1^{(j)},b_2^{(j)}) \in \mathfrak A_j^2$ be a pair. Suppose that the masses of the pairs $\bd^{(j)}$ are bounded by a constant $\Theta$, and that the limit $\lim_{j \to \infty}\|Z_{\bd^{(j)}}(x)\|_1$ exists for any rectangular pencil $x$ of any size. Then for any real number $R \geq 1$ and any integer $p \geq 1$ the limit $\lim_{j \to \infty}J_{R,p}(\bd^{(j)})$ exists. Moreover, if $(\bd'^{(j)})_{j \geq 1}$ is another sequence with the same properties and with $\lim_{j \to \infty}\|Z_{\bd'^{(j)}}(x)\|_1 = \lim_{j \to \infty}\|Z_{\bd^{(j)}}(x)\|_1$ for any rectangular pencil $x$, then $\lim_{j \to \infty}J_{R,p}(\bd'^{(j)}) = \lim_{j \to \infty}J_{R,p}(\bd^{(j)})$.
\end{lemma}

\begin{proof}
The proof is a tracial variant of Lemma~\ref{lem:cycle} and proceeds in five steps. In the first three steps $(\mathfrak A,\tau)$ is a fixed von Neumann algebra with a faithful normal finite trace.

\emph{Step 1: the transform of a rectangular matrix.} For $C \in \M_{h,k}(\mathfrak A)$ and $s > 0$ we put
\[
 T_C(s) \ov{\mathrm{def}}{=} C\big(s^2+C^*C\big)^{-1}C^* \in \M_h(\mathfrak A) .
\]
As in \eqref{eq:column}, $T_C(s) = CC^*(s^2+CC^*)^{-1}$, so that $0 \leq T_C(s) \leq 1$. By the trace property, $\tau_h(T_C(s)) = \tau_k(C^*C(s^2+C^*C)^{-1})$. If $\mu$ denotes the spectral distribution of $|C|$ under $\tau_k$, Tonelli's theorem and $\int_0^\infty\tfrac{u^2}{s^2+u^2}\d s = \tfrac{\pi u}{2}$ for $u \geq 0$ give
\begin{equation}
\label{eq:sf-TC-integral}
 \int_0^\infty\tau_h\big(T_C(s)\big)\d s = \int_{[0,\infty)}\bigg(\int_0^\infty\frac{u^2}{s^2+u^2}\d s\bigg)\d\mu(u) = \frac{\pi}{2}\|C\|_1 .
\end{equation}

\emph{Step 2: a logarithmic identity.} Let $C \in \M_{h,k}(\mathfrak A)$ and let $D = D^* \in \M_h$ with $\|D\| < 1$. We identify $D$ with $D \ot 1 \in \M_h(\mathfrak A)$. We claim that
\begin{equation}
\label{eq:sf-log}
 \pi\big(\|(1+D)^{\frac{1}{2}} C\|_1-\|C\|_1\big)
 =
 \sum_{l = 1}^\infty\frac{(-1)^{l+1}}{l}
 \int_0^\infty \tau_h\big((DT_C(s))^l\big)\d s ,
\end{equation}
where the series converges absolutely. For a positive element $X \in \M_k(\mathfrak A)$, the spectral theorem, Tonelli's theorem and the identity $\int_0^\infty\log(1+\tfrac{u^2}{s^2})\d s = \pi u$ for $u \geq 0$ give
\[
 \int_0^\infty\tau_k\big(\log(s^2+X)-\log(s^2)1\big)\d s = \pi\tau_k\big(X^{\frac{1}{2}}\big) ,
\]
the integrand being nonnegative. We apply this to $X_0 \ov{\mathrm{def}}{=} C^*C$ and to $X_1 \ov{\mathrm{def}}{=} C^*(1+D)C$, which satisfy $\tau_k(X_0^{\frac{1}{2}}) = \|C\|_1$ and $\tau_k(X_1^{\frac{1}{2}}) = \|(1+D)^{\frac{1}{2}}C\|_1$. For $s > 0$ and $t \in [0,1]$ we put $A_t \ov{\mathrm{def}}{=} s^2+C^*(1+tD)C$. Subtracting the two finite integrals, we obtain
\begin{equation}
\label{eq:sf-log-start}
 \pi\big(\|(1+D)^{\frac{1}{2}} C\|_1-\|C\|_1\big) = \int_0^\infty\big(\tau_k(\log A_1)-\tau_k(\log A_0)\big)\d s .
\end{equation}
Now, fix $s > 0$. Since $0 \leq 1+tD \leq 2$, the spectrum of $A_t$ is contained in the compact interval $K_s \ov{\mathrm{def}}{=} [s^2,s^2+2\|C\|^2]$ for any $t \in [0,1]$. We show that the function $t \mapsto \tau_k(\log A_t)$ is differentiable on $[0,1]$ with derivative $\tau_k(A_t^{-1}C^*DC)$. For a polynomial $f$, the derivative of $t \mapsto \tau_k(f(A_t))$ is $\tau_k(f'(A_t)C^*DC)$. Indeed, the derivative of $t \mapsto A_t^n$ is $\sum_{i=0}^{n-1}A_t^iC^*DCA_t^{n-1-i}$, whose trace is $n\tau_k(A_t^{n-1}C^*DC)$ by the trace property. Choose polynomials $f_n$ such that $f_n'$ converges uniformly on $K_s$ to $u \mapsto u^{-1}$ as $n \to \infty$ and $f_n(s^2) = \log(s^2)$. Then $f_n$ converges uniformly on $K_s$ to $\log$. Since $|\tau_k(Z)| \leq \|Z\|\tau_k(1)$ and $|\tau_k(ZC^*DC)| \leq \|Z\|\|C^*DC\|\tau_k(1)$ for any $Z \in \M_k(\mathfrak A)$, the functions $t \mapsto \tau_k(f_n(A_t))$ converge uniformly on $[0,1]$ to $t \mapsto \tau_k(\log A_t)$ and their derivatives converge uniformly to $t \mapsto \tau_k(A_t^{-1}C^*DC)$. This proves the differentiability. By the trace property, $\tau_k(A_t^{-1}C^*DC) = \tau_h(DCA_t^{-1}C^*)$. We write $T_C$ for $T_C(s) = CA_0^{-1}C^*$. Since $\|tDT_C\| \leq \|D\| < 1$, the element $1+tDT_C$ is invertible. We have
\begin{align*}
 A_t^{-1}C^*(1+tDT_C)
 &= A_t^{-1}\big(C^*+tC^*DCA_0^{-1}C^*\big)
 = A_t^{-1}\big(A_0+tC^*DC\big)A_0^{-1}C^* \\
 &= A_t^{-1}A_tA_0^{-1}C^* = A_0^{-1}C^* .
\end{align*}
Multiplying on the left by $C$ and on the right by $(1+tDT_C)^{-1}$, we obtain $CA_t^{-1}C^* = T_C(1+tDT_C)^{-1}$. Hence, expanding the inverse in a norm convergent Neumann series,
\[
 \frac{\d}{\d t}\tau_k(\log A_t) = \tau_h\big(DT_C(1+tDT_C)^{-1}\big) = \sum_{l=1}^{\infty}(-t)^{l-1}\tau_h\big((DT_C)^l\big) ,\quad t \in [0,1] .
\]
Integrating over $t \in [0,1]$ term by term, we obtain
\[
 \tau_k(\log A_1)-\tau_k(\log A_0) = \sum_{l=1}^{\infty}\frac{(-1)^{l+1}}{l}\tau_h\big((DT_C(s))^l\big) .
\]
Since $T_C(s) \geq 0$ and $\|T_C(s)\| \leq 1$, we have
\begin{equation}
\label{eq:sf-word-bound}
 \big|\tau_h\big((DT_C(s))^l\big)\big| = \big|\tau_h\big((DT_C(s))^{l-1}D \cdot T_C(s)\big)\big| \leq \big\|(DT_C(s))^{l-1}D\big\|\tau_h\big(T_C(s)\big) \leq \|D\|^l\tau_h\big(T_C(s)\big) .
\end{equation}
By \eqref{eq:sf-TC-integral}, $\sum_{l=1}^{\infty}\tfrac{1}{l}\int_0^\infty|\tau_h((DT_C(s))^l)|\d s \leq \tfrac{\pi}{2}\log\big(\tfrac{1}{1-\|D\|}\big)\|C\|_1 < \infty$. Hence we may integrate over $s$ term by term, and \eqref{eq:sf-log-start} gives \eqref{eq:sf-log}.

\emph{Step 3: integrated words.} Let $l \geq 1$ be an integer and let $a_1,c_1,\ldots,a_l,c_l \in \{1,\ldots,h\}$. For $C \in \M_{h,k}(\mathfrak A)$ we denote by $(T_C(s))_{ac}$, $1 \leq a,c \leq h$, the entries of $T_C(s)$ and we consider the integrated word
\[
 \Omega_C \ov{\mathrm{def}}{=} \int_0^\infty\tau\big((T_C(s))_{a_1c_1}(T_C(s))_{a_2c_2}\cdots(T_C(s))_{a_lc_l}\big)\d s .
\]
It is well defined. Indeed, the entry $(T_C)_{ac}$ is the product of the $a$th row of $T_C^{\frac{1}{2}}$ and the $c$th column of $T_C^{\frac{1}{2}}$, so that H\"older's inequality gives $\|(T_C)_{ac}\|_1 \leq \tau_h(T_C)$, and the other entries have norm at most one. Hence the integrand is bounded by $\tau_h(T_C(s))$, which is integrable by \eqref{eq:sf-TC-integral}. We use the matrix units $e_{rr'}$ of $\M_l$ and of $\M_h$, with the indices of the first factor taken modulo $l$ in $\{1,\ldots,l\}$, and we put $c_0 \ov{\mathrm{def}}{=} c_l$ and
\[
 D_\Omega \ov{\mathrm{def}}{=} \sum_{r=1}^{l}e_{r,r+1} \ot e_{c_{r-1},a_r} \in \M_l \ot \M_h .
\]
We claim that
\begin{equation}
\label{eq:sf-cycle}
 \tau_{lh}\Big(\big(D_\Omega(I_l \ot T_C(s))\big)^l\Big) = l\tau\big((T_C(s))_{a_1c_1}\cdots(T_C(s))_{a_lc_l}\big) .
\end{equation}
Indeed, write $T \ov{\mathrm{def}}{=} T_C(s)$. For $l = 1$ the identity is $\tau_h(e_{c_1,a_1}T) = \tau(T_{a_1c_1})$. For $l \geq 2$ expand the $l$th power of $D_\Omega(I_l \ot T)$. For $r_1,\ldots,r_l \in \{1,\ldots,l\}$, the product of the matrix units $e_{r_i,r_i+1}$, $1 \leq i \leq l$, taken in this order, vanishes unless $r_{i+1} = r_i+1$ modulo $l$ for $1 \leq i \leq l-1$, in which case it equals $e_{r,r}$ with $r \ov{\mathrm{def}}{=} r_1$. Moreover $e_{c_{r-1},a_r}Te_{c_r,a_{r+1}} = T_{a_rc_r}e_{c_{r-1},a_{r+1}}$. Iterating, we see that the term with $r_1 = r$ is
\[
 e_{r,r} \ot T_{a_rc_r}T_{a_{r+1}c_{r+1}}\cdots T_{a_{r+l-2}c_{r+l-2}}e_{c_{r-1},a_{r-1}}T ,
\]
with indices modulo $l$. Its trace under $\tau_{lh}$ is
\[
 \tau\big(T_{a_rc_r}\cdots T_{a_{r+l-2}c_{r+l-2}}T_{a_{r-1}c_{r-1}}\big) ,
\]
since $\tau_h(Xe_{c,a}T) = \tau(XT_{ac})$ for $X \in \mathfrak A$ and $a,c \in \{1,\ldots,h\}$. By the trace property this is $\tau(T_{a_1c_1}\cdots T_{a_lc_l})$ for each of the $l$ values of $r$. This proves \eqref{eq:sf-cycle}.

\emph{Step 4: convergence of integrated words.} We return to the sequence of the statement. Fix a rectangular pencil $x$ of $h \times k$ matrices and put $C^{(j)} \ov{\mathrm{def}}{=} Z_{\bd^{(j)}}(x) \in \M_{h,k}(\mathfrak A_j)$. Put $\Theta_x \ov{\mathrm{def}}{=} \Theta\max(\|x_1\|_1,\|x_2\|_1)$. By \eqref{eq:sf-pencil-bound}, $\|C^{(j)}\|_1 \leq \Theta_x$ for any $j \geq 1$. We show that for any $l \geq 1$ and any indices $a_1,c_1,\ldots,a_l,c_l \in \{1,\ldots,h\}$, the integrated words $\Omega_{C^{(j)}}$ converge as $j \to \infty$ to a limit which depends only on $x$, on the indices and on the limits of the trace norms of the rectangular pencils.

Let $\mathfrak S$ be the real vector space of selfadjoint matrices of $\M_l \ot \M_h$, of real dimension $l^2h^2$. For $D \in \mathfrak S$ with $\|D\| < 1$ the matrix $(1+D)^{\frac{1}{2}}(I_l \ot C^{(j)})$ is equal to $Z_{\bd^{(j)}}((1+D)^{\frac{1}{2}}(I_l \ot x_1),(1+D)^{\frac{1}{2}}(I_l \ot x_2))$, so that it is a rectangular pencil in $\bd^{(j)}$. Moreover $T_{I_l \ot C^{(j)}}(s) = I_l \ot T_{C^{(j)}}(s)$. By hypothesis, the function
\[
 F_j(D) \ov{\mathrm{def}}{=} \pi\Big(\big\|(1+D)^{\frac{1}{2}}(I_l \ot C^{(j)})\big\|_1-\big\|I_l \ot C^{(j)}\big\|_1\Big)
\]
converges as $j \to \infty$ to a limit $F(D)$ for any $D \in \mathfrak S$ with $\|D\| < 1$, and $F$ depends only on the limits of the trace norms of the rectangular pencils. By \eqref{eq:sf-log} applied to $I_l \ot C^{(j)}$, we have $F_j(D) = \sum_{\mathsf m=1}^{\infty}\Upsilon_{j,\mathsf m}(D)$, where the letter $\mathsf m$ denotes a degree, distinct from the band index $m \in \{1,2\}$ of Step 5, and
\[
 \Upsilon_{j,\mathsf m}(D) \ov{\mathrm{def}}{=} \frac{(-1)^{\mathsf m+1}}{\mathsf m}\int_0^\infty\tau_{lh}\Big(\big(D(I_l \ot T_{C^{(j)}}(s))\big)^{\mathsf m}\Big)\d s ,\quad D \in \M_l \ot \M_h .
\]
For any $\mathsf m \geq 1$ the function $\Upsilon_{j,\mathsf m}$ is a homogeneous polynomial of degree $\mathsf m$ in the complex entries of $D$. Every coefficient is integrable by the entry estimate of Step 3. The estimate \eqref{eq:sf-word-bound} uses only the norm of $D$ and the fact that $T_C(s)$ is a positive contraction, so it holds also for nonselfadjoint $D$ of arbitrary norm. By \eqref{eq:sf-word-bound} and \eqref{eq:sf-TC-integral}, we have $|\Upsilon_{j,\mathsf m}(D)| \leq \tfrac{\pi l\Theta_x}{2}\|D\|^{\mathsf m}$ for any $D \in \M_l \ot \M_h$, and this bound is uniform in $j$.

We claim that for any $\mathsf m \geq 1$ the polynomials $\Upsilon_{j,\mathsf m}$ converge as $j \to \infty$, coefficientwise, to a polynomial $\Upsilon_{\mathsf m}$ which depends only on $F$. The space of homogeneous polynomials of degree $\mathsf m$ in the entries of $D$ is finite-dimensional, and the sequence $(\Upsilon_{j,\mathsf m})_{j \geq 1}$ is bounded in it for the norm of the supremum on the unit ball. Let $(j')$ be a subsequence. By a diagonal extraction, there is a further subsequence $(j'')$ along which $\Upsilon_{j'',\mathsf m}$ converges to some polynomial $\Upsilon_{\mathsf m}'$ for any $\mathsf m \geq 1$. For $D \in \mathfrak S$ with $\|D\| \leq \tfrac{1}{2}$, dominated convergence for the series, with the summable bound $\tfrac{\pi l\Theta_x}{2}2^{-\mathsf m}$, gives $F(D) = \sum_{\mathsf m=1}^{\infty}\Upsilon_{\mathsf m}'(D)$. Let $D \in \mathfrak S$ with $\|D\| \leq \tfrac{1}{2}$. For real $t \in [-1,1]$ we obtain $F(tD) = \sum_{\mathsf m=1}^{\infty}t^{\mathsf m}\Upsilon_{\mathsf m}'(D)$, an absolutely convergent power series in $t$, whose coefficients are determined by the function $t \mapsto F(tD)$. Thus $\Upsilon_{\mathsf m}'(D)$ is determined by $F$ for any $D \in \mathfrak S$ with $\|D\| \leq \tfrac{1}{2}$, hence for any $D \in \mathfrak S$ by homogeneity. Finally, choose a basis $(E_\beta)_{1 \leq \beta \leq l^2h^2}$ of the real vector space $\mathfrak S$. It is also a basis of the complex vector space $\M_l \ot \M_h$, and $\Upsilon_{\mathsf m}'(\sum_{\beta=1}^{l^2h^2}z_\beta E_\beta)$ is a polynomial in $(z_\beta) \in \Cbb^{l^2h^2}$ with complex coefficients, which is determined by its values at real points. Hence $\Upsilon_{\mathsf m}'$ is determined by $F$, and all subsequential limits coincide. This proves the claim.

Now, let $l \geq 1$ and $a_1,c_1,\ldots,a_l,c_l \in \{1,\ldots,h\}$, and let $D_\Omega$ be the matrix of Step 3. By \eqref{eq:sf-cycle}, we have $\Upsilon_{j,l}(D_\Omega) = (-1)^{l+1}\Omega_{C^{(j)}}$. By the claim, $\Omega_{C^{(j)}}$ converges as $j \to \infty$ to $(-1)^{l+1}\Upsilon_l(D_\Omega)$, which depends only on $F$. We have proved that all integrated nonempty words in the entries of $T_{C^{(j)}}$ converge, with limits determined by the limits of the trace norms of rectangular pencils.

\emph{Step 5: the test $J_{R,p}$.} We apply Step 4 to the rectangular pencil with the $3 \times 2$ coefficients $x_1 = e_{11}+e_{32}$ and $x_2 = e_{21}$, that is
\[
 C \ov{\mathrm{def}}{=} Z_{\bd}(x) = \begin{bmatrix}b_1&0\\ b_2&0\\0&b_1\end{bmatrix} \in \M_{3,2}(\mathfrak A) ,
\]
for a pair $\bd = (b_1,b_2)$ in a finite von Neumann algebra $(\mathfrak A,\tau)$. We have $C^*C = \begin{bmatrix}\columnb^*\columnb&0\\0&b_1^*b_1\end{bmatrix}$. Hence $(s^2+C^*C)^{-1}$ is block diagonal, and
\[
 T_C(s) = \begin{bmatrix}T(s)&0\\0&V(s)\end{bmatrix} ,\quad V(s) \ov{\mathrm{def}}{=} b_1\big(s^2+b_1^*b_1\big)^{-1}b_1^* = |b_1^*|^2\big(s^2+|b_1^*|^2\big)^{-1} ,
\]
where $T(s)$ is the $2 \times 2$ block matrix of \eqref{eq:column}. Thus the entries of $T_C(s)$ are the four entries $T_{kl}(s)$, $k,l \in \{1,2\}$, the element $V(s)$ and zeros. The extra copy of $b_1$ permits us to recover mixed words involving both band projections and the truncated column at the same scale. We now approximate the operators $P(s)$, $Q(s)$ and $\sym((H^{[R]}(s))_{21})$ of \eqref{eq:sf-block} by polynomials without constant term in these entries. Let $0 < \eta < \tfrac{1}{100}$.

We first consider $H^{[R]}$. The function $t \mapsto \tfrac{g_R(t)}{t}$ extends continuously to $[0,1]$ with the value $1$ at $0$. By the Weierstrass theorem there is a polynomial $q_R$ with real coefficients such that $|\tfrac{g_R(t)}{t}-q_R(t)| \leq \eta$ for $t \in (0,1]$. The polynomial $F_R(t) \ov{\mathrm{def}}{=} tq_R(t)$ has no constant term and satisfies $|g_R(t)-F_R(t)| \leq \eta t$ for $t \in [0,1]$. By the functional calculus, $|g_R(T(s))-F_R(T(s))| \leq \eta T(s)$, hence $\|H^{[R]}(s)-F_R(T(s))\|_1 \leq \eta\tau_2(T(s))$. The $(2,1)$ entry is a compression by contractions, so that, using \eqref{eq:sf-TC-integral} for the column $\columnb$,
\begin{align*}
 \int_0^\infty\Big\|\sym\big((H^{[R]}(s))_{21}\big)-\sym\big((F_R(T(s)))_{21}\big)\Big\|_1\d s
 &\leq \eta\int_0^\infty\tau_2\big(T(s)\big)\d s \\
 &\ov{\eqref{eq:sf-TC-integral}}{=} \frac{\pi\eta}{2}\|\columnb\|_1 \leq \frac{\pi\eta}{2}\big(\|b_1\|_1+\|b_2\|_1\big) .
\end{align*}
Moreover $|F_R| \leq R+\eta \leq R+1$ on $[0,1]$, so that $\|F_R(T(s))\| \leq R+1$.

Now, we consider the band projections. Let $m \in \{1,2\}$ and write $I_m = [\alpha_m,\beta_m)$, with $\alpha_1 = 1$, $\beta_1 = \alpha_2 = \tfrac{32}{31}$ and $\beta_2 = \tfrac{16}{15}$. Since $\beta_m-\alpha_m \geq \tfrac{1}{31} > 2\eta$, we may define the continuous piecewise affine function $\varphi_m \co [0,\infty) \to [0,1]$ which vanishes outside $(\alpha_m-\eta,\beta_m+\eta)$, is equal to $1$ on $[\alpha_m+\eta,\beta_m-\eta]$ and is affine on $[\alpha_m-\eta,\alpha_m+\eta]$ and on $[\beta_m-\eta,\beta_m+\eta]$. The function $|\one_{I_m}-\varphi_m|$ is bounded by one and vanishes outside two intervals of length $2\eta$ contained in $[1-\eta,\infty)$, on which $y^{-2} \leq (1-\eta)^{-2}$. Hence, as in \eqref{eq:sf-band-integral},
\begin{align*}
 \int_0^\infty\Big\|\one_{I_m}\Big(\frac{|b_1^*|}{s}\Big)-\varphi_m\Big(\frac{|b_1^*|}{s}\Big)\Big\|_1\d s
 &= \int_{(0,\infty)}u\bigg(\int_0^\infty\big|\one_{I_m}(y)-\varphi_m(y)\big|\frac{\d y}{y^2}\bigg)\d\nu(u) \\
 &\leq \frac{4\eta}{(1-\eta)^2}\|b_1\|_1 .
\end{align*}
The function $\varpi(y) \ov{\mathrm{def}}{=} \tfrac{y^2}{1+y^2}$ is an increasing bijection from $[0,\infty)$ onto $[0,1)$, and $V(s) = \varpi(\tfrac{|b_1^*|}{s})$. Put $\psi_m(t) \ov{\mathrm{def}}{=} \varphi_m(\varpi^{-1}(t))$ for $t \in [0,1)$ and $\psi_m(1) \ov{\mathrm{def}}{=} 0$. Then $\psi_m$ is continuous on $[0,1]$, it vanishes on $[0,\varpi(\alpha_m-\eta)]$ and on $[\varpi(\beta_m+\eta),1]$, and $\varphi_m(\tfrac{|b_1^*|}{s}) = \psi_m(V(s))$. As above, there is a polynomial $f_m$ with real coefficients and without constant term such that $|\psi_m(t)-f_m(t)| \leq \eta t$ for $t \in [0,1]$. Since $\int_0^\infty\tau(V(s))\d s = \tfrac{\pi}{2}\|b_1\|_1$ by \eqref{eq:sf-TC-integral}, we obtain
\[
 \int_0^\infty\Big\|\one_{I_m}\Big(\frac{|b_1^*|}{s}\Big)-f_m\big(V(s)\big)\Big\|_1\d s \leq \Big(\frac{4\eta}{(1-\eta)^2}+\frac{\pi\eta}{2}\Big)\|b_1\|_1 \leq 6\eta\|b_1\|_1 ,
\]
and $\|f_m(V(s))\| \leq 1+\eta$.

For $s > 0$ we put
\[
 \Xi(s) \ov{\mathrm{def}}{=} \sym\big((H^{[R]}(s))_{21}\big) .
\]
Since $Q(s)^2 = Q(s)$, we have $Y_R(s)^*Y_R(s) = P(s)\Xi(s)Q(s)\Xi(s)P(s)$, so that the integrand of \eqref{eq:sf-test} is $\tau(\Pi(P(s),Q(s),\Xi(s)))$, where $\Pi$ is the noncommutative polynomial
\[
 \Pi(\mathsf p,\mathsf q,\mathsf k) \ov{\mathrm{def}}{=} \Big(\mathsf p-\frac{1}{R^2}\mathsf p\mathsf k\mathsf q\mathsf k\mathsf p\Big)^p .
\]
Expanding the power, $\Pi$ is a sum of $2^p$ monomials with coefficients of modulus at most one, each of which is a product of at most $5p$ letters. We put $\widetilde P(s) \ov{\mathrm{def}}{=} f_1(V(s))$, $\widetilde Q(s) \ov{\mathrm{def}}{=} f_2(V(s))$ and $\widetilde\Xi(s) \ov{\mathrm{def}}{=} \sym((F_R(T(s)))_{21})$, and
\[
 \widetilde J_{R,p,\eta}(\bd) \ov{\mathrm{def}}{=} \int_0^\infty\tau\Big(\Pi\big(\widetilde P(s),\widetilde Q(s),\widetilde\Xi(s)\big)\Big)\d s .
\]
All the operators $P(s),Q(s),\Xi(s),\widetilde P(s),\widetilde Q(s),\widetilde\Xi(s)$ have norm at most $R+1$. For operators $X_1,\ldots,X_n,\widetilde X_1,\ldots,\widetilde X_n$ of norm at most $R+1$, the telescoping identity and H\"older's inequality give
\[
 \big|\tau(X_1\cdots X_n)-\tau(\widetilde X_1\cdots\widetilde X_n)\big| \leq (R+1)^{n-1}\sum_{i=1}^{n}\|X_i-\widetilde X_i\|_1 .
\]
Applying this to each monomial of $\Pi$ and integrating over $s$ with the three preceding approximation bounds, we obtain
\begin{equation}
\label{eq:sf-approx}
 \big|J_{R,p}(\bd)-\widetilde J_{R,p,\eta}(\bd)\big| \leq 2^p \cdot 5p(R+1)^{5p}\cdot 6\eta\big(\|b_1\|_1+\|b_2\|_1\big) .
\end{equation}
On the other hand, $f_1(V)$, $f_2(V)$ and the entries of $F_R(T)$ are polynomials without constant term in the entries of $T_C$, by matrix multiplication. Indeed for any integer $n \geq 1$, the $(k,l)$ entry of $T^n$ is the sum of the ordered products $\prod_{j=1}^n T_{a_{j-1}a_j}$ over all paths from $a_0 = k$ to $a_n = l$ in $\{1,2\}$. In this product $j$ is a dummy index, unrelated to the index $j$ of the sequences $(\bd^{(j)})_{j \geq 1}$ of the statement, used in Step 4 and below. For $n = 1$ there is just the term $T_{kl}$. Moreover $\sym((F_R(T))_{21}) = \tfrac{1}{2}((F_R(T))_{21}+(F_R(T))_{12})$, since $F_R$ has real coefficients, so that $F_R(T)$ is selfadjoint. Each monomial of $\Pi$ contains at least one letter. Hence $\widetilde J_{R,p,\eta}(\bd)$ is a finite linear combination, with coefficients depending only on $R$, $p$ and $\eta$, of integrated nonempty words in the entries of $T_C$.

We conclude. Let $\epsi > 0$ and choose $\eta \in (0,\tfrac{1}{100})$ such that the right-hand side of \eqref{eq:sf-approx} is at most $\tfrac{\epsi}{3}$ for pairs of mass at most $\Theta$. By Step 4 applied to the pencil $C$, the sequence $(\widetilde J_{R,p,\eta}(\bd^{(j)}))_{j \geq 1}$ converges, hence is a Cauchy sequence. By \eqref{eq:sf-approx}, $|J_{R,p}(\bd^{(j)})-J_{R,p}(\bd^{(j')})| \leq \tfrac{2\epsi}{3}+|\widetilde J_{R,p,\eta}(\bd^{(j)})-\widetilde J_{R,p,\eta}(\bd^{(j')})|$ for any $j,j' \geq 1$. Thus $(J_{R,p}(\bd^{(j)}))_{j \geq 1}$ is a Cauchy sequence, which proves the first assertion. For the second assertion, consider the interleaved sequence $\bd^{(1)},\bd'^{(1)},\bd^{(2)},\bd'^{(2)},\ldots$ It has masses bounded by the larger of the two mass bounds, and the trace norms of its rectangular pencils converge, since both sequences have the same limits. By the first assertion, $J_{R,p}$ converges along the interleaved sequence. Hence the two limits coincide.
\end{proof}

\begin{lemma}
\label{lem:sf-random}
There is a sequence $(\bd^{(j)})_{j \geq 1}$ of pairs of matrices satisfying (G) such that $\|Z_{\bd^{(j)}}(x)\|_1 \to \Nf(x)$ as $j \to \infty$ for any rectangular pencil $x$, where $\Nf$ is computed after zero padding, and such that, with $J_{R,p}$ computed using the ordinary trace,
\begin{equation}
\label{eq:sf-inf}
 \inf_{\substack{R \geq 1\\ p \in \N,\ p \geq 1}}\ \lim_{j \to \infty}J_{R,p}(\bd^{(j)}) = 0 .
\end{equation}
The limits exist by Lemma~\ref{lem:sf-transfer}.
\end{lemma}

\begin{proof}
We use the circular model \eqref{eq:model} with the cutoff $\eps \in (0,1)$ and the dimension $N$, and the parametrization \eqref{eq:scale} of the scale $s = \lambda_Nr$ by $v \in \R$, with $r = \eps^{-v}$ and $q = \tfrac{N}{Mr}$. Recall from \eqref{eq:window} and Subsection~\ref{subsec:sampling} that $E(s) = \one_{[1,2]}(\tfrac{|b_1^*|}{s})$, that $E_1(s) = P(s)$ and $E_2(s) = Q(s)$ are the first two of its sixteen bands, and that, given the matrices, the scale $s$ is sampled with the probability density $\tfrac{2d(s)}{\|b_1\|_1}$ with respect to $\d s$, where $d(s) \ov{\mathrm{def}}{=} \rank E(s)$. The function $s \mapsto \tfrac{2d(s)}{\|b_1\|_1}$ is a probability density when $b_1 \neq 0$, which holds almost surely, see below. Indeed $\int_0^\infty d(s)\d s = \tfrac{1}{2}\|b_1\|_1$, by the computation \eqref{eq:sf-band-integral} with the interval $[1,2]$ of mass $\tfrac{1}{2}$ for $y^{-2}\d y$. We write $d = d(s)$. We assign the value zero to any rank ratio with denominator $d$ when $d = 0$. Such scales have zero sampling probability, although they must also be considered under the auxiliary uniform law of $v$. We also put $d_i \ov{\mathrm{def}}{=} \rank E_i(s)$ for $i = 1,2$. All the conditions on the matrices and on the scale considered below are expressed by Borel functions of $(G_1,G_2)$ and of $s$, or of $v$: spectral projections of a selfadjoint matrix on an interval, ranks, the Gram--Schmidt frame defined below and the smallest singular value of a matrix restricted to the range of this frame are Borel functions of the matrix, and $(s,G_1,G_2) \mapsto \tfrac{|b_1^*|}{s}$ is continuous. Hence the events considered below are jointly measurable, as required in \eqref{eq:TV-events} and in the use of Fubini's theorem in Step 4. The first matrix $b_1$ is nonzero almost surely. Let $\mathfrak F_1$ be the $\sigma$-algebra generated by the first colour $G_1$ and by the randomization used to sample the scale. At the sampled scale we use the matrices $A_1,A_2$ and the uncut compression $S_0 = E\sym(A_2A_1^*)E$ of \eqref{eq:weights} and of the paragraph containing \eqref{eq:variance}. Note that $H_{21}(s) = A_2A_1^*$ at the scale $s$, by \eqref{eq:weights}.

\emph{Step 1: first-colour estimates.} Fix $\gamma \in (0,\tfrac{1}{64})$ and put $\alpha \ov{\mathrm{def}}{=} \tfrac{K}{4}$ and $C_3 \ov{\mathrm{def}}{=} K$, as at the start of the proof of Theorem~\ref{thm:gap}. We retain $C_0$ from Subsection~\ref{subsec:dyadic-bounds}. Let $\mathfrak E_\gamma$ be the $\mathfrak F_1$-measurable event on which the following properties hold at the sampled scale:
\begin{equation}
\label{eq:sf-first-colour}
 \alpha q \leq d \leq C_3q ,\quad \Big|\frac{d_i}{d}-\frac{1}{16}\Big| < \gamma\quad(i = 1,2) ,\quad \frac{c_2}{q}\Id \leq \mathrm{Cov}\big(S_0 \bigm| \mathfrak F_1\big) \leq \frac{C_2}{q}\Id ,
\end{equation}
where the covariance is the conditional covariance of the centered Gaussian vector $S_0$ on the real Hilbert space of selfadjoint matrices $D_0$ with $D_0 = ED_0E$, equipped with the Hilbert--Schmidt inner product, and $c_2,C_2$ are the constants of \eqref{eq:c2C2}. We claim that $\lim_{\eps \to 0}\limsup_{N \to \infty}\mathbb P(\mathfrak E_\gamma^c) = 0$. Indeed, by \eqref{eq:ranks}, for $v$ uniform on $(-\tfrac{2}{3},\tfrac{2}{3})$ and independent of the matrices, the probability that the first two conditions fail tends to zero in the iterated limit, first $N \to \infty$ and then $\eps \to 0$, since $\tfrac{d}{q} \to \tfrac{K}{2} \in (\alpha,C_3)$ and $\tfrac{d_i}{d} \to \tfrac{1}{16}$. For the third condition, let $\varkappa \in (0,\tfrac{1}{3})$. For a deterministic $v \in [-\tfrac{2}{3}+\varkappa,\tfrac{2}{3}-\varkappa]$ and $\eps < \eps_\varkappa$, Lemma~\ref{lem:weight} gives the ellipticity inequalities \eqref{eq:elliptic} with probability tending to one as $N \to \infty$, and on this event \eqref{eq:variance} gives the covariance bounds of \eqref{eq:sf-first-colour}. By dominated convergence in $v$, the probability of failure for a uniform $v$ restricted to $|v| \leq \tfrac{2}{3}-\varkappa$ tends to zero as $N \to \infty$, and the complementary interval has probability $\tfrac{3}{2}\varkappa$ for the uniform law $u_0$. Letting $\varkappa \to 0$ after the iterated limit proves the claim for $v$ uniform. Finally \eqref{eq:TV-events} and \eqref{eq:TV} transfer the claim to the sampling density of the scale. Moreover, for any fixed integer $d_0 \geq 1$, the probability of the event $\{d < d_0\}$ tends to zero in the same iterated limit. Indeed, for $v$ uniform on $(-\tfrac{2}{3},\tfrac{2}{3})$ we have $q \geq \tfrac{2}{3}N\eps^{\frac{4}{3}}$, which tends to infinity as $N \to \infty$ at fixed $\eps$, and $\tfrac{d}{q} \to \tfrac{K}{2}$ in probability, and we transfer again by \eqref{eq:TV-events}. Moreover, by the choice of $C_0$ in Subsection~\ref{subsec:dyadic-bounds}, on $\mathfrak E_\gamma$ we have
\begin{equation}
\label{eq:sf-norm-event}
 \mathbb P\big(\|S_0\| > C_0 \bigm| \mathfrak F_1\big) \leq 2\e^{-q} .
\end{equation}

\emph{Step 2: a subspace on which the block is bounded below.} Suppose that $d \geq 64$ and put $k \ov{\mathrm{def}}{=} \lfloor(\tfrac{1}{16}-2\gamma)d\rfloor$. On $\mathfrak E_\gamma$ we have
\[
 d_1 > \Big(\frac{1}{16}-\gamma\Big)d \geq k ,\quad k \geq \Big(\frac{1}{16}-\frac{1}{32}\Big)64-1 = 1 ,
\]
\[
 d_2-k > \Big(\frac{1}{16}-\gamma\Big)d-\Big(\frac{1}{16}-2\gamma\Big)d = \gamma d ,\quad d_1-k < \Big(\frac{1}{16}+\gamma\Big)d-\Big(\frac{1}{16}-2\gamma\Big)d+1 = 3\gamma d+1 ,
\]
and $d_2 > (\tfrac{1}{16}-\gamma)d \geq \tfrac{3d}{64}$. Let $\mathsf V$ be the span of the first $k$ vectors of the orthonormal basis of $P\Cbb^N$ given by the measurable frame construction following \eqref{eq:c2C2}. Then $\mathsf V$ is a $k$-dimensional subspace of $P\Cbb^N$ which is $\mathfrak F_1$-measurable.

Let $\xi \in \mathsf V$ be an $\mathfrak F_1$-measurable unit vector. We consider $QS_0\xi$ as a random vector of the real vector space $Q\Cbb^N$, of real dimension $2d_2$, equipped with the real inner product $\Re\la\cdot,\cdot\ra$. Conditionally on $\mathfrak F_1$, it is a centered Gaussian vector, since it is a real linear function of $S_0$. For $\zeta \in Q\Cbb^N$, we have $\la QS_0\xi,\zeta\ra = \la S_0\xi,\zeta\ra = \Tr(S_0\xi\zeta^*)$. Since $S_0$ is selfadjoint, $\overline{\Tr(S_0\xi\zeta^*)} = \Tr(\zeta\xi^*S_0)$, so that
\[
 \Re\la QS_0\xi,\zeta\ra = \Tr\big(S_0D_\zeta\big) ,\quad D_\zeta \ov{\mathrm{def}}{=} \frac{1}{2}\big(\xi\zeta^*+\zeta\xi^*\big) .
\]
The matrix $D_\zeta$ is selfadjoint and satisfies $D_\zeta = ED_\zeta E$. Since $\xi \perp \zeta$ and $\|\xi\| = 1$, we have $\Tr((\xi\zeta^*)^2) = (\zeta^*\xi)^2 = 0$ and
\[
 \|D_\zeta\|_2^2 = \frac{1}{4}\big(\Tr(\xi\zeta^*\zeta\xi^*)+\Tr(\zeta\xi^*\xi\zeta^*)+2\Re\Tr\big((\xi\zeta^*)^2\big)\big) = \frac{\|\zeta\|^2}{2} .
\]
Hence, on $\mathfrak E_\gamma$, the conditional variance of $\Re\la QS_0\xi,\zeta\ra$ is at least $\tfrac{c_2}{q}\tfrac{\|\zeta\|^2}{2} \geq \tfrac{\alpha c_2}{2d}\|\zeta\|^2$, where we used $d \geq \alpha q$. In other words, the conditional covariance operator of $QS_0\xi$ on $Q\Cbb^N$ is at least $\sigma_d^2\Id$ with $\sigma_d^2 \ov{\mathrm{def}}{=} \tfrac{\alpha c_2}{2d}$. Consequently its conditional density with respect to the Lebesgue measure of $Q\Cbb^N \cong \R^{2d_2}$ exists and is bounded by $(2\pi\sigma_d^2)^{-d_2} = (\tfrac{d}{\pi\alpha c_2})^{d_2}$. The volume of a ball of radius $2t$ in $\R^{2d_2}$ is $\tfrac{\pi^{d_2}(2t)^{2d_2}}{d_2!}$, and $d_2! \geq (\tfrac{d_2}{\e})^{d_2}$. Using $d_2 \geq \tfrac{3d}{64}$, we obtain for any $t > 0$
\[
 \mathbb P\big(\|QS_0\xi\| \leq 2t \bigm| \mathfrak F_1\big)
 \leq \Big(\frac{d}{\pi\alpha c_2}\Big)^{d_2}\frac{\pi^{d_2}(2t)^{2d_2}}{d_2!}
 \leq \Big(\frac{4\e dt^2}{\alpha c_2d_2}\Big)^{d_2}
 \leq \Big(\frac{256\e t^2}{3\alpha c_2}\Big)^{d_2}
 \leq (C_5t)^{2d_2} ,
\]
where $C_5 \ov{\mathrm{def}}{=} \max\big((\tfrac{256\e}{3\alpha c_2})^{\frac{1}{2}},1\big)$ is an absolute constant.

Let $t \in (0,1)$. Choose an $\mathfrak F_1$-measurable $\tfrac{t}{C_0}$-net $\mathcal N_t$ of the unit sphere of $\mathsf V$ with $\card\mathcal N_t \leq (1+\tfrac{2C_0}{t})^{2k}$, for instance a fixed net of the unit sphere of $\Cbb^k$ transported by the Gram--Schmidt frame of $\mathsf V$. Suppose that $\|S_0\| \leq C_0$ and that $\|QS_0\xi_0\| > 2t$ for any $\xi_0 \in \mathcal N_t$. For a unit vector $\xi \in \mathsf V$ choose $\xi_0 \in \mathcal N_t$ with $\|\xi-\xi_0\| \leq \tfrac{t}{C_0}$. Then $\|QS_0\xi\| \geq \|QS_0\xi_0\|-\|S_0\|\|\xi-\xi_0\| > 2t-t = t$. Hence, on $\mathfrak E_\gamma \cap \{d \geq 64\}$, the conditional probability that $\|QS_0\xi\| \geq t\|\xi\|$ fails for some $\xi \in \mathsf V$ is at most
\[
 2\e^{-q}+\Big(1+\frac{2C_0}{t}\Big)^{2k}(C_5t)^{2d_2}
 \leq 2\e^{-q}+\big((1+2C_0)C_5\big)^{2d}t^{2(d_2-k)}
 \leq 2\e^{-q}+\Big(\big((1+2C_0)C_5\big)^{2}t^{2\gamma}\Big)^{d} ,
\]
where we used $1+\tfrac{2C_0}{t} \leq \tfrac{1+2C_0}{t}$, $k \leq d$, $d_2 \leq d$, $C_5 \geq 1$, $t < 1$ and $d_2-k \geq \gamma d$. We did not condition the Gaussian law on the norm event, whose probability is estimated by \eqref{eq:sf-norm-event}. Choose $t_\gamma \in (0,1)$, depending only on $\gamma$, such that $((1+2C_0)C_5)^2t_\gamma^{2\gamma} \leq \e^{-1}$. Then the conditional probability is at most $2\e^{-q}+\e^{-d}$. In particular, with probability tending to one in the iterated limit of Step 1, the operator $QS_0P$ satisfies $\|QS_0\xi\| \geq t_\gamma\|\xi\|$ for any $\xi \in \mathsf V$. We make no assertion on its least singular value on the whole space $P\Cbb^N$.

\emph{Step 3: the integrand at a good scale.} Let $r_R(s)$ be the rank of $H(s)-H^{[R]}(s)$. The $(2,1)$ block of $H(s)-H^{[R]}(s)$ has rank at most $r_R(s)$, and $\sym$ at most doubles the rank. Since $H_{21}(s) = A_2A_1^*$ and $P,Q \leq E$, we have $QS_0P = Q\sym(H_{21}(s))P$, so that $Y_R(s)-QS_0P = Q\sym((H^{[R]}(s)-H(s))_{21})P$ has rank at most $2r_R(s)$. Suppose that $\|QS_0\xi\| \geq t_\gamma\|\xi\|$ for any $\xi \in \mathsf V$. The subspace $\mathsf V' \ov{\mathrm{def}}{=} \mathsf V \cap \ker(Y_R(s)-QS_0P)$ of $P\Cbb^N$ has dimension at least $k-2r_R(s)$, and $\|Y_R(s)\xi\| = \|QS_0\xi\| \geq t_\gamma\|\xi\|$ for any $\xi \in \mathsf V'$. By the min-max principle, the positive matrix $PY_R(s)^*Y_R(s)P$ acting on $P\Cbb^N$ has at least $k-2r_R(s)$ eigenvalues, counted with multiplicities, which are at least $t_\gamma^2$, whenever $k-2r_R(s) > 0$. Write $\mathfrak j_{R,p}(s)$ for the integrand of \eqref{eq:sf-test}. The matrix $P-R^{-2}Y_R(s)^*Y_R(s)$ acting on $P\Cbb^N$ has $d_1$ eigenvalues in $[0,1]$, and at least $k-2r_R(s)$ of them are at most $1-\tfrac{t_\gamma^2}{R^2}$. Counting the remaining eigenvalues with the bound one, we obtain
\[
 \mathfrak j_{R,p}(s) \leq d_1-\big(k-2r_R(s)\big)_++d\Big(1-\frac{t_\gamma^2}{R^2}\Big)^p \leq 3\gamma d+1+2r_R(s)+d\Big(1-\frac{t_\gamma^2}{R^2}\Big)^p .
\]
At any scale, $\mathfrak j_{R,p}(s) \leq \Tr(P(s)) = d_1 \leq d$ by \eqref{eq:sf-integrand}.

\emph{Step 4: choice of the sequence.} Let $(x^{(q')})_{q' \geq 1}$ be the enumeration of rational pencils of the proof of Corollary~\ref{cor:G-exists}. Put $\gamma_l \ov{\mathrm{def}}{=} \tfrac{1}{128l}$ for integers $l \geq 1$. For integers $j,l \geq 1$, we say that a scale $s$ is $(j,l)$-good for a realization of the matrices if $d(s) \geq \max(j,64)$, $|\tfrac{d_i}{d}-\tfrac{1}{16}| < \gamma_l$ for $i = 1,2$, and $\|QS_0\xi\| \geq t_{\gamma_l}\|\xi\|$ for any $\xi \in \mathsf V$, where $\mathsf V$ is defined in Step 2 with $\gamma = \gamma_l$. Otherwise the scale is $(j,l)$-bad. These sets of scales are Borel, jointly in the scale and the matrices, as explained at the beginning of the proof. Fix $j$ and $l$, and consider the joint law of the matrices and of the sampled scale. Let $d_0 \geq \max(j,64)$ be an integer. On $\mathfrak E_{\gamma_l} \cap \{d \geq d_0\}$ we have $q \geq \tfrac{d}{C_3} \geq \tfrac{d_0}{C_3}$, so that Step 2 bounds the conditional probability of failure of the lower bound on $\mathsf V$ by $2\e^{-\frac{d_0}{C_3}}+\e^{-d_0}$. Hence the probability that the sampled scale is $(j,l)$-bad is at most $\mathbb P(d < d_0)+\mathbb P(\mathfrak E_{\gamma_l}^c)+2\e^{-\frac{d_0}{C_3}}+\e^{-d_0}$. By Step 1, the first two terms tend to zero in the iterated limit, first $N \to \infty$ and then $\eps \to 0$. Since $d_0$ is arbitrary, the probability that the sampled scale is $(j,l)$-bad tends to zero in this iterated limit. This probability is the expectation of the conditional probability $\vartheta_{j,l} \ov{\mathrm{def}}{=} \int_{\{s \text{ is } (j,l)\text{-bad}\}}\tfrac{2d(s)}{\|b_1\|_1}\d s$ given the two matrices. By Proposition~\ref{prop:law} and the proof of Corollary~\ref{cor:G-exists}, the trace norms of the pencils $x^{(1)},\ldots,x^{(j)}$ are within $\tfrac{1}{j}$ of their values under $\Nf$ with probability tending to one as $N \to \infty$, for $\eps$ as below. By Markov's inequality, $\mathbb P(\vartheta_{j,l} \geq \tfrac{1}{j}) \leq j\mathbb E[\vartheta_{j,l}]$. Choose first $\eps < \tfrac{1}{j}$ so small that $|\Nf_\eps(x^{(q')})-\Nf(x^{(q')})| \leq \tfrac{1}{2j}$ for $1 \leq q' \leq j$, with $\Nf_\eps$ defined in \eqref{eq:Neps}, and that $\limsup_{N \to \infty}\mathbb E[\vartheta_{j,l}] < \tfrac{1}{8j^2}$ for $1 \leq l \leq j$. Then choose $N \geq j$ so large that $\mathbb E[\vartheta_{j,l}] < \tfrac{1}{8j^2}$ for $1 \leq l \leq j$ and that the trace norms of $x^{(1)},\ldots,x^{(j)}$ are within $\tfrac{1}{j}$ of their values under $\Nf$ with probability at least $\tfrac{3}{4}$. Then $\sum_{l=1}^{j}\mathbb P(\vartheta_{j,l} \geq \tfrac{1}{j}) \leq \sum_{l=1}^{j}j\mathbb E[\vartheta_{j,l}] < \tfrac{1}{8}$, and a finite union bound shows that, with probability at least $1-\tfrac{1}{4}-\tfrac{1}{8} = \tfrac{5}{8}$, the trace norms of $x^{(1)},\ldots,x^{(j)}$ are within $\tfrac{1}{j}$ of their values under $\Nf$ and $\vartheta_{j,l} < \tfrac{1}{j}$ for $1 \leq l \leq j$. Choose one such realization and denote it by $\bd^{(j)}$. For a fixed $q' \geq 1$ and any $j \geq q'$, the trace norm of $x^{(q')}$ for $\bd^{(j)}$ is within $\tfrac{1}{j}$ of $\Nf(x^{(q')})$, so that $\|Z_{\bd^{(j)}}(x^{(q')})\|_1 \to \Nf(x^{(q')})$ as $j \to \infty$. Since the enumeration starts with the pencils $x^{(1)} = (1,0)$ and $x^{(2)} = (0,1)$ of size one, we obtain $\|b_i^{(j)}\|_1 \to 1$ for $i = 1,2$, so that the masses of the pairs $\bd^{(j)}$ are bounded, say by $\Theta$. As in the proof of Corollary~\ref{cor:G-exists}, the functions $y \mapsto \|Z_{\bd^{(j)}}(y)\|_1$ on the pencils of a fixed size are $\Theta$-Lipschitz for $\sum_{i=1}^{2}\|y_i-y_i'\|_1$, by the triangle inequality and $\|y_i \ot b_i^{(j)}\|_1 = \|y_i\|_1\|b_i^{(j)}\|_1$, and $\Nf$ is continuous by Lemma~\ref{lem:N-factor}, part 2. By density of the rational pencils, $\|Z_{\bd^{(j)}}(x)\|_1 \to \Nf(x)$ for any pencil $x$, and for any rectangular pencil after zero padding. This is the only property of the sequence used in the proof of Theorem~\ref{thm:sf}, besides \eqref{eq:sf-inf}. As in the proof of Corollary~\ref{cor:G-exists}, the sequence $(\bd^{(j)})_{j \geq 1}$ satisfies (G), by Proposition~\ref{prop:test} and a density argument. In particular $\lim_{j \to \infty}\|b_i^{(j)}\|_1 = 1$ for $i = 1,2$.

\emph{Step 5: integration.} Fix $l \geq 1$, $R \geq 1$ and $p \geq 1$, and let $j \geq l$. At a $(j,l)$-good scale we have $1 \leq \tfrac{d(s)}{j}$, so that the bound of Step 3 gives $\mathfrak j_{R,p}(s) \leq (3\gamma_l+\tfrac{1}{j}+(1-\tfrac{t_{\gamma_l}^2}{R^2})^p)d(s)+2r_R(s)$. At a $(j,l)$-bad scale we use $\mathfrak j_{R,p}(s) \leq d(s)$. We have $\int_0^\infty d(s)\d s = \tfrac{1}{2}\|b_1^{(j)}\|_1$ and, by the definition of $\vartheta_{j,l}$, $\int_{\{s \text{ is } (j,l)\text{-bad}\}}d(s)\d s = \tfrac{1}{2}\|b_1^{(j)}\|_1\vartheta_{j,l} < \tfrac{1}{2j}\|b_1^{(j)}\|_1$. Moreover $\int_0^\infty 2r_R(s)\d s \leq \tfrac{2}{\sqrt R}(\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1)$ by \eqref{eq:rankR}. Hence
\[
 J_{R,p}(\bd^{(j)}) \leq \frac{\|b_1^{(j)}\|_1}{2}\bigg(3\gamma_l+\frac{2}{j}+\Big(1-\frac{t_{\gamma_l}^2}{R^2}\Big)^p\bigg)+\frac{2}{\sqrt R}\big(\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1\big) .
\]
The limit of the left-hand side as $j \to \infty$ exists by Lemma~\ref{lem:sf-transfer}, since the sequence satisfies (G) and since the trace norms of rectangular pencils are obtained after zero padding. It also follows from Lemma~\ref{lem:sf-transfer} applied directly with the two properties established at the end of Step 4, namely the boundedness of the masses and the convergence of the trace norms of all rectangular pencils, without using (G). Letting $j \to \infty$ and using $\lim_{j \to \infty}\|b_i^{(j)}\|_1 = 1$ for $i = 1,2$, we obtain
\begin{equation}
\label{eq:sf-order}
 \lim_{j \to \infty}J_{R,p}(\bd^{(j)})
 \leq \frac{3\gamma_l}{2}+\frac{4}{\sqrt R}
     +\frac{1}{2}\Big(1-\frac{t_{\gamma_l}^2}{R^2}\Big)^p .
\end{equation}
Let $\delta > 0$. First choose $l$ with $\tfrac{3\gamma_l}{2} \leq \tfrac{\delta}{3}$, then $R$ with $\tfrac{4}{\sqrt R} \leq \tfrac{\delta}{3}$ and finally $p$ with $\tfrac{1}{2}(1-\tfrac{t_{\gamma_l}^2}{R^2})^p \leq \tfrac{\delta}{3}$. Then the left-hand side of \eqref{eq:sf-order} is at most $\delta$. This proves \eqref{eq:sf-inf}.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:sf}]
Let $\cal{M}$ be a von Neumann algebra equipped with a normal semifinite faithful trace $\tau$. Suppose that $u \co \OH_2 \to \cal{M}_*$ is a linear complete isometry. We use the tracial identification of $\cal{M}_*$ with $\L^1(\cal{M},\tau)$ as Banach spaces, with the pairing $(b,z) \mapsto \tau(bz)$, and the spectral description and H\"older inequality of \cite[Section 1 pp.~1463--1465]{PX03}. For $i = 1,2$ let $b_i \in \L^1(\cal{M},\tau)$ be the $\tau$-measurable operator which represents $u(e_i)$, that is $u(e_i)(z) = \tau(b_iz)$ for any $z \in \cal{M}$. Since $u$ is isometric at the first level, we have $\tau(|b_i|) = \|u(e_i)\| = 1$. No operator space identification with a differently paired $\L^1$-space is used.

\emph{Step 1: finite corners.} For $j \geq 1$ and $i = 1,2$ put $b_{i,j} \ov{\mathrm{def}}{=} b_i\one_{[\frac{1}{j},j]}(|b_i|)$. Write $b_i = w_i|b_i|$ for the polar decomposition, and let $\mu_i$ be the spectral distribution of $|b_i|$ under $\tau$. Then $b_{i,j} = w_i|b_i|\one_{[\frac{1}{j},j]}(|b_i|)$ belongs to $\cal{M}$, with $\|b_{i,j}\| \leq j$, and $|b_i-b_{i,j}| = |b_i|\one_{[0,\frac{1}{j}) \cup (j,\infty)}(|b_i|)$. Hence
\[
 \|b_i-b_{i,j}\|_1 = \int_{[0,\frac{1}{j}) \cup (j,\infty)}t\d\mu_i(t) \xra[j \to \infty]{} 0 ,
\]
by dominated convergence, since $\int_{[0,\infty)}t\d\mu_i(t) = 1$. The right support of $b_{i,j}$ is $r_{i,j} \ov{\mathrm{def}}{=} w_i^*w_i\one_{[\frac{1}{j},j]}(|b_i|) = \one_{[\frac{1}{j},j]}(|b_i|)$, and $\tau(r_{i,j}) \leq j\tau(|b_i|\one_{[\frac{1}{j},j]}(|b_i|)) \leq j$, since $1 \leq jt$ for $t \geq \tfrac{1}{j}$. The left support $l_{i,j}$ of $b_{i,j}$ is equivalent to $r_{i,j}$ in the sense of Murray and von Neumann, by the polar decomposition, so that $\tau(l_{i,j}) = \tau(r_{i,j}) \leq j$. For two projections $e,f \in \cal{M}$ the projection $(e \vee f)-e$ is the left support of $(1-e)f$, hence is equivalent to a subprojection of $f$, so that $\tau(e \vee f) \leq \tau(e)+\tau(f)$. Consequently, the projection $f_j \ov{\mathrm{def}}{=} r_{1,j} \vee r_{2,j} \vee l_{1,j} \vee l_{2,j}$ satisfies $\tau(f_j) \leq 4j$. Since $b_{1,j} \to b_1 \neq 0$ in $\L^1(\cal{M},\tau)$, we have $f_j \neq 0$ for $j$ large enough, and we only consider such $j$. We put $\mathfrak A_j \ov{\mathrm{def}}{=} f_j\cal{M}f_j$, equipped with the restriction of $\tau$, still denoted by $\tau$, which is a faithful normal finite trace on $\mathfrak A_j$. Since $f_jb_{i,j}f_j = b_{i,j}$, the pair $\bd_j \ov{\mathrm{def}}{=} (b_{1,j},b_{2,j})$ belongs to $\mathfrak A_j^2$, and its mass is at most two.

Let $u_j \co \OH_2 \to \cal{M}_*$ be the linear map defined by $u_j(e_i)(z) \ov{\mathrm{def}}{=} \tau(b_{i,j}z)$ and put $\eta_j \ov{\mathrm{def}}{=} \sum_{i=1}^{2}\|b_i-b_{i,j}\|_1$. In Step 1, $p(y)$ is the function \eqref{eq:p} evaluated at $y$, given by \eqref{eq:p-OH}. It is not related to the integer exponent $p$ of $J_{R,p}$, which appears from Step 2 on. For $y = y_1 \ot e_1+y_2 \ot e_2 \in \M_s(\OH_2)$, we have $\|y\|_{\M_s(\OH_2)} = p(y)$ and
\[
 \big\|(\Id_{\M_s} \ot (u-u_j))(y)\big\|_{\M_s(\cal{M}_*)} \leq \sum_{i=1}^{2}\|y_i\|\|u(e_i)-u_j(e_i)\| \leq \max\big(\|y_1\|,\|y_2\|\big)\eta_j \ov{\eqref{eq:p-entries}}{\leq} \eta_jp(y) .
\]
Since $u$ is a complete isometry, we deduce that
\begin{equation}
\label{eq:sf-uj}
 (1-\eta_j)p(y) \leq \big\|(\Id_{\M_s} \ot u_j)(y)\big\|_{\M_s(\cal{M}_*)} \leq (1+\eta_j)p(y) ,\quad y \in \M_s(\OH_2),\ s \geq 1 .
\end{equation}
Now, let $\psi_{i,j} \in (\mathfrak A_j)_*$ be the restriction of $u_j(e_i)$ to $\mathfrak A_j$. For $[\varphi_{kl}] \in \M_s(\cal{M}_*)$ with $\varphi_{kl}$ in the span of $u_j(e_1),u_j(e_2)$, we have $\varphi_{kl}(z) = \varphi_{kl}(f_jzf_j)$ for any $z \in \cal{M}$, by the trace property and $b_{i,j} = f_jb_{i,j}f_j$. Thus the map $z \mapsto [\varphi_{kl}(z)]$ on $\cal{M}$ is the composition of the compression $z \mapsto f_jzf_j$ from $\cal{M}$ onto $\mathfrak A_j$ with the restricted map on $\mathfrak A_j$. Since both the compression and the inclusion $\mathfrak A_j \subset \cal{M}$ are complete contractions, the two maps have the same completely bounded norm. Hence the map $e_i \mapsto \psi_{i,j}$ from $\OH_2$ into $(\mathfrak A_j)_*$ has the same matrix norms as $u_j$, and \eqref{eq:sf-uj} holds for it.

Next, we check that Proposition~\ref{prop:test}, part 1, holds for a pair $\bd = (b_1,b_2)$ in a von Neumann algebra $\mathfrak A$ with a faithful normal finite trace $\tau$, with $\Tr$ replaced by $\tau$ on $\mathfrak A$. Here $Z_{\bd}(x) = \sum_{i=1}^{2}x_i \ot b_i \in \M_s(\mathfrak A)$, its trace norm is computed with $\Tr_{\M_s} \ot \tau$, and $p_{\bd}(x)$ is the norm of $\sum_{i=1}^{2}x_i^{\mathsf T} \ot \tau(b_i\cdot)$ in $\M_s(\mathfrak A_*)$, as in \eqref{eq:Z}. This norm is the completely bounded norm of the map $\Psi \co \mathfrak A \to \M_s$, $z \mapsto \sum_{i=1}^{2}\tau(b_iz)x_i^{\mathsf T}$. By Smith's lemma \cite[Proposition 2.2.2 p.~24]{ER}, we have $\|\Psi\|_\cb = \|\Id_{\M_s} \ot \Psi\|$. The map $\Id_{\M_s} \ot \Psi \co \M_s(\mathfrak A) \to \M_s \ot \M_s$ is normal, hence it is the adjoint, for the trace pairings, of a linear map $\Psi^{(s)}_* \co S_1^{s^2} \to \L^1(\M_s(\mathfrak A),\Tr_{\M_s} \ot \tau)$ with the same norm. The unit ball of $S_1^{s^2}$ is the convex hull of the rank-one matrices $\vecop(C)\vecop(D)^*$ with $\|C\|_2 = \|D\|_2 = 1$, by the singular value decomposition. The computation of the proof of Proposition~\ref{prop:test}, in which $\Tr$ on $\M_n$ is replaced by $\tau$, gives $\Psi^{(s)}_*(\vecop(C)\vecop(D)^*) = (C \ot 1)Z_{\bd}(x)(D^* \ot 1)$. Indeed the $(k,k')$ entry is $\sum_{l,l'=1}^s C_{kl}\ovl{D_{k' l'}}\sum_{i=1}^2(x_i)_{ll'}b_i$, since here $\Psi$ acts on the second tensor factor of $\M_s(\mathfrak A) = \M_s \ot \mathfrak A$, whereas in the proof of Proposition~\ref{prop:test} the amplification was the second factor. Replacing $C,D$ by $C^{\mathsf T},D^{\mathsf T}$ preserves the two Hilbert--Schmidt unit spheres and gives the convention in Proposition~\ref{prop:test}. With the polar decompositions and the homogeneity argument of that proof, we obtain the first equality of \eqref{eq:cb}. For the second equality, the proof of Proposition~\ref{prop:test} applies verbatim with the partial trace $\Id_{\M_s} \ot \tau$ in place of $\Tr_n$, with $\rho_L \ov{\mathrm{def}}{=} (\Id_{\M_s} \ot \tau)(|Z^*|)$ and $\rho_R \ov{\mathrm{def}}{=} (\Id_{\M_s} \ot \tau)(|Z|)$, which are positive matrices of trace $\|Z\|_1$, and with H\"older's inequality in the noncommutative $\L^p$-spaces of the finite trace $\Tr_{\M_s} \ot \tau$. In particular, for $Z \neq 0$ the same regularization as in the proof of Proposition~\ref{prop:test}, with $\theta$ in place of $\eta$ since $\eta_j$ already denotes the truncation errors in this step, namely $A^2 = \tfrac{1}{1+s\theta}\big(\tfrac{\rho_L}{\|Z\|_1}+\theta I_s\big)$ with $\theta > 0$, gives
\[
 \big\|(CA^{-1}\ot 1)|Z^*|^{\frac{1}{2}}\big\|_2^2
 = \Tr(CA^{-1}\rho_LA^{-1}C) \leq (1+s\theta)\|Z\|_1\Tr(C^2)
\]
for $C \geq 0$, since $\rho_L \leq (1+s\theta)\|Z\|_1 A^2$, which follows from $(1+s\theta)\|Z\|_1A^2 = \rho_L+\theta\|Z\|_1I_s$. Likewise $B^2 = \tfrac{1}{1+s\theta}\big(\tfrac{\rho_R}{\|Z\|_1}+\theta I_s\big)$ gives
$\||Z|^{\frac{1}{2}}(B^{-1}D\ot 1)\|_2^2 = \Tr(DB^{-1}\rho_RB^{-1}D) \leq (1+s\theta)\|Z\|_1\Tr(D^2)$
for $D \geq 0$. No factor $\tau(1)$ occurs, even when the finite corners vary. If $Z_{\bd}(x) = 0$, then every weighted pencil $Z_{\bd}(A^{-1}xB^{-1})$ vanishes as well.

Applying the second equality of \eqref{eq:cb} in $\mathfrak A_j$ with \eqref{eq:sf-uj}, \eqref{eq:p-transpose} and \eqref{eq:N}, as in the proof of Proposition~\ref{prop:test}, part 2, we obtain, for any $j$ large enough so that $\eta_j < 1$ and for any pencil $x$,
\begin{equation}
\label{eq:sf-pencils}
 (1-\eta_j)\Nf(x) \leq \|Z_{\bd_j}(x)\|_1 \leq (1+\eta_j)\Nf(x) .
\end{equation}
Rectangular pencils are treated by adding zero rows or columns. In particular, for any rectangular pencil $x$, the trace norm $\|Z_{\bd_j}(x)\|_1$ converges to $\Nf(x)$ as $j \to \infty$.

\emph{Step 2: equality of the two band traces.} Let $(\bd^{(j)})_{j \geq 1}$ be the sequence of Lemma~\ref{lem:sf-random}. By Lemma~\ref{lem:sf-random}, or equivalently by (G) and Proposition~\ref{prop:test}, part 2, we have $\lim_{j \to \infty}\|Z_{\bd^{(j)}}(x)\|_1 = \Nf(x)$ for any rectangular pencil $x$. By Step 1, the sequence $(\bd_j)$ in the finite algebras $(\mathfrak A_j,\tau)$ has the same limits and its masses are bounded by two. By Lemma~\ref{lem:sf-transfer}, for any real number $R \geq 1$ and any integer $p \geq 1$, we have $\lim_{j \to \infty}J_{R,p}(\bd_j) = \lim_{j \to \infty}J_{R,p}(\bd^{(j)})$. For $m \in \{1,2\}$, $j \geq 1$ and $s > 0$ we put
\[
 D_{m,j}(s) \ov{\mathrm{def}}{=} \tau\big(\one_{sI_m}(|b_{1,j}^*|)\big),\quad
 D_m(s) \ov{\mathrm{def}}{=} \tau\big(\one_{sI_m}(|b_1^*|)\big) ,
\]
where $sI_m \ov{\mathrm{def}}{=} \{sy : y \in I_m\}$, so that $\one_{sI_m}(t) = \one_{I_m}(\tfrac{t}{s})$ for any $t \geq 0$. In this proof the functions $D_{m,j}$ and $D_m$ of $s$ are not related to the matrices $C,D$ of Step 1. By \eqref{eq:sf-band-integral} applied in $(\mathfrak A_j,\tau)$, we have $\int_0^\infty D_{1,j}(s)\d s = \int_0^\infty D_{2,j}(s)\d s = \tfrac{1}{32}\|b_{1,j}\|_1$. Hence the integrals of the positive and negative parts of $D_{1,j}-D_{2,j}$ agree, and $\int_0^\infty|D_{1,j}-D_{2,j}|\d s = 2\int_0^\infty(D_{1,j}-D_{2,j})_+\d s$. By \eqref{eq:sf-defect} applied in $(\mathfrak A_j,\tau)$, for any $R \geq 1$ and $p \geq 1$,
\[
 \limsup_{j \to \infty}\int_0^\infty|D_{1,j}(s)-D_{2,j}(s)|\d s
 \leq 2\lim_{j \to \infty}J_{R,p}(\bd_j) = 2\lim_{j \to \infty}J_{R,p}(\bd^{(j)}) .
\]
Taking the infimum over $R$ and $p$, \eqref{eq:sf-inf} gives $\lim_{j \to \infty}\int_0^\infty|D_{1,j}(s)-D_{2,j}(s)|\d s = 0$.

Now, we let $j \to \infty$ inside the bands. With the polar decomposition $b_1 = w_1|b_1|$, we have $b_{1,j}b_{1,j}^* = w_1|b_1|^2\one_{[\frac{1}{j},j]}(|b_1|)w_1^*$ and $|b_1^*| = w_1|b_1|w_1^*$. Hence $|b_{1,j}^*| = |b_1^*|\one_{[\frac{1}{j},j]}(|b_1^*|)$, since $x \mapsto w_1xw_1^*$ is a normal $*$-isomorphism between the support corners of $|b_1|$ and $|b_1^*|$. It intertwines the spectral calculi there, and the truncating function vanishes at zero. Since $0 \notin sI_m$, we obtain $\one_{sI_m}(|b_{1,j}^*|) = \one_{sI_m \cap [\frac{1}{j},j]}(|b_1^*|)$. Thus $D_{m,j}(s)$ increases to $D_m(s)$ as $j \to \infty$, for any $s > 0$, by the normality of $\tau$. Applying monotone convergence to the finite-corner identities \eqref{eq:sf-band-integral} gives $\int_0^\infty D_m(s)\d s = \lim_{j \to \infty}\tfrac{1}{32}\|b_{1,j}\|_1 = \tfrac{1}{32}\|b_1\|_1 = \tfrac{1}{32} < \infty$. In fact $\|D_m-D_{m,j}\|_{\L^1((0,\infty),\d s)} = \tfrac{1}{32}\|b_1-b_{1,j}\|_1 \to 0$ as $j \to \infty$. Consequently, we have
\[
 \int_0^\infty|D_1(s)-D_2(s)|\d s = \lim_{j \to \infty}\int_0^\infty|D_{1,j}(s)-D_{2,j}(s)|\d s = 0 ,
\]
that is $D_1 = D_2$ almost everywhere on $(0,\infty)$.

\emph{Step 3: incompatibility with integrability.} Let $\nu$ be the spectral distribution of $|b_1^*|$ under $\tau$ on $(0,\infty)$, that is $\nu(B) \ov{\mathrm{def}}{=} \tau(\one_B(|b_1^*|))$ for any Borel set $B \subset (0,\infty)$. It is finite on each interval $[\delta,\infty)$ with $\delta > 0$, and $\int_{(0,\infty)}t\d\nu(t) = \tau(|b_1^*|) = 1$. For $m \in \{1,2\}$ and $z \in \R$, Fubini's theorem and the change of variables $s = \tfrac{t}{y}$ at each $t > 0$ give
\begin{equation}
\label{eq:sf-mellin}
 \int_0^\infty s^{\i z}D_m(s)\d s
 = \int_{(0,\infty)}\bigg(\int_0^\infty s^{\i z}\one_{I_m}\Big(\frac{t}{s}\Big)\d s\bigg)\d\nu(t)
 =
 \bigg(\int_{(0,\infty)} t^{1+\i z}\d\nu(t)\bigg)
 \int_{I_m}y^{-2-\i z}\d y .
\end{equation}
Fubini's theorem applies, since the same computation with $|s^{\i z}| = 1$ gives the finite value $\tfrac{1}{32}$. The function $\Phi(z) \ov{\mathrm{def}}{=} \int_{(0,\infty)}t^{1+\i z}\d\nu(t)$ is continuous on $\R$ by dominated convergence, with the dominating function $t \mapsto t$, and $\Phi(0) = 1$. Choose $z_0 > 0$ with $\Phi(z) \neq 0$ for $|z| < z_0$. Since $D_1 = D_2$ almost everywhere, \eqref{eq:sf-mellin} gives, for any $z \in (-z_0,z_0)$,
\[
 \int_{I_1}y^{-2-\i z}\d y = \int_{I_2}y^{-2-\i z}\d y .
\]
Both sides are differentiable in $z$, with derivative $-\i\int_{I_m}y^{-2-\i z}\log y\d y$ for $m = 1,2$, by differentiation under the integral sign on the compact intervals $\ovl{I_m}$. Comparing the derivatives at $z = 0$, we obtain
\[
 \int_{I_1}\frac{\log y}{y^2}\d y =
 \int_{I_2}\frac{\log y}{y^2}\d y .
\]
However $\log y < \log\tfrac{32}{31}$ for $y \in I_1$ and $\log y \geq \log\tfrac{32}{31}$ for $y \in I_2$, with strict inequality for $y \in I_2 \setminus \{\tfrac{32}{31}\}$. Since both intervals have mass $\tfrac{1}{32}$ for $y^{-2}\d y$ by \eqref{eq:sf-band-mass}, the first integral is strictly smaller than $\tfrac{1}{32}\log\tfrac{32}{31}$ and the second is strictly larger. This contradiction proves the theorem. No logarithmic moment of $|b_1^*|$ was required, since only the explicit factors $\int_{I_m}y^{-2-\i z}\d y$ were differentiated.

\emph{An alternative estimate in the finite corners.} The contradiction also follows from a quantitative lower bound before passing to the limit in the bands. Fix $a > 0$ and put $h \ov{\mathrm{def}}{=} \tfrac{1}{32}$ and $w_a(s) \ov{\mathrm{def}}{=} \tfrac{s}{a+s}$. In this paragraph $h$ denotes this number, which is the common mass of $I_1$ and $I_2$ for $y^{-2}\d y$ in \eqref{eq:sf-band-mass}, and not a number of rows of a pencil as in Lemma~\ref{lem:sf-transfer}. By Step 2 the spectral measure of $|b_{1,j}^*|$ on $(0,\infty)$ is the restriction of $\nu$ to $[\tfrac{1}{j},j]$. For a spectral value $t > 0$, the substitution $s = tu$ sends the condition $\tfrac{t}{s} \in I_1$ to $1-h < u \leq 1$, and $\tfrac{t}{s} \in I_2$ to $1-2h < u \leq 1-h$, since $\tfrac{t}{s} = \tfrac{1}{u}$, $\tfrac{31}{32} = 1-h$ and $\tfrac{15}{16} = 1-2h$. Since $0 \leq w_a \leq 1$, Fubini's theorem and \eqref{eq:sf-defect} give
\begin{align*}
 J_{R,p}(\bd_j)
 &\ov{\eqref{eq:sf-defect}}{\geq} \int_0^\infty w_a(s)\big(D_{1,j}(s)-D_{2,j}(s)\big)\d s \\
 &= \int_{[\frac{1}{j},j]}t\int_{1-h}^1\big(w_a(tu)-w_a(t(u-h))\big)\d u\d\nu(t) \\
 &\geq h^2\int_{[\frac{1}{j},j]}\frac{at^2}{(a+t)^2}\d\nu(t) .
\end{align*}
Indeed, the difference in parentheses is $\tfrac{ath}{(a+tu)(a+t(u-h))} \geq \tfrac{ath}{(a+t)^2}$, since $w_a(x)-w_a(y) = \tfrac{a(x-y)}{(a+x)(a+y)}$ for $x,y \geq 0$ and $0 \leq t(u-h) \leq tu \leq t$ for $u \in (1-h,1]$, and the integral in $u$ runs over an interval of length $h$. The last bound is independent of $R$ and $p$. As $j \to \infty$ it increases to a strictly positive finite number, since $0 < \tfrac{at^2}{(a+t)^2} \leq \tfrac{t}{4}$ for $t > 0$, by $(a+t)^2 \geq 4at$, and $\int t\d\nu(t) = 1$. The equality of limits in Step 2 now contradicts \eqref{eq:sf-inf} directly.
\end{proof}

\begin{cor}
\label{cor:free}
For any nonabelian free group $G$ on finitely or countably many generators, there is no linear complete isometry of $\OH_2$ into $\VN(G)_*$. In particular non-injectivity and separability of the predual do not suffice.
\end{cor}

\begin{proof}
The vector state of $\delta_e$ on the left group algebra $\VN(G)$ is tracial, by checking the group elements and using separate normality, and faithful since the right translations commute with the left translations and their orbit of $\delta_e$ spans a dense subspace. Theorem~\ref{thm:sf} applies. The representation space $\ell^2(G)$ is separable. The algebra is a factor since the Fourier coefficients of a central element are constant on conjugacy classes and square summable. Each nonidentity word has infinitely many conjugates. Indeed choose a letter $a$ different from the inverse of its first letter and from its last letter. Conjugation by $a^k$ adds $2k$ letters without cancellation for $k \geq 1$. Hence a central element has only its identity coefficient and faithfulness gives scalarity.

For completeness, we recall why $\VN(G)$ is not injective. Suppose that there is a projection $F$ of norm one from $B(\ell^2(G))$ onto $\VN(G)$. By Tomiyama's theorem \cite[Theorem III.3.4 p.~131]{Tak1}, $F$ is positive and satisfies $F(aXb) = aF(X)b$ for any $a,b \in \VN(G)$ and $X \in B(\ell^2(G))$. Let $\tau(Y) \ov{\mathrm{def}}{=} \la Y\delta_e,\delta_e\ra$ be the trace of $\VN(G)$. For a subset $A \subset G$ let $\one_A \in B(\ell^2(G))$ be the multiplication operator by the indicator function of $A$, and put $\mu(A) \ov{\mathrm{def}}{=} \tau(F(\one_A))$. Then $\mu$ is finitely additive, positive and $\mu(G) = \tau(1) = 1$. For a left translation $\lambda_g$, $g \in G$, we have $\lambda_g\one_A\lambda_g^* = \one_{gA}$, hence $\mu(gA) = \tau(\lambda_gF(\one_A)\lambda_g^*) = \tau(F(\one_A)) = \mu(A)$, since $\tau$ is a trace. Thus $\mu$ is a left invariant mean on $G$. For two distinct generators $a,b$, let $W_c$ be the set of reduced words starting with the letter $c$. Since $aW_{a^{-1}} = G\setminus W_a$, left invariance gives $\mu(W_{a^{-1}}) = \mu(G \setminus W_a) = 1-\mu(W_a)$, that is $\mu(W_a)+\mu(W_{a^{-1}}) = 1$, and in the same way $\mu(W_b)+\mu(W_{b^{-1}}) = 1$. The four sets $W_a,W_{a^{-1}},W_b,W_{b^{-1}}$ are pairwise disjoint, so that their union would have mean two, which exceeds $\mu(G) = 1$. This contradiction shows that $\VN(G)$ is not injective.
\end{proof}



\section{One complex coefficient and its absolute value}
\label{sec:single}

The obstructions of Section~\ref{sec:blocks} concern pairs. In this section we examine what can be said about a single coefficient. The answer depends on the phase. For the free model of Section~\ref{sec:law}, the positive coefficient $|b_1|$ can be duplicated asymptotically by a single unitary, in the sense of the reference systems of Proposition~\ref{prop:ref}, whereas the complex coefficient $b_1$ cannot (Theorem~\ref{thm:phase}). The second assertion is deduced from a statement on one random matrix of the comparison model, at a fixed small cutoff (Theorem~\ref{thm:random}). These results are not used in the proofs of Theorems~\ref{thm:main} and \ref{thm:sf}.

\subsection{Duplication in the free model}

We use the free model of Section~\ref{sec:law}: the factor $A = \VN(\mathbb F_\infty)$, the trace $\tau = M\varphi$ and the elements $X_j$ and $h_k$ of \eqref{eq:free-model}. In this section we write $X \ov{\mathrm{def}}{=} X_1$ and $Y \ov{\mathrm{def}}{=} X_2$, so that $h_1 = \tfrac{1}{\sqrt 2}(X+\i Y)$, and we put
\[
 B \ov{\mathrm{def}}{=} \tau(|h_1|) ,\quad b_k \ov{\mathrm{def}}{=} \frac{h_k}{B} ,\quad k \geq 1 ,\quad \rho \ov{\mathrm{def}}{=} |b_1| .
\]
Thus $\|b_k\|_1 = 1$ for the trace $\tau$. Indeed, for each $k \geq 1$ the triples $(\Lambda,s_{2k-1},s_{2k})$ and $(\Lambda,s_1,s_2)$ consist of free variables, by the freeness recalled before \eqref{eq:free-model}, with the same individual distributions, hence have the same joint distribution for $\varphi$. Since $h_k$ is obtained from $(\Lambda,s_{2k-1},s_{2k})$ as $h_1$ is obtained from $(\Lambda,s_1,s_2)$ in \eqref{eq:free-model}, and since $\tau(|h_k|)$ is determined by the moments of $h_k^*h_k$, we obtain $\tau(|h_k|) = \tau(|h_1|) = B$. By Proposition~\ref{prop:law}, part 3, we have $\tfrac{B}{c_*L} \to 1$ as $\eps \to 0$. All these objects depend on the cutoff $\eps$. For $b \in A$ with $\|b\|_1 = 1$ we put
\begin{equation}
\label{eq:D-duplication}
 \mathrm{Dup}(b) \ov{\mathrm{def}}{=} \inf_U\big\|U(P\ot b)U^*-u\ot b\big\|_1 ,
\end{equation}
where $P = e_{11}$ and $u = \tfrac{1}{2}I_2$ are as in Section~\ref{sec:trans}, and where $U$ ranges over the unitaries of $\M_2 \otvn A$. This is the error of an intrinsic duplication of the given coefficient: no additional catalyst is returned, in contrast with the catalytic distance \eqref{eq:catalytic-distance}.

\begin{thm}
\label{thm:phase}
As $\eps \to 0$ we have $\mathrm{Dup}(\rho) \to 0$, but $\liminf_{\eps \to 0}\mathrm{Dup}(b_1) > 0$. Consequently, for any integer $k_0 \geq 1$,
\[
 \liminf_{\eps \to 0}\ \inf_U\ \max_{1 \leq k \leq k_0}\big\|U(P\ot b_k)U^*-u\ot b_k\big\|_1 > 0 ,
\]
the infimum being taken over the unitaries $U \in \M_2\otvn A$.
\end{thm}

By Proposition~\ref{prop:ref}, applied in the finite factor $A$ to the family $\mathcal F = \{\rho\}$, the first assertion means the following for the positive coefficient $\rho$. For every $\delta > 0$ and every $\eps$ small enough there is a unitary $U \in \M_2 \otvn A$ with $d_U \leq \delta$, hence $g_U \leq 2\delta+\sqrt{2\delta}$ by part 1 of that proposition. By part 2, the canonical purification $(P\ot\Gamma(\rho))^{\frac{1}{2}}$ of the density $P\ot\Gamma(\rho)$ of $\M_2\ot\M_2\otvn A$ is then sent by $\xi \mapsto U_{13}\xi U_{13}^*$, that is by $U_{13}$ acting on the system and by the right multiplication by $U_{13}^*$ acting on the purifying copy, to the canonical purification $(u\ot\Gamma(\rho))^{\frac{1}{2}}$ of $u\ot\Gamma(\rho)$, with an error in $\L^2(\M_2\ot\M_2\otvn A)$ at most $(2\delta+\sqrt{2\delta})^{\frac{1}{2}}$. Since $(P\ot\Gamma(\rho))^{\frac{1}{2}} = P\ot\Gamma(\rho)^{\frac{1}{2}}$, the initial vector is the canonical purification $\Gamma(\rho)^{\frac{1}{2}}$ of the density $\Gamma(\rho)$, tensored with the vector $P = e_{11}$ of $\L^2(\M_2)$, which represents $e_1 \ot e_1$ (Remark~\ref{rem:purification}). Thus the canonical purification of $\Gamma(\rho)$, with this ancilla, is transported by a common unitary, acting on the system and on the purifying copy, to that of $u \ot \Gamma(\rho)$ with a vector error tending to zero. Since $(u\ot\Gamma(\rho))^{\frac{1}{2}} = \tfrac{1}{\sqrt 2}I_2\ot\Gamma(\rho)^{\frac{1}{2}}$ and $\tfrac{1}{\sqrt 2}I_2$ represents a Bell vector (Remark~\ref{rem:purification}), a maximally entangled pair of qubits is asymptotically extracted from this state. It concerns $\rho$ only. The second assertion shows that the complex coefficient $b_1$ cannot be duplicated, although its modulus $\rho$ can. The obstruction concerns the transport of $b_1$ as a whole, tested in trace norm on the weighted complex coefficient. It does not concern a separate unweighted error on a chosen extension of the polar part of $b_1$ to a unitary.

\begin{thm}
\label{thm:random}
Let $b \ov{\mathrm{def}}{=} \lambda_NH_1 = \tfrac{\lambda_N}{\sqrt 2}(X+\i Y)$ be the first matrix coefficient of the comparison model \eqref{eq:model}, where now $X$ and $Y$ denote the weighted GUE matrices of Section~\ref{sec:law}. There are absolute constants $\delta_1 > 0$ and $\eps_1 > 0$ such that for any fixed integer $m \geq 1$ and any fixed $\eps \in (0,\eps_1)$,
\begin{equation}
\label{eq:random}
 \lim_{N \to \infty}\mathbb P\big(\beta_m(b) > \delta_1\big) = 1 .
\end{equation}
Moreover, with probability tending to one as $N \to \infty$, every unitary $U \in \M_2 \ot \M_N$ satisfies $\|U(P\ot b)U^*-u\ot b\|_1 > \delta_1$. The same holds if both GUE matrices before weighting are replaced by independent Haar unitary conjugates of the diagonal matrix of midpoint quantiles of the standard semicircle law.
\end{thm}

Theorem~\ref{thm:random} concerns a single random matrix. The function $\beta_m$ is $1$-Lipschitz for the trace norm, although its infimum allows auxiliary densities of all finite sizes, whereas the duplication error is $2$-Lipschitz, see the end of the proof of Theorem~\ref{thm:random}. Taking the scalar density $h = 1$ in \eqref{eq:beta} gives the same lower bound for the distance to the unitary conjugates of block diagonal matrices.

\begin{lemma}
\label{lem:transfer}
Fix $\eps \in (0,1)$, a unitary $U \in \M_2 \otvn A$ and $\theta > 0$. Let $b^{\mathrm{mat}} \ov{\mathrm{def}}{=} \tfrac{M}{NB}H_1$. With probability tending to one as $N \to \infty$, there is a unitary $U_N \in \M_2 \ot \M_N$ such that
\[
 \big\|U_N(P \ot b^{\mathrm{mat}})U_N^*-u \ot b^{\mathrm{mat}}\big\|_1 \leq \big\|U(P\ot b_1)U^*-u\ot b_1\big\|_1+\theta .
\]
\end{lemma}

\begin{proof}
We proceed in three steps. First, by Borel functional calculus, $U = \e^{\i H_U}$ for a selfadjoint $H_U \in \M_2 \otvn A$ with $\|H_U\| \leq \pi$. Let $\mathcal P$ be the $*$-algebra generated by $\Lambda^{\frac{1}{2}}$ and the $s_j$, $j \geq 1$. Its weak closure is $A$, since $\W^*(\Lambda^{\frac{1}{2}}) = \W^*(u_0)$ and $\W^*(s_j) = \W^*(u_j)$. By the Kaplansky density theorem \cite[Theorem II.4.8 p.~82]{Tak1}, applied to the $*$-algebra $\M_2 \ot \mathcal P$, whose weak closure is $\M_2 \otvn A$, the element $\tfrac{H_U}{\pi}$ is a strong$^*$ limit of a net of elements of the unit ball of $\M_2 \ot \mathcal P$. Replacing each element of the net by its real part, which has norm at most one and converges strongly to the same limit, and since strong convergence of a bounded net implies convergence in the norm of $\L^2(\M_2 \otvn A,\Tr\ot\tau)$ against the finite trace, there is a selfadjoint element $H_{\mathrm{pol}} \in \M_2 \ot \mathcal P$ with $\|H_{\mathrm{pol}}\| \leq \pi$ and $\|H_U-H_{\mathrm{pol}}\|_2 \leq \theta'$, where $\theta' > 0$ is chosen below and $\|\cdot\|_2$ is the norm of $\L^2(\M_2 \otvn A,\Tr\ot\tau)$. Replacing a polynomial expression by its real part, we may assume that $H_{\mathrm{pol}}$ is given by a formally selfadjoint noncommutative polynomial. Since
\[
 \e^{\i H_U}\e^{-\i H_{\mathrm{pol}}}-1 = \int_0^1\frac{\d}{\d r}\big(\e^{\i rH_U}\e^{-\i rH_{\mathrm{pol}}}\big)\d r = \i\int_0^1\e^{\i rH_U}(H_U-H_{\mathrm{pol}})\e^{-\i rH_{\mathrm{pol}}}\d r ,
\]
we have $\|U-U'\|_2 \leq \|H_U-H_{\mathrm{pol}}\|_2 \leq \theta'$ with $U' \ov{\mathrm{def}}{=} \e^{\i H_{\mathrm{pol}}}$. For any $Z$ we have $\|UZU^*-U'ZU'^*\|_1 \leq 2\|U-U'\|_2\|Z\|_2$ by H\"older's inequality. Since $b_1$ is bounded at fixed cutoff, choosing $\theta' \ov{\mathrm{def}}{=} \tfrac{\theta}{4(1+\|P \ot b_1\|_2)}$, we can replace $U$ by $U'$ at the cost $\tfrac{\theta}{2}$.

Second, let $m_0 \geq 2$ be an integer such that $H_{\mathrm{pol}}$ involves only $\Lambda^{\frac{1}{2}}$ and $s_1,\ldots,s_{2m_0}$. We enlarge the probability space by independent GUE matrices $X_k^0,Y_k^0$, $3 \leq k \leq m_0$, as in Step 1 of the proof of Proposition~\ref{prop:law}. We evaluate $H_{\mathrm{pol}}$ on matrices, replacing $\Lambda^{\frac{1}{2}}$ by $D^{\frac{1}{2}}$ and $s_{2k-1},s_{2k}$ by $X_k^0,Y_k^0$, with the enumeration fixed after \eqref{eq:free-model}. This gives a selfadjoint matrix $H_N \in \M_2 \ot \M_N$, and we put $U_N \ov{\mathrm{def}}{=} \e^{\i H_N}$. The same substitution sends $h_1$ to $H_1$. Since $Y$ denotes $X_2$ in this section, we write $\Xi$ for the following formal expression. Put $\Xi \ov{\mathrm{def}}{=} \e^{\i H_{\mathrm{pol}}}(P \ot h_1)\e^{-\i H_{\mathrm{pol}}}-u \ot h_1$, a formal expression of the class $\mathscr E_{2,m_0}$ of Step 1 of the proof of Proposition~\ref{prop:law}, obtained with the continuous functions $t \mapsto \e^{\pm\i t}$ applied to the formally selfadjoint $H_{\mathrm{pol}}$. Then $|\Xi| = g(\Xi^*\Xi)$ with the continuous function $g(t) \ov{\mathrm{def}}{=} \sqrt{\max(t,0)}$, so that $|\Xi|$ belongs to $\mathscr E_{2,m_0}$ as well. Its matrix substitution is $|U_N(P \ot H_1)U_N^*-u \ot H_1|$ and its value in $\M_2 \ot A$ is $|U'(P \ot h_1)U'^*-u \ot h_1|$. By Step 1 of the proof of Proposition~\ref{prop:law}, $(\Tr \ot \tau_N)(|U_N(P \ot H_1)U_N^*-u \ot H_1|)$ converges in probability to $(\Tr \ot \tau)(|U'(P \ot h_1)U'^*-u \ot h_1|)$ as $N \to \infty$.

Third, since $\tau_N = \tfrac{M}{N}\Tr$, we have $\|U_N(P \ot b^{\mathrm{mat}})U_N^*-u \ot b^{\mathrm{mat}}\|_1 = \tfrac{1}{B}(\Tr \ot \tau_N)(|U_N(P \ot H_1)U_N^*-u \ot H_1|)$, which converges in probability to $\|U'(P\ot b_1)U'^*-u\ot b_1\|_1$. Hence the event that some unitary $U_N \in \M_2 \ot \M_N$ satisfies the inequality of the lemma has probability tending to one on the enlarged probability space. This event depends only on $H_1$, hence only on $G_1$: the infimum of $\|U_N(P \ot b^{\mathrm{mat}})U_N^*-u \ot b^{\mathrm{mat}}\|_1$ over the compact unitary group is attained and is a function of $H_1$ alone. Therefore its probability is the same on the original probability space. This proves the lemma. The unitary $U$ may depend on all the free generators.
\end{proof}

\subsection{Positive duplication}

We use the following orbit formula, which is the diffuse finite factor case of \cite[Proposition 6 p.~20]{LSWW}, stated there for normal states. Here $P\ot\rho$ and $u\ot\rho$ have trace one for $\Tr\ot\tau$, hence are densities of normal states. We give a direct argument. Note that here the state varies with the cutoff and the target is one Bell pair, whereas the embezzling property of \cite[Definitions 8 and 9 p.~21]{LSWW} quantifies over all finite targets and arbitrarily small errors for one fixed state.

\begin{lemma}
\label{lem:orbit}
Let $\mathfrak M$ be a diffuse factor with a faithful normal finite trace $\tilde\tau$, and let $a,c \in \mathfrak M$ be positive. For $r \geq 0$ put $n_a(r) \ov{\mathrm{def}}{=} \tilde\tau(\one_{(r,\infty)}(a))$ and $n_c(r) \ov{\mathrm{def}}{=} \tilde\tau(\one_{(r,\infty)}(c))$. Then
\[
 \inf_U\|UaU^*-c\|_1 = \int_0^\infty|n_a(r)-n_c(r)|\d r ,
\]
where $U$ ranges over the unitaries of $\mathfrak M$.
\end{lemma}

\begin{proof}
We first prove the lower bound. Let $g \ov{\mathrm{def}}{=} \sgn(n_a-n_c)$ and $G(x) \ov{\mathrm{def}}{=} \int_0^xg(r)\d r$ for $x \geq 0$, which is $1$-Lipschitz with $G(0) = 0$. By the layer cake formula, $\tilde\tau(G(a')) = \int_0^\infty g(r)n_{a'}(r)\d r$ for any positive $a'$. Since $n_{UaU^*} = n_a$, we obtain $\tilde\tau(G(UaU^*))-\tilde\tau(G(c)) = \int_0^\infty|n_a-n_c|\d r$. For a $\C^1$ function $G_0$ with $|G_0'| \leq 1$ and selfadjoint $x,y$, we have $\tilde\tau(G_0(x))-\tilde\tau(G_0(y)) = \int_0^1\tilde\tau(G_0'(y+t(x-y))(x-y))\d t$. This identity holds for polynomials by cyclicity of the trace, and for $\C^1$ functions by uniform approximation of $G_0'$ on a compact interval. Hence $|\tilde\tau(G_0(x))-\tilde\tau(G_0(y))| \leq \|x-y\|_1$. By uniform approximation of $G$ by such functions on a compact interval, the same holds for $G$. Taking $x = UaU^*$ and $y = c$ gives the lower bound.

For the upper bound, let $\eta > 0$ and round $a$ and $c$ to the mesh $\eta\N$, that is $a_\eta \ov{\mathrm{def}}{=} \sum_{k \geq 0}k\eta\one_{[k\eta,(k+1)\eta)}(a)$ and $c_\eta \ov{\mathrm{def}}{=} \sum_{k \geq 0}k\eta\one_{[k\eta,(k+1)\eta)}(c)$. Then $\|a-a_\eta\|_1 \leq \eta\tilde\tau(1)$, $\|c-c_\eta\|_1 \leq \eta\tilde\tau(1)$, and $\int_0^\infty|n_a-n_{a_\eta}|\d r \leq \eta\tilde\tau(1)$, and $\int_0^\infty|n_c-n_{c_\eta}|\d r \leq \eta\tilde\tau(1)$. The spectral projections of $a_\eta$ and $c_\eta$ form two finite families of mutually orthogonal projections with sum one. Since $\mathfrak M$ is diffuse, every projection is the sum of subprojections with arbitrary prescribed traces. Subdividing these projections according to the common refinement of the two partitions of $[0,\tilde\tau(1)]$ obtained by stacking the traces in decreasing order of the eigenvalues, we obtain, for some integer $\ell_\eta \geq 1$, two families $(e_q)_{1 \leq q \leq \ell_\eta}$ and $(f_q)_{1 \leq q \leq \ell_\eta}$ of mutually orthogonal projections with sum one and $\tilde\tau(e_q) = \tilde\tau(f_q)$, such that $a_\eta = \sum_{q=1}^{\ell_\eta}\alpha_qe_q$ and $c_\eta = \sum_{q=1}^{\ell_\eta}\gamma_qf_q$ with $(\alpha_q)$ and $(\gamma_q)$ nonincreasing. In a finite factor, projections with equal trace are equivalent, so that there are partial isometries $w_q$ with $w_q^*w_q = e_q$ and $w_qw_q^* = f_q$, and $U \ov{\mathrm{def}}{=} \sum_{q=1}^{\ell_\eta}w_q$ is a unitary with $Ua_\eta U^* = \sum_{q=1}^{\ell_\eta}\alpha_qf_q$. Then $\|Ua_\eta U^*-c_\eta\|_1 = \sum_{q=1}^{\ell_\eta}|\alpha_q-\gamma_q|\tilde\tau(f_q)$, which is the area between the decreasing rearrangements of $a_\eta$ and $c_\eta$, and by the Fubini theorem this area equals $\int_0^\infty|n_{a_\eta}-n_{c_\eta}|\d r$. By the triangle inequality for $\int_0^\infty|\cdot|\d r$ and the last two of the four estimates above, $\int_0^\infty|n_{a_\eta}-n_{c_\eta}|\d r \leq \int_0^\infty|n_a-n_c|\d r+2\eta\tilde\tau(1)$. Hence, by the triangle inequality, the unitary invariance of the trace norm and the first two of the four estimates above,
\[
 \|UaU^*-c\|_1 \leq \|a-a_\eta\|_1+\|Ua_\eta U^*-c_\eta\|_1+\|c_\eta-c\|_1 \leq \int_0^\infty|n_a(r)-n_c(r)|\d r+4\eta\tilde\tau(1) .
\]
Letting $\eta \to 0$ proves the upper bound.
\end{proof}

\begin{proof}[of the first assertion of Theorem~\ref{thm:phase}]
The algebra $\M_2 \otvn A$ with the trace $\Tr \ot \tau$ is a diffuse finite factor. Put $n(r) \ov{\mathrm{def}}{=} \nu_\eps((r,\infty))$, so that $\tau(\one_{(r,\infty)}(\rho)) = n(Br)$. The tail of $P \ot \rho$ is $r \mapsto n(Br)$ and that of $u \ot \rho = \tfrac{1}{2}I_2 \ot \rho$ is $r \mapsto 2n(2Br)$. By Lemma~\ref{lem:orbit} and the substitution $r \mapsto \tfrac{r}{B}$, we obtain
\begin{equation}
\label{eq:positive}
 \mathrm{Dup}(\rho) = \int_0^\infty\big|n(Br)-2n(2Br)\big|\d r = \frac{1}{B}\int_0^\infty\big|n(r)-2n(2r)\big|\d r .
\end{equation}
We split the last integral at $\eps^{\frac{2}{3}}$ and $\eps^{-\frac{2}{3}}$. On the one hand, $n \leq M \leq \tfrac{3}{2}\eps^{-\frac{2}{3}}$, so that the integral over $[0,\eps^{\frac{2}{3}}]$ is at most $\tfrac{9}{2}$. On the other hand, $n(r) \leq \tfrac{\tau(h_1^*h_1)}{r^2} \leq \tfrac{9\eps^{-\frac{2}{3}}}{r^2}$ by the end of the proof of Proposition~\ref{prop:law}, so that the integral over $[\eps^{-\frac{2}{3}},\infty)$ is at most $9+\tfrac{9}{2}$. On the central interval we substitute $r = \e^{vL} = \eps^{-v}$, $-\tfrac{2}{3} < v < \tfrac{2}{3}$, which gives
\[
 \int_{\eps^{\frac{2}{3}}}^{\eps^{-\frac{2}{3}}}|n(r)-2n(2r)|\d r = L\int_{-\frac{2}{3}}^{\frac{2}{3}}\big|rn(r)-2rn(2r)\big|\d v .
\]
For fixed $v$, both $rn(r) = r\nu_\eps((r,\infty))$ and $2rn(2r) = 2r\nu_\eps((2r,\infty))$ tend to $K$ as $\eps \to 0$ by \eqref{eq:tail} with $\beta = \infty$, applied to the scales $r$ and $2r$. By Proposition~\ref{prop:law}, part 3, both are bounded by $2\kappa^{\frac{3}{2}}$. By dominated convergence, the central integral is $o(L)$. Since $B \sim c_*L$, we conclude that $\mathrm{Dup}(\rho) \to 0$ as $\eps \to 0$.
\end{proof}

\subsection{A single sample}

We use the real system \eqref{eq:real} of the pair $(\lambda_NX,\lambda_NY)$ of weighted GUE matrices, at scales $s = \lambda_Nr$ with $r = \e^{vL}$ for a fixed deterministic $v$, as in Subsection~\ref{subsec:sampling}. Its window is $E = \one_{[r,2r]}(X)$, with rank $d$, and its bands $E_k$ have ranks $d_k$. With the notation \eqref{eq:weights} for the GUE version, we have $\tfrac{X}{r} = W^{\frac{1}{2}}X'W^{\frac{1}{2}}$ and $\tfrac{Y}{r} = W^{\frac{1}{2}}Y'W^{\frac{1}{2}}$, where $X' = \sqrt{Mr}X_1^0$ and $Y' = \sqrt{Mr}Y_1^0$, as in the paragraph \emph{Choice of $C_0$} of Subsection~\ref{subsec:dyadic-bounds}, are independent GUE matrices with variance $\tfrac{1}{q}$ in the following sense: for every selfadjoint $K_0 \in \M_N$ with $\|K_0\|_2 = 1$ the real variables $\Tr(X'K_0)$ and $\Tr(Y'K_0)$ are centered Gaussian of variance $\tfrac{1}{q}$. Indeed $\Tr(X_1^0K_0)$ and $\Tr(Y_1^0K_0)$ have variance $\tfrac{1}{N}$ by the normalization following \eqref{eq:model}, and $\tfrac{Mr}{N} = \tfrac{1}{q}$ by \eqref{eq:scale}. Conditionally on $X$, the uncut compression $S_0 \ov{\mathrm{def}}{=} E\tfrac{Y}{r}E$ is a centered Gaussian vector in the space of selfadjoint matrices $D_0 = ED_0E$, with $\mathrm{Var}(\Tr(D_0S_0) \mid X) = \tfrac{1}{q}\|W^{\frac{1}{2}}D_0W^{\frac{1}{2}}\|_2^2$. On the event of Lemma~\ref{lem:weight} in its GUE version, this variance lies between $\tfrac{a^2}{q}\|D_0\|_2^2$ and $\tfrac{b^2}{q}\|D_0\|_2^2$. If moreover $d \leq C_3q$, the argument following \eqref{eq:c2C2}, with $C_2 = 2b^2 \geq b^2$, shows that $\|S_0\| \leq C_0$ with conditional probability at least $1-2\e^{-q}$. On this event the cut and uncut observables coincide. The following small rank argument handles both the duplication problem and arbitrary auxiliary multiplicities. It does not use any independence between the copies created by a catalyst.

\begin{lemma}
\label{lem:small}
Let $|v| < \tfrac{1}{2}$ and let $r = \e^{vL}$ be a deterministic scale. Condition on $X$, and suppose that $d_k \leq \tfrac{d}{12}$ for $1 \leq k \leq 16$, that $\tfrac{K}{16}q \leq d \leq C_3q$, and that the conclusions of Lemma~\ref{lem:weight} hold in its GUE version. There is an absolute constant $c_5 > 0$ such that, with conditional probability tending to one as $N \to \infty$ at fixed cutoff, the real system $\mathcal Z$ at this scale satisfies
\begin{equation}
\label{eq:small}
 \sum_{\nu=1}^{17}\big\|[\mathcal Z_\nu,Q]\big\|_2^2 \geq c_5\rank Q
\end{equation}
for every projection $Q \leq E$ of rank at most $\tfrac{3d}{5}$.
\end{lemma}

\begin{proof}
We work conditionally on $X$, under the hypotheses of the lemma. All probabilities below are conditional probabilities given $X$, and $S_0$ keeps its conditional Gaussian law: we never condition on the event $\{\|S_0\| \leq C_0\}$, whose conditional probability tends to one by the choice of $C_0$. The conditional covariance of $S_0$ is at least $\tfrac{a^2}{q} \geq \tfrac{a^2K}{16d}$ times the identity. The failure of \eqref{eq:small} will be contained in the union of the event $\{\|S_0\| > C_0\}$ and of small ball events for matrices of nets which are fixed given $X$. Throughout the proof $C$ denotes an absolute constant. In the following deterministic commutator comparisons we work on $\{\|S_0\| \leq C_0\}$, where $f(S_0) = S_0$. All small ball estimates are taken under the original conditional Gaussian law given $X$.

\emph{Band-preserving projections.} Let $Q = \sum_{k=1}^{16}E_kQE_k$ be a projection of rank $1 \leq k_Q \leq \tfrac{7d}{10}$. Then $[E_k,Q] = 0$ for all $k$, so that the left-hand side of \eqref{eq:small} is $\|[S_0,Q]\|_2^2$. The real linear map $A \mapsto [A,Q]$ on the selfadjoint matrices of the corner vanishes on the matrices commuting with $Q$ and is isometric on the off-diagonal part with respect to $Q \oplus (E-Q)$, which has real dimension $2k_Q(d-k_Q) \geq \tfrac{3k_Qd}{5}$. As in Step 1 of the proof of Lemma~\ref{lem:rect}, for $0 < \varsigma \leq 1$ we obtain $\mathbb P(\|[S_0,Q]\|_2 < \varsigma\sqrt{k_Q}) \leq (C\varsigma)^{\frac{3k_Qd}{5}}$. Write $Q = \sum_kX_kX_k^*$ with isometries $X_k \co \Cbb^{q_k} \to E_k\Cbb^N$, where $\sum_kq_k = k_Q$. These frames $X_k$ and their ranks $q_k$ are used only in this paragraph; they are unrelated to the conditioning matrix $X$ and to the ratio $q = \tfrac{N}{Mr}$, which appears in the conditional covariance above and in the bound $2\e^{-q}$ below. Nets of these frames have joint cardinality at most $(\tfrac{3}{\varsigma})^{2\sum_kq_kd_k} \leq (\tfrac{3}{\varsigma})^{\frac{k_Qd}{6}}$, and replacing the frames by net points changes $Q$ by at most $2\varsigma\sqrt{k_Q}$ in Hilbert--Schmidt norm, hence the commutator by at most $4C_0\varsigma\sqrt{k_Q}$. We therefore apply the small ball bound at each net point with radius $(1+4C_0)\varsigma\sqrt{k_Q}$. As in Step 2 of the proof of Lemma~\ref{lem:rect}, the union bound over the nets and over the at most $(k_Q+1)^{16}$ profiles, without conditioning on the norm event, shows that, outside an event of conditional probability at most $2\e^{-q}+\sum_{k_Q \geq 1}(k_Q+1)^{16}\e^{-c_4k_Qd}$, every band-preserving projection $Q$ of rank $1 \leq k_Q \leq \tfrac{7d}{10}$ satisfies $\|[S_0,Q]\|_2 \geq \varsigma\sqrt{k_Q}$, for some absolute $\varsigma > 0$ and $c_4 > 0$.
Indeed the product of the net size and the probability bound for one profile is at most $(3^{1/6}(C(1+4C_0))^{3/5}\varsigma^{13/30})^{k_Qd}$, since $\tfrac{3}{5}-\tfrac{1}{6} = \tfrac{13}{30}$. We first choose $\varsigma$ so small that $(1+4C_0)\varsigma \leq 1$ and the base is strictly less than one.

\emph{Arbitrary projections.} Let $Q \leq E$ be a projection of rank $1 \leq k_Q \leq \tfrac{3d}{5}$ and let $\Sigma$ be the left-hand side of \eqref{eq:small}. Put $T \ov{\mathrm{def}}{=} \sum_{k=1}^{16}E_kQE_k$ and $Q_0 \ov{\mathrm{def}}{=} \one_{[\frac{1}{2},1]}(T)$, which is a band-preserving projection. As in Step 4 of the proof of Lemma~\ref{lem:rect}, $\sum_{k=1}^{16}\|[E_k,Q]\|_2^2 = 2\|Q-T\|_2^2$, and $\|Q-T\|_2^2 = \Tr(Q)-\Tr(T^2) = \Tr(T-T^2)$. For $t \in [0,1]$ we have $(\one_{[\frac{1}{2},1]}(t)-t)^2 \leq t(1-t)$, hence $\|Q_0-T\|_2^2 \leq \Tr(T-T^2)$, and
\[
 \|Q_0-Q\|_2^2 \leq 4\Tr(T-T^2) = 2\sum_{k=1}^{16}\|[E_k,Q]\|_2^2 \leq 2\Sigma .
\]
For projections $Q,Q_0$ we have $|\rank Q_0-\rank Q| = |\Tr(Q_0-Q)| \leq \|Q_0-Q\|_2^2$, since $\Tr((Q_0-Q)^2) = \Tr Q_0+\Tr Q-2\Tr(Q_0Q)$ and $\Tr(Q_0Q) \leq \min(\Tr Q_0,\Tr Q)$. Let $c' \ov{\mathrm{def}}{=} \min(\tfrac{1}{12},\tfrac{\varsigma^2}{128C_0^2})$. If $\Sigma \geq c'k_Q$, there is nothing to prove. Otherwise $\|Q_0-Q\|_2^2 < 2c'k_Q \leq \tfrac{k_Q}{6}$, so that $\tfrac{5k_Q}{6} \leq \rank Q_0 \leq \tfrac{7k_Q}{6} \leq \tfrac{7d}{10}$. By the first part,
\[
 \Sigma^{\frac{1}{2}} \geq \|[S_0,Q]\|_2 \geq \|[S_0,Q_0]\|_2-2C_0\|Q-Q_0\|_2 \geq \varsigma\sqrt{\frac{5k_Q}{6}}-2C_0\sqrt{2c'k_Q} \geq \frac{\varsigma}{2}\sqrt{k_Q} .
\]
Hence \eqref{eq:small} holds with $c_5 \ov{\mathrm{def}}{=} \min(c',\tfrac{\varsigma^2}{4})$.
\end{proof}

We record a deterministic consequence of \eqref{eq:small} on any such corner. Suppose that, at the scale $r$, the real system $\mathcal Z$ satisfies \eqref{eq:small} for every projection $Q \leq E$ of rank at most $\tfrac{3d}{5}$. We also have $\|\mathcal Z_\nu\| \leq C_0$ for $1 \leq \nu \leq 17$, since the bands are projections, $C_0 \geq 1$ and $\|f\|_\infty = C_0$ for the cutoff function $f$ used in \eqref{eq:window} and \eqref{eq:real}. No other property of the realization is used below, so that the following inequality holds simultaneously for all choices of $\mathcal K'$, $\mathcal Y_\nu$ and $V$, which may be made after the draw. Let $\mathcal Y_1,\ldots,\mathcal Y_{17}$ be arbitrary selfadjoint operators of norm at most $C_0$ on a Hilbert space $\mathcal K'$ of dimension at most $\tfrac{3d}{5}$, and let $V \co E\Cbb^N \to \mathcal K'$ be linear. Then
\begin{equation}
\label{eq:low}
 \sum_{\nu=1}^{17}\|\mathcal Y_\nu V-V\mathcal Z_\nu\|_2^2 \geq c_6\|V\|_2^2 ,\quad c_6 \ov{\mathrm{def}}{=} \frac{c_5^2}{136C_0^2} .
\end{equation}
Indeed, consider on $\mathcal K' \oplus E\Cbb^N$ the selfadjoint operator $\mathbf H \ov{\mathrm{def}}{=} \begin{bmatrix} 0 & V \\ V^* & 0\end{bmatrix}$ and $\mathcal D_\nu \ov{\mathrm{def}}{=} \diag(\mathcal Y_\nu,\mathcal Z_\nu)$. Then $\|[\mathcal D_\nu,\mathbf H]\|_2^2 = 2\|\mathcal Y_\nu V-V\mathcal Z_\nu\|_2^2$ and $|\mathbf H| = \diag(|V^*|,|V|)$. Writing the entries in an eigenbasis of $\mathbf H$ as in the proof of Lemma~\ref{lem:calculus}, part 1, and using that $x \mapsto |x|$ is $1$-Lipschitz, we obtain $\|[\mathcal Z_\nu,|V|]\|_2^2 \leq \|[\mathcal D_\nu,|\mathbf H|]\|_2^2 \leq 2\|\mathcal Y_\nu V-V\mathcal Z_\nu\|_2^2$. The spectral projections $Q_t \ov{\mathrm{def}}{=} \one_{(\sqrt t,\infty)}(|V|)$, $t > 0$, satisfy $Q_t \leq E$, $\rank Q_t \leq \dim\mathcal K' \leq \tfrac{3d}{5}$ and $\int_0^\infty\rank Q_t\d t = \|V\|_2^2$. Applying \eqref{eq:coarea} to the selfadjoint operators $\mathcal Z_\nu$ and $|V|$, for which $g_t(|V|) = Q_t$, summing over $\nu$ and using \eqref{eq:small} and the Cauchy--Schwarz inequality over the seventeen indices, we obtain
\[
 c_5\|V\|_2^2 \leq \sum_{\nu=1}^{17}\int_0^\infty\|[\mathcal Z_\nu,Q_t]\|_2^2\d t \leq 2C_0\|V\|_2\sqrt{17}\bigg(2\sum_{\nu=1}^{17}\|\mathcal Y_\nu V-V\mathcal Z_\nu\|_2^2\bigg)^{\frac{1}{2}} ,
\]
where we used $\|\mathcal Z_\nu\| \leq C_0$ and $\||V|\|_2 = \|V\|_2$. Dividing by $\|V\|_2$ when $V \neq 0$ and squaring gives \eqref{eq:low}, since $4 \cdot 17 \cdot 2 = 136$.

\subsection{Choosing scales before choosing the transport}
\label{sec:fixed}

We now choose a good set of scales for a fixed realization. For $v \in \R$ and $r = \e^{vL}$ put
\[
 d \ov{\mathrm{def}}{=} \rank\one_{[r,2r]}(X) ,\quad d' \ov{\mathrm{def}}{=} \rank\one_{[2r,4r]}(X) .
\]
At the scale $s = \lambda_Nr$ the window of the real system of $(\lambda_NX,\lambda_NY)$ is $\one_{[s,2s]}(\lambda_NX) = \one_{[r,2r]}(X)$, and we also write $d(s)$ and $d'(s)$ for these two ranks, regarded as functions of $s > 0$. Thus the window of $(\lambda_NX,\lambda_NY)$ at the scale $s$ has rank $d(s)$, and that of $\tfrac{1}{2}(\lambda_NX,\lambda_NY)$ at the scale $s$, which is the window of $(\lambda_NX,\lambda_NY)$ at the scale $2s$, has rank $d(2s) = d'(s)$.
At fixed cutoff, by Step 1 of the proof of Proposition~\ref{prop:law} and the last assertion of that proposition, for almost every $v$ the ratios $\tfrac{d}{q}$, $\tfrac{d_k}{q}$ and $\tfrac{d'}{q}$ converge in probability as $N \to \infty$ to $\tfrac{r}{2}\nu_\eps([r,2r])$, $\tfrac{r}{2}\nu_\eps(rI_k)$ and $\tfrac{r}{2}\nu_\eps([2r,4r])$, the factor $\tfrac{1}{2}$ coming from the positive spectrum. As $\eps \to 0$, by \eqref{eq:tail}, these limits tend to $\tfrac{K}{4}$, $\tfrac{K}{64}$ and $\tfrac{K}{8}$ for any fixed $v \in (-\tfrac{1}{2},\tfrac{1}{2})$. By dominated convergence of the indicators, there is $\eps_1 \in (0,\eps_{\frac{1}{6}})$, where $\eps_{\frac{1}{6}}$ is given by Lemma~\ref{lem:weight} with $\varkappa = \tfrac{1}{6}$, such that $\tfrac{B}{c_*L} \leq \tfrac{3}{2}$ for $\eps < \eps_1$ by Proposition~\ref{prop:law}, part 3, and such that for any $\eps \in (0,\eps_1)$ there is a deterministic Borel set $\mathcal V_\eps \subset (-\tfrac{1}{2},\tfrac{1}{2})$ of length at least $\tfrac{3}{4}$ on which the fixed-cutoff limits satisfy, with a fixed slack,
\begin{equation}
\label{eq:ratios}
 \frac{K}{8} < \lim_{N \to \infty}\frac{d}{q} < \frac{3K}{8} ,\quad \lim_{N \to \infty}\frac{d_k}{d} < \frac{1}{12} ,\quad \lim_{N \to \infty}\frac{d'}{d} < \frac{3}{5} .
\end{equation}
In \eqref{eq:ratios} the limits are in probability at fixed cutoff. We give both ratios with denominator $d$ the value zero if $d = 0$. We never use the value $\tfrac{K}{4}$ itself at fixed cutoff. The threshold $\eps_1$ depends only on these absolute slacks and not on $m$. Fix $\eps \in (0,\eps_1)$ and $m \geq 1$. For $v \in \mathcal V_\eps$ outside the countable set of $v$ for which one of the numbers $r$, $2r$, $4r$ and $a_kr$, $0 \leq k \leq 16$, is an atom of $\nu_\eps$, the following hold with probability tending to one as $N \to \infty$: the strict inequalities \eqref{eq:ratios} for the matrix ratios, hence $\tfrac{K}{16}q \leq d \leq C_3q$ and $d \geq 2m$ since $q \to \infty$, the conclusions of Lemma~\ref{lem:weight} in its GUE version, since $|v| < \tfrac{1}{2} = \tfrac{2}{3}-\tfrac{1}{6}$, and the conclusion of Lemma~\ref{lem:small}.

For a realization at dimension $N$, let $\mathcal G_N$ be the set of $v \in \mathcal V_\eps$ such that at the scale $r = \e^{vL}$ we first require $d \geq 2m$, then require that the matrix ratios satisfy \eqref{eq:ratios} with $\tfrac{K}{16}q \leq d \leq C_3q$, and finally require that the conclusions of Lemma~\ref{lem:weight} and of Lemma~\ref{lem:small} hold. We check that the set of pairs formed by a parameter $v$ and a realization with $v \in \mathcal G_N$ is Borel, which is needed for the Fubini theorem. The windows, the bands and the projections of Lemma~\ref{lem:weight} are spectral projections of $X$ on intervals or, for conditions on $|X|$, finite unions of intervals with endpoints depending continuously on $v$, hence Borel functions of $(v,X)$, and their ranks are Borel. A bound on all unit vectors of a zero range is vacuous and we take no extremum there. On each set where these ranks are fixed, we choose orthonormal frames of their ranges by the Gram--Schmidt procedure applied to the projections of the standard basis vectors, in their natural order, skipping the vectors which depend linearly on the previous ones. These frames are Borel functions of $(v,X)$. The infimum of $\la W\zeta,\zeta\ra$ over the unit vectors $\zeta$ of a range is then a minimum of a continuous function over the fixed unit sphere of the coefficients in the frame, hence a Borel function of $(v,X)$, and the same holds for the supremum. In the same way, for each rank $k_Q$ the minimum of the left-hand side of \eqref{eq:small} over the projections $Q \leq E$ of rank $k_Q$ is the minimum of a continuous function of the observables over the fixed compact set of isometries $\Cbb^{k_Q} \to \Cbb^d$, composed with the frame of the window, hence a Borel function of the parameter and of the realization. Hence the set of pairs $(v,\text{realization})$ with $v \in \mathcal G_N$ is Borel. By the Fubini theorem and dominated convergence, the expected length of $\mathcal V_\eps \setminus \mathcal G_N$ tends to zero as $N \to \infty$. By the Markov inequality, with probability tending to one the set $\mathcal G_N$ has length at least $\tfrac{1}{2}$. On this event, the set $\mathcal G$ of scales $s = \lambda_N\e^{vL}$ with $v \in \mathcal G_N$ satisfies
\begin{equation}
\label{eq:good}
 \int_{\mathcal G}d(s)\d s \geq \int_{\mathcal G_N}\frac{K}{16}q\lambda_NrL\d v \geq c_7 \ov{\mathrm{def}}{=} \frac{K}{32c_*} ,
\end{equation}
since $\d s = \lambda_NrL\d v$ and $q\lambda_NrL = \tfrac{1}{c_*}$. The constant $c_7$ is absolute. This holds with probability tending to one as $N \to \infty$, for any fixed $m$ and any fixed $\eps \in (0,\eps_1)$. The speed of this convergence may depend on $\eps$ and $m$. This is harmless since \eqref{eq:random} is a limit as $N \to \infty$ at fixed cutoff.

\begin{proof}[of Theorem~\ref{thm:random}]
\emph{Reduction to selfadjoint pairs.} Let $h$ be a density, $U$ a unitary and $a$ a matrix which is block diagonal for one partition with blocks of size at most $m$, and put $\eta \ov{\mathrm{def}}{=} \|U(b\ot h)U^*-a\|_1$. Taking the real and imaginary parts multiplied by $\sqrt 2$, with the same unitary, we obtain a comparison of the selfadjoint pair $(\lambda_NX,\lambda_NY) \ot h$ with the block diagonal selfadjoint pair $(\sqrt 2\Re a,\sqrt 2\Im a)$ of total error at most $2\sqrt 2\eta$, since $\|\Re z\|_1,\|\Im z\|_1 \leq \|z\|_1$. For the duplication problem we take $h = P$ and the target $u \ot b$, absorbing the flip from $b \ot P$ to $P \ot b$ into the unitary, and we obtain in the same way a comparison of $(\lambda_NX,\lambda_NY)$ with two copies of $\tfrac{1}{2}(\lambda_NX,\lambda_NY)$. By Proposition~\ref{prop:law} and Lemma~\ref{lem:Bsemi}, part 4, the masses $\|\lambda_NX\|_1$ and $\|\lambda_NY\|_1$ converge in probability to $\tfrac{B}{c_*L}$, so that they are bounded by $2$ with probability tending to one if $\tfrac{B}{c_*L} \leq \tfrac{3}{2}$. Then the source pair has mass at most $4$ and, if $\eta \leq 1$, the target pair has mass at most $4+2\sqrt 2 \leq 7$.

\emph{The two systems.} We may assume $\eta \leq 1$ since we seek a lower bound at most one. Let $(E_{\mathrm{in}},\mathcal Z_{\nu,\mathrm{in}})$ be the real system of the amplified source pair $(\lambda_NX,\lambda_NY) \ot h$ before conjugation, and $(F,\mathcal Y_\nu)$ that of the target. By Proposition~\ref{prop:windows}, part 2, for the real system, and since conjugation by $U$ conjugates the system,
\begin{equation}
\label{eq:omega1}
 \int_0^\infty\Big(\|FU-UE_{\mathrm{in}}\|_2^2+\sum_{\nu=1}^{17}\|\mathcal Y_\nu U-U\mathcal Z_{\nu,\mathrm{in}}\|_2^2\Big)\d s \leq \omega_1(\eta) ,
\end{equation}
where $\omega_1(\eta) \ov{\mathrm{def}}{=} \omega_7(2\sqrt 2\eta)^2 \to 0$ as $\eta \to 0$, and $\omega_1$ is nondecreasing by Proposition~\ref{prop:windows}.

\emph{Retained summands and target pieces.} Diagonalize $h$. For a positive eigenvalue $\lambda$ of $h$, counted with multiplicity, the corresponding summand of the source system at the scale $s$ is the system of $(\lambda_NX,\lambda_NY)$ at the scale $\tfrac{s}{\lambda}$. At the scale $s$ we retain the summands with $\tfrac{s}{\lambda} \in \mathcal G$, and we denote by $E_\lambda(s)$ the source window of such a summand, of rank $d(\tfrac{s}{\lambda})$. The kernel of $h$ contributes nothing. In the block case, we decompose $F(s)$ into the pieces $F_j(s)$ given by the blocks of $\ad$, which have rank at most $m \leq \tfrac{d}{2}$ on $\mathcal G$. In the duplication case, $h = P$ has the single positive eigenvalue $1$, and we take as pieces the windows of the two copies of $\tfrac{1}{2}(\lambda_NX,\lambda_NY)$, whose rank at the scale $s$ is $d'(s)$ since the system of $\tfrac{1}{2}(\lambda_NX,\lambda_NY)$ at the scale $s$ is that of $(\lambda_NX,\lambda_NY)$ at the scale $2s$. In the block case each piece has rank at most $m \leq \tfrac{1}{2}d(\tfrac{s}{\lambda}) \leq \tfrac{3}{5}d(\tfrac{s}{\lambda})$ for every retained summand, since $\tfrac{s}{\lambda} \in \mathcal G$ and $d \geq 2m$ at the scales of $\mathcal G$. In the duplication case the only retained eigenvalue is $\lambda = 1$, so that $s \in \mathcal G$, and each piece has rank $d'(s) < \tfrac{3}{5}d(s)$ by the matrix ratio of \eqref{eq:ratios} imposed in the definition of $\mathcal G_N$. Hence in both cases each piece has rank at most $\tfrac{3}{5}d(\tfrac{s}{\lambda})$ for every retained summand. The pieces reduce the target system and the summands reduce the source system.

\emph{The contradiction.} Put $V_{j\lambda}(s) \ov{\mathrm{def}}{=} F_j(s)UE_\lambda(s)$. Applying \eqref{eq:low} at the scale $\tfrac{s}{\lambda} \in \mathcal G$ to the restricted target observables on the range of $F_j(s)$, we obtain $\sum_{\nu=1}^{17}\|\mathcal Y_\nu V_{j\lambda}-V_{j\lambda}\mathcal Z_{\nu,\mathrm{in}}\|_2^2 \geq c_6\|V_{j\lambda}\|_2^2$. The error on the left-hand side is the compression $F_j(\mathcal Y_\nu U-U\mathcal Z_{\nu,\mathrm{in}})E_\lambda$ of the full error, since the pieces and the summands are reducing. These compressions are mutually orthogonal for the Hilbert--Schmidt inner product. Here and below, $j$ runs over the pieces and $\lambda$ over the retained positive eigenvalues of $h$, counted with multiplicity. Summing over $j$ and $\lambda$ and integrating, with \eqref{eq:omega1}, we obtain $c_6\int_0^\infty\sum_{j,\lambda}\|V_{j\lambda}\|_2^2\d s \leq \omega_1(\eta)$. On the other hand, for each retained $\lambda$ we have $\sum_j\|V_{j\lambda}\|_2^2 = \|FUE_\lambda\|_2^2 \geq \rank E_\lambda-\|(FU-UE_{\mathrm{in}})E_\lambda\|_2^2$, since $(1-F)UE_\lambda = (UE_{\mathrm{in}}-FU)E_\lambda$. Summing over the retained $\lambda$, integrating, using \eqref{eq:omega1}, the substitution $s = \lambda t$ and \eqref{eq:good}, we obtain
\[
 \int_0^\infty\sum_{j,\lambda}\|V_{j\lambda}\|_2^2\d s \geq \sum_{\lambda > 0}\lambda\int_{\mathcal G}d(t)\d t-\omega_1(\eta) \geq c_7-\omega_1(\eta) ,
\]
since the positive eigenvalues of $h$ sum to one. Hence $c_6(c_7-\omega_1(\eta)) \leq \omega_1(\eta)$. Choose an absolute $\eta_0 \in (0,1]$ with $\omega_1(\eta_0) < \tfrac{c_6c_7}{1+c_6}$. This argument holds simultaneously for all densities, partitions and unitaries chosen after the draw, on the event of probability tending to one where \eqref{eq:good} holds and the masses are bounded. Hence, on this event, every block comparison and every duplication comparison of $b$ has error at least $\eta_0$. This proves both Gaussian bounds with $\delta_1 \ov{\mathrm{def}}{=} \tfrac{\eta_0}{4}$.

\emph{Haar conjugates.} Finally, couple each GUE matrix with the matrix with prescribed spectrum by keeping its eigenvectors ordered by increasing eigenvalues and replacing its eigenvalues by the midpoint quantiles of the semicircle law. In this paragraph $q_1 \leq \cdots \leq q_N$ denote these midpoint quantiles and $\diag(q)$ the diagonal matrix with these entries. They are not related to the parameter $q$ of \eqref{eq:scale}. By unitary invariance and simplicity of the spectrum almost surely, the eigenvector matrix $V$ is Haar distributed modulo the diagonal unitaries and independent of the spectrum, and $V\diag(q)V^*$ depends only on the coset of $V$. Hence the coupled matrix is a Haar conjugate of the diagonal of quantiles, independently for the two colours, that is for the two matrices $X_1^0$ and $Y_1^0$. Let $T$ be one of the two GUE matrices $X_1^0,Y_1^0$, with eigenvalues $\mu_1(T) \leq \cdots \leq \mu_N(T)$, and let $\hat T$ be the coupled matrix, with the same ordered eigenbasis and with eigenvalues $q_1 \leq \cdots \leq q_N$, the midpoint quantiles of the standard semicircle law. Then $\|T-\hat T\|_1 = \sum_{j=1}^{N}|\mu_j(T)-q_j|$. The empirical spectral distribution of $T$ converges to the semicircle law almost surely by \cite[Theorem 4 p.~107]{MS17}, applied with the identity matrix as deterministic matrix, and $\|T\| \leq 20$ with probability tending to one by Lemma~\ref{lem:gaussian-norm}. Since the empirical distribution of the $q_j$ converges to the same law, the mean $\tfrac{1}{N}\sum_{j=1}^{N}|\mu_j(T)-q_j|$, which is the integral over $[0,1]$ of the absolute difference of the two empirical quantile functions, tends to zero in probability: these quantile functions take values in $[-20,20]$ with probability tending to one, and they converge almost everywhere on $(0,1)$ to the semicircle quantile function, which is continuous. More explicitly, after clipping the empirical quantiles to $[-20,20]$ the integrals tend to zero almost surely by dominated convergence. The clipped and original integrals coincide on $\{\|T\| \leq 20\}$, giving convergence in probability without any almost sure bound on $\|T\|$. With the weights of \eqref{eq:model}, the corresponding difference of the first matrix coefficients satisfies, in the ordinary trace norm,
\[
 \frac{\lambda_N\sqrt M}{\sqrt 2}\big\|D^{\frac{1}{2}}(T-\hat T)D^{\frac{1}{2}}\big\|_1
 \leq \frac{\lambda_N\sqrt M\|D\|}{\sqrt 2}\|T-\hat T\|_1
 = \frac{M^{\frac{3}{2}}\|D\|}{\sqrt 2c_*L}\cdot\frac{1}{N}\sum_{j=1}^{N}|\mu_j(T)-q_j| ,
\]
since $\lambda_N = \tfrac{M}{Nc_*L}$. At fixed cutoff the prefactor $\tfrac{M^{\frac{3}{2}}\|D\|}{\sqrt 2c_*L}$ is bounded independently of $N$ by $\tfrac{M^{\frac{3}{2}}}{\sqrt{2} c_*L\eps}$, since $\|D\| \leq \eps^{-1}$. It follows that the trace norm of the difference between $b$ and its Haar version tends to zero in probability, the two colours, that is the two matrices $X_1^0$ and $Y_1^0$, contributing separately. The function $\beta_m$ is $1$-Lipschitz for the trace norm, since only the source term of \eqref{eq:beta} moves. The duplication error $\mathrm{Dup}$ of \eqref{eq:D-duplication}, extended to unnormalized coefficients, is $2$-Lipschitz, since at a fixed unitary both the source $U(P\ot b)U^*$ and the target $u\ot b$ move by at most the trace norm of the change of $b$, the matrices $P$ and $u$ having trace norm one. Hence the assertions follow for the Haar version with this same $\delta_1$, using the Gaussian lower bound $\eta_0$, since the trace norm differences eventually lie below $\tfrac{\delta_1}{4}$ with probability tending to one. No such transfer is claimed at $\eps = \tfrac{1}{N}$.
\end{proof}

\begin{proof}[of the second assertion of Theorem~\ref{thm:phase}]
Let $\delta_1$ and $\eps_1$ be given by Theorem~\ref{thm:random}. Suppose that $\mathrm{Dup}(b_1) < \tfrac{\delta_1}{2}$ for some $\eps \in (0,\eps_1)$. Recall from the choice of $\eps_1$ in Subsection~\ref{sec:fixed}, made before the proof of Theorem~\ref{thm:random}, that $\tfrac{B}{c_*L} \leq \tfrac{3}{2}$. Choose a unitary $U$ with $\|U(P\ot b_1)U^*-u\ot b_1\|_1 < \tfrac{\delta_1}{2}$. By Lemma~\ref{lem:transfer}, applied with $\theta \ov{\mathrm{def}}{=} \tfrac{\delta_1}{2}-\|U(P\ot b_1)U^*-u\ot b_1\|_1 > 0$, with probability tending to one as $N \to \infty$ there is a unitary $U_N$ such that the duplication error of $\tfrac{M}{NB}H_1$ is at most $\theta+\|U(P\ot b_1)U^*-u\ot b_1\|_1 = \tfrac{\delta_1}{2}$. Since $b = \lambda_NH_1 = \tfrac{B}{c_*L}\cdot\tfrac{M}{NB}H_1$ and the duplication error is homogeneous of degree one, the duplication error of $b$ for $U_N$ is at most $\tfrac{3}{2}\cdot\tfrac{\delta_1}{2} = \tfrac{3\delta_1}{4} < \delta_1$. This contradicts Theorem~\ref{thm:random}. Hence $\mathrm{Dup}(b_1) \geq \tfrac{\delta_1}{2}$ for all $\eps \in (0,\eps_1)$, and $\liminf_{\eps \to 0}\mathrm{Dup}(b_1) > 0$. The assertion for $k_0$ coefficients follows by considering the first one.
\end{proof}

\begin{remark}
\label{rem:trajectories}
\normalfont
Let $m \geq 1$ be a fixed old size and let $c \in \M_m$ be an old matrix. For any density $g \in \M_{r'}$ with eigenvalues $g_1,\ldots,g_{r'}$, the matrix $c \ot g$ is unitarily conjugate to $\bigoplus_{k=1}^{r'}g_kc$, which is block diagonal with blocks of size $m$. Hence, writing $d(b,c) \ov{\mathrm{def}}{=} d((b),(c))$ for the tuples $(b)$ and $(c)$ of length one, we have $d(b,c) \geq \beta_m(b)$ in the notation of \eqref{eq:catalytic-distance} and \eqref{eq:beta}, since the unitary which conjugates $c \ot g$ to this block diagonal matrix can be absorbed into the unitary $U$ of \eqref{eq:catalytic-distance}. Thus \eqref{eq:random} excludes a small global catalytic error, that is a small catalytic distance from $b$ to any matrix of size $m$, even for an old coefficient $c$ chosen after the draw. Summability of successive distances would imply bounded masses, since $|\|b\|_1-\|c\|_1| \leq d(b,c)$ by trace norm invariance under the allowed amplifications and conjugations. Along a sequence of realizations with a common eventual lower bound for each fixed $m$, Proposition~\ref{prop:compact} excludes summable successive catalytic distances already for this coefficient. Such sequences can be obtained almost surely by imposing the bounds for $m \leq j$ with failure probability at most $2^{-j}$ at stage $j$, by the Borel--Cantelli lemma. For the Gaussian comparison model one can jointly impose convergence on increasingly many pencils by the iterated limit of Proposition~\ref{prop:law}, and then apply Proposition~\ref{prop:test}. The probability estimates for blocks alone would not ensure (G).
\end{remark}



\section{Freedom of the deterministic model}
\label{sec:choice}

The one-coordinate obstruction of Theorem~\ref{thm:random} concerns random eigenvectors in the iterated regime, where $N \to \infty$ at a fixed small cutoff. The following construction shows that, on the diagonal $\eps = \tfrac{1}{N}$, deterministic eigenvectors with exactly prescribed spectra can approximate any tuple. It explains why we do not rely on a one-coordinate argument for deterministic sequences. The two regimes differ. At a fixed cutoff the entries of $\lambda_N\sqrt{M}D^{\frac{1}{2}}SD^{\frac{1}{2}}$, for any matrix $S$ of norm at most $2$, are at most $\tfrac{2\lambda_N\sqrt{M}}{\eps} = \tfrac{2M^{\frac{3}{2}}}{\eps Nc_*L}$ in modulus, since $\|D\| \leq \eps^{-1}$, so that they are $O_\eps(\tfrac{1}{N})$ and the construction below is not available there. We do not know whether the conclusion of Theorem~\ref{thm:random} holds on the diagonal $\eps = \tfrac{1}{N}$ for Haar eigenvectors.

\begin{prop}
\label{prop:exact}
Let $p,m \geq 1$ and let $\cdt = (c_1,\ldots,c_p)$ be a tuple of matrices of $\M_m$. For $\eps = \tfrac{1}{N}$ let $D$ be the matrix \eqref{eq:D} and put
\[
 f_N \ov{\mathrm{def}}{=} \frac{M^{\frac{3}{2}}}{\sqrt 2Nc_*L} .
\]
For any $N$ large enough there exist selfadjoint matrices $S_1,\ldots,S_{2p} \in \M_N$, each with spectrum exactly the midpoint quantiles of the standard semicircle law, such that the matrices $b_i \ov{\mathrm{def}}{=} f_ND^{\frac{1}{2}}(S_{2i-1}+\i S_{2i})D^{\frac{1}{2}}$ satisfy
\[
 \sum_{i=1}^{p}\big\|b_i-(0_{N-m} \oplus c_i)\big\|_1 = O\Big(\frac{1}{\log N}\Big) ,
\]
the constant depending on $\cdt$. The size $N$ can be chosen in any prescribed infinite set of integers.
\end{prop}

Note that $f_N = \tfrac{\lambda_N\sqrt M}{\sqrt 2}$, so that $b_i$ has the form of the coefficients \eqref{eq:model} with $G_i$ replaced by $\tfrac{1}{\sqrt 2}(S_{2i-1}+\i S_{2i})$.

\begin{proof}
With $\eps = \tfrac{1}{N}$ we have $L = \log N$ and $M = \tfrac{3}{2}(N^{\frac{2}{3}}-N^{-\frac{2}{3}})$, so that $f_N \asymp \tfrac{1}{\log N}$. By \eqref{eq:D}, we have $D_{jj} \leq \tfrac{C}{N}$ for $j \leq \tfrac{N}{2}$. For $1 \leq l \leq \lceil\tfrac{N}{2}\rceil$, the bracket in \eqref{eq:D} for $j = N+1-l$ equals $N^{-\frac{2}{3}}+\tfrac{2l-1}{2N}(N^{\frac{2}{3}}-N^{-\frac{2}{3}})$, which is comparable to $lN^{-\frac{1}{3}}$, so that $D_{N+1-l,N+1-l} \asymp N^{\frac{1}{2}}l^{-\frac{3}{2}}$.

We place the prescribed tuple on the last $m$ positions $\mathcal T \ov{\mathrm{def}}{=} \{N-m+1,\ldots,N\}$, and we write $D_{\mathcal T}$ for the corresponding diagonal block of $D$, so that $\|D_{\mathcal T}^{-1}\| \leq Cm^{\frac{3}{2}}N^{-\frac{1}{2}}$. Write $c_i = R_i+\i J_i$ with selfadjoint $R_i,J_i$. Let $\Theta$ be one of the matrices $R_i$ or $J_i$, and let $S$ be the corresponding matrix $S_{2i-1}$ or $S_{2i}$. We construct $S$ such that its block on $\mathcal T$ is
\[
 H \ov{\mathrm{def}}{=} f_N^{-1}D_{\mathcal T}^{-\frac{1}{2}}\Theta D_{\mathcal T}^{-\frac{1}{2}} ,
\]
which satisfies $\|H\| \leq Cm^{\frac{3}{2}}\|\Theta\|\tfrac{\log N}{\sqrt N}$. For $N$ large, $\|H\|$ is smaller than the $m$ largest positive midpoint quantiles of the semicircle law, which tend to $2$. Let $(\xi_1,\ldots,\xi_m)$ be an orthonormal eigenbasis of $H$ in $\Cbb^{\mathcal T}$ with eigenvalues $h_1,\ldots,h_m$, and let $s_1,\ldots,s_m$ be the $m$ largest positive quantiles. For $1 \leq \alpha \leq m$ we use the plane spanned by $\xi_\alpha$ and the basis vector $e_\alpha$ of the position $\alpha \in \{1,\ldots,m\}$, and on this plane the block
\[
 \begin{bmatrix}
 h_\alpha & \sqrt{s_\alpha^2-h_\alpha^2} \\
 \sqrt{s_\alpha^2-h_\alpha^2} & -h_\alpha
 \end{bmatrix} ,
\]
which has trace zero and determinant $-s_\alpha^2$, hence the eigenvalues $s_\alpha$ and $-s_\alpha$. The symmetric list of quantiles contains $-s_\alpha$. For $m < l \leq \lfloor\tfrac{N}{2}\rfloor$ we use on the plane spanned by $e_l$ and $e_{N+1-l}$ the block $\begin{bmatrix} 0 & s \\ s & 0\end{bmatrix}$ with eigenvalues $\pm s$, where $s$ runs over the remaining positive quantiles. If $N$ is odd, the middle position receives the middle quantile $0$. Then $S$ is selfadjoint, its spectrum is the list of midpoint quantiles, and its block on $\mathcal T$ is $H$. Consequently, the block of $f_ND^{\frac{1}{2}}SD^{\frac{1}{2}}$ on $\mathcal T$ is $\Theta$.

We estimate the other entries of $f_ND^{\frac{1}{2}}SD^{\frac{1}{2}}$. Let $P_{\mathcal T}$ be the orthogonal projection onto $\Cbb^{\mathcal T}$, let $P_0$ be the orthogonal projection onto the span of $e_1,\ldots,e_m$, and let $D_0 \ov{\mathrm{def}}{=} P_0DP_0$. The cross block
\[
 P_{\mathcal T}SP_0 = \sum_{\alpha=1}^{m}(s_\alpha^2-h_\alpha^2)^{\frac{1}{2}}\xi_\alpha e_\alpha^*
\]
has rank at most $m$ and norm at most $2$. The weighted cross block $f_ND_{\mathcal T}^{\frac{1}{2}}(P_{\mathcal T}SP_0)D_0^{\frac{1}{2}}$ need not be diagonal in the vectors $\xi_\alpha$, since $D_{\mathcal T}$ need not preserve them, but its rank is at most $m$. Hence its trace norm is at most $m$ times its operator norm, that is at most $2mf_N\|D_{\mathcal T}\|^{\frac{1}{2}}\max_{1 \leq \alpha \leq m}D_{\alpha\alpha}^{\frac{1}{2}} \leq Cmf_NN^{\frac{1}{4}}N^{-\frac{1}{2}}$, since $\|D_{\mathcal T}\| \leq CN^{\frac{1}{2}}$ and $D_{\alpha\alpha} \leq \tfrac{C}{N}$ for $\alpha \leq m \leq \tfrac{N}{2}$. The adjoint block $P_0SP_{\mathcal T}$ gives the same bound. The block $P_0SP_0 = \diag(-h_1,\ldots,-h_m)$ gives the diagonal entries $-f_Nh_\alpha D_{\alpha\alpha}$, which are at most $Cf_NN^{-1}$ in modulus. These three terms have trace norm at most $Cmf_N(N^{-\frac{1}{4}}+N^{-1})$. The entries of the block on $\{l,N+1-l\}$ are at most $2f_ND_{ll}^{\frac{1}{2}}D_{N+1-l,N+1-l}^{\frac{1}{2}} \leq Cf_NN^{-\frac{1}{2}}N^{\frac{1}{4}}l^{-\frac{3}{4}}$. Summing the trace norms of these $2 \times 2$ blocks, we obtain at most
\[
 Cf_NN^{-\frac{1}{4}}\sum_{l=1}^{\lfloor\frac{N}{2}\rfloor}l^{-\frac{3}{4}} \leq 4Cf_NN^{-\frac{1}{4}}\Big(\frac{N}{2}\Big)^{\frac{1}{4}} \leq C'f_N .
\]
Hence $\|f_ND^{\frac{1}{2}}SD^{\frac{1}{2}}-(0 \oplus \Theta)\|_1 = O(f_N)$. Since $b_i-(0 \oplus c_i)$ is the sum of the errors for $R_i$ and for $\i J_i$, all the errors tend to zero at the rate $O(f_N) = O(\tfrac{1}{\log N})$, on the same placement of the prescribed tuple. The size $N$ is chosen after the tuple, in any prescribed infinite set.
\end{proof}

The rate $O(f_N)$ is the exact order of this construction. Indeed, let $N > 2m$ be large enough, as in the proof. The positions $l$ and $N+1-l$ with $m < l \leq \lfloor\tfrac{N}{2}\rfloor$, and the middle position if $N$ is odd, lie outside $\mathcal T \cup \{1,\ldots,m\}$. Hence the matrices $S_{2i-1}$ and $S_{2i}$, the diagonal matrix $D$, and therefore the error $b_i-(0_{N-m} \oplus c_i)$, are block diagonal for the decomposition of $\Cbb^N$ into $\Cbb^{\mathcal T} \oplus \mathrm{span}(e_1,\ldots,e_m)$, the planes $\mathrm{span}(e_l,e_{N+1-l})$, $m < l \leq \lfloor\tfrac{N}{2}\rfloor$, and the middle position if $N$ is odd. If $s_l$ and $s'_l$ are the quantiles placed on the plane of index $l$ for $S_{2i-1}$ and $S_{2i}$, the block of the error on this plane is
\[
 f_N(s_l+\i s'_l)\big(D_{ll}D_{N+1-l,N+1-l}\big)^{\frac{1}{2}}\begin{bmatrix} 0 & 1 \\ 1 & 0\end{bmatrix} ,
\]
whose trace norm is $2f_N|s_l+\i s'_l|(D_{ll}D_{N+1-l,N+1-l})^{\frac{1}{2}} \geq 2f_Ns_l(D_{ll}D_{N+1-l,N+1-l})^{\frac{1}{2}}$, since $s_l,s'_l \geq 0$. The trace norm of a block diagonal matrix is the sum of the trace norms of its blocks. Moreover $D \geq \tfrac{1}{N}I_N$, since $\eps I_N \leq D$ with $\eps = \tfrac{1}{N}$. For $1 \leq l \leq \tfrac{N}{2}$ the bracket computed in the proof for $j = N+1-l$ is at most $N^{-\frac{2}{3}}+lN^{-\frac{1}{3}} \leq 2lN^{-\frac{1}{3}}$, so that $D_{N+1-l,N+1-l} \geq 2^{-\frac{3}{2}}N^{\frac{1}{2}}l^{-\frac{3}{2}} \geq N^{-1}$, in accordance with $D \geq \tfrac{1}{N}I_N$. Hence $(D_{ll}D_{N+1-l,N+1-l})^{\frac{1}{2}} \geq \tfrac{1}{N}$ for $m < l \leq \lfloor\tfrac{N}{2}\rfloor$, and we obtain
\[
 \big\|b_i-(0_{N-m} \oplus c_i)\big\|_1 \geq 2f_N\cdot\frac{1}{N}\sum_{m < l \leq \lfloor\frac{N}{2}\rfloor}s_l .
\]
The numbers $s_l$, $m < l \leq \lfloor\tfrac{N}{2}\rfloor$, are the positive midpoint quantiles of the standard semicircle law $\mu_{\mathrm{sc}}$, of density $\tfrac{1}{2\pi}\sqrt{4-x^2}$ on $[-2,2]$, except the $m$ largest ones, which are at most $2$. The empirical distribution of the midpoint quantiles converges weakly to $\mu_{\mathrm{sc}}$, and the function $x \mapsto \max(x,0)$ is bounded and continuous on $[-2,2]$. Hence $\tfrac{1}{N}$ times the sum of all the positive midpoint quantiles tends to $\int_0^2x\d\mu_{\mathrm{sc}}(x) = \tfrac{1}{2\pi}\int_0^2x\sqrt{4-x^2}\d x = \tfrac{4}{3\pi}$, and the $m$ omitted quantiles contribute at most $\tfrac{2m}{N}$ to it. Thus the last mean tends to $\tfrac{4}{3\pi}$, and $\|b_i-(0_{N-m} \oplus c_i)\|_1 \geq \tfrac{4}{3\pi}f_N$ for $N$ large enough, with a constant independent of the tuple $\cdt$. Since $f_N \asymp \tfrac{1}{\log N}$, the rate $O(\tfrac{1}{\log N})$ of Proposition~\ref{prop:exact} cannot be improved for this construction.

One may prescribe a summable approximation error along a sequence by fixing each tuple before choosing its larger size. The matrix norm perturbation on any fixed unit ball is bounded by the mass of the errors, and the successive distances increase by at most the two adjacent errors. Here zero padding has zero catalytic cost by taking rank-one auxiliary densities of the two opposite sizes and matching the occupied coordinates. Nevertheless Corollary~\ref{cor:chain} excludes simultaneous preservation of (G) and summability. Thus, on the diagonal $\eps = \tfrac{1}{N}$, exceptional eigenvectors bring the coefficients arbitrarily close to any prescribed tuple, in particular to block diagonal ones, but they cannot solve the common transport problem for the operator Hilbert plane.



\section{Approximate recovery through small blocks and injective von Neumann algebras}
\label{sec:recovery}

In this section we prove Theorem~\ref{thm:main} for arbitrary injective von Neumann algebras. The proof goes through a statement of quantum information theory, which is the main application of the spectral gap of Theorem~\ref{thm:gap}. Consider a sequence $(\bd^{(j)})_{j \geq 1}$ of pairs of matrices satisfying (G), that is a sequence of matrix models of $\OH_2$. Suppose that a sender holds one of the two coefficients $b_1^{(j)},b_2^{(j)}$, encodes it by a channel into a memory consisting of a classical register with finitely many values and, for each value of the register, a quantum register of dimension at most $m$, and that a receiver decodes the memory by a second channel, without being told which coefficient was supplied. Theorem~\ref{thm:qrate} below shows that the total recovery error in trace norm stays above a universal constant $\epsi_0 > 0$, asymptotically along the sequence, for every fixed bound $m$ on the size of the quantum registers and whatever the number of values of the classical register. No distributional assumption on the pairs is made. In words, no channel through a quantum memory of bounded size, even assisted by an arbitrarily large classical memory, approximately recovers the matrix models of the operator Hilbert plane.

The proof combines three ingredients. The first one is a grouping lemma, which reduces arbitrary classical registers to a single matrix algebra of a size depending only on $m$, on the number of states to be recovered and on the tolerated error (Lemma~\ref{lem:qmerge}). The second one is a quantitative and dimension-free version, at the level of Kraus operators, of Petz's characterization of the channels which preserve two states (Lemma~\ref{lem:qmod}). It shows that the Kraus operators of a channel which nearly preserves two positive matrices approximately match the changes of scale in the weighted sense specified below. After a smooth filtering of the Kraus operators in the logarithm of the ratio of scales, we obtain operators which nearly intertwine the systems of Section~\ref{sec:words} at two related scales (Lemma~\ref{lem:qshift}). The third ingredient is a cutoff on the output of the channel which, combined with an operator bound on the Choi matrix of a composite through $\M_D$, costs a factor of order $D^2$ for a memory of dimension $D$, one factor $D$ coming from each of these two steps. It produces a state on the product corner fields of Section~\ref{sec:gap} which gives a small value to the intertwining operator $\specgap$ and which is bounded above, on the positive product corner fields, by $C_*D^2$ times the normalized product trace, where the constant $C_*$ depends neither on $D$ nor on the size of the matrices, see \eqref{eq:qdom} (Proposition~\ref{prop:qmoment}). A high moment then contradicts Theorem~\ref{thm:gap}. Finally, the characterization of injectivity by semidiscreteness turns a complete isometry of $\OH_2$ into the predual of an injective von Neumann algebra into a sequence satisfying (G) which, for each fixed positive tolerance, can eventually be recovered within that tolerance through one matrix algebra of size depending on the tolerance (Subsection~\ref{subsec:injective}).

The consequences of these results for the compression of finite families of quantum states, in particular for the eight states obtained by normalizing the positive and negative parts of the real and imaginary parts of $b_1^{(j)}$ and $b_2^{(j)}$, are developed in the companion paper \cite{ArhD}. The stability of catalytic transport of finite families of states is treated in \cite{ArhC}. The present section uses neither of these papers.

\subsection{Channels and memories with a classical register}
\label{subsec:channels}

Let $\cal{M}$ and $\cal{N}$ be von Neumann algebras. A channel $\Phi \co \cal{M}_* \to \cal{N}_*$ is the preadjoint of a normal unital completely positive map $\Phi^\dagger \co \cal{N} \to \cal{M}$, that is $\Phi(\omega) \ov{\mathrm{def}}{=} \omega \circ \Phi^\dagger$ for $\omega \in \cal{M}_*$. A channel maps normal states to normal states, and it is a complete contraction, since $\Phi^\dagger$ is a unital completely positive map, hence a complete contraction \cite[Lemma 5.1.1 p.~78]{ER}, and since the operator space structure of the predual is induced by the dual. In particular $\|\Phi(\omega)\| \leq \|\omega\|$ for any $\omega \in \cal{M}_*$, and $\|\Phi(\omega)\| = \omega(1)$ for a positive $\omega$, since $\Phi(\omega)$ is positive with $\Phi(\omega)(1) = \omega(\Phi^\dagger(1)) = \omega(1)$. A composite of channels is a channel.

For matrix algebras we use the trace pairing: a matrix $b \in \M_n$ represents the functional $z \mapsto \Tr(bz)$ on $\M_n$, and the norm of $(\M_n)_*$ is the trace norm $\|\cdot\|_1$. A channel $\Phi \co (\M_n)_* \to (\M_{n'})_*$ is then a linear map $\M_n \to \M_{n'}$, characterized by $\Tr(\Phi(b)z) = \Tr(b\Phi^\dagger(z))$ for $b \in \M_n$ and $z \in \M_{n'}$. It is completely positive and trace preserving. Conversely, every completely positive trace preserving linear map $\Phi \co \M_n \to \M_{n'}$ is a channel, its adjoint for the trace pairing being unital and completely positive. We use the following description by Kraus operators. Let $(e_a)_{1 \leq a \leq n}$ be the canonical basis of $\Cbb^n$ and $e_{ab} \ov{\mathrm{def}}{=} e_ae_b^*$. The Choi matrix $\sum_{a,b=1}^{n}e_{ab} \ot \Phi(e_{ab}) \in \M_n \ot \M_{n'}$ is positive, being the image under $\Id_{\M_n} \ot \Phi$ of the positive matrix $\sum_{a,b=1}^{n}e_{ab} \ot e_{ab} = \zeta\zeta^*$, where $\zeta \ov{\mathrm{def}}{=} \sum_{a=1}^{n}e_a \ot e_a$. Write it as a finite sum $\sum_{l \in \Lambda}\xi_l\xi_l^*$ of rank one positive matrices, by the spectral theorem, and write $\xi_l = \sum_{a=1}^{n}e_a \ot k_{l,a}$ with $k_{l,a} \in \Cbb^{n'}$. Let $K_l \in \M_{n',n}$ be the matrix whose $a$-th column is $k_{l,a}$, that is $K_le_a = k_{l,a}$. Comparing the $(a,b)$ blocks, we obtain $\Phi(e_{ab}) = \sum_{l \in \Lambda}k_{l,a}k_{l,b}^* = \sum_{l \in \Lambda}K_le_{ab}K_l^*$, hence by linearity
\begin{equation}
\label{eq:kraus}
 \Phi(z) = \sum_{l \in \Lambda}K_lzK_l^* ,\quad \Phi^\dagger(x) = \sum_{l \in \Lambda}K_l^*xK_l ,\quad \sum_{l \in \Lambda}K_l^*K_l = I_n ,
\end{equation}
for $z \in \M_n$ and $x \in \M_{n'}$. The last identity follows from $\Tr(\Phi(e_{ab})) = \Tr(e_{ab}) = \delta_{ab}$, which reads $\sum_{l}k_{l,b}^*k_{l,a} = \delta_{ab}$, and the formula for $\Phi^\dagger$ follows from the trace property. A finite family $(K_l)_{l \in \Lambda}$ satisfying \eqref{eq:kraus} is called a Kraus family of $\Phi$. The spectral decomposition of the Choi matrix gives a choice with $\card\Lambda \leq nn'$, since this matrix acts on a space of dimension $nn'$. This restriction is unnecessary in what follows. In fact, replacing any nonzero $K_l$ by $q$ copies of $q^{-\frac{1}{2}}K_l$ leaves both sums in \eqref{eq:kraus} unchanged for any integer $q \geq 1$, so there is no such bound for an arbitrary Kraus family.

A memory algebra is a finite direct sum $\cal{B} = \bigoplus_{\ell=1}^{N}\M_{d_\ell}$ of matrix algebras, with integers $N \geq 1$ and $d_\ell \geq 1$. Its predual is identified with $\bigoplus_{\ell=1}^{N}\M_{d_\ell}$ through the pairing $((y_\ell)_\ell,(x_\ell)_\ell) \mapsto \sum_{\ell=1}^{N}\Tr(y_\ell x_\ell)$, and its norm is $\|(y_\ell)_\ell\| = \sum_{\ell=1}^{N}\|y_\ell\|_1$. The index $\ell$ is interpreted as the value of a classical register with $N$ possible values, and $\M_{d_\ell}$ as a quantum register used when the classical register takes the value $\ell$. We say that $\cal{B}$ has blocks of size at most $m$ if $d_\ell \leq m$ for $1 \leq \ell \leq N$. Only the sizes $d_\ell$ are restricted, and the number $N$ of values of the classical register is arbitrary. A matrix algebra $\M_D$ is a memory algebra with one block of size $D$.

For a von Neumann algebra $\cal{M}$, a memory algebra $\cal{B}$ and channels $\Gamma \co \cal{M}_* \to \cal{B}_*$ and $\Psi \co \cal{B}_* \to \cal{M}_*$, the composite $\Psi\Gamma$ is called a composite through $\cal{B}$. For $1 \leq \ell \leq N$ let $\iota_\ell \co (\M_{d_\ell})_* \to \cal{B}_*$ be the inclusion as the $\ell$-th summand. It is the preadjoint of the coordinate map $\pi_\ell \co \cal{B} \to \M_{d_\ell}$, which is a unital $*$-homomorphism, so that $\iota_\ell$ is a channel. Hence $\Psi_\ell \ov{\mathrm{def}}{=} \Psi\iota_\ell$ is a channel, and $\Psi((y_\ell)_\ell) = \sum_{\ell=1}^{N}\Psi_\ell(y_\ell)$.

For an integer $D \geq 1$ and a pair $\bd = (b_1,b_2)$ of $n \times n$ matrices we put
\begin{equation}
\label{eq:rhoD}
 \varrho_D(\bd) \ov{\mathrm{def}}{=} \inf_{\Phi}\sum_{i=1}^{2}\big\|\Phi(b_i)-b_i\big\|_1 ,
\end{equation}
where the infimum runs over the composites $\Phi = \Psi\Gamma$ of channels $\Gamma \co (\M_n)_* \to (\M_D)_*$ and $\Psi \co (\M_D)_* \to (\M_n)_*$. For an integer $m \geq 1$ we put
\begin{equation}
\label{eq:rhohyb}
 \varrho^{\mathrm{hyb}}_m(\bd) \ov{\mathrm{def}}{=} \inf_{\Phi}\sum_{i=1}^{2}\big\|\Phi(b_i)-b_i\big\|_1 ,
\end{equation}
where the infimum runs over the composites $\Phi$ through memory algebras with blocks of size at most $m$, with an arbitrary number of blocks. Taking one block, we obtain $\varrho^{\mathrm{hyb}}_m(\bd) \leq \varrho_m(\bd)$. The coefficients $b_i$ need not be positive, and the channels are not told which coefficient they act on: the same composite $\Phi$ is used for $b_1$ and $b_2$.

The next lemma replaces a classical register by a single matrix algebra whose size depends only on the size of the blocks, on the number of states and on the tolerated error. A grouping argument of this kind, for states given by a Koashi--Imoto decomposition and for the error averaged over a classical label, is contained in the proof of \cite[Theorem 22 pp.~18--19]{WCDHW}. We give a direct proof for the maximum of the errors over a finite list of states. The same statement, with additional information on the intermediate direct sums, is proved in the companion paper \cite[Lemma~3.5]{ArhD}; we include the proof to keep the present paper self-contained.

\begin{lemma}
\label{lem:qmerge}
Let $k,m \geq 1$ be integers, let $\eta > 0$ and put
\begin{equation}
\label{eq:qnet}
 D \ov{\mathrm{def}}{=} m\bigg\lceil\Big(1+\frac{4k}{\eta}\Big)^{km^2}\bigg\rceil .
\end{equation}
Let $\cal{M}$ be a von Neumann algebra and let $\omega_1,\ldots,\omega_k$ be normal states on $\cal{M}$. Let $\cal{B} = \bigoplus_{\ell=1}^{N}\M_{d_\ell}$ be a memory algebra with blocks of size at most $m$, and let $\Gamma \co \cal{M}_* \to \cal{B}_*$ and $\Psi \co \cal{B}_* \to \cal{M}_*$ be channels. Then there exist channels $\Gamma' \co \cal{M}_* \to (\M_D)_*$ and $\Psi' \co (\M_D)_* \to \cal{M}_*$ such that
\begin{equation}
\label{eq:qnet-outputs}
 \big\|\Psi'\Gamma'(\omega_i)-\Psi\Gamma(\omega_i)\big\| \leq \eta ,\quad 1 \leq i \leq k .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: blocks of equal size.} We first reduce to the case $d_\ell = m$ for all $\ell$. Let $d \leq m$, let $V \co \Cbb^d \to \Cbb^m$ be an isometry and let $\sigma_0 \in \M_d$ be a density. The maps $\alpha \co \M_d \to \M_m$, $y \mapsto VyV^*$, and $\beta \co \M_m \to \M_d$, $y \mapsto V^*yV+\Tr((I_m-VV^*)y)\sigma_0$, are completely positive and trace preserving, hence channels, and $\beta\alpha = \Id$, since $V^*V = I_d$ and $(I_m-VV^*)V = 0$. Applying $\alpha$ on each block after $\Gamma$ and $\beta$ on each block before $\Psi$, we replace $\cal{B}$ by $\bigoplus_{\ell=1}^{N}\M_m$ without changing the composite $\Psi\Gamma$. We assume from now on that $d_\ell = m$ for $1 \leq \ell \leq N$.

\emph{Step 2: the normalized outputs.} For $1 \leq i \leq k$ write $\Gamma(\omega_i) = (\sigma_{i,\ell})_{1 \leq \ell \leq N}$, where $\sigma_{i,\ell} \in \M_m$ is positive and $\sum_{\ell=1}^{N}\Tr(\sigma_{i,\ell}) = 1$, since $\Gamma(\omega_i)$ is a state of $\cal{B}$. Put $w_\ell \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_{i=1}^{k}\Tr(\sigma_{i,\ell})$, so that $w_\ell \geq 0$ and $\sum_{\ell=1}^{N}w_\ell = 1$. Let $\Lambda_+ \ov{\mathrm{def}}{=} \{\ell : w_\ell > 0\}$, which is nonempty. If $w_\ell = 0$, then $\sigma_{i,\ell} = 0$ for every $i$, since the $\sigma_{i,\ell}$ are positive. For $\ell \in \Lambda_+$ and $1 \leq i \leq k$ put $a_{i,\ell} \ov{\mathrm{def}}{=} w_\ell^{-1}\sigma_{i,\ell}$, and $\ad_\ell \ov{\mathrm{def}}{=} (a_{1,\ell},\ldots,a_{k,\ell})$. Then $\|a_{i,\ell}\|_1 = w_\ell^{-1}\Tr(\sigma_{i,\ell}) \leq k$. Thus the $k$-tuples $\ad_\ell$ belong to the closed ball of radius $k$ of the real vector space $\mathcal S$ of $k$-tuples of selfadjoint $m \times m$ matrices, normed by $\|(y_1,\ldots,y_k)\| \ov{\mathrm{def}}{=} \max_{1 \leq i \leq k}\|y_i\|_1$. This space has real dimension $km^2$.

\emph{Step 3: grouping.} Let $\mathcal P \subset \{\ad_\ell : \ell \in \Lambda_+\}$ be a maximal subset whose points have pairwise distances strictly greater than $\tfrac{\eta}{2}$. It exists, since the set of the tuples $\ad_\ell$ is finite. The open balls of radius $\tfrac{\eta}{4}$ centered at the points of $\mathcal P$ are pairwise disjoint and contained in the ball of radius $k+\tfrac{\eta}{4}$. Comparing the Lebesgue measures of these balls in $\mathcal S \simeq \R^{km^2}$, we obtain $\card\mathcal P \leq (1+\tfrac{4k}{\eta})^{km^2}$. By maximality, every $\ad_\ell$, $\ell \in \Lambda_+$, is at distance at most $\tfrac{\eta}{2}$ from some point of $\mathcal P$. Fix an enumeration of $\mathcal P$, and assign to each $\ell \in \Lambda_+$ the first point of $\mathcal P$ at distance at most $\tfrac{\eta}{2}$ from $\ad_\ell$. This defines a partition of $\Lambda_+$ into at most $\card\mathcal P$ nonempty classes $\mathfrak c$, and any two tuples $\ad_\ell,\ad_{\ell'}$ with $\ell,\ell'$ in the same class satisfy $\|a_{i,\ell}-a_{i,\ell'}\|_1 \leq \eta$ for $1 \leq i \leq k$. We add the indices $\ell \notin \Lambda_+$ to the first class. For a class $\mathfrak c$ put $w_{\mathfrak c} \ov{\mathrm{def}}{=} \sum_{\ell \in \mathfrak c}w_\ell > 0$.

Let $\cal{B}' \ov{\mathrm{def}}{=} \bigoplus_{\mathfrak c}\M_m$, with one block for each class. Define $\Gamma'' \co \cal{B}_* \to \cal{B}'_*$ by $\Gamma''((y_\ell)_\ell) \ov{\mathrm{def}}{=} (\sum_{\ell \in \mathfrak c}y_\ell)_{\mathfrak c}$. It is the preadjoint of the unital $*$-homomorphism $\cal{B}' \to \cal{B}$, $(x_{\mathfrak c})_{\mathfrak c} \mapsto (x_{\mathfrak c(\ell)})_\ell$, where $\mathfrak c(\ell)$ is the class of $\ell$, hence a channel. Define $\Psi'' \co \cal{B}'_* \to \cal{M}_*$ by
\[
 \Psi''\big((y_{\mathfrak c})_{\mathfrak c}\big) \ov{\mathrm{def}}{=} \sum_{\mathfrak c}\sum_{\ell \in \mathfrak c \cap \Lambda_+}\frac{w_\ell}{w_{\mathfrak c}}\Psi_\ell(y_{\mathfrak c}) .
\]
On each block it is a convex combination of the channels $\Psi_\ell$, hence $\Psi''$ is a channel: its adjoint is $x \mapsto (\sum_{\ell \in \mathfrak c \cap \Lambda_+}\tfrac{w_\ell}{w_{\mathfrak c}}\Psi_\ell^\dagger(x))_{\mathfrak c}$, which is normal, unital and completely positive. Let $1 \leq i \leq k$. Since $\sigma_{i,\ell} = 0$ for $\ell \notin \Lambda_+$, we have
\[
 \Psi\Gamma(\omega_i) = \sum_{\ell \in \Lambda_+}\Psi_\ell(\sigma_{i,\ell}) = \sum_{\mathfrak c}\sum_{\ell \in \mathfrak c \cap \Lambda_+}w_\ell\Psi_\ell(a_{i,\ell}) ,
 \quad
 \Psi''\Gamma''\Gamma(\omega_i) = \sum_{\mathfrak c}\sum_{\ell \in \mathfrak c \cap \Lambda_+}w_\ell\Psi_\ell(\bar a_{i,\mathfrak c}) ,
\]
where $\bar a_{i,\mathfrak c} \ov{\mathrm{def}}{=} w_{\mathfrak c}^{-1}\sum_{\ell' \in \mathfrak c}\sigma_{i,\ell'} = \sum_{\ell' \in \mathfrak c \cap \Lambda_+}\tfrac{w_{\ell'}}{w_{\mathfrak c}}a_{i,\ell'}$ is a convex combination of the matrices $a_{i,\ell'}$, $\ell' \in \mathfrak c \cap \Lambda_+$. For $\ell \in \mathfrak c \cap \Lambda_+$ the convexity of the trace norm gives $\|\bar a_{i,\mathfrak c}-a_{i,\ell}\|_1 \leq \max_{\ell' \in \mathfrak c \cap \Lambda_+}\|a_{i,\ell'}-a_{i,\ell}\|_1 \leq \eta$. Since each $\Psi_\ell$ is contractive, we obtain
\[
 \big\|\Psi''\Gamma''\Gamma(\omega_i)-\Psi\Gamma(\omega_i)\big\|
 \leq \sum_{\mathfrak c}\sum_{\ell \in \mathfrak c \cap \Lambda_+}w_\ell\big\|\bar a_{i,\mathfrak c}-a_{i,\ell}\big\|_1
 \leq \eta\sum_{\ell \in \Lambda_+}w_\ell = \eta .
\]
No lower bound on the weights $w_\ell$ is used.

\emph{Step 4: one matrix algebra.} Let $L$ be the number of classes, so that $L \leq \card\mathcal P$ and $Lm \leq D$. Let $P_1,\ldots,P_L$ be the orthogonal projections of $\Cbb^D$ onto the spans of the consecutive blocks of $m$ basis vectors, $P_{\mathfrak c}$ corresponding to the $\mathfrak c$-th class in a fixed order, and $P_\perp \ov{\mathrm{def}}{=} I_D-\sum_{\mathfrak c}P_{\mathfrak c}$. Identify $P_{\mathfrak c}\M_DP_{\mathfrak c}$ with $\M_m$. Let $\Gamma''' \co \cal{B}'_* \to (\M_D)_*$ send $(y_{\mathfrak c})_{\mathfrak c}$ to the block diagonal matrix with the diagonal blocks $y_{\mathfrak c}$ and zero elsewhere, and let $\Pi \co (\M_D)_* \to \cal{B}'_*$ send $z$ to $(P_{\mathfrak c}zP_{\mathfrak c}+\delta_{\mathfrak c,\mathfrak c_1}\Tr(P_\perp z)\sigma_1)_{\mathfrak c}$, where $\mathfrak c_1$ is the first class and $\sigma_1 \in \M_m$ is a fixed density. Both maps are completely positive and trace preserving, hence channels, and $\Pi\Gamma''' = \Id$. Put $\Gamma' \ov{\mathrm{def}}{=} \Gamma'''\Gamma''\Gamma$ and $\Psi' \ov{\mathrm{def}}{=} \Psi''\Pi$. Then $\Psi'\Gamma' = \Psi''\Gamma''\Gamma$, and Step 3 gives \eqref{eq:qnet-outputs}.
\end{proof}

\subsection{Approximate preservation and changes of scale}
\label{subsec:changes-scale}

In this subsection we consider sequences of matrices of arbitrary sizes, indexed by an integer $j \geq 1$ tending to infinity. To lighten the notation we suppress the index $j$: all the sizes, matrices and channels below may depend on $j$, and $o(1)$ denotes a quantity which tends to zero as $j \to \infty$. Inside a single matrix computation we also use the letters $i,j$ for row and column indices. For a positive matrix $A$ with spectral decomposition $A = \sum_{a}aP_a$ and $v \in \R$ we put
\[
 A^{\i v} \ov{\mathrm{def}}{=} \sum_{a > 0}a^{\i v}P_a ,
 \quad
 A^{-\i v} \ov{\mathrm{def}}{=} (A^{\i v})^* ,
\]
the sums running over the strictly positive eigenvalues. Thus $A^{\i v}$ vanishes on the kernel of $A$, also for $v = 0$, and $A^{\i v}A^{-\i v} = A^{-\i v}A^{\i v}$ is the support projection $s(A)$ of $A$. If $A$ is invertible, $A^{\i v}$ is unitary. For a channel $\Phi$ on $\M_n$, that is a channel from $(\M_n)_*$ to $(\M_n)_*$, with a Kraus family $(K_l)_{l \in \Lambda}$, and for a positive matrix $A \in \M_n$, we consider the seminorm
\begin{equation}
\label{eq:defect}
 \mathfrak e_A(Z) \ov{\mathrm{def}}{=} \bigg(\sum_{l \in \Lambda}\big\|(ZK_l-K_lZ)A^{\frac{1}{2}}\big\|_2^2\bigg)^{\frac{1}{2}} ,\quad Z \in \M_n .
\end{equation}
It is the norm of the image of $Z$ under the linear map $Z \mapsto ((ZK_l-K_lZ)A^{\frac{1}{2}})_{l \in \Lambda}$ into the Hilbert direct sum of copies of $S_2^n$, hence a seminorm. Since $\|X-Y\|_2^2 \leq 2\|X\|_2^2+2\|Y\|_2^2$, and since
\[
 \sum_{l}\big\|ZK_lA^{\frac{1}{2}}\big\|_2^2 = \Tr\big(Z\Phi(A)Z^*\big) \leq \big\|ZA^{\frac{1}{2}}\big\|_2^2+\|Z\|^2\|\Phi(A)-A\|_1 ,
 \quad
 \sum_{l}\big\|K_lZA^{\frac{1}{2}}\big\|_2^2 = \big\|ZA^{\frac{1}{2}}\big\|_2^2
\]
by \eqref{eq:kraus}, where we used $|\Tr(Z(\Phi(A)-A)Z^*)| \leq \|Z^*Z\|\|\Phi(A)-A\|_1$, we have
\begin{equation}
\label{eq:defect-bound}
 \mathfrak e_A(Z)^2 \leq 4\big\|ZA^{\frac{1}{2}}\big\|_2^2+2\|Z\|^2\|\Phi(A)-A\|_1 ,\quad Z \in \M_n .
\end{equation}

\begin{lemma}
\label{lem:qmod}
Let $C \geq 1$ and $\Theta_0 > 0$. Suppose that, along the sequence, $A,B \in \M_n$ satisfy $A \geq 0$, $B > 0$, $A \leq CB$ and $\Tr B \leq \Theta_0$, and that $\Phi$ is a channel on $\M_n$ with a Kraus family $(K_l)_{l \in \Lambda}$ such that
\[
 \|\Phi(A)-A\|_1+\|\Phi(B)-B\|_1 = o(1) .
\]
Then for each $v \in \R$, with $X_v \ov{\mathrm{def}}{=} B^{-\i v}A^{\i v}$, we have
\begin{equation}
\label{eq:qmod}
 \mathfrak e_A(X_v)^2 = \sum_{l \in \Lambda}\big\|(X_vK_l-K_lX_v)A^{\frac{1}{2}}\big\|_2^2 = o(1) .
\end{equation}
\end{lemma}

If $\Phi$ preserves $A$ and $B$ exactly, the proof below shows that the left-hand side of \eqref{eq:qmod} vanishes. This exact case is related to Petz's characterization of sufficient channels by Connes cocycles \cite{Pet88}, see \cite[Theorem~3, (iv), p.~267]{JP}. The method of the proof, namely a resolvent quasi-entropy, its monotonicity under channels and the passage to imaginary powers, follows the proof of \cite[Theorem 3 pp.~103--105]{Pet88} in the exact case. Lemma~\ref{lem:qmod} is a quantitative version, independent of the dimension, at the level of Kraus operators. In the convention $u_v \ov{\mathrm{def}}{=} A^{\i v}B^{-\i v}$ for the cocycle of the two positive functionals, we have $X_v = u_{-v}^*$. Note also that $\mathfrak e_A(Z)$ does not depend on the choice of the Kraus family, since $\mathfrak e_A(Z)^2 = \Tr(A^{\frac{1}{2}}(\Phi^\dagger(Z^*Z)-\Phi^\dagger(Z^*)Z-Z^*\Phi^\dagger(Z)+Z^*Z)A^{\frac{1}{2}})$, by expanding the squares and using \eqref{eq:kraus}.

\begin{proof}
\emph{Step 1: a resolvent quadratic form.} Let $(f_i)_{1 \leq i \leq n}$ be an orthonormal basis of eigenvectors of $B$, with $Bf_i = b_if_i$ and $b_i > 0$, and let $(g_j)_{1 \leq j \leq n}$ be an orthonormal basis of eigenvectors of $A$, with $Ag_j = a_jg_j$ and $a_j \geq 0$. For a matrix $x \in \M_n$ put $x_{ij} \ov{\mathrm{def}}{=} \la xg_j,f_i\ra$, and put $u_{ij} \ov{\mathrm{def}}{=} \la g_j,f_i\ra$, so that $\sum_{i=1}^{n}|u_{ij}|^2 = 1$ for each $j$. For $\lambda > 0$ consider the function
\[
 J_\lambda(x) \ov{\mathrm{def}}{=} \Tr\big((1-x)A(1-x)^*\big)+\lambda\Tr\big(x^*Bx\big) = \big\|(1-x)A^{\frac{1}{2}}\big\|_2^2+\lambda\big\|B^{\frac{1}{2}}x\big\|_2^2 ,\quad x \in \M_n .
\]
Computing the Hilbert--Schmidt norms in the bases $(g_j)$ and $(f_i)$, we obtain
\[
 J_\lambda(x) = \sum_{i,j=1}^{n}\Big(a_j|u_{ij}-x_{ij}|^2+\lambda b_i|x_{ij}|^2\Big) .
\]
For $a \geq 0$, $b > 0$ and $u,z \in \Cbb$, expanding the squares gives $a|u-z|^2+\lambda b|z|^2 = (a+\lambda b)|z-z_\star|^2+\tfrac{a\lambda b}{a+\lambda b}|u|^2$ with $z_\star \ov{\mathrm{def}}{=} \tfrac{au}{a+\lambda b}$. Hence $J_\lambda$ has a unique minimizer $x_\lambda$, given by $(x_\lambda)_{ij} = \tfrac{a_j}{a_j+\lambda b_i}u_{ij}$, and
\begin{equation}
\label{eq:qmod-quadratic}
 J_\lambda(x) = J_\lambda(x_\lambda)+\big\|(x-x_\lambda)A^{\frac{1}{2}}\big\|_2^2+\lambda\big\|B^{\frac{1}{2}}(x-x_\lambda)\big\|_2^2 ,\quad x \in \M_n .
\end{equation}

We bound $\|x_\lambda\|$ independently of the size. Put $T \ov{\mathrm{def}}{=} B^{-\frac{1}{2}}A^{\frac{1}{2}}$. Since $A \leq CB$, we have $B^{-\frac{1}{2}}AB^{-\frac{1}{2}} \leq C$, hence $\|T\|^2 = \|TT^*\| = \|B^{-\frac{1}{2}}AB^{-\frac{1}{2}}\| \leq C$. Let $g_\lambda(y) \ov{\mathrm{def}}{=} \tfrac{\e^{\frac{y}{2}}}{\e^y+\lambda}$ for $y \in \R$. With the substitution $y = \log\lambda+w$ we have $g_\lambda(y) = \tfrac{1}{2\sqrt\lambda}\cosh(\tfrac{w}{2})^{-1}$. To check the Fourier constant, substitute $t = \e^w$ and put $z = \tfrac{1}{2}-\i v$. Then $0 < \Re z < 1$ and Euler's beta integral and reflection formula give
\[
 \int_{\R}\frac{\e^{-\i vw}}{\cosh(w/2)}\d w
 = 2\int_0^\infty \frac{t^{z-1}}{1+t}\d t
 = 2\Gamma(z)\Gamma(1-z)
 = \frac{2\pi}{\sin(\pi z)} = \frac{2\pi}{\cosh(\pi v)} .
\]
With the convention $\widehat g(v) \ov{\mathrm{def}}{=} \int_{\R}g(y)\e^{-\i vy}\d y$ and the formula $\int_{\R}\cosh(\tfrac{w}{2})^{-1}\e^{-\i vw}\d w = 2\pi\cosh(\pi v)^{-1}$, we obtain $\widehat g_\lambda(v) = \pi\lambda^{-\frac{1}{2}-\i v}\cosh(\pi v)^{-1}$. Hence $\widehat g_\lambda$ is integrable, $\tfrac{1}{2\pi}\|\widehat g_\lambda\|_{\L^1(\R)} = \tfrac{1}{2\sqrt\lambda}\int_{\R}\tfrac{\d v}{\cosh(\pi v)} = \tfrac{1}{2\sqrt\lambda}$, and the Fourier inversion formula $g_\lambda(y) = \tfrac{1}{2\pi}\int_{\R}\widehat g_\lambda(v)\e^{\i vy}\d v$ holds for every $y \in \R$, since $g_\lambda$ is integrable and continuous and $\widehat g_\lambda$ is integrable. We claim that
\begin{equation}
\label{eq:qmod-fourier}
 x_\lambda = \frac{1}{2\pi}\int_{\R}\widehat g_\lambda(v)B^{-\i v}TA^{\i v}\d v .
\end{equation}
Indeed, the $(i,j)$ entry of $B^{-\i v}TA^{\i v}$ in the bases $(g_j)$ and $(f_i)$ vanishes if $a_j = 0$, and is $b_i^{-\i v}a_j^{\i v}a_j^{\frac{1}{2}}b_i^{-\frac{1}{2}}u_{ij}$ if $a_j > 0$. By Fourier inversion at $y = \log a_j-\log b_i$, the $(i,j)$ entry of the right-hand side of \eqref{eq:qmod-fourier} is $g_\lambda(\log a_j-\log b_i)a_j^{\frac{1}{2}}b_i^{-\frac{1}{2}}u_{ij} = \tfrac{a_j}{a_j+\lambda b_i}u_{ij}$ if $a_j > 0$, and zero if $a_j = 0$. This proves \eqref{eq:qmod-fourier}. Since $B^{-\i v}$ is unitary and $A^{\i v}$ is a partial isometry, we conclude that
\begin{equation}
\label{eq:qmod-norm}
 \|x_\lambda\| \leq \frac{1}{2\pi}\|\widehat g_\lambda\|_{\L^1(\R)}\|T\| \leq \frac{1}{2}\sqrt{\frac{C}{\lambda}} .
\end{equation}

\emph{Step 2: monotonicity under the channel.} For any $z \in \M_n$, expanding the product and using $\sum_lK_l^*K_l = 1$ gives the identity
\begin{equation}
\label{eq:qkraus}
 \Phi^\dagger(z^*z)-\Phi^\dagger(z)^*\Phi^\dagger(z) = \sum_{l \in \Lambda}\big(zK_l-K_l\Phi^\dagger(z)\big)^*\big(zK_l-K_l\Phi^\dagger(z)\big) \geq 0 .
\end{equation}
Indeed, with $y \ov{\mathrm{def}}{=} \Phi^\dagger(z)$, the right-hand side is $\Phi^\dagger(z^*z)-\Phi^\dagger(z^*)y-y^*y+y^*y$, and $\Phi^\dagger(z^*) = y^*$. Fix $\lambda > 0$, put $x \ov{\mathrm{def}}{=} x_\lambda$ and $y \ov{\mathrm{def}}{=} \Phi^\dagger(x)$. We claim that
\begin{equation}
\label{eq:qmod-claim}
 J_\lambda(y)+\sum_{l \in \Lambda}\big\|(xK_l-K_ly)A^{\frac{1}{2}}\big\|_2^2 \leq \Tr\big((1-x)\Phi(A)(1-x)^*\big)+\lambda\Tr\big(x^*\Phi(B)x\big) .
\end{equation}
Indeed, $(1-x)K_l = K_l(1-y)-(xK_l-K_ly)$ for each $l$. Since $\sum_lK_l^*(xK_l-K_ly) = \Phi^\dagger(x)-y = 0$, the cross terms vanish after summation over $l$, and
\[
 \Tr\big((1-x)\Phi(A)(1-x)^*\big) = \sum_{l}\big\|(1-x)K_lA^{\frac{1}{2}}\big\|_2^2 = \Tr\big((1-y)A(1-y)^*\big)+\sum_{l}\big\|(xK_l-K_ly)A^{\frac{1}{2}}\big\|_2^2 ,
\]
where we used $\sum_l\|K_l(1-y)A^{\frac{1}{2}}\|_2^2 = \|(1-y)A^{\frac{1}{2}}\|_2^2$. Moreover, by the duality $\Tr(\Phi(B)w) = \Tr(B\Phi^\dagger(w))$ and by \eqref{eq:qkraus} applied to $z = x^*$, for which $\Phi^\dagger(x^*) = y^*$, we have
\[
 \lambda\Tr\big(x^*\Phi(B)x\big) = \lambda\Tr\big(B\Phi^\dagger(xx^*)\big) \geq \lambda\Tr\big(Byy^*\big) = \lambda\Tr\big(y^*By\big) .
\]
Adding these two relations proves \eqref{eq:qmod-claim}. The right-hand side of \eqref{eq:qmod-claim} is at most $J_\lambda(x)+r_\lambda$, where
\[
 r_\lambda \ov{\mathrm{def}}{=} \|1-x_\lambda\|^2\|\Phi(A)-A\|_1+\lambda\|x_\lambda\|^2\|\Phi(B)-B\|_1 \leq \Big(1+\frac{1}{2}\sqrt{\frac{C}{\lambda}}\Big)^2\|\Phi(A)-A\|_1+\frac{C}{4}\|\Phi(B)-B\|_1 ,
\]
by \eqref{eq:qmod-norm}. Thus $r_\lambda = o(1)$ for each fixed $\lambda$. By \eqref{eq:qmod-quadratic}, $J_\lambda(y)-J_\lambda(x) \geq \|(y-x)A^{\frac{1}{2}}\|_2^2$. With \eqref{eq:qmod-claim} we obtain
\[
 \big\|(y-x)A^{\frac{1}{2}}\big\|_2^2+\sum_{l}\big\|(xK_l-K_ly)A^{\frac{1}{2}}\big\|_2^2 \leq r_\lambda .
\]
Since $xK_l-K_lx = (xK_l-K_ly)+K_l(y-x)$ and $\sum_l\|K_l(y-x)A^{\frac{1}{2}}\|_2^2 = \|(y-x)A^{\frac{1}{2}}\|_2^2$, the two terms on the right are orthogonal after summation over $l$, by $\sum_l K_l^*(xK_l-K_ly) = 0$. Thus the squared defect is at most $r_\lambda$. Even the triangle inequality in the Hilbert direct sum gives
\begin{equation}
\label{eq:qmod-xlambda}
 \mathfrak e_A(x_\lambda) \leq 2r_\lambda^{\frac{1}{2}} = o(1) \quad \text{for each fixed } \lambda > 0 .
\end{equation}

\emph{Step 3: passage to the imaginary powers.} For a function $\varphi \co [0,\infty) \to \Cbb$ with $\varphi(0) = 0$ we define the matrix $M_\varphi$ by its entries $(M_\varphi)_{ij} \ov{\mathrm{def}}{=} \varphi(\tfrac{a_j}{b_i})u_{ij}$ in the bases $(g_j)$ and $(f_i)$. The map $\varphi \mapsto M_\varphi$ is linear, $x_\lambda = M_{\psi_\lambda}$ with $\psi_\lambda(q) \ov{\mathrm{def}}{=} \tfrac{q}{q+\lambda}$, and $X_v = M_{\varphi_v}$ with $\varphi_v(q) \ov{\mathrm{def}}{=} q^{\i v}$ for $q > 0$ and $\varphi_v(0) \ov{\mathrm{def}}{=} 0$, since the $(i,j)$ entry of $B^{-\i v}A^{\i v}$ is $b_i^{-\i v}a_j^{\i v}u_{ij}$ if $a_j > 0$ and zero otherwise. Let $\mathfrak m$ be the positive measure on $[0,\infty)$ which gives the mass $a_j|u_{ij}|^2$ to the point $\tfrac{a_j}{b_i}$ for each pair $(i,j)$, coincident masses being added. Then
\begin{equation}
\label{eq:qmod-measure}
 \big\|M_\varphi A^{\frac{1}{2}}\big\|_2^2 = \sum_{i,j=1}^{n}\Big|\varphi\Big(\frac{a_j}{b_i}\Big)\Big|^2|u_{ij}|^2a_j = \int_{[0,\infty)}|\varphi|^2\d\mathfrak m ,
\end{equation}
and $\mathfrak m([0,\infty)) = \sum_ja_j = \Tr A \leq C\Theta_0$. We bound the tails of $\mathfrak m$. Let $0 < d_0 < R_0$. If $\tfrac{a_j}{b_i} < d_0$, then $a_j \leq d_0b_i$, so that $\mathfrak m([0,d_0)) \leq d_0\sum_{i,j}b_i|u_{ij}|^2 = d_0\Tr B \leq d_0\Theta_0$, since $\sum_j|u_{ij}|^2 = 1$ for each $i$. If $\tfrac{a_j}{b_i} > R_0$, then $a_j < R_0^{-1}\tfrac{a_j^2}{b_i}$, so that
\[
 \mathfrak m\big((R_0,\infty)\big) \leq \frac{1}{R_0}\sum_{i,j}\frac{a_j^2}{b_i}|u_{ij}|^2 = \frac{1}{R_0}\Tr\big(AB^{-1}A\big) = \frac{1}{R_0}\Tr\big(A^{\frac{1}{2}}(T^*T)A^{\frac{1}{2}}\big) \leq \frac{C\Tr A}{R_0} \leq \frac{C^2\Theta_0}{R_0} ,
\]
since $\Tr(AB^{-1}A) = \|B^{-\frac{1}{2}}A\|_2^2$, $T^*T = A^{\frac{1}{2}}B^{-1}A^{\frac{1}{2}}$ and $\|T^*T\| \leq C$.

Let $\eta \in (0,1]$. Choose $0 < 2d_0 < R_0$ with $2d_0\Theta_0+\tfrac{C^2\Theta_0}{R_0} \leq \tfrac{\eta^2}{4}$, and let $\vartheta \co [0,\infty] \to [0,1]$ be a continuous function equal to one on $[2d_0,R_0]$ and to zero on $[0,d_0] \cup [2R_0,\infty]$. The function $f(q) \ov{\mathrm{def}}{=} \vartheta(q)q^{\i v}$ for $0 < q < \infty$, $f(0) = f(\infty) \ov{\mathrm{def}}{=} 0$, belongs to $\C([0,\infty])$, where $[0,\infty]$ is the one-point compactification of $[0,\infty)$, and $|f-\varphi_v| \leq \one_{[0,2d_0) \cup (R_0,\infty)}$ on $[0,\infty)$. Hence
\[
 \int|f-\varphi_v|^2\d\mathfrak m \leq \mathfrak m\big([0,2d_0)\big)+\mathfrak m\big((R_0,\infty)\big) \leq \frac{\eta^2}{4} .
\]
We now approximate $f$ uniformly. Let $\mathcal R$ be the linear span of the constant function $1$ and of the functions $e_\lambda(q) \ov{\mathrm{def}}{=} \tfrac{1}{q+\lambda}$, $\lambda > 0$, regarded as continuous functions on $[0,\infty]$ with $e_\lambda(\infty) \ov{\mathrm{def}}{=} 0$. For $\lambda \neq \mu$ we have $e_\lambda e_\mu = \tfrac{e_\lambda-e_\mu}{\mu-\lambda} \in \mathcal R$, and $\sup_{q \geq 0}|e_\lambda(q)e_\mu(q)-e_\lambda(q)^2| \leq \tfrac{|\mu-\lambda|}{\lambda^2\mu} \to 0$ as $\mu \to \lambda$, so that $e_\lambda^2$ belongs to the uniform closure $\ovl{\mathcal R}$ of $\mathcal R$. Hence $\mathcal R\mathcal R \subset \ovl{\mathcal R}$, and $\ovl{\mathcal R}$ is a closed subalgebra of $\C([0,\infty])$ by continuity of the product. It is closed under complex conjugation, contains the constants, and separates the points of $[0,\infty]$, since $e_1$ is injective on $[0,\infty]$. By the Stone--Weierstrass theorem, $\ovl{\mathcal R} = \C([0,\infty])$. Let $\theta \ov{\mathrm{def}}{=} \tfrac{\eta}{4(1+(C\Theta_0)^{\frac{1}{2}})}$ and choose $g = c_0+\sum_{r=1}^{p}c_re_{\lambda_r} \in \mathcal R$ with $\sup_{[0,\infty]}|f-g| \leq \theta$. Then $|g(0)| = |g(0)-f(0)| \leq \theta$, and
\[
 \varphi \ov{\mathrm{def}}{=} g-g(0) = \sum_{r=1}^{p}c_r\Big(\frac{1}{q+\lambda_r}-\frac{1}{\lambda_r}\Big) = -\sum_{r=1}^{p}\frac{c_r}{\lambda_r}\psi_{\lambda_r}
\]
is a fixed linear combination of the functions $\psi_\lambda$, with $\varphi(0) = 0$ and $\sup_{[0,\infty)}|f-\varphi| \leq 2\theta$. Note that $p$, the coefficients and the $\lambda_r$ depend only on $\eta$, $v$, $C$ and $\Theta_0$, and not on $j$. By \eqref{eq:qmod-measure} we obtain
\[
 \big\|(X_v-M_\varphi)A^{\frac{1}{2}}\big\|_2 \leq \Big(\int|\varphi_v-f|^2\d\mathfrak m\Big)^{\frac{1}{2}}+\Big(\int|f-\varphi|^2\d\mathfrak m\Big)^{\frac{1}{2}} \leq \frac{\eta}{2}+2\theta(C\Theta_0)^{\frac{1}{2}} \leq \eta .
\]
Moreover $M_\varphi = -\sum_{r}\tfrac{c_r}{\lambda_r}x_{\lambda_r}$, so that $\|M_\varphi\| \leq \kappa_\varphi \ov{\mathrm{def}}{=} \sum_r\tfrac{|c_r|}{2\lambda_r}\sqrt{\tfrac{C}{\lambda_r}}$ by \eqref{eq:qmod-norm}, a bound independent of $j$, and $\|X_v\| \leq 1$. By \eqref{eq:defect-bound} applied to $Z \ov{\mathrm{def}}{=} X_v-M_\varphi$, by the triangle inequality for the seminorm $\mathfrak e_A$ and by \eqref{eq:qmod-xlambda},
\[
 \mathfrak e_A(X_v) \leq \mathfrak e_A(X_v-M_\varphi)+\sum_{r=1}^{p}\frac{|c_r|}{\lambda_r}\mathfrak e_A(x_{\lambda_r})
 \leq \Big(4\eta^2+2(1+\kappa_\varphi)^2\|\Phi(A)-A\|_1\Big)^{\frac{1}{2}}+o(1) .
\]
Hence $\limsup_{j \to \infty}\mathfrak e_A(X_v) \leq 2\eta$. Since $\eta \in (0,1]$ is arbitrary, this proves \eqref{eq:qmod}.
\end{proof}

We now apply Lemma~\ref{lem:qmod} to the column of a pair. For a pair $\bd = (b_1,b_2)$ of $n \times n$ matrices, let $\columnb \in \M_{2n,n}$ be the column of \eqref{eq:column}, and put
\begin{equation}
\label{eq:column-modulus}
 A \ov{\mathrm{def}}{=} (\columnb\columnb^*)^{\frac{1}{2}} = |\columnb^*| \in \M_2(\M_n) = \M_{2n} ,
\end{equation}
so that $H(t) = (\tfrac{A}{t})^2$ for $t > 0$, with $H(t)$ as in \eqref{eq:column}. We write $A = [A_{ab}]_{a,b = 1}^{2}$ with blocks $A_{ab} \in \M_n$. We have $\Tr A = \|\columnb\|_1 \leq \|b_1\|_1+\|b_2\|_1$. For a channel $\Phi$ on $\M_n$ with a Kraus family $(K_l)_{l \in \Lambda}$, we denote by $\widetilde\Phi \ov{\mathrm{def}}{=} \Id_{\M_2} \ot \Phi$ the amplified channel on $\M_2(\M_n)$, with the Kraus family $(\widetilde K_l)_{l \in \Lambda}$, $\widetilde K_l \ov{\mathrm{def}}{=} I_2 \ot K_l$. For a matrix $c \in \M_{2n,n}$ we write $\Phi(c) \in \M_{2n,n}$ for the column obtained by applying $\Phi$ to the two blocks of $c$.

Recall from Section~\ref{sec:words} the integrated trace $\ttau$ of \eqref{eq:integrated-trace} and the norm of a matrix field $Y$ defined by $\|Y\|_{\L^2(\ttau)}^2 = \int_0^\infty\|Y(t)\|_2^2\d t$. Let $(L_l(u))_{l \in \Lambda,u \in \R}$ be a family of matrices of $\M_n$ depending measurably on $u$. For families $(Z_l(t,u))_{l \in \Lambda}$ of matrices depending measurably on $(t,u) \in (0,\infty) \times \R$ we put
\[
 \|Z\|_\Sigma \ov{\mathrm{def}}{=} \bigg(\sum_{l \in \Lambda}\int_{\R}\int_0^\infty\big\|Z_l(t,u)\big\|_2^2\d t\d u\bigg)^{\frac{1}{2}} \in [0,\infty] ,
\]
which is a norm on the families with $\|Z\|_\Sigma < \infty$, two families being identified when they agree for almost every $(t,u)$. Throughout, $s \ov{\mathrm{def}}{=} \e^ut$ denotes the scale associated with $(t,u)$. For a matrix field $Y$ we put
\begin{equation}
\label{eq:energy}
 \mathfrak d_L(Y) \ov{\mathrm{def}}{=} \big\|Y(\e^ut)L_l(u)-L_l(u)Y(t)\big\|_\Sigma = \bigg(\sum_{l \in \Lambda}\int_{\R}\int_0^\infty\big\|Y(\e^ut)L_l(u)-L_l(u)Y(t)\big\|_2^2\d t\d u\bigg)^{\frac{1}{2}} ,
\end{equation}
and we call it the intertwining energy of $Y$. For fields with values in $\M_2(\M_n)$ we use the same definitions with $\widetilde L_l(u) \ov{\mathrm{def}}{=} I_2 \ot L_l(u)$ in place of $L_l(u)$, and we write $\mathfrak d_{\widetilde L}$. The map $Y \mapsto \mathfrak d_L(Y)$ is a seminorm on the fields for which it is finite. If $Y = [Y_{ab}]_{a,b=1}^{2}$ is a field with values in $\M_2(\M_n)$, then $Y(s)\widetilde L_l(u)-\widetilde L_l(u)Y(t)$ has the blocks $Y_{ab}(s)L_l(u)-L_l(u)Y_{ab}(t)$, hence
\begin{equation}
\label{eq:energy-blocks}
 \mathfrak d_L(Y_{ab}) \leq \mathfrak d_{\widetilde L}(Y) ,\quad a,b \in \{1,2\} .
\end{equation}

\begin{lemma}
\label{lem:qshift}
Let $\Theta_0 > 0$. Suppose that, along the sequence, $\bd = (b_1,b_2)$ is a pair of $n \times n$ matrices with $\|b_1\|_1+\|b_2\|_1 \leq \Theta_0$, that $\Phi$ is a channel on $\M_n$ with a Kraus family $(K_l)_{l \in \Lambda}$ such that
\[
 \varrho \ov{\mathrm{def}}{=} \sum_{i=1}^{2}\big\|\Phi(b_i)-b_i\big\|_1 = o(1) ,
\]
and that $\alpha > 0$ is a number with $\alpha = o(1)$. With the notation \eqref{eq:column-modulus}, put
\begin{equation}
\label{eq:common-weight}
 h_0 \ov{\mathrm{def}}{=} A_{11}+A_{22}+\frac{\alpha}{n}I_n ,\quad
 \Xi \ov{\mathrm{def}}{=} \big(\Phi(h_0)-h_0\big)_+ ,\quad
 \delta \ov{\mathrm{def}}{=} \alpha+\sqrt{\Tr\Xi} ,\quad
 h \ov{\mathrm{def}}{=} h_0+\sum_{p=0}^{\infty}(1+\delta)^{-p-1}\Phi^p(\Xi) .
\end{equation}
\begin{enumerate}
\item The matrix $h$ is positive definite, $\Tr h \leq \Theta_0+\alpha+\sqrt{\Tr\Xi}$, $\delta = o(1)$, $A \leq 2I_2 \ot h$, $\Phi(h) \leq (1+\delta)h$ and $\|\Phi(h)-h\|_1 \leq 2\delta\Tr h = o(1)$.
\item Fix a real smooth function $\chi$ supported in $[-1,1]$ with $\int_{\R}\chi^2 = 1$, and put $\chi_d(y) \ov{\mathrm{def}}{=} d^{-\frac{1}{2}}\chi(\tfrac{y}{d})$ for $0 < d \leq 1$. Let $(e_i)_{1 \leq i \leq n}$ be an orthonormal basis of eigenvectors of $h$, with $he_i = h_ie_i$, and define the matrices $L_l(u) = L_{l,d}(u)$, $l \in \Lambda$, $u \in \R$, by their entries
\begin{equation}
\label{eq:qshift}
 \big(L_l(u)\big)_{ij} \ov{\mathrm{def}}{=} \chi_d\big(\log h_i-\log h_j-u\big)(K_l)_{ij} ,
\end{equation}
where $(K_l)_{ij} \ov{\mathrm{def}}{=} \la K_le_j,e_i\ra$. Then
\begin{equation}
\label{eq:qrows}
 \int_{\R}\sum_{l \in \Lambda}L_l(u)^*L_l(u)\d u = I_n ,\quad
 \int_{\R}\e^{-u}\sum_{l \in \Lambda}L_l(u)L_l(u)^*\d u \leq (1+\delta)\e^dI_n ,
\end{equation}
and for any measurable matrix field $Y$ with values in $\M_n$ and $\|Y\|_{\L^2(\ttau)} < \infty$,
\begin{equation}
\label{eq:qmarg}
 \big\|L_l(u)Y(t)\big\|_{\Sigma} = \|Y\|_{\L^2(\ttau)} ,\quad
 \big\|Y(\e^ut)L_l(u)\big\|_{\Sigma} \leq \big((1+\delta)\e^d\big)^{\frac{1}{2}}\|Y\|_{\L^2(\ttau)} .
\end{equation}
The same holds for fields with values in $\M_2(\M_n)$ with $\widetilde L_l(u)$ in place of $L_l(u)$.
\item Let $\mathcal Z = (E_1,\ldots,E_{16},S)$ be the system \eqref{eq:window} of $\bd$ and $E = \sum_{k=1}^{16}E_k$. For each of the eighteen fields $Y \in \{E,E_1,\ldots,E_{16},S\}$ we have
\begin{equation}
\label{eq:qenergy}
 \lim_{d \to 0^+}\limsup_{j \to \infty}\mathfrak d_{L_d}(Y) = 0 ,
\end{equation}
where $L_d = (L_{l,d}(u))$ is the family \eqref{eq:qshift} of width $d$.
\end{enumerate}
\end{lemma}

The width $d$ is fixed while the index $j$ of the sequence tends to infinity, and only then $d$ tends to zero.

\begin{proof}
\emph{Step 1: the amplified channel nearly preserves $A$.} Let $\columnb = W|\columnb|$ be the polar decomposition of the column, with $|\columnb| = (\columnb^*\columnb)^{\frac{1}{2}} \in \M_n$ and a partial isometry $W \in \M_{2n,n}$ with $W^*W|\columnb| = |\columnb|$. Then $A = W|\columnb|W^* = \columnb W^*$, since $(W|\columnb|W^*)^2 = W|\columnb|^2W^* = \columnb\columnb^*$. Put
\[
 U_l \ov{\mathrm{def}}{=} \widetilde K_lW|\columnb|^{\frac{1}{2}} \in \M_{2n,n} ,\quad V_l \ov{\mathrm{def}}{=} WK_l|\columnb|^{\frac{1}{2}} \in \M_{2n,n} ,\quad l \in \Lambda .
\]
By \eqref{eq:kraus} and since $W^*W \leq 1$, we have
\begin{gather*}
 \sum_l\|U_l\|_2^2 = \Tr\big(|\columnb|^{\frac{1}{2}}W^*W|\columnb|^{\frac{1}{2}}\big) = \Tr|\columnb| = \Tr A , \\
 \sum_l\|V_l\|_2^2 = \sum_l\Tr\big(|\columnb|^{\frac{1}{2}}K_l^*W^*WK_l|\columnb|^{\frac{1}{2}}\big) \leq \Tr|\columnb| = \Tr A .
\end{gather*} Moreover $\widetilde K_lW|\columnb| = \widetilde K_l\columnb$ is the column with the blocks $K_lb_1,K_lb_2$, so that
\[
 \sum_lU_lV_l^* = \sum_l\widetilde K_l\columnb K_l^*W^* = \Phi(\columnb)W^*
\]
and
\[
 \bigg\|\sum_lU_lV_l^*-A\bigg\|_1 = \big\|(\Phi(\columnb)-\columnb)W^*\big\|_1 \leq \big\|\Phi(\columnb)-\columnb\big\|_1 \leq \varrho ,
\]
where we used $A = \columnb W^*$ and $\|c\|_1 \leq \|c_1\|_1+\|c_2\|_1$ for a column $c$ with the blocks $c_1,c_2$. Expanding the squares, we obtain
\[
 \sum_l\|U_l-V_l\|_2^2 = \sum_l\|U_l\|_2^2+\sum_l\|V_l\|_2^2-2\Re\Tr\Big(\sum_lU_lV_l^*\Big) \leq 2\Re\Tr\Big(A-\sum_lU_lV_l^*\Big) \leq 2\varrho .
\]
Since $\widetilde\Phi(A) = \sum_l\widetilde K_lW|\columnb|W^*\widetilde K_l^* = \sum_lU_lU_l^*$, H\"older's inequality and the Cauchy--Schwarz inequality give
\begin{equation}
\label{eq:qshift-A}
\begin{split}
 \big\|\widetilde\Phi(A)-A\big\|_1
 &\leq \bigg\|\sum_lU_l(U_l-V_l)^*\bigg\|_1+\varrho
 \leq \Big(\sum_l\|U_l\|_2^2\Big)^{\frac{1}{2}}\Big(\sum_l\|U_l-V_l\|_2^2\Big)^{\frac{1}{2}}+\varrho \\
 &\leq \sqrt{2\varrho\Tr A}+\varrho = o(1) .
\end{split}
\end{equation}

\emph{Step 2: the common weight.} Write $A^{\frac{1}{2}} = [Y_1\ Y_2]$ with two column blocks $Y_1,Y_2 \in \M_{2n,n}$, so that $A_{ab} = Y_a^*Y_b$. For $\xi = (\xi_1,\xi_2) \in \Cbb^n \oplus \Cbb^n$ we have
\[
 \la A\xi,\xi\ra = \big\|Y_1\xi_1+Y_2\xi_2\big\|^2 \leq 2\la A_{11}\xi_1,\xi_1\ra+2\la A_{22}\xi_2,\xi_2\ra \leq 2\big\la(I_2 \ot (A_{11}+A_{22}))\xi,\xi\big\ra ,
\]
since $A_{11},A_{22} \geq 0$. Hence $A \leq 2I_2 \ot h_0$. The map $\Phi$ commutes with the partial trace $\Tr_{\M_2} \ot \Id_{\M_n}$, which sends $[Z_{ab}]$ to $Z_{11}+Z_{22}$, that is $\Phi(Z_{11}+Z_{22}) = \widetilde\Phi(Z)_{11}+\widetilde\Phi(Z)_{22}$. Since the partial trace is trace preserving and completely positive, it is contractive for the trace norm. Moreover $\Phi(\tfrac{\alpha}{n}I_n)$ and $\tfrac{\alpha}{n}I_n$ are positive with trace $\alpha$. Hence
\[
 \big\|\Phi(h_0)-h_0\big\|_1 \leq \big\|\widetilde\Phi(A)-A\big\|_1+\Big\|\Phi\Big(\frac{\alpha}{n}I_n\Big)\Big\|_1+\Big\|\frac{\alpha}{n}I_n\Big\|_1 = \big\|\widetilde\Phi(A)-A\big\|_1+2\alpha = o(1) ,
\]
by \eqref{eq:qshift-A}. Since $\Tr(X_+) \leq \|X\|_1$ for a selfadjoint matrix $X$, we obtain $\Tr\Xi = o(1)$, hence $\delta = o(1)$, and $\delta > 0$. The matrices $\Phi^p(\Xi)$, $p \geq 0$, are positive with trace $\Tr\Xi$, since $\Phi$ is positive and trace preserving. Hence the series defining $h$ converges absolutely in trace norm, and
\[
 \Tr h = \Tr h_0+\sum_{p=0}^{\infty}(1+\delta)^{-p-1}\Tr\Xi = \Tr A+\alpha+\frac{\Tr\Xi}{\delta} \leq \Theta_0+\alpha+\sqrt{\Tr\Xi} ,
\]
where we used $\sum_{p \geq 0}(1+\delta)^{-p-1} = \tfrac{1}{\delta}$ and $\delta \geq \sqrt{\Tr\Xi}$. Moreover $h \geq h_0 \geq \tfrac{\alpha}{n}I_n$, so that $h$ is positive definite, and $A \leq 2I_2 \ot h_0 \leq 2I_2 \ot h$. Since $\Phi(h_0)-h_0 \leq \Xi$ and $\Phi$ is continuous and linear, we have
\[
 \Phi(h) = \Phi(h_0)+\sum_{p=1}^{\infty}(1+\delta)^{-p}\Phi^p(\Xi) \leq h_0+\sum_{p=0}^{\infty}(1+\delta)^{-p}\Phi^p(\Xi) = h_0+(1+\delta)(h-h_0) \leq (1+\delta)h .
\]
The matrix $(1+\delta)h-\Phi(h)$ is therefore positive, with trace $\delta\Tr h$, since $\Phi$ preserves the trace. Hence $\|\Phi(h)-h\|_1 \leq \|(1+\delta)h-\Phi(h)\|_1+\delta\|h\|_1 = 2\delta\Tr h = o(1)$. This proves the first part.

\emph{Step 3: the marginal estimates.} Put $y_i \ov{\mathrm{def}}{=} \log h_i$. The $(j,k)$ entry of $\sum_lL_l(u)^*L_l(u)$ is $\sum_l\sum_i\chi_d(y_i-y_j-u)\chi_d(y_i-y_k-u)\ovl{(K_l)_{ij}}(K_l)_{ik}$. All the functions of $u$ involved are continuous with compact support, and the substitution $w = y_i-y_j-u$ gives $\int_{\R}\chi_d(y_i-y_j-u)\chi_d(y_i-y_k-u)\d u = \int_{\R}\chi_d(w)\chi_d(w+y_j-y_k)\d w \ov{\mathrm{def}}{=} \gamma(y_j-y_k)$, which depends only on $j$ and $k$. Hence the $(j,k)$ entry of the first integral of \eqref{eq:qrows} is $\gamma(y_j-y_k)(\sum_lK_l^*K_l)_{jk} = \gamma(y_j-y_k)\delta_{jk} = \gamma(0)\delta_{jk} = \delta_{jk}$, since $\int\chi_d^2 = 1$. For the second integral, the $(i,k)$ entry of $\e^{-u}\sum_lL_l(u)L_l(u)^*$ is $\sum_l\sum_j\e^{-u}\chi_d(y_i-y_j-u)\chi_d(y_k-y_j-u)(K_l)_{ij}\ovl{(K_l)_{kj}}$. In the term of index $j$ we substitute $u = z-y_j$, so that $\e^{-u} = \e^{-z}h_j$. Putting $D_z \ov{\mathrm{def}}{=} \chi_d(\log h-z) = \diag(\chi_d(y_i-z))_i$, which is selfadjoint, we obtain
\begin{align*}
 \int_{\R}\e^{-u}\sum_lL_l(u)L_l(u)^*\d u
 &= \int_{\R}\e^{-z}D_z\Big(\sum_lK_lhK_l^*\Big)D_z\d z
 = \int_{\R}\e^{-z}D_z\Phi(h)D_z\d z \\
 &\leq (1+\delta)\int_{\R}\e^{-z}D_zhD_z\d z ,
\end{align*}
where we used $\Phi(h) \leq (1+\delta)h$ and the fact that $X \mapsto D_zXD_z$ and integration preserve the order. The last integral is the diagonal matrix with the entries $\int_{\R}\e^{-z}h_i\chi_d(y_i-z)^2\d z = \int_{\R}\e^{w}\chi_d(w)^2\d w \leq \e^d$, by the substitution $z = y_i-w$ and since $\chi_d$ vanishes outside $[-d,d]$. This proves \eqref{eq:qrows}.

For a field $Y$ with $\|Y\|_{\L^2(\ttau)} < \infty$, Tonelli's theorem and the first identity of \eqref{eq:qrows} give
\[
 \big\|L_l(u)Y(t)\big\|_\Sigma^2 = \int_0^\infty\Tr\Big(Y(t)^*\Big(\int_{\R}\sum_lL_l(u)^*L_l(u)\d u\Big)Y(t)\Big)\d t = \|Y\|_{\L^2(\ttau)}^2 .
\]
For the second estimate we substitute $t = \e^{-u}s$ at fixed $u$, so that $\d t = \e^{-u}\d s$, and we use the second part of \eqref{eq:qrows}:
\[
 \big\|Y(\e^ut)L_l(u)\big\|_\Sigma^2 = \int_0^\infty\Tr\Big(Y(s)\Big(\int_{\R}\e^{-u}\sum_lL_l(u)L_l(u)^*\d u\Big)Y(s)^*\Big)\d s \leq (1+\delta)\e^d\|Y\|_{\L^2(\ttau)}^2 .
\]
For $\widetilde L_l(u) = I_2 \ot L_l(u)$ the same computations apply, since \eqref{eq:qrows} holds with $I_2 \ot I_n$ after tensoring by $I_2$. This proves the second part.

\emph{Step 4: comparison of two changes of scale.} For the rest of the proof we fix $d \in (0,1]$ and we may assume that $\delta \leq 1$, which holds for $j$ large. Put $\hat h \ov{\mathrm{def}}{=} I_2 \ot h$, and let $A = \sum_aaP_a$ be the spectral decomposition of $A$. We put
\[
 R_l(u) \ov{\mathrm{def}}{=} \sum_{a,b > 0}\chi_d\big(\log a-\log b-u\big)P_a\widetilde K_lP_b ,\quad l \in \Lambda ,\ u \in \R ,
\]
the sum running over the strictly positive eigenvalues of $A$. We claim that
\begin{equation}
\label{eq:qplanch}
 \sum_{l \in \Lambda}\int_{\R}\big\|\big(\widetilde L_l(u)-R_l(u)\big)A^{\frac{1}{2}}\big\|_2^2\d u = o(1) .
\end{equation}
By Fourier inversion, $\chi_d(y) = \tfrac{1}{2\pi}\int_{\R}\widehat\chi_d(v)\e^{\i vy}\d v$ for every $y \in \R$, where $\widehat\chi_d$ is a Schwartz function. Since the eigenvalues of $\hat h$ are those of $h$, with the spectral projections $I_2 \ot (\text{those of }h)$, this gives
\[
 \widetilde L_l(u) = \frac{1}{2\pi}\int_{\R}\widehat\chi_d(v)\e^{-\i vu}\hat h^{\i v}\widetilde K_l\hat h^{-\i v}\d v ,\quad
 R_l(u) = \frac{1}{2\pi}\int_{\R}\widehat\chi_d(v)\e^{-\i vu}A^{\i v}\widetilde K_lA^{-\i v}\d v .
\]
Hence $F_l(u) \ov{\mathrm{def}}{=} (\widetilde L_l(u)-R_l(u))A^{\frac{1}{2}} = \tfrac{1}{2\pi}\int_{\R}\widehat\chi_d(v)\e^{-\i vu}G_l(v)\d v$ with $G_l(v) \ov{\mathrm{def}}{=} (\hat h^{\i v}\widetilde K_l\hat h^{-\i v}-A^{\i v}\widetilde K_lA^{-\i v})A^{\frac{1}{2}}$. The function $v \mapsto \widehat\chi_d(v)G_l(v)$ is continuous, bounded by $2\|\widetilde K_l\|\|A^{\frac{1}{2}}\||\widehat\chi_d(v)|$ in operator norm and by $2\|\widetilde K_l\|\|A^{\frac{1}{2}}\|_2|\widehat\chi_d(v)|$ in Hilbert--Schmidt norm, where $\|A^{\frac{1}{2}}\|_2^2 = \Tr A$, hence integrable and square integrable with values in the finite-dimensional Hilbert space $S_2^{2n}$. The Plancherel theorem, applied to each coordinate, gives
\begin{equation}
\label{eq:qplanch-formula}
 \int_{\R}\|F_l(u)\|_2^2\d u = \frac{1}{2\pi}\int_{\R}|\widehat\chi_d(v)|^2\|G_l(v)\|_2^2\d v .
\end{equation}
We compute $\|G_l(v)\|_2$. Multiplying on the left by the unitary $\hat h^{-\i v}$ does not change the Hilbert--Schmidt norm. The matrix $Y \ov{\mathrm{def}}{=} \hat h^{-\i v}G_l(v)$ satisfies $Y = Ys(A)$, and for such a matrix $\|YA^{\i v}\|_2^2 = \Tr(A^{-\i v}Y^*YA^{\i v}) = \Tr(Y^*Ys(A)) = \|Y\|_2^2$. Since $A^{\frac{1}{2}}A^{\i v} = A^{\i v}A^{\frac{1}{2}}$ and $A^{-\i v}A^{\i v}A^{\frac{1}{2}} = A^{\frac{1}{2}}$, we obtain
\[
 \|G_l(v)\|_2 = \big\|\big(\widetilde K_l\hat h^{-\i v}A^{\i v}-\hat h^{-\i v}A^{\i v}\widetilde K_l\big)A^{\frac{1}{2}}\big\|_2 = \big\|\big(X_v\widetilde K_l-\widetilde K_lX_v\big)A^{\frac{1}{2}}\big\|_2 ,\quad X_v \ov{\mathrm{def}}{=} \hat h^{-\i v}A^{\i v} .
\]
We apply Lemma~\ref{lem:qmod} on $\M_{2n}$ to the channel $\widetilde\Phi$ with the Kraus family $(\widetilde K_l)$, to the matrix $A$ and to the positive definite matrix $\hat h$, with the constant $C = 2$ and with $2\Theta_0+2$ in place of the constant $\Theta_0$ of Lemma~\ref{lem:qmod}, which bounds the trace of the second matrix and not a mass. The hypotheses hold for all the indices $j$ considered from now on, that is those with $\delta \leq 1$: $A \leq 2\hat h$ by the first part, $\Tr\hat h \leq 2\Theta_0+2$, since by the first part and by the definition of $\delta$ in \eqref{eq:common-weight} we have
\[
 \Tr\hat h = 2\Tr h \leq 2\big(\Theta_0+\alpha+\sqrt{\Tr\Xi}\big) = 2(\Theta_0+\delta) \leq 2\Theta_0+2 ,
\]
moreover $\|\widetilde\Phi(A)-A\|_1 = o(1)$ by \eqref{eq:qshift-A}, and $\|\widetilde\Phi(\hat h)-\hat h\|_1 = 2\|\Phi(h)-h\|_1 = o(1)$ by the first part. Discarding the finitely many indices with $\delta > 1$ does not affect the conclusion of Lemma~\ref{lem:qmod}, which concerns the limit $j \to \infty$. Hence $\sum_l\|G_l(v)\|_2^2 = o(1)$ for each fixed $v$. Moreover, for all $v$,
\[
 \sum_l\|G_l(v)\|_2^2 \leq 2\sum_l\big\|X_v\widetilde K_lA^{\frac{1}{2}}\big\|_2^2+2\sum_l\big\|\widetilde K_lX_vA^{\frac{1}{2}}\big\|_2^2 \leq 2\Tr\widetilde\Phi(A)+2\Tr A = 4\Tr A \leq 4\Theta_0 ,
\]
since $\|X_v\| \leq 1$ and $\widetilde\Phi$ preserves the trace. Summing \eqref{eq:qplanch-formula} over $l$ and applying the dominated convergence theorem along the sequence, with the integrable dominating function $\tfrac{2\Theta_0}{\pi}|\widehat\chi_d|^2$, we obtain \eqref{eq:qplanch}.

\emph{Step 5: functions of the column.} Let $g \co [0,\infty) \to \Cbb$ be continuous with compact support contained in an interval $[a_0',b_0']$ with $0 < a_0' < b_0' < \infty$, and consider the field $Y_g(t) \ov{\mathrm{def}}{=} g(\tfrac{A}{t})$ with values in $\M_{2n}$. Put $\Pi(t) \ov{\mathrm{def}}{=} \one_{[a_0',b_0']}(\tfrac{A}{t})$. For an eigenvalue $a > 0$ of $A$ we have $\int_0^\infty\one_{[a_0',b_0']}(\tfrac{a}{t})\d t = a(\tfrac{1}{a_0'}-\tfrac{1}{b_0'})$, and the integrand vanishes for $a = 0$. Hence
\begin{equation}
\label{eq:qband}
 \int_0^\infty\Pi(t)\d t = \Big(\frac{1}{a_0'}-\frac{1}{b_0'}\Big)A ,
 \quad
 \|Y_g\|_{\L^2(\ttau)}^2 = \sum_{a > 0}\Tr(P_a)\int_0^\infty\Big|g\Big(\frac{a}{t}\Big)\Big|^2\d t = \Tr(A)\int_0^\infty|g(y)|^2\frac{\d y}{y^2} ,
\end{equation}
by the substitution $t = \tfrac{a}{y}$. Since $\Pi(t)$ is a projection, the first formula and \eqref{eq:qplanch} give
\[
 \big\|(\widetilde L_l(u)-R_l(u))\Pi(t)\big\|_\Sigma^2 = \Big(\frac{1}{a_0'}-\frac{1}{b_0'}\Big)\sum_l\int_{\R}\Tr\Big((\widetilde L_l(u)-R_l(u))A(\widetilde L_l(u)-R_l(u))^*\Big)\d u = o(1) .
\]
Next, $Y_g(s)R_l(u)-R_l(u)Y_g(t) = \sum_{a,b > 0}\chi_d(\log a-\log b-u)\big(g(\tfrac{a}{s})-g(\tfrac{b}{t})\big)P_a\widetilde K_lP_b$, since $g(0) = 0$, and the summands are mutually orthogonal for the Hilbert--Schmidt inner product. With $s = \e^ut$, put $z \ov{\mathrm{def}}{=} \log a-\log b-u$ and $y \ov{\mathrm{def}}{=} \tfrac{b}{t}$. Then $\tfrac{a}{s} = \e^zy$, and the substitution $t = \tfrac{b}{y}$ gives, for $|z| \leq d$,
\[
 \int_0^\infty\Big|g\Big(\frac{a}{\e^ut}\Big)-g\Big(\frac{b}{t}\Big)\Big|^2\d t = b\int_0^\infty|g(\e^zy)-g(y)|^2\frac{\d y}{y^2} \leq b\omega_g(d) ,
\]
where
\[
 \omega_g(d) \ov{\mathrm{def}}{=} \sup_{|z| \leq d}\int_0^\infty|g(\e^zy)-g(y)|^2\frac{\d y}{y^2} .
\]
Since $\chi_d(z) = 0$ for $|z| > d$ and $\int_{\R}\chi_d(\log a-\log b-u)^2\d u = 1$, Tonelli's theorem gives
\begin{equation}
\label{eq:qshift-R}
\begin{split}
 \big\|Y_g(s)R_l(u)-R_l(u)Y_g(t)\big\|_\Sigma^2
 &\leq \omega_g(d)\sum_l\sum_{a,b > 0}b\big\|P_a\widetilde K_lP_b\big\|_2^2 \\
 &\leq \omega_g(d)\sum_{b > 0}b\sum_l\big\|\widetilde K_lP_b\big\|_2^2 = \omega_g(d)\Tr A ,
\end{split}
\end{equation}
since $\sum_l\|\widetilde K_lP_b\|_2^2 = \Tr P_b$ by \eqref{eq:kraus}. For $|z| \leq d \leq 1$ the function $y \mapsto g(\e^zy)-g(y)$ vanishes outside $[\tfrac{a_0'}{\e},\e b_0']$ and tends to zero uniformly as $z \to 0$, by the uniform continuity of $g$. Hence $\omega_g(d) \to 0$ as $d \to 0^+$.

We now compare $\mathsf U_l \ov{\mathrm{def}}{=} Y_g(s)\widetilde L_l(u)$ and $\mathsf V_l \ov{\mathrm{def}}{=} \widetilde L_l(u)Y_g(t)$, regarded as families indexed by $l$ and depending on $(t,u)$, with $s = \e^ut$. Since $g$ vanishes outside $[a_0',b_0']$, we have $Y_g(t) = Y_g(t)\Pi(t) = \Pi(t)Y_g(t)$, hence $\mathsf V_l = \mathsf V_l\Pi(t)$ and
\[
 \begin{aligned}
 \mathsf U_l\Pi(t)-\mathsf V_l &= Y_g(s)\big(\widetilde L_l(u)-R_l(u)\big)\Pi(t) \\
 &\quad +\big(Y_g(s)R_l(u)-R_l(u)Y_g(t)\big)\Pi(t) \\
 &\quad +\big(R_l(u)-\widetilde L_l(u)\big)\Pi(t)Y_g(t) .
 \end{aligned}
\]
With $\|Y_g\| \leq \|g\|_\infty$, the preceding estimates give, at fixed $d$,
\begin{equation}
\label{eq:qshift-b}
 \limsup_{j \to \infty}\big\|\mathsf U_l\Pi(t)-\mathsf V_l\big\|_\Sigma \leq \big(\omega_g(d)\Theta_0\big)^{\frac{1}{2}} .
\end{equation}
To remove $\Pi(t)$, note that $\mathsf U_l(1-\Pi(t))$ is orthogonal, for the Hilbert--Schmidt inner product at each $(t,u)$, to every matrix of the form $X\Pi(t)$, so that, with $\mathsf a \ov{\mathrm{def}}{=} \|\mathsf V_l\|_\Sigma$ and $\mathsf b \ov{\mathrm{def}}{=} \|\mathsf U_l\Pi(t)-\mathsf V_l\|_\Sigma$,
\[
 \|\mathsf U_l-\mathsf V_l\|_\Sigma^2 = \mathsf b^2+\|\mathsf U_l\|_\Sigma^2-\|\mathsf U_l\Pi(t)\|_\Sigma^2 ,
 \quad
 \|\mathsf U_l\Pi(t)\|_\Sigma^2 = \|\mathsf V_l+(\mathsf U_l\Pi(t)-\mathsf V_l)\|_\Sigma^2 \geq \mathsf a^2+\mathsf b^2-2\mathsf a\mathsf b .
\]
By \eqref{eq:qmarg} for $\widetilde L$, $\|\mathsf U_l\|_\Sigma^2 \leq (1+\delta)\e^d\|Y_g\|_{\L^2(\ttau)}^2 = (1+\delta)\e^d\mathsf a^2$. Consequently, we obtain the direct bound
\begin{equation}
\label{eq:qshift-removal}
 \mathfrak d_{\widetilde L}(Y_g)^2 = \|\mathsf U_l-\mathsf V_l\|_\Sigma^2 \leq \big((1+\delta)\e^d-1\big)\mathsf a^2+2\mathsf a\mathsf b .
\end{equation}
By \eqref{eq:qband}, $\mathsf a^2 \leq \Theta_0\int_0^\infty|g(y)|^2y^{-2}\d y$, a bound independent of $j$ and $d$. Since $\delta = o(1)$, \eqref{eq:qshift-b} and \eqref{eq:qshift-removal} give
\[
 \limsup_{j \to \infty}\mathfrak d_{\widetilde L_d}(Y_g)^2 \leq (\e^d-1)\Theta_0\int_0^\infty|g(y)|^2\frac{\d y}{y^2}+2\Theta_0\Big(\int_0^\infty|g(y)|^2\frac{\d y}{y^2}\Big)^{\frac{1}{2}}\omega_g(d)^{\frac{1}{2}} ,
\]
which tends to zero as $d \to 0^+$. Thus \eqref{eq:qenergy} holds for $Y_g$, with $\widetilde L$ in place of $L$.

This also handles the kernel of $A$. In particular no estimate on the inverse of its smallest positive eigenvalue was used in removing $\Pi(t)$. We extend this to the functions $g$ which are continuous on $[0,\infty)$ with $g(0) = 0$ and $\int_0^\infty|g(y)|^2y^{-2}\d y < \infty$. For two such functions $g,g'$, the seminorm property, \eqref{eq:qmarg} and \eqref{eq:qband} give
\begin{equation}
\label{eq:qshift-approx}
 \mathfrak d_{\widetilde L}(Y_g-Y_{g'}) \leq \Big(1+\big((1+\delta)\e^d\big)^{\frac{1}{2}}\Big)\|Y_{g-g'}\|_{\L^2(\ttau)} \leq 4\Theta_0^{\frac{1}{2}}\Big(\int_0^\infty|g(y)-g'(y)|^2\frac{\d y}{y^2}\Big)^{\frac{1}{2}} ,
\end{equation}
for $\delta \leq 1$ and $d \leq 1$, since $1+\sqrt{2\e} < 4$. The continuous functions with compact support in $(0,\infty)$ are dense in $\L^2((0,\infty),y^{-2}\d y)$, and the bound \eqref{eq:qshift-approx} is uniform in $j$ and $d$. Hence \eqref{eq:qenergy} holds for $Y_g$ with $\widetilde L$ in place of $L$. We apply this to $\mathsf g_R(y) \ov{\mathrm{def}}{=} \min(y^2,R)$ for a real number $R \geq 1$, which is continuous on $[0,\infty)$ with $\mathsf g_R(0) = 0$, and for which $\int_0^\infty\mathsf g_R(y)^2y^{-2}\d y = \int_0^{\sqrt R}y^2\d y+\int_{\sqrt R}^\infty R^2y^{-2}\d y = \tfrac{R^{\frac{3}{2}}}{3}+R^{\frac{3}{2}} < \infty$. Since $H(t) = (\tfrac{A}{t})^2$, we have $Y_{\mathsf g_R}(t) = \min(H(t),R) = g_R(T(t)) = H^{[R]}(t)$, the truncation \eqref{eq:HR}, where $g_R$ is the function of Section~\ref{sec:words}, defined on $[0,1]$, and $T$ is the field \eqref{eq:column}. The two functions $\mathsf g_R$ and $g_R$ are different, but they define the same field $H^{[R]}$. By \eqref{eq:energy-blocks}, each of the four blocks of $H^{[R]}$ satisfies
\begin{equation}
\label{eq:qenergy-HR}
 \lim_{d \to 0^+}\limsup_{j \to \infty}\mathfrak d_{L_d}\big((H^{[R]})_{ab}\big) = 0 ,\quad a,b \in \{1,2\},\ R \geq 1 .
\end{equation}

\emph{Step 6: the window fields.} We use three elementary properties of the intertwining energy, valid for any $d \in (0,1]$ when $\delta \leq 1$. First, for a selfadjoint field $X$ and a Lipschitz function $q \co \R \to \Cbb$ with constant $\Lip(q)$, we have $\mathfrak d_L(q(X)) \leq \Lip(q)\mathfrak d_L(X)$. Indeed, at fixed $(t,u,l)$, write the entries of $L_l(u)$ between orthonormal eigenbases $(\xi_\alpha)$ of $X(s)$ and $(\zeta_\beta)$ of $X(t)$, with eigenvalues $x_\alpha$ and $y_\beta$. The entries of $q(X(s))L_l(u)-L_l(u)q(X(t))$ are $(q(x_\alpha)-q(y_\beta))\la L_l(u)\zeta_\beta,\xi_\alpha\ra$, those of $X(s)L_l(u)-L_l(u)X(t)$ are $(x_\alpha-y_\beta)\la L_l(u)\zeta_\beta,\xi_\alpha\ra$, and we sum the squares of the moduli. Secondly, for bounded fields $X,Y$, writing $\|X\|_\infty \ov{\mathrm{def}}{=} \sup_{t > 0}\|X(t)\|$, we have
\[
 \mathfrak d_L(XY) \leq \|X\|_\infty\mathfrak d_L(Y)+\|Y\|_\infty\mathfrak d_L(X) ,
\]
since $X(s)Y(s)L_l(u)-L_l(u)X(t)Y(t) = X(s)(Y(s)L_l(u)-L_l(u)Y(t))+(X(s)L_l(u)-L_l(u)X(t))Y(t)$. Thirdly, as in \eqref{eq:qshift-approx}, $\mathfrak d_L(Y-Y') \leq 4\|Y-Y'\|_{\L^2(\ttau)}$ for fields with $\|Y-Y'\|_{\L^2(\ttau)} < \infty$.

\emph{The bands.} We use the notation of the proof of Proposition~\ref{prop:windows}, with the mass bound $\Theta_0$ in place of $B$ there. The estimates \eqref{eq:band-smoothing}, \eqref{eq:band-truncation} and \eqref{eq:compression-truncation} of that proof, and the identity \eqref{eq:rankR}, concern a single pair of mass at most $B$ and do not use the second pair $\bd'$ of that proof. From that proof we only use the functions $\chi_{k,\eta}$ and $\tilde\chi_{k,\eta}$ and these estimates; the letters $A$ and $u$ keep their meaning of the present proof, namely the matrix \eqref{eq:column-modulus} and the real variable of the family $L$. Let $1 \leq k \leq 16$, $\eta \in (0,\tfrac{1}{62}]$ and $R \geq 1$. Put $X_R \ov{\mathrm{def}}{=} (H^{[R]})_{11}$ and $V_R \ov{\mathrm{def}}{=} X_R(1+X_R)^{-1}$. Then $\tilde\chi_{k,\eta}(V_R) = q_{k,\eta}(X_R)$ with $q_{k,\eta}(x) \ov{\mathrm{def}}{=} \chi_{k,\eta}(\sqrt{x})$ for $x \geq 0$, extended by zero on $(-\infty,0)$. The function $\chi_{k,\eta}$ is Lipschitz with constant $\tfrac{1}{2\eta}$ and vanishes on $[0,1-\eta] \supset [0,\tfrac{1}{2}]$, and $x \mapsto \sqrt{x}$ is $1$-Lipschitz on $[\tfrac{1}{4},\infty)$. Hence $q_{k,\eta}$ vanishes on $(-\infty,\tfrac{1}{4}]$ and is Lipschitz on $\R$ with constant $\tfrac{1}{2\eta}$. By \eqref{eq:band-smoothing}, \eqref{eq:band-truncation} and \eqref{eq:rankR}, integrated over the scale,
\[
 \big\|E_k-q_{k,\eta}(X_R)\big\|_{\L^2(\ttau)} \leq (36\eta\Theta_0)^{\frac{1}{2}}+\frac{C_1}{\eta}\Big(\frac{\Theta_0}{\sqrt R}\Big)^{\frac{1}{2}} ,
\]
where $C_1$ is the absolute constant denoted by $C$ in \eqref{eq:band-truncation}, so that $\tfrac{C_1}{\eta}$ is the Lipschitz constant of $\tilde\chi_{k,\eta}$ on $[0,1]$ used there. We write $C_1$ since the letter $C$ denotes the constant of Lemma~\ref{lem:qmod} in Step 4. In detail, $E_k-q_{k,\eta}(X_R) = (E_k-\chi_{k,\eta}(\sqrt{H_{11}}))+(\tilde\chi_{k,\eta}(V)-\tilde\chi_{k,\eta}(V_R))$ with $V \ov{\mathrm{def}}{=} H_{11}(1+H_{11})^{-1}$, since $\chi_{k,\eta}(\sqrt{H_{11}}) = \tilde\chi_{k,\eta}(V)$; the first term has norm at most $(36\eta\Theta_0)^{\frac{1}{2}}$ by \eqref{eq:band-smoothing}, and the square of the norm of the second one is at most $\tfrac{C_1^2}{\eta^2}\int_0^\infty r_R(s)\d s \leq \tfrac{C_1^2}{\eta^2}\tfrac{\Theta_0}{\sqrt R}$ by \eqref{eq:band-truncation} and \eqref{eq:rankR}. Consequently,
\[
 \mathfrak d_L(E_k) \leq \frac{1}{2\eta}\mathfrak d_L(X_R)+4(36\eta\Theta_0)^{\frac{1}{2}}+\frac{4C_1}{\eta}\Big(\frac{\Theta_0}{\sqrt R}\Big)^{\frac{1}{2}} .
\]
By \eqref{eq:qenergy-HR}, the first term has an upper limit as $j \to \infty$ which tends to zero as $d \to 0^+$, for fixed $\eta$ and $R$. Choosing first $\eta$ small and then $R$ large, we obtain \eqref{eq:qenergy} for $E_k$, and then for $E = \sum_{k=1}^{16}E_k$ by the triangle inequality.

\emph{The compression.} Let $R \geq 1$ and $\theta \in (0,1]$, and put $\mathcal A_R \ov{\mathrm{def}}{=} \sym((H^{[R]})_{21}) = \tfrac{1}{2}((H^{[R]})_{21}+(H^{[R]})_{12})$, since $((H^{[R]})_{21})^* = (H^{[R]})_{12}$. This is the field denoted by $A_R$ in the proof of Proposition~\ref{prop:windows}; we write $\mathcal A_R$, since the letter $A$ denotes the matrix \eqref{eq:column-modulus} in the present proof, and since the letter $\Xi$ is used in \eqref{eq:common-weight}. Then $\|\mathcal A_R\|_\infty \leq R$ and, by \eqref{eq:qenergy-HR} and since $\mathfrak d_L(\mathcal A_R) \leq \tfrac{1}{2}(\mathfrak d_L((H^{[R]})_{21})+\mathfrak d_L((H^{[R]})_{12}))$ by the seminorm property, $\mathcal A_R$ satisfies \eqref{eq:qenergy}. By the product rule, with $\|E\|_\infty \leq 1$,
\[
 \mathfrak d_L(E\mathcal A_RE) \leq 2R\mathfrak d_L(E)+\mathfrak d_L(\mathcal A_R) .
\]
Since the function $f$ of Section~\ref{sec:words} is $1$-Lipschitz, $\mathfrak d_L(f(E\mathcal A_RE)) \leq \mathfrak d_L(E\mathcal A_RE)$. By \eqref{eq:compression-truncation}, in which $A_R = \mathcal A_R$, we have $\|S-f(E\mathcal A_RE)\|_{\L^2(\ttau)} \leq 2C_{f,\theta}(\tfrac{\Theta_0}{\sqrt R})^{\frac{1}{2}}+2\theta\Theta_0^{\frac{1}{2}}$. Hence
\[
 \mathfrak d_L(S) \leq 2R\mathfrak d_L(E)+\mathfrak d_L(\mathcal A_R)+8C_{f,\theta}\Big(\frac{\Theta_0}{\sqrt R}\Big)^{\frac{1}{2}}+8\theta\Theta_0^{\frac{1}{2}} .
\]
For fixed $R$ and $\theta$, the upper limit as $j \to \infty$ of the first two terms tends to zero as $d \to 0^+$, by the result for $E$ and by \eqref{eq:qenergy-HR}. Choosing first $\theta$ small and then $R$ large, we obtain \eqref{eq:qenergy} for $S$. This completes the proof.
\end{proof}


\subsection{A uniform lower bound for recovery}
\label{subsec:uniform-recovery}

Let $C_0$, $c$ and $B_0$ be as in Theorem~\ref{thm:gap}. Decreasing $c$ if necessary, which preserves \eqref{eq:gap}, we assume that $0 < c < B_0$. For a pair $\bd = (b_1,b_2)$ of square matrices with $\|b_1\|_1 > 0$ and an integer $p \geq 1$, we put
\begin{equation}
\label{eq:Gp}
 G_p(\bd) \ov{\mathrm{def}}{=} (\phi_{\bd}\ot\phi_{\bd}^{\oppo})\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big) ,
\end{equation}
where $\specgap$ is the product corner field \eqref{eq:specgap} computed with $\bd' = \bd$. Thus the left-hand side of \eqref{eq:gap} is $\lim_{j \to \infty}G_p(\bd^{(j)})$. We fix once and for all a real smooth function $\chi$ supported in $[-1,1]$ with $\int_{\R}\chi^2 = 1$, which is used in Lemma~\ref{lem:qshift}. For $0 < d \leq 1$ we put $\mathfrak b_d \ov{\mathrm{def}}{=} \tfrac{1}{2\pi}\|\widehat\chi_d\|_{\L^1(\R)}$. Since $\widehat\chi_d(v) = d^{\frac{1}{2}}\widehat\chi(dv)$, we have $\mathfrak b_d = d^{-\frac{1}{2}}\tfrac{1}{2\pi}\|\widehat\chi\|_{\L^1(\R)}$, which is finite and positive, since $\widehat\chi$ is a nonzero Schwartz function.

\begin{prop}
\label{prop:qmoment}
There are constants $\epsi_0 > 0$ and $C_* > 0$, depending only on $C_0$, $c$, $B_0$ and $\chi$, with the following property. Let $D,n \geq 1$ be integers and let $\bd = (b_1,b_2)$ be a pair of $n \times n$ matrices with $\|b_1\|_1+\|b_2\|_1 \leq 4$, $\|b_1\|_1 \geq \tfrac{1}{2}$ and $\varrho_D(\bd) < \epsi_0$. Then
\begin{equation}
\label{eq:qmoment}
 G_p(\bd) \geq \frac{1}{C_*D^2}\Big(1-\frac{c}{2B_0}\Big)^p \quad \text{for every integer } p \geq 1 .
\end{equation}
\end{prop}

\begin{proof}
\emph{Step 0: the constants.} Put
\[
 \eta_* \ov{\mathrm{def}}{=} \min\Big(\frac{1}{8},\frac{1}{8}\sqrt{\frac{c}{2}}\Big) .
\]
In Step 1 we choose $d \in (0,1]$ and $\epsi_0 > 0$ depending only on $\eta_*$, $C_0$ and $\chi$. Then we choose $M_0 \geq 1$ such that
\begin{equation}
\label{eq:qM0}
 \Big(\frac{2\e}{M_0}\Big)^{\frac{1}{2}} \leq \min\Big(\frac{1}{8},\frac{1}{16\sqrt{17}C_0}\sqrt{\frac{c}{2}}\Big) ,
\end{equation}
and we put $C_* \ov{\mathrm{def}}{=} 64\mathfrak b_d^2M_0$. Thus $\eta_*$, $d$, $\epsi_0$, $M_0$ and $C_*$ depend only on $C_0$, $c$ and $\chi$, through the fixed choices of Section~\ref{sec:words}. The constant $B_0$ enters these constants only through the condition $c < B_0$ imposed above, and it is used only in Step 5.

\emph{Step 1: a fixed filter.} We claim that there exist $d \in (0,1]$ and $\epsi_0 > 0$, depending only on $\eta_*$, $C_0$ and $\chi$, with the following property. For any $n \geq 1$, any pair $\bd$ of $n \times n$ matrices with $\|b_1\|_1+\|b_2\|_1 \leq 4$, any channel $\Phi$ on $\M_n$ such that $\varrho \ov{\mathrm{def}}{=} \sum_{i=1}^{2}\|\Phi(b_i)-b_i\|_1 < \epsi_0$ and any Kraus family $(K_l)$ of $\Phi$, the number $\delta$ and the matrix $h$ of \eqref{eq:common-weight}, computed with $\alpha \ov{\mathrm{def}}{=} \varrho+\epsi_0$, and the family $L = (L_{l,d}(u))$ of \eqref{eq:qshift} of width $d$ satisfy
\begin{equation}
\label{eq:qfilter}
 \delta \leq 1 ,\quad \mathfrak d_L(E) \leq \eta_* ,\quad \sum_{\nu=1}^{17}\mathfrak d_L(\mathcal Z_\nu)^2 \leq \eta_*^2 ,
\end{equation}
where $\mathcal Z = (E_1,\ldots,E_{16},S)$ is the system \eqref{eq:window} of $\bd$ and $E = \sum_kE_k$.

Suppose that the claim is false. Then, for all integers $1 \leq k \leq N$, applying the negation of the claim with the width $\tfrac{1}{k}$ in place of $d$ and with the threshold $\tfrac{1}{N}$ in place of $\epsi_0$, we obtain an integer $n_{k,N}$, a pair $\bd_{k,N}$ of mass at most $4$, a channel $\Phi_{k,N}$ with $\varrho_{k,N} < \tfrac{1}{N}$ and a Kraus family of $\Phi_{k,N}$ for which, with $\alpha_{k,N} \ov{\mathrm{def}}{=} \varrho_{k,N}+\tfrac{1}{N}$ and at the width $\tfrac{1}{k}$, one of the three inequalities of \eqref{eq:qfilter} fails. We arrange these data in one sequence indexed by $j \geq 1$, by enumerating the pairs $(k,N)$ with $1 \leq k \leq N$ by increasing $N$, and for fixed $N$ by increasing $k$. Along this sequence $N \to \infty$, hence $\varrho = o(1)$ and $0 < \alpha < \tfrac{2}{N} = o(1)$, and the masses are at most $4$. By Lemma~\ref{lem:qshift}, applied with $\Theta_0 = 4$, we have $\delta = o(1)$, and \eqref{eq:qenergy} holds for each of the eighteen fields $Y \in \{E,E_1,\ldots,E_{16},S\}$. Hence there is an integer $k_0 \geq 1$ such that $\limsup_{j \to \infty}\mathfrak d_{L_{1/k_0}}(Y) < \tfrac{\eta_*}{\sqrt{17}}$ for each of these eighteen fields. Consequently, for all but finitely many indices $j$ we have $\delta \leq 1$ and $\mathfrak d_{L_{1/k_0}}(Y) < \tfrac{\eta_*}{\sqrt{17}}$ for the eighteen fields, which implies the three inequalities of \eqref{eq:qfilter} at the width $\tfrac{1}{k_0}$. However, the infinitely many indices $j$ corresponding to the pairs $(k_0,N)$, $N \geq k_0$, violate one of these inequalities at the width $\tfrac{1}{k_0}$. For clarity, the index of $(k_0,N)$ in this enumeration is $\tfrac{N(N-1)}{2}+k_0$, and the calculation of $h$ for this entry does not depend on the width tested. Thus the fixed width is tested infinitely often on exactly the counterexamples selected for it. This contradiction proves the claim. We fix such $d$ and $\epsi_0$, and then $M_0$ and $C_*$ as in Step 0.

\emph{Step 2: a bound on the Kraus operators and a cutoff on the output.} Let $\bd$ be as in the statement. Since $\varrho_D(\bd) < \epsi_0$, there are channels $\Gamma \co (\M_n)_* \to (\M_D)_*$ and $\Psi \co (\M_D)_* \to (\M_n)_*$ such that $\Phi \ov{\mathrm{def}}{=} \Psi\Gamma$ satisfies $\varrho = \sum_{i=1}^{2}\|\Phi(b_i)-b_i\|_1 < \epsi_0$. Let $(K_l)_{l \in \Lambda}$ be a Kraus family of the channel $\Phi$ on $\M_n$, and let $h$, $\delta$ and $L_l(u) = L_{l,d}(u)$ be as in Step 1, so that \eqref{eq:qfilter} holds.

We identify $\M_n$ with $\Cbb^n \ot \Cbb^n$ through the unitary map $\vecop \co S_2^n \to \Cbb^n \ot \Cbb^n$ defined by $\vecop(xy^*) \ov{\mathrm{def}}{=} x \ot \ovl{y}$, where $\ovl{y}$ is the vector of the complex conjugate coordinates of $y$ in the canonical basis. Then $\vecop(K) = \sum_{i,j}K_{ij}e_i \ot e_j$ and
\begin{equation}
\label{eq:vec}
 \vecop(XKY) = (X \ot Y^{\mathsf T})\vecop(K) ,\quad X,K,Y \in \M_n ,
\end{equation}
as one checks on $K = xy^*$, since $XKY = (Xx)(Y^*y)^*$ and $\ovl{Y^*y} = Y^{\mathsf T}\ovl{y}$. Put $\Omega \ov{\mathrm{def}}{=} \Psi(I_D) \in \M_n$, which is positive with $\Tr\Omega = D$. We claim that
\begin{equation}
\label{eq:qchoi}
 \sum_{l \in \Lambda}\vecop(K_l)\vecop(K_l)^* \leq D\Omega \ot I_n .
\end{equation}
Let $\zeta \ov{\mathrm{def}}{=} \sum_{a=1}^{n}e_a \ot e_a$. Then $\vecop(K) = (K \ot I_n)\zeta$, so that the left-hand side of \eqref{eq:qchoi} is $\sum_l(K_l \ot I_n)\zeta\zeta^*(K_l \ot I_n)^* = (\Phi \ot \Id_{\M_n})(\zeta\zeta^*)$. Put $Z \ov{\mathrm{def}}{=} (\Gamma \ot \Id_{\M_n})(\zeta\zeta^*) \in \M_D \ot \M_n$. It is positive since $\Gamma$ is completely positive, and its partial trace over $\M_D$ is $(\Tr \ot \Id)(\zeta\zeta^*) = \sum_{a,b}\Tr(e_{ab})e_{ab} = I_n$, since $\Gamma$ preserves the trace. Write $Z = [Z_{ab}]_{a,b=1}^{D}$ with blocks $Z_{ab} \in \M_n$. Then $Z_{aa} \geq 0$ and $\sum_aZ_{aa} = I_n$, so that $Z_{aa} \leq I_n$. For $\xi = \sum_{a=1}^{D}e_a \ot \xi_a$, the Cauchy--Schwarz inequality gives
\[
 \la Z\xi,\xi\ra = \Big\|\sum_{a=1}^{D}Z^{\frac{1}{2}}(e_a \ot \xi_a)\Big\|^2 \leq D\sum_{a=1}^{D}\big\|Z^{\frac{1}{2}}(e_a \ot \xi_a)\big\|^2 = D\sum_{a=1}^{D}\la Z_{aa}\xi_a,\xi_a\ra \leq D\|\xi\|^2 .
\]
Hence $Z \leq DI_D \ot I_n$. Since $\Psi \ot \Id_{\M_n}$ is positive, we obtain $(\Phi \ot \Id)(\zeta\zeta^*) = (\Psi \ot \Id)(Z) \leq D\Psi(I_D) \ot I_n$, which is \eqref{eq:qchoi}.

As in Step 4 of the proof of Lemma~\ref{lem:qshift}, Fourier inversion gives
\[
 L_l(u) = \frac{1}{2\pi}\int_{\R}\widehat\chi_d(v)\e^{-\i vu}h^{\i v}K_lh^{-\i v}\d v .
\] By \eqref{eq:vec}, $\vecop(h^{\i v}K_lh^{-\i v}) = \mathsf W_v\vecop(K_l)$ with $\mathsf W_v \ov{\mathrm{def}}{=} h^{\i v} \ot (h^{-\i v})^{\mathsf T} = h^{\i v} \ot \ovl{h^{\i v}}$, a unitary, where $\ovl{X}$ denotes the entrywise complex conjugate of a matrix $X$. Let $\nu_d$ be the probability measure $\tfrac{1}{2\pi \mathfrak b_d}|\widehat\chi_d(v)|\d v$ on $\R$. For $\xi \in \Cbb^n \ot \Cbb^n$, the Cauchy--Schwarz inequality for $\nu_d$ and \eqref{eq:qchoi} give
\begin{align*}
 \sum_l\big|\la\vecop(L_l(u)),\xi\ra\big|^2
 &\leq \mathfrak b_d^2\sum_l\int_{\R}\big|\la \mathsf W_v\vecop(K_l),\xi\ra\big|^2\d\nu_d(v) \\
 &= \mathfrak b_d^2\int_{\R}\Big\la\Big(\sum_l\vecop(K_l)\vecop(K_l)^*\Big)\mathsf W_v^*\xi,\mathsf W_v^*\xi\Big\ra\d\nu_d(v) \\
 &\leq \mathfrak b_d^2D\int_{\R}\big\la \mathsf W_v(\Omega \ot I_n)\mathsf W_v^*\xi,\xi\big\ra\d\nu_d(v)
 = \mathfrak b_d^2D\big\la(\Omega_d \ot I_n)\xi,\xi\big\ra ,
\end{align*}
where $\Omega_d \ov{\mathrm{def}}{=} \int_{\R}h^{\i v}\Omega h^{-\i v}\d\nu_d(v)$, since $\mathsf W_v(\Omega \ot I_n)\mathsf W_v^* = h^{\i v}\Omega h^{-\i v} \ot I_n$. The matrix $\Omega_d$ is positive with $\Tr\Omega_d = \Tr\Omega = D$. We have obtained
\begin{equation}
\label{eq:qchoibound}
 \sum_{l \in \Lambda}\vecop(L_l(u))\vecop(L_l(u))^* \leq \mathfrak b_d^2D\Omega_d \ot I_n ,\quad u \in \R .
\end{equation}
Put $R \ov{\mathrm{def}}{=} M_0D$ and $Q_s \ov{\mathrm{def}}{=} \one_{[0,Rs]}(\Omega_d)$ for $s > 0$. Summing over the eigenvalues $\omega$ of $\Omega_d$, counted with multiplicity, we obtain
\begin{equation}
\label{eq:qcutoff}
 \int_0^\infty\Tr(I_n-Q_s)\d s = \sum_{\omega}\int_0^\infty\one_{(Rs,\infty)}(\omega)\d s = \frac{\Tr\Omega_d}{R} = \frac{1}{M_0} .
\end{equation}
Here $\int_0^\infty\one_{(Rs,\infty)}(\omega)\d s = \tfrac{\omega}{R}$ for each eigenvalue $\omega \geq 0$, and $\Tr\Omega_d = D$. In this proof the letter $R$ always denotes the cutoff $M_0D$; it is not related to the truncation level $R$ and to the matrices $R_l(u)$ of the proof of Lemma~\ref{lem:qshift}.

\emph{Step 3: a state of small energy.} For $l \in \Lambda$ and $(t,u) \in (0,\infty) \times \R$, with $s = \e^ut$, put
\[
 W_l(t,u) \ov{\mathrm{def}}{=} E(s)Q_sL_l(u)E(t) ,\quad V_l(t,u) \ov{\mathrm{def}}{=} E(s)L_l(u)E(t) .
\]
These families are not related to the partial isometry $W$ and to the matrices $V_l$ of the proof of Lemma~\ref{lem:qshift}, nor to the unitaries $\mathsf W_v$ of Step 2. Then $W_l(t,u)$ belongs to the space $\mathcal K(s,t)$ of Section~\ref{sec:gap} for the pair $\bd$ with itself. Since $W_l-V_l = -E(s)(I_n-Q_s)L_l(u)E(t)$, the second estimate of \eqref{eq:qmarg}, applied to the field $s \mapsto I_n-Q_s$, together with \eqref{eq:qcutoff}, $\delta \leq 1$ and $d \leq 1$, gives
\[
 \|W-V\|_\Sigma \leq \big\|(I_n-Q_{\e^ut})L_l(u)\big\|_\Sigma \leq \Big(\frac{(1+\delta)\e^d}{M_0}\Big)^{\frac{1}{2}} \leq \Big(\frac{2\e}{M_0}\Big)^{\frac{1}{2}} .
\]
Since $(I_n-E(s))E(s) = 0$, we have $V_l-L_l(u)E(t) = -(I_n-E(s))\big(L_l(u)E(t)-E(s)L_l(u)\big)$, hence $\|V-L_l(u)E(t)\|_\Sigma \leq \mathfrak d_L(E) \leq \eta_*$. By the first identity of \eqref{eq:qmarg} and \eqref{eq:tauE}, $\|L_l(u)E(t)\|_\Sigma = \|E\|_{\L^2(\ttau)} = \ttau(E)^{\frac{1}{2}} = (\tfrac{1}{2}\|b_1\|_1)^{\frac{1}{2}} \geq \tfrac{1}{2}$. Put $\mu \ov{\mathrm{def}}{=} \|W\|_\Sigma^2$. By the triangle inequality and \eqref{eq:qM0},
\[
 \sqrt{\mu} \geq \frac{1}{2}-\eta_*-\Big(\frac{2\e}{M_0}\Big)^{\frac{1}{2}} \geq \frac{1}{4} .
\]
For $1 \leq \nu \leq 17$ we have $\mathcal Z_\nu = E\mathcal Z_\nu E$, hence $\mathcal Z_\nu(s)V_l-V_l\mathcal Z_\nu(t) = E(s)\big(\mathcal Z_\nu(s)L_l(u)-L_l(u)\mathcal Z_\nu(t)\big)E(t)$, so that $\|\mathcal Z_\nu(s)V-V\mathcal Z_\nu(t)\|_\Sigma \leq \mathfrak d_L(\mathcal Z_\nu)$. Moreover $\|\mathcal Z_\nu\| \leq C_0$, since the bands are projections, $C_0 \geq 1$ and $\|S\| \leq \|f\|_\infty = C_0$. Hence $\|\mathcal Z_\nu(s)(W-V)-(W-V)\mathcal Z_\nu(t)\|_\Sigma \leq 2C_0\|W-V\|_\Sigma$. By the Minkowski inequality in $\ell^2(\{1,\ldots,17\})$, \eqref{eq:qfilter} and \eqref{eq:qM0},
\[
 \bigg(\sum_{\nu=1}^{17}\big\|\mathcal Z_\nu(s)W-W\mathcal Z_\nu(t)\big\|_\Sigma^2\bigg)^{\frac{1}{2}} \leq \eta_*+2\sqrt{17}C_0\Big(\frac{2\e}{M_0}\Big)^{\frac{1}{2}} \leq \frac{1}{4}\sqrt{\frac{c}{2}} .
\]
For a bounded product corner field $F$ of $\bd$ in the sense of Section~\ref{sec:gap}, put
\[
 \psi(F) \ov{\mathrm{def}}{=} \frac{1}{\mu}\sum_{l \in \Lambda}\int_{\R}\int_0^\infty\big\la F(\e^ut,t)W_l(t,u),W_l(t,u)\big\ra\d t\d u .
\]
The substitution $(u,t) \mapsto (\e^ut,t)$ has strictly positive Jacobian $\e^ut$, so changing a representative on a product null set does not affect the integral. The integrand is measurable and bounded by $\sup_{s,t}\|F(s,t)\|\|W_l(t,u)\|_2^2$, which is integrable. Hence $\psi$ is a positive linear functional on the bounded product corner fields with $\psi(1) = \tfrac{1}{\mu}\|W\|_\Sigma^2 = 1$, that is a state. By \eqref{eq:specgap-form} and the last two estimates,
\begin{equation}
\label{eq:qsmall}
 \psi(\specgap) = \frac{1}{\mu}\sum_{\nu=1}^{17}\big\|\mathcal Z_\nu(s)W-W\mathcal Z_\nu(t)\big\|_\Sigma^2 \leq 16 \cdot \frac{c}{32} = \frac{c}{2} .
\end{equation}

\emph{Step 4: domination by the product trace.} Let $F$ be a bounded positive product corner field. For $s,t > 0$ let $\widetilde F(s,t)$ be the positive operator on $\Cbb^n \ot \Cbb^n$ which corresponds through $\vecop$ to $F(s,t)$ on the subspace $\vecop(\mathcal K(s,t))$ and vanishes on its orthogonal complement. By \eqref{eq:vec}, $\vecop(\mathcal K(s,t))$ is the range of the projection $E(s) \ot E(t)^{\mathsf T}$, and $\vecop(W_l(t,u)) = (E(s)Q_s \ot E(t)^{\mathsf T})\vecop(L_l(u))$. Since $E(t)$ is a selfadjoint projection, so is $E(t)^{\mathsf T}$. Hence, by \eqref{eq:qchoibound} and since $Q_s\Omega_dQ_s \leq RsQ_s$ and $E(s)Q_sE(s) \leq E(s)$,
\begin{align*}
 \sum_l\vecop(W_l(t,u))\vecop(W_l(t,u))^*
 &\leq \mathfrak b_d^2DE(s)Q_s\Omega_dQ_sE(s) \ot E(t)^{\mathsf T} \\
 &\leq \mathfrak b_d^2DRsE(s) \ot E(t)^{\mathsf T} .
\end{align*}
Since $\widetilde F(s,t) \geq 0$, we obtain
\begin{align*}
 \sum_l\big\la F(s,t)W_l(t,u),W_l(t,u)\big\ra
 &= \Tr\Big(\widetilde F(s,t)\sum_l\vecop(W_l(t,u))\vecop(W_l(t,u))^*\Big) \\
 &\leq \mathfrak b_d^2DRs\Tr_{\mathcal K(s,t)}\big(F(s,t)\big) .
\end{align*}
At fixed $t$, the substitution $s = \e^ut$ gives $\d s = s\d u$. Hence, by Tonelli's theorem,
\[
 \mu\psi(F) \leq \mathfrak b_d^2DR\int_0^\infty\int_0^\infty\Tr_{\mathcal K(s,t)}\big(F(s,t)\big)\d s\d t = \mathfrak b_d^2DR\ttau(E)^2(\phi_{\bd}\ot\phi_{\bd}^{\oppo})(F) .
\]
Since $\mu \geq \tfrac{1}{16}$, $R = M_0D$ and $\ttau(E) = \tfrac{1}{2}\|b_1\|_1 \leq 2$, we conclude that
\begin{equation}
\label{eq:qdom}
 \psi(F) \leq 64\mathfrak b_d^2M_0D^2(\phi_{\bd}\ot\phi_{\bd}^{\oppo})(F) = C_*D^2(\phi_{\bd}\ot\phi_{\bd}^{\oppo})(F) .
\end{equation}
The first factor $D$ comes from the block estimate \eqref{eq:qchoi}. The second comes from the cutoff $R = M_0D$, required here to keep $\tfrac{\Tr(\Omega_d)}{R} = \tfrac{1}{M_0}$ fixed. The factor $64$ is the product of the bounds $\tfrac{1}{\mu} \leq 16$ and $\ttau(E)^2 \leq 4$. All these choices precede the choice of the moment. The cutoff is needed because, at fixed $t$, the substitution $s = \e^ut$ gives $\d u = \tfrac{1}{s}\d s$, hence $\d t\d u = \tfrac{1}{s}\d s\d t$, and the factor $s$ in $Q_s\Omega_dQ_s \leq RsQ_s$ compensates the density $\tfrac{1}{s}$, which is unbounded near $s = 0$. For a composite $\Psi\Gamma$ through a memory algebra $\cal{B} = \bigoplus_{\ell=1}^{N}\M_{d_\ell}$ with blocks of size at most $m$, and for a Kraus family $(K_l)$ of this composite, the argument of \eqref{eq:qchoi}, applied block by block to $(\Gamma \ot \Id_{\M_n})(\zeta\zeta^*) \in \cal{B} \ot \M_n$, only gives $\sum_l\vecop(K_l)\vecop(K_l)^* \leq m\Psi(1_{\cal{B}}) \ot I_n$, where now $\Tr\Psi(1_{\cal{B}}) = \sum_{\ell=1}^{N}d_\ell$ is not bounded in terms of $m$. In this paragraph $\Gamma$, $\Psi$, $(K_l)$ and the number $N$ of blocks refer to such a composite, and not to the channels and the Kraus family of Step 2 or to the integer $N$ of Step 1. For instance, the complete dephasing $z \mapsto \sum_{a=1}^{n}z_{aa}e_{aa}$ of $\M_n$ is a composite through $\bigoplus_{\ell=1}^{n}\M_1$, with $\Gamma(z) = (z_{\ell\ell})_\ell$ and $\Psi((y_\ell)_\ell) = \sum_\ell y_\ell e_{\ell\ell}$. For it $\sum_l\vecop(K_l)\vecop(K_l)^* = \sum_{a=1}^{n}e_{aa} \ot e_{aa}$, which satisfies this bound with $m = 1$ and $\Psi(1_{\cal{B}}) = I_n$, and $\Tr\Psi(1_{\cal{B}}) = n$. Moreover, if $\sum_{a=1}^{n}e_{aa} \ot e_{aa} \leq \theta\Omega' \ot I_n$ for a number $\theta > 0$ and a positive matrix $\Omega'$, then evaluating both sides at $e_a \ot e_a$ gives $1 \leq \theta\Omega'_{aa}$ for each $a$, hence $\theta\Tr\Omega' \geq n$, so that no bound of the form \eqref{eq:qchoi}, that is with $\theta = D$ and $\Omega' = \Omega$, has a product $\theta\Tr\Omega'$ bounded independently of $n$ for this composite. The resulting factor $m\sum_\ell d_\ell$ is therefore not bounded along a sequence in general, which is why classical registers are first removed by Lemma~\ref{lem:qmerge}.

\emph{Step 5: conclusion.} Since $0 \leq \specgap \leq B_0$, the map $g \mapsto \psi(g(\specgap))$ is a positive linear functional on $\C([0,B_0])$ with value one at the constant function $1$. By the Riesz representation theorem, it is given by a probability measure $\nu_\psi$ on $[0,B_0]$, and $\int_{[0,B_0]}x\d\nu_\psi(x) = \psi(\specgap) \leq \tfrac{c}{2}$ by \eqref{eq:qsmall}. Let $p \geq 1$. The function $x \mapsto (1-\tfrac{x}{B_0})^p$ is convex and nonincreasing on $[0,B_0]$. By Jensen's inequality,
\[
 \psi\Big(\Big(1-\frac{\specgap}{B_0}\Big)^p\Big) = \int\Big(1-\frac{x}{B_0}\Big)^p\d\nu_\psi(x) \geq \Big(1-\frac{1}{B_0}\int x\d\nu_\psi(x)\Big)^p \geq \Big(1-\frac{c}{2B_0}\Big)^p .
\]
Applying \eqref{eq:qdom} to the bounded positive field $F = (1-\tfrac{\specgap}{B_0})^p$ gives \eqref{eq:qmoment}.
\end{proof}

\begin{thm}
\label{thm:qrate}
There exists a constant $\epsi_0 > 0$ such that, for every sequence $(\bd^{(j)})_{j \geq 1}$ of pairs of matrices satisfying (G),
\begin{equation}
\label{eq:qrate}
 \inf_{m \geq 1}\ \liminf_{j \to \infty}\ \varrho^{\mathrm{hyb}}_m(\bd^{(j)}) \geq \epsi_0 ,
\end{equation}
that is, for any integer $m \geq 1$,
\[
 \liminf_{j \to \infty}\ \inf_{\Psi,\Gamma}\ \sum_{i=1}^{2}\big\|\Psi\Gamma(b_i^{(j)})-b_i^{(j)}\big\|_1 \geq \epsi_0 ,
\]
where the infimum runs over all the channels $\Gamma \co (\M_{n_j})_* \to \cal{B}_*$ and $\Psi \co \cal{B}_* \to (\M_{n_j})_*$ and over all the memory algebras $\cal{B} = \bigoplus_{\ell=1}^{N}\M_{d_\ell}$ with $N \geq 1$ and $1 \leq d_\ell \leq m$.
\end{thm}

The constant $\epsi_0$ depends only on the choices of $C_0$, $c$, $B_0$ and $\chi$ made once and for all, and it is not explicit.

\begin{proof}
Let $\epsi_0$ and $C_*$ be given by Proposition~\ref{prop:qmoment}. Let $(\bd^{(j)})$ satisfy (G). By (G) at the level $s = 1$, $\|b_i^{(j)}\|_1 \to 1$ for $i = 1,2$. Hence there is $j_1 \geq 1$ such that $\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1 \leq 4$ and $\|b_1^{(j)}\|_1 \geq \tfrac{1}{2}$ for $j \geq j_1$.

\emph{Step 1: one matrix algebra.} Let $D \geq 1$. Since $(1-\tfrac{c}{2B_0})/(1-\tfrac{c}{B_0}) > 1$, there is an integer $p \geq 1$ with
\[
 C_*D^2\Big(1-\frac{c}{B_0}\Big)^p < \Big(1-\frac{c}{2B_0}\Big)^p .
\]
Suppose that $\varrho_D(\bd^{(j)}) < \epsi_0$ for infinitely many $j \geq j_1$. For these $j$, Proposition~\ref{prop:qmoment} gives $G_p(\bd^{(j)}) \geq \tfrac{1}{C_*D^2}(1-\tfrac{c}{2B_0})^p$. By Theorem~\ref{thm:gap}, $G_p(\bd^{(j)})$ converges as $j \to \infty$ to a limit which is at most $(1-\tfrac{c}{B_0})^p$. Hence $(1-\tfrac{c}{B_0})^p \geq \tfrac{1}{C_*D^2}(1-\tfrac{c}{2B_0})^p$, which contradicts the choice of $p$. More explicitly, with $q \ov{\mathrm{def}}{=} \big(1-\tfrac{c}{2B_0}\big)\big(1-\tfrac{c}{B_0}\big)^{-1} > 1$, any integer $p > \max\big(0,\tfrac{\log(C_*D^2)}{\log q}\big)$ suffices, since then $C_*D^2 < q^p$, which is the displayed inequality divided by $(1-\tfrac{c}{B_0})^p > 0$. In this proof the letter $q$ denotes only this ratio; it is not related to the number $q$ of copies in Subsection~\ref{subsec:channels} or to the ratio $q = \tfrac{N}{Mr}$ of the previous sections. Here $p$ is fixed after $D$ and before $j$ tends to infinity. Consequently, $\varrho_D(\bd^{(j)}) \geq \epsi_0$ for all but finitely many $j$. In particular
\begin{equation}
\label{eq:qrate-D}
 \liminf_{j \to \infty}\varrho_D(\bd^{(j)}) \geq \epsi_0 \quad \text{for any integer } D \geq 1 .
\end{equation}

\emph{Step 2: a classical register.} Let $m \geq 1$ and $\eta \in (0,1]$, and let $D$ be the integer \eqref{eq:qnet} with $k = 8$. Let $\bd = (b_1,b_2)$ be a pair of $n \times n$ matrices, and let $\Phi = \Psi\Gamma$ be a composite through a memory algebra with blocks of size at most $m$. For $i = 1,2$ we decompose $b_i = P_{i,1}-P_{i,2}+\i(P_{i,3}-P_{i,4})$, where $P_{i,1}$ and $P_{i,2}$ are the positive and negative parts of the selfadjoint matrix $\Re b_i = \tfrac{1}{2}(b_i+b_i^*)$, and $P_{i,3}$ and $P_{i,4}$ are those of $\Im b_i = \tfrac{1}{2\i}(b_i-b_i^*)$. Then $P_{i,r} \geq 0$ and
\[
 \sum_{r=1}^{4}\Tr(P_{i,r}) = \|\Re b_i\|_1+\|\Im b_i\|_1 \leq 2\|b_i\|_1 .
\]
Put $\omega_{i,r} \ov{\mathrm{def}}{=} \Tr(P_{i,r})^{-1}P_{i,r}$ if $P_{i,r} \neq 0$ and $\omega_{i,r} \ov{\mathrm{def}}{=} \tfrac{1}{n}I_n$ otherwise. These are eight densities. Lemma~\ref{lem:qmerge} applied to them gives channels $\Gamma'$ and $\Psi'$ through $\M_D$ with $\|\Psi'\Gamma'(\omega_{i,r})-\Psi\Gamma(\omega_{i,r})\|_1 \leq \eta$ for all $i,r$. By linearity, since $P_{i,r} = \Tr(P_{i,r})\omega_{i,r}$ in all cases,
\[
 \big\|\Psi'\Gamma'(b_i)-\Psi\Gamma(b_i)\big\|_1 \leq \sum_{r=1}^{4}\Tr(P_{i,r})\eta \leq 2\eta\|b_i\|_1 .
\]
Hence $\varrho_D(\bd) \leq \sum_{i=1}^{2}\|\Psi\Gamma(b_i)-b_i\|_1+2\eta(\|b_1\|_1+\|b_2\|_1)$. Taking the infimum over all composites through memory algebras with blocks of size at most $m$, we obtain
\[
 \varrho_D(\bd) \leq \varrho^{\mathrm{hyb}}_m(\bd)+2\eta\big(\|b_1\|_1+\|b_2\|_1\big) .
\]
We apply this to $\bd = \bd^{(j)}$ and let $j \to \infty$. By \eqref{eq:qrate-D} and since $\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1 \to 2$, we obtain $\liminf_{j \to \infty}\varrho^{\mathrm{hyb}}_m(\bd^{(j)}) \geq \epsi_0-4\eta$. Letting $\eta \to 0$ at fixed $m$ gives $\liminf_{j \to \infty}\varrho^{\mathrm{hyb}}_m(\bd^{(j)}) \geq \epsi_0$ for every $m \geq 1$, which is \eqref{eq:qrate}.
\end{proof}

\begin{remark}
\label{rem:qrate-interpretation}
\normalfont
1. The order of the quantifiers in \eqref{eq:qrate} is essential: the size $m$ of the quantum registers is fixed before $j$ tends to infinity. For $m \geq n_j$ the identity channel of $(\M_{n_j})_*$ is a composite through $\M_{n_j}$, and the recovery error vanishes. The normalization contained in (G) is also necessary: the pairs $\tfrac{1}{j}\bd^{(j)}$ define maps $\OH_2 \to (\M_{n_j})_*$ which, for all sufficiently large $j$, have the same distortion as $\bd^{(j)}$, and the composite through $\M_1$ which sends every matrix $z$ to $\Tr(z)\sigma$, for a fixed density $\sigma$, has an error at most $\tfrac{2}{j}(\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1) \to 0$ on these pairs.

2. In the language of quantum information, Theorem~\ref{thm:qrate} says that no compression scheme in which the encoder writes into a classical register of arbitrary size and, for each value of the register, into a quantum register of dimension at most $m$, approximately recovers the two coefficients of the matrix models of $\OH_2$, simultaneously and with one scheme. The resource which is charged is the largest dimension of a quantum register, not the total dimension of the memory. Incompressible families of states were found by Wolff, Christandl, Durhuus, Hirche and Winter \cite{WCDHW}. For families built from independent Haar unitaries they give explicit lower bounds, for the error averaged over the labels with their probabilities and with the dimension of the whole output charged, with at least three labels \cite[Proposition 9 p.~11]{WCDHW} and with at least eight labels \cite[Proposition 8 p.~11]{WCDHW}, using the Hilbert--Schmidt spectral gap of random unitary channels \cite{Has07}. Their argument uses the memory only through the ranks of the Kraus operators of the composite channel. For a memory with a classical register, the composite has a Kraus family whose operators factor through a single block, hence have rank at most the size of the largest block, so that the same argument charges only the largest block. To specify the norm, let $d \geq 4$ be even, choose $U_1,\ldots,U_{d/2}$ independently with Haar distribution on the unitary group of $\M_n$, and put $U_{i+d/2} = U_i^*$ for $1 \leq i \leq d/2$. For the selfadjoint operator
\[
 T(X) \ov{\mathrm{def}}{=} \frac{1}{d}\sum_{i=1}^{d}U_i X U_i^*
\]
on Hilbert--Schmidt space, the gap concerns $\sup_{\Tr X = 0, \|X\|_2 = 1}\|T(X)\|_2$, which is the largest modulus of an eigenvalue of $T$ on the traceless matrices, since $T$ is selfadjoint for the Hilbert--Schmidt inner product, $T(I_n) = I_n$, and $T$ preserves the traceless matrices, which form the orthogonal complement of $I_n$. Hastings proved that, at fixed $d$, for every $\theta > 0$ this supremum lies within $\theta$ of $\tfrac{2\sqrt{d-1}}{d} < 1$ with probability tending to one as $n \to \infty$ \cite[p.~032315-1]{Has07}. The commutator bounds of \cite[Proposition 5]{WCDHW} only use the corresponding upper bound on the second largest eigenvalue. In fact the corresponding supremum with the matrix operator norm in both places equals one whenever $n \geq 2d$. To see this, fix a unit vector $\xi$ and let $P$ project onto the span of $U_i^*\xi$, $1 \leq i \leq d$. With $r \ov{\mathrm{def}}{=} \mathrm{rank}(P) \leq d$, we have $T(P)\xi = \xi$, since $PU_i^*\xi = U_i^*\xi$ for $1 \leq i \leq d$. Thus $X = P-\tfrac{r}{n}I_n$ is traceless, $T(X)\xi = (1-\tfrac{r}{n})\xi$, and $\|T(X)\| \geq 1-\tfrac{r}{n} = \|X\|$, since the eigenvalues of $X$ are $1-\tfrac{r}{n}$ and $-\tfrac{r}{n}$ and since $\tfrac{r}{n} \leq \tfrac{d}{n} \leq \tfrac{1}{2}$, while $\|T(X)\| \leq \|X\|$ by the triangle inequality. Here $d$ counts all terms, including the adjoints. Song and Zong \cite[Theorem~1 p.~2]{SZ} constructed pairs of equiprobable full-rank states for which any fixed fractional reduction of the output dimension, all the classical registers retained after compression being counted in this dimension, causes a loss of mutual information bounded below independently of the dimension; a classical memory which is not counted in the cost is left to a separate analysis there \cite[Section~VI p.~5]{SZ}. A classical record of arbitrary finite size which is not charged is allowed in \cite[Theorem 10 p.~12 and Corollary 19 p.~16]{WCDHW} for Haar random states when the reference system is large, and in the variant with a classical reference \cite[p.~17]{WCDHW} when the number of labels is large. These results bound the loss of mutual information from below, hence also the trace norm recovery error, by \cite[Lemma 3 p.~3]{WCDHW}. Classical side information of arbitrary size which is not charged is also allowed by Bluhm, Rauber and Wolf \cite[Definition 4.1 and Theorem 5.1]{BRW}, for the compression relative to a fixed compact set of observables, with an error threshold depending on this set. The point of Theorem~\ref{thm:qrate} is its universality: the obstruction holds, with one threshold, for every sequence of matrix models of $\OH_2$ satisfying (G), without any distributional assumption, for two coefficients, and only the size of the quantum registers is charged. In its proof the limiting spectral gap of Theorem~\ref{thm:gap}, which is a gap for a limiting distribution and not for operator norms at finite sizes (Remark~\ref{rem:no-uniform-gap}), replaces the gap of random unitary channels.

3. Consider the eight densities $\omega_{i,r}$ of Step 2 of the proof of Theorem~\ref{thm:qrate}, computed for $\bd^{(j)}$. If a composite $\Phi$ through a memory algebra with blocks of size at most $m$ satisfies $\|\Phi(\omega_{i,r})-\omega_{i,r}\|_1 \leq e$ for all $i,r$, then, by linearity, $\sum_{i=1}^{2}\|\Phi(b_i^{(j)})-b_i^{(j)}\|_1 \leq 2e(\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1)$. Hence, by \eqref{eq:qrate}, the lower limit as $j \to \infty$ of the infimum of such $e$ is at least $\tfrac{\epsi_0}{4}$, for every fixed $m$. Indeed the sum of errors for each composite is at least $\varrho_m^{\mathrm{hyb}}(\bd^{(j)})$. Dividing by $2(\|b_1^{(j)}\|_1+\|b_2^{(j)}\|_1)$, which tends to $4$ and is eventually positive, gives the bound even if the infimum is not attained. This consequence for the compression of finite families of states, the description of the limiting minimal sufficient algebras of such experiments and the general relation between asymptotic compression and injectivity are developed in \cite{ArhD}. The stability of the simultaneous catalytic transport of finite families of states under approximate reversibility is treated in \cite{ArhC}.
\end{remark}

\subsection{Injective von Neumann algebras}
\label{subsec:injective}

We now prove Theorem~\ref{thm:main} in full generality. We use the characterization of injectivity by semidiscreteness in the following form, which requires neither a factor nor a separable predual.

\begin{lemma}
\label{lem:semidiscrete}
Let $\cal{M}$ be a nonzero injective von Neumann algebra. There exist a directed set $\mathbb A$, positive integers $D_\alpha$ and normal unital completely positive maps $B_\alpha \co \cal{M} \to \M_{D_\alpha}$ and $A_\alpha \co \M_{D_\alpha} \to \cal{M}$, $\alpha \in \mathbb A$, such that $\lim_\alpha\omega(A_\alpha B_\alpha(x)) = \omega(x)$ for any $x \in \cal{M}$ and any $\omega \in \cal{M}_*$.
\end{lemma}

The implication from injectivity to semidiscreteness is due to Wassermann \cite[Theorem 6 p.~45]{Was77}. The factorization through matrix algebras by completely positive contractions was sketched by Choi and Effros \cite[pp.~75--76]{CE78}, and its normal unital form is formulated by Haagerup \cite[Section 1 pp.~163--164]{Haa85}. The converse implication, from semidiscreteness to injectivity, is due to Effros and Lance \cite[Corollary 5.10 p.~27]{EL77}; we do not use it. We deduce the lemma from the version of Takesaki \cite[Theorem XV.3.1 pp.~173--174]{Tak3}.

\begin{proof}
For a von Neumann algebra $\cal{M}$ acting on a Hilbert space $H$, the existence of a projection of norm one from $\B(H)$ onto $\cal{M}$, which is the definition of injectivity used in this paper, is equivalent, by \cite[Corollary XV.1.3 p.~155]{Tak3}, to the injectivity of $\cal{M}$ in the sense of \cite[Definition XV.1.2 p.~155]{Tak3}, which is condition (i) of \cite[Theorem XV.3.1 pp.~173--174]{Tak3}. By the implication from (i) to (iii) of \cite[Theorem XV.3.1 pp.~173--174]{Tak3}, there is a net $(S_\alpha,T_\alpha)_{\alpha \in \mathbb A}$ of pairs of completely positive contractions $S_\alpha \co \cal{M} \to \M_{D_\alpha}$ and $T_\alpha \co \M_{D_\alpha} \to \cal{M}$, with $S_\alpha$ normal, such that $T_\alpha S_\alpha(x) \to x$ in the $\sigma$-strong$^*$ topology for any $x \in \cal{M}$. The maps $T_\alpha$ are normal, since their domains are finite-dimensional. Since the $\sigma$-strong$^*$ topology is finer than the $\sigma$-weak topology, $\omega(T_\alpha S_\alpha(x)) \to \omega(x)$ for any $x \in \cal{M}$ and $\omega \in \cal{M}_*$.

We make the maps unital. Fix a normal state $\varphi$ on $\cal{M}$ (a unit vector state in a nonzero normal unital representation suffices, and faithfulness is unnecessary) and let $\tr$ denote the normalized trace on $\M_{D_\alpha}$. Since $S_\alpha$ is completely positive and contractive, $0 \leq S_\alpha(1) \leq 1$, and in the same way $0 \leq T_\alpha(1) \leq 1$. Put
\[
 B_\alpha(x) \ov{\mathrm{def}}{=} S_\alpha(x)+\varphi(x)\big(1-S_\alpha(1)\big) ,\quad
 A_\alpha(z) \ov{\mathrm{def}}{=} T_\alpha(z)+\tr(z)\big(1-T_\alpha(1)\big) .
\]
The maps $x \mapsto \varphi(x)(1-S_\alpha(1))$ and $z \mapsto \tr(z)(1-T_\alpha(1))$ are normal and completely positive. Indeed, if $[x_{ab}] \in \M_q(\cal{M})$ is positive, then the scalar matrix $[\varphi(x_{ab})]$ is positive, since $\sum_{a,b}\ovl{\lambda_a}\varphi(x_{ab})\lambda_b = \varphi(\Lambda^*[x_{ab}]\Lambda) \geq 0$ for the column $\Lambda = (\lambda_b1)_b$, and hence $[\varphi(x_{ab})(1-S_\alpha(1))] = [\varphi(x_{ab})] \ot (1-S_\alpha(1))$ is positive; the same argument applies to $\tr$. Hence $B_\alpha$ and $A_\alpha$ are normal, unital and completely positive. By the definition of $A_\alpha$ applied to $z = B_\alpha(x)$, and by the linearity of $T_\alpha$ applied to $B_\alpha(x) = S_\alpha(x)+\varphi(x)(1-S_\alpha(1))$, we have
\begin{align*}
 A_\alpha B_\alpha(x)
 &= T_\alpha\big(B_\alpha(x)\big)+\tr\big(B_\alpha(x)\big)\big(1-T_\alpha(1)\big) \\
 &= T_\alpha S_\alpha(x)+\varphi(x)T_\alpha\big(1-S_\alpha(1)\big)+\tr\big(B_\alpha(x)\big)\big(1-T_\alpha(1)\big) .
\end{align*}
Since $T_\alpha(1-S_\alpha(1)) = T_\alpha(1)-T_\alpha S_\alpha(1)$, we obtain
\[
 A_\alpha B_\alpha(x)-T_\alpha S_\alpha(x) = \varphi(x)\big(T_\alpha(1)-T_\alpha S_\alpha(1)\big)+\tr\big(B_\alpha(x)\big)\big(1-T_\alpha(1)\big) \ov{\mathrm{def}}{=} \Delta_\alpha(x) .
\]
The map $\Delta_\alpha$ is positive, since $T_\alpha(1)-T_\alpha S_\alpha(1) = T_\alpha(1-S_\alpha(1)) \geq 0$, $1-T_\alpha(1) \geq 0$, and $\varphi$ and $\tr \circ B_\alpha$ are positive functionals. Moreover $\Delta_\alpha(1) = 1-T_\alpha S_\alpha(1)$. Let $\omega \in \cal{M}_*$ be positive. Then $\omega \circ \Delta_\alpha$ is a positive functional on $\cal{M}$, so that $|\omega(\Delta_\alpha(x))| \leq \omega(\Delta_\alpha(1))\|x\| = \omega(1-T_\alpha S_\alpha(1))\|x\| \to 0$. Hence
\[
 \omega\big(A_\alpha B_\alpha(x)\big)-\omega(x) = \omega\big(\Delta_\alpha(x)\big)+\omega\big(T_\alpha S_\alpha(x)-x\big) \xra[\alpha]{} 0 .
\]
Since every $\omega \in \cal{M}_*$ is a linear combination of four positive normal functionals, by the Jordan decomposition of its real and imaginary parts, the lemma follows.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:main}]
Let $\cal{M}$ be an injective von Neumann algebra and suppose that $u \co \OH_2 \to \cal{M}_*$ is a linear complete isometry. Put $\varphi_i \ov{\mathrm{def}}{=} u(e_i)$ for $i = 1,2$. Since $u$ is injective and $e_1 \neq 0$, we have $\varphi_1 \neq 0$, so that $\cal{M}_* \neq \{0\}$, hence $\cal{M} \neq \{0\}$, and Lemma~\ref{lem:semidiscrete} applies. For a normal unital completely positive map $T$ between von Neumann algebras, the preadjoint $T_* \co \psi \mapsto \psi \circ T$ is a channel, hence a complete contraction between the preduals (Subsection~\ref{subsec:channels}).

\emph{Step 1: codes through one matrix algebra.} We claim that for any $\eta > 0$ there exist an integer $D \geq 1$ and normal unital completely positive maps $B \co \cal{M} \to \M_D$ and $A \co \M_D \to \cal{M}$ such that
\begin{equation}
\label{eq:inj-code}
 \|\varphi_i \circ AB-\varphi_i\| < \eta ,\quad i = 1,2 .
\end{equation}
Indeed, take nets $(A_\alpha)$ and $(B_\alpha)$ as in Lemma~\ref{lem:semidiscrete}. In the Banach space $\cal{M}_* \oplus \cal{M}_*$ with the maximum norm, the pairs $(\varphi_1 \circ A_\alpha B_\alpha,\varphi_2 \circ A_\alpha B_\alpha)$ converge weakly to $(\varphi_1,\varphi_2)$, since every continuous linear functional on this space is given by a pair of elements of $\cal{M}$. By the Hahn--Banach separation theorem, the weak closure of a convex set coincides with its norm closure, so that $(\varphi_1,\varphi_2)$ belongs to the norm closure of the convex hull of these pairs. Hence there exist indices $\alpha_1,\ldots,\alpha_L$ and weights $t_1,\ldots,t_L \geq 0$ with $\sum_{l=1}^{L}t_l = 1$ such that $\|\sum_{l=1}^{L}t_l\varphi_i \circ A_{\alpha_l}B_{\alpha_l}-\varphi_i\| < \eta$ for $i = 1,2$. Put $D \ov{\mathrm{def}}{=} \sum_{l=1}^{L}D_{\alpha_l}$, let $B(x) \in \M_D$ be the block diagonal matrix with the diagonal blocks $B_{\alpha_1}(x),\ldots,B_{\alpha_L}(x)$, and put $A(z) \ov{\mathrm{def}}{=} \sum_{l=1}^{L}t_lA_{\alpha_l}(z_{ll})$ for $z \in \M_D$, where $z_{ll}$ is the $l$-th diagonal block of $z$. Both maps are normal, unital and completely positive, and $AB = \sum_{l=1}^{L}t_lA_{\alpha_l}B_{\alpha_l}$. This proves \eqref{eq:inj-code}.

\emph{Step 2: a sequence satisfying (G).} For any integer $j \geq 1$, Step 1 gives an integer $D_j \geq 1$ and normal unital completely positive maps $B_j \co \cal{M} \to \M_{D_j}$ and $A_j \co \M_{D_j} \to \cal{M}$ with $\|\varphi_i \circ A_jB_j-\varphi_i\| < \tfrac{1}{j}$ for $i = 1,2$. Let $b_i^{(j)} \in \M_{D_j}$ be the matrix which represents the normal functional $\varphi_i \circ A_j$ in the trace pairing, that is $\varphi_i(A_j(z)) = \Tr(b_i^{(j)}z)$ for $z \in \M_{D_j}$. Let $s \geq 1$ and $x = (x_1,x_2) \in \M_s(\OH_2)$, identified with $\sum_{i=1}^{2}x_i \ot e_i$. Since $(A_j)_*$ is a complete contraction and $u$ is a complete isometry, we have
\[
 \bigg\|\sum_{i=1}^{2}x_i \ot b_i^{(j)}\bigg\|_{\M_s((\M_{D_j})_*)}
 \leq \bigg\|\sum_{i=1}^{2}x_i \ot \varphi_i\bigg\|_{\M_s(\cal{M}_*)}
 = \|x\|_{\M_s(\OH_2)} .
\]
On the other hand, $(B_j)_*$ is a complete contraction which maps $\varphi_i \circ A_j$ to $\varphi_i \circ A_jB_j$. Using $\|y \ot \psi\|_{\M_s(\cal{M}_*)} = \|y\|\|\psi\|$ for $y \in \M_s$ and $\psi \in \cal{M}_*$, and $\|x_i\| \leq \|x\|_{\M_s(\OH_2)}$ by \eqref{eq:p-entries}, we obtain
\begin{align*}
 \|x\|_{\M_s(\OH_2)}
 &\leq \bigg\|\sum_{i=1}^{2}x_i \ot (\varphi_i \circ A_jB_j)\bigg\|_{\M_s(\cal{M}_*)}+\sum_{i=1}^{2}\|x_i\|\|\varphi_i \circ A_jB_j-\varphi_i\| \\
 &\leq \bigg\|\sum_{i=1}^{2}x_i \ot b_i^{(j)}\bigg\|_{\M_s((\M_{D_j})_*)}+\frac{2}{j}\|x\|_{\M_s(\OH_2)} .
\end{align*}
Hence the sequence $(\bd^{(j)})_{j \geq 1}$ of pairs $\bd^{(j)} = (b_1^{(j)},b_2^{(j)})$ satisfies (G).

\emph{Step 3: a code of fixed size.} Let $\epsi_0$ be the constant of Theorem~\ref{thm:qrate}. By Step 1 there are an integer $D \geq 1$ and normal unital completely positive maps $B \co \cal{M} \to \M_D$ and $A \co \M_D \to \cal{M}$ satisfying \eqref{eq:inj-code} with $\eta \ov{\mathrm{def}}{=} \tfrac{\epsi_0}{4}$. For $j \geq 1$ the maps $B_j \circ A \co \M_D \to \M_{D_j}$ and $B \circ A_j \co \M_{D_j} \to \M_D$ are normal, unital and completely positive, so that $\Gamma_j \ov{\mathrm{def}}{=} (B_j \circ A)_*$ and $\Psi_j \ov{\mathrm{def}}{=} (B \circ A_j)_*$ are channels from $(\M_{D_j})_*$ to $(\M_D)_*$ and from $(\M_D)_*$ to $(\M_{D_j})_*$, respectively. In particular $(B_j \circ A)_* = A_* (B_j)_*$ and $(B \circ A_j)_* = (A_j)_* B_*$. Evaluating at $z \in \M_{D_j}$ gives $\Tr(\Psi_j\Gamma_j(b_i^{(j)})z) = \Tr(b_i^{(j)} B_j(A(B(A_j(z)))))$. The functional represented by $\Psi_j\Gamma_j(b_i^{(j)})$ is $\varphi_i \circ A_jB_jABA_j$. Since precomposition with the unital completely positive map $A_j$ is contractive on $\cal{M}_*$, we obtain
\begin{align*}
 \big\|\Psi_j\Gamma_j(b_i^{(j)})-b_i^{(j)}\big\|_1
 &= \big\|(\varphi_i \circ A_jB_jAB-\varphi_i) \circ A_j\big\|
 \leq \big\|\varphi_i \circ A_jB_jAB-\varphi_i\big\| \\
 &\leq \big\|(\varphi_i \circ A_jB_j-\varphi_i) \circ AB\big\|+\big\|\varphi_i \circ AB-\varphi_i\big\|
 < \frac{1}{j}+\frac{\epsi_0}{4} .
\end{align*}
Summing over $i = 1,2$, we obtain $\varrho^{\mathrm{hyb}}_D(\bd^{(j)}) \leq \varrho_D(\bd^{(j)}) < \tfrac{2}{j}+\tfrac{\epsi_0}{2}$ for any $j \geq 1$, since $\Psi_j\Gamma_j$ is a composite through the single matrix algebra $\M_D$. Hence $\liminf_{j \to \infty}\varrho^{\mathrm{hyb}}_D(\bd^{(j)}) \leq \tfrac{\epsi_0}{2}$, which contradicts Theorem~\ref{thm:qrate} applied to the sequence of Step 2. Hence there is no complete isometry $u$.
\end{proof}

\begin{remark}
\label{rem:injective-other}
\normalfont
1. Theorem~\ref{thm:main} localizes. Let $u \co \OH_2 \to \cal{M}_*$ be a linear complete isometry and let $p$ be the supremum of the support projections of the normal positive functionals $|u(e_i)|$ and $|u(e_i)^*|$, $i = 1,2$. The restriction $\psi \mapsto \psi|_{p\cal{M}p}$ is the preadjoint of the inclusion map $p\cal{M}p \to \cal{M}$, and the map $\varphi \mapsto \varphi(p \cdot p)$ is the preadjoint of the normal unital completely positive compression $x \mapsto pxp$ from $\cal{M}$ onto $p\cal{M}p$. Both are complete contractions. Since $u(e_i)(x) = u(e_i)(pxp)$ for $x \in \cal{M}$, the second map is a left inverse of the first one on the range of $u$, so that the restriction to $p\cal{M}p$ is a complete isometry on the range of $u$. Hence $p\cal{M}p$ is not injective. The same holds for any von Neumann subalgebra with a normal conditional expectation onto it that preserves the functionals $u(e_i)$.

2. By Theorem~\ref{thm:main}, the von Neumann algebra of Remark~\ref{rem:some-predual}, whose predual is an ultraproduct of the preduals $(\M_{n_j})_*$ and contains $\OH_2$ completely isometrically, is not injective.

3. For von Neumann algebras generated by an upward directed family of finite-dimensional $*$-subalgebras, Proposition~\ref{prop:main-afd} gives a proof of Theorem~\ref{thm:main} which does not use the present section. Theorem~\ref{thm:main} for general injective algebras, and Theorem~\ref{thm:sf}, together show that a von Neumann algebra whose predual contains $\OH_2$ completely isometrically is neither injective nor semifinite, as is the case for the free Araki--Woods factors of Theorem~\ref{thm:intro-explicit}.
\end{remark}

By Theorems~\ref{thm:main} and \ref{thm:sf}, a von Neumann algebra whose predual contains $\OH_2$ completely isometrically is neither injective nor semifinite. Theorems~\ref{thm:explicit}, \ref{thm:types} and \ref{thm:periodic}, Corollaries~\ref{cor:explicit-transfer} and \ref{cor:rotation} and Proposition~\ref{prop:atom} provide prescribed factors of each type $\mathrm{III}_\lambda$, $0 \leq \lambda \leq 1$, whose preduals contain $\OH$ completely isometrically, and in particular all the free Araki--Woods algebras whose representation has an eigenvector of nonzero frequency, or contains the translations of infinite multiplicity as a direct summand, or contains the translations of multiplicity one together with a nonzero fixed vector. If the representation contains the translations of finite multiplicity $m \geq 2$ as a direct summand, Corollary~\ref{cor:explicit-transfer}, part 2, gives $\OH_m$, in particular $\OH_2$, and a complete isometry of $\OH$ itself follows from \cite[Theorem~4.4]{ArhB}, see Remark~\ref{rem:P1}, part 2. Indeed, the proof of Corollary~\ref{cor:explicit-transfer}, part 2, gives a copy of $\cal{P}_m$ with a normal conditional expectation onto it. By \cite[Theorem~4.4]{ArhB}, this copy is also a copy of $\cal{P}_\infty$, and Corollary~\ref{cor:explicit-transfer}, part 1, applies with $m = \infty$.

\begin{remark}
\label{rem:P1}
\normalfont
This remark collects consequences of results of the companion paper \cite{ArhB}. The statements marked \emph{(proved here)} use only the present paper. The statements marked \emph{(using \cite{ArhB})} use the cited results of \cite{ArhB} as external inputs. None of them is used to prove our theorems.

1. \emph{(Proved here.)} The free Araki--Woods factor $\cal{P}_1$ of the translations of multiplicity one is not covered by the explicit construction of Section~\ref{sec:explicit}, beyond the one-dimensional space $\OH_1$ given by Theorem~\ref{thm:explicit} with $m = 1$. Indeed, by Remark~\ref{rem:kernel-rigidity}, the covariance used in Section~\ref{sec:explicit} cannot be realized by one-particle vectors with a simple Lebesgue spectrum for $d \geq 2$. This multiplicity argument rules out the stated covariance prescription, without classifying all possible first-chaos formulas.

2. \emph{(Using \cite{ArhB}.)} Nevertheless, the predual of $\cal{P}_1$ contains $\OH$ completely isometrically. Indeed, by \cite[Theorem~4.4]{ArhB}, there is an isomorphism of $\cal{P}_1$ onto $\cal{P}_\infty$ which carries the vacuum state to the vacuum state, and Theorem~\ref{thm:explicit} applies to $\cal{P}_\infty$. Composing the copy of $\OH$ in $(\cal{P}_\infty)_*$ with this isomorphism gives normal functionals on $\cal{P}_1$ realizing $\OH$, but the isomorphism does not supply a first-chaos formula on $\cal{P}_1$. Independently of \cite[Theorem~4.4]{ArhB}, a proper embedding of $(\cal{P}_\infty,\varphi)$ into $(\cal{P}_1,\varphi)$ which preserves the vacuum states and whose range is the image of a faithful normal conditional expectation is constructed in \cite[Theorem~3.7]{ArhB}, together with an isometry $\mathfrak{V}$ from the full Fock space of $\cal{P}_\infty$ into that of $\cal{P}_1$ with $\mathfrak{V}\Omega = \Omega$. Combined with Theorem~\ref{thm:explicit} and Lemma~\ref{lem:cond-exp}, it gives the explicit vectors $\xi_j \ov{\mathrm{def}}{=} \mathfrak{V}g_j$, $j \geq 1$, of the Fock space of $\cal{P}_1$, where $g_j$ is the one-particle vector of Theorem~\ref{thm:intro-explicit}, such that the normal functionals $a \mapsto \tfrac{2}{c_*}(\la a\Omega,\xi_j\ra+\la a\xi_j,\Omega\ra)$ on $\cal{P}_1$ are the images of the basis vectors $e_j$ under a complete isometry of $\OH$ into $(\cal{P}_1)_*$ \cite[Corollary~3.8]{ArhB}. These vectors lie in the closed span of the tensors of length at least three \cite[Remark~3.9]{ArhB}, so that they do not give a first-chaos formula either.

3. \emph{(Proved here.)} Let $(U_t)$ be a strongly continuous orthogonal representation of $\R$ on a separable real Hilbert space $H_\R$. The absolutely continuous subspace of the complexification of $H_\R$ for the generator of $(U_t)$ is invariant under the complex conjugation, since the spectral measure of the conjugate of a vector is the image of its spectral measure under $u \mapsto -u$. Hence it is the complexification of a closed invariant real subspace $H_\R^{\mathrm{ac}}$ of $H_\R$, and $H_\R$ is the orthogonal direct sum of $H_\R^{\mathrm{ac}}$ and of its orthogonal complement, which is invariant since each $U_t$ is orthogonal. By the free product decomposition of Subsection~\ref{subsec:faw} and by Takesaki's theorem as in the proof of Corollary~\ref{cor:explicit-transfer}, the von Neumann subalgebra of $\Gamma(H_\R,U_t)''$ generated by the fields of the vectors of $H_\R^{\mathrm{ac}}$, which is the free Araki--Woods algebra of the restriction of $(U_t)$ to $H_\R^{\mathrm{ac}}$, is the range of a normal conditional expectation on $\Gamma(H_\R,U_t)''$.

4. \emph{(Using \cite{ArhB}.)} In the same way as in part 2, the companion paper \cite{ArhB} shows that the free Araki--Woods factor of any nonzero purely absolutely continuous strongly continuous orthogonal representation of $\R$ on a separable real Hilbert space, with its free quasi-free state, is isomorphic to $(\cal{P}_\infty,\varphi)$ \cite[Theorem~5.11, part 2]{ArhB}. Combined with part 3 and with Corollary~\ref{cor:explicit-transfer}, part 1, applied with $m = \infty$, this shows that $\OH$ embeds completely isometrically into the predual of $\Gamma(H_\R,U_t)''$ as soon as the spectral measure of $(U_t)$ has a nonzero absolutely continuous part.
\end{remark}


\paragraph{AI statement.} The author acknowledges having used a calculator.

\paragraph{Competing interests.} The author declares that he has no competing interests.

\paragraph{Data availability.} No data sets were generated or analysed during the current study.

{\footnotesize

\vspace{0.2cm}

\noindent C\'edric Arhancet\\
\noindent 6 rue Didier Daurat, 81000 Albi, France\\
URL: \href{https://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
cedric.arhancet@protonmail.com\\
ORCID: 0000-0002-5179-6972

}

\end{document}